\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs,mathtools,microtype,booktabs,longtable,array}
\usepackage[a4paper,margin=27mm]{geometry}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}{Question}

\theoremstyle{remark}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\Alg}{Alg}

\newcommand{\Q}{\mathbf Q}\newcommand{\Z}{\mathbf Z}\newcommand{\F}{\mathbf F}

\title{The axis form of a Lefschetz pencil on an abelian variety over a finite field is positive definite when normalized Frobenius has at most one root-of-unity eigenvalue on the variable cohomology}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $B$ be the smooth axis of a Lefschetz pencil on an abelian variety
$X$ of dimension $2r+2$ over a finite field. Grothendieck's programme on
heights (Montpellier archive, cote~44) needs the form $(-1)^r\int_Bxy$
to be positive definite on the algebraic classes of $B$ killed by the
Gysin map to $X$. We prove this whenever, after a known positive
algebraic subspace is removed, normalized Frobenius on the remaining
variable cohomology has at most one eigenvalue that is a root of unity,
counted with multiplicity, assuming no Tate or standard conjecture.
Variants allow one such direction in each block of an algebraic
orthogonal decomposition, a line over a totally real field, or an
imaginary-quadratic plane reversed by Frobenius. We construct genuine
Lefschetz pencils to which they apply: $S_3$-symmetric families with
three residual potential Tate directions and analogues in all even
dimensions, dihedral families with unbounded residual multiplicity, cyclic families on powers of an elliptic curve in every
characteristic, where the height pairing of the pencil is positive with
the expected radical, and supersingular axes with positive spans of
every rank. For every prime $p\equiv3\pmod4$ we construct a smooth
surface in $E^4$, $E:y^2=x^3-x$, with no lift to characteristic zero,
and axes containing it whose primitive class is not the specialization
of an algebraic class on any smooth projective lift of ramification
index at most $3p$ (at most $5$ if $p=3$). Products of Fermat
hypersurfaces satisfy the Hodge standard conjecture in characteristic
$p$ if abelian varieties do; the degree-seven Fermat fourfold in
characteristic two satisfies the Tate conjecture; even-dimensional
supersingular Fermat hypersurfaces and their squares satisfy the Hodge
standard conjecture; and effective cycles of complementary dimensions on
an abelian variety obey a sharp intersection bound in all
characteristics.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The question}
Let $k$ be a finite field of characteristic $p$, let $X/k$ be an
abelian variety of dimension $2r+2$ with $r\geq1$, let $L$ be an
ample line bundle with $h=c_1(L)$, and let $\kappa:B\hookrightarrow X$
be a smooth complete intersection of two members of $|L|$: the axis
of the pencil they span. For a prime $\ell\ne p$ the
\emph{variable middle cohomology} of the axis is
\[
 V_\ell=\ker\bigl(\kappa_*:H^{2r}(B_{\bar k},\Q_\ell(r))
          \longrightarrow H^{2r+4}(X_{\bar k},\Q_\ell(r+2))\bigr).
\]
Write $\Alg^r(B)$ for the image of the rational cycles of codimension
$r$ on $B_{\bar k}$ in $H^{2r}(B_{\bar k},\Q_\ell(r))$, for one fixed
$\ell=\ell_0$, and put
\[
 A_B=\Alg^r(B)\cap V_{\ell_0},\qquad q_B(x,y)=(-1)^r\int_Bxy .
\]

\begin{question}\label{q:axis}
Is $q_B$ positive definite on $A_B$?
\end{question}

The question comes from Grothendieck's programme on heights in
cote~44 of the Montpellier archive. The programme lists, as Theorem~5
on scan~004, the positivity of a height pairing attached to a Lefschetz
pencil, and a marginal note on the letter of scan~008 restricts it to
primitive classes \cite[cote~44, scans~004 and~008]{GrothCote44}. For a
genuine Lefschetz pencil on $X$ with generic member $Y$, the height
pairing on $\CH^{r+1}(Y)_{\mathrm{hom},\Q}$, modulo the classes
$\mathcal H_0$ that come from the blow-up $\operatorname{Bl}_BX$, is the
orthogonal sum of the ambient form on the primitive algebraic middle
classes of $X$ and the form $q_B$ on $A_B$
\cite[Theorem~17.3]{TomeIIB}. If the ambient form is positive definite,
the height is therefore positive semidefinite with radical exactly
$\mathcal H_0$ if and only if $q_B$ is positive definite on $A_B$
\cite[Corollary~17.4]{TomeIIB}. The ambient form is positive definite
when the Hodge standard conjecture holds for $X$; Question~\ref{q:axis}
is the other half. By \cite[Proposition~15.7]{TomeIIB}, $A_B$ is the
orthogonal complement of the ambient classes in the primitive algebraic
middle classes of $B$, so Question~\ref{q:axis} is the part of the Hodge
standard conjecture for $B$ in its middle degree that the conjecture for
$X$ does not cover. In characteristic zero both forms are positive
definite by Hodge theory \cite[Corollary~17.4]{TomeIIB}.

The first approach, \emph{approach~(a)}, is to lift: if a class of
$A_B$ lifts together with $B$ to an algebraic class in characteristic
zero, its sign is the Hodge--Riemann sign. Most of this paper concerns
instead what Frobenius and the crystalline comparison determine without
lifting, and the limits of approach~(a).

\subsection{Results}
\emph{Frobenius criteria.} Let $K\subset A_B$ be a rational subspace on
which $q_B$ is known to be positive definite ($K=0$ is allowed), and let
$\tau$ be the number of roots of unity, counted with algebraic
multiplicity, among the eigenvalues of normalized Frobenius on the
orthogonal complement of $K$ in $V_\ell$. If $\tau\leq1$, then $q_B$ is
positive definite on all of $A_B$, and $A_B$ is $K$ or $K\perp\Q z$ with
$q_B(z,z)>0$ (A15). No Tate conjecture, Frobenius semisimplicity or
standard conjecture is assumed, and the cycles spanning $K$ need not
lift. The same holds block by block for an orthogonal decomposition of
the variable cohomology by algebraic idempotents defined on a lift of
the axis (A19), with symmetric-group and elementary two-group examples
(A19a, A19b); for one line over a totally real coefficient field of the
block (A24); and for an imaginary-quadratic block on which Frobenius
reverses the action, where two residual directions are allowed (A34,
A34a). The last criterion compares the Hasse invariants of the Betti
and crystalline forms: given self-dual Betti and crystalline lattices
and an imaginary-quadratic operator anticommuting with Frobenius, if
the whole potential Tate part is spanned by a rational space $T$ of
algebraic classes, then the negative index of $q_T$ is divisible by
four. This holds at inert primes (A34, A36), at split primes (A37) and
at the prime two (A41, A41a); a skew correspondence on the non-Tate part
of the special fibre suffices (A36), and such a correspondence does not
exist on every axis (A36b).
Along the way, the kernels of the $\ell$-adic and crystalline cycle
class maps coincide on projected cycles when $\tau\leq1$ (A18b, A18d),
which gives a necessary Hodge-filtration test for lifting a class
(A18c). Section~\ref{sec:c44-a17} treats residual blocks of rank two and
three that are fully algebraic, and shows by arithmetic examples that
the data used above cannot decide their signs.

\emph{Families.} The criteria apply to genuine Lefschetz pencils
constructed here: an affine $S_3$-action on $E^6$ for any elliptic curve
$E$ in characteristic $p>3$, with three residual potential Tate
directions and positive definite $A_B$ on a Zariski-dense set of closed
parameters (A20, A21, A21a), and its analogue in every even dimension
(A23); a dihedral family of order ten with five residual directions
(A25), and dihedral families whose residual multiplicity grows without
bound with the dimension (A26); cyclic families on powers of an
elliptic curve in every characteristic, with an imaginary-quadratic
residual plane (A35 and A37b for $p\equiv2\pmod 3$, A38 for
$p\equiv1\pmod3$, A40 in characteristic three, A42 and A42a in
characteristic two); and closed supersingular axes carrying positive
spans of every rank (A16a). On the cyclic families the ambient form is
positive definite unconditionally, and the height pairing of the pencil
is positive semidefinite with radical exactly $\mathcal H_0$ (A42b).

\emph{Nonliftable primitive classes.} For every prime $p\equiv3\pmod4$
there is a smooth connected surface $S\subset E^4$, with
$E:y^2=x^3-x$, that has no smooth projective lift to characteristic
zero: its top cup form on $H^1$ has zero infinitesimal stabilizer (A14,
A14b). There are genuine Lefschetz axes $B\subset E^6$ containing
$S\times\{0\}^2$ on which the primitive class $w$ of $S$ spans $A_B$ and
has positive square, and $w$ is not the specialization of an algebraic
class on any smooth projective lift of $B$ over a complete discrete
valuation ring of absolute ramification index at most~$5$ when $p=3$
(A31f, A31i, A31t) and at most $3p$ when $p\geq7$ (A31j--A31s). For
larger ramification the lifting of $w$ is reduced to lifting $S$ to a
finite order inside the model (A31l, A31o, A31q). Section~\ref{sec:final-research-limits}
records where this method stops.

\emph{Fermat hypersurfaces and abelian varieties.} The motive of a
Fermat hypersurface of degree $d$ over $\Z[1/d,\zeta_{2d}]$ is a direct
summand of a sum of Tate twists of motives of powers of the Jacobian of
the Fermat curve (F08). Consequently, if the Hodge standard conjecture
holds for abelian varieties in characteristic $p$, it holds for products
of Fermat hypersurfaces with their product polarizations, and for every
polarization when the factors have dimension at least three (F10). For
the degree-seven Fermat fourfold in characteristic two, which is not
supersingular, the Tate conjecture holds in every codimension, with
$360$ Tate classes coming from explicit ruled surfaces that are not
specializations of algebraic classes in the Fermat lifting, and the
Hodge standard conjecture holds for it (F11--F14). Even-dimensional
supersingular Fermat hypersurfaces satisfy the Hodge standard
conjecture, and so do their squares for the Segre polarization,
together with the Lefschetz standard conjecture and the other
conditions of Grothendieck's cote~16 (S01--S03). On an abelian variety
of dimension $g$ in any characteristic, effective cycles $Z,Z'$ of
complementary dimensions $r,g-r$ satisfy the sharp bound
$\deg(Z\cdot Z')\leq\deg(h^rZ)\deg(h^{g-r}Z')/(r!(g-r)!\chi(L))$
(W01, W12). Under hypothesis~(HSA) below, a multiple of every class in a
Weil plane is a difference of effective cycles, with the multiple and
the degrees bounded quadratically in the least degree of a subvariety
detecting the plane (W02--W04, W13).

\subsection{Two hypotheses}
Two statements about abelian varieties in characteristic $p$ enter some
results as explicit hypotheses:

\begin{itemize}
\item[(HSA)] For every abelian variety over an algebraically closed
field of characteristic $p$, numerical and $\ell$-adic homological
equivalence coincide, and the Hodge standard conjecture holds for every
ample class.
\item[(TA)] The $\ell$-adic Tate conjecture holds for abelian varieties
over finite fields of characteristic $p$.
\end{itemize}

Both are stated in OpenAI's preprint on the rational Hodge conjecture
for CM abelian varieties \cite[Corollaries~8.3 and~8.4]{OpenAI032}; see
also Milne's account \cite{MilneReport2026}. No result of this paper
uses them unless its statement says so. They are used in F10, F11(4),
F12(3), W02--W04 and W13, and in remarks on the full height for an
arbitrary ambient abelian variety. For the powers of elliptic curves of
A42b, and for Lefschetz classes in general
\cite[Remarks~3.7--3.8]{MilnePolarizations2002}, the needed positivity
is known unconditionally.

\subsection{Relation to Tome~II.B}
Tome~II.B of the series \emph{The algebraic geometry of Alexander
Grothendieck and its development} \cite{TomeIIB} proves the height
isometry and the specialization results used above (its Chapter~17),
and, in its Chapter~15, the primitive decomposition of the axis, the
lifting of an embedded axis, axes through prescribed centres with a
positive Gram bound, the selection of closed axes with prescribed
algebraic kernel by monodromy, the explicit tensor certificate behind
A14, the coherent semiregularity and Hodge freeness of the lifts, the
lifting of a class from a finite initial support, and the Hasse
invariant of the central slope space. We cite those results there and
do not repeat them. Every new result stated in this paper is proved
here in full.

\subsection{Organization and conventions}
Section~\ref{sec:setup} fixes the setting. The results carry names
(A14, A31f, F10, \dots) by which the text refers to them;
Table~\ref{tab:results} gives the place of each. Equation tags carry the name of the
result they belong to. \emph{Geometric generic} parameter points are
taken over algebraic closures of function fields; they are not closed
points over $\overline{\F}_p$, and a statement at the former does not
by itself settle the sign at the latter. Positive semidefiniteness and
positive definiteness are kept apart throughout, and no equality of
numerical and homological equivalence on an axis is assumed unless it
is stated.

\begin{longtable}{@{}p{12mm}p{104mm}p{28mm}@{}}
\caption{The named results and where they are stated.}\label{tab:results}\\
\toprule Name & Statement & Place\\ \midrule\endfirsthead
\toprule Name & Statement & Place\\ \midrule\endhead
\bottomrule\endlastfoot
A14 & A smooth surface with an intrinsic lifting obstruction & Section~\ref{sec:b1}\\
A14a & Orthogonal freedom of the variable middle summand & Section~\ref{sec:b52}\\
A14b & Varying the residue characteristic & Proposition~\ref{res:A14b}\\
A15 & A positive span and one potential Tate direction & Theorem~\ref{res:A15}\\
A15a & The simple rank-one case & Corollary~\ref{res:A15a}\\
A16 & Odd orthogonal selection & Lemma~\ref{res:A16}\\
A16a & Closed supersingular axes with positive spans of arbitrary rank & Corollary~\ref{res:A16a}\\
A17 & Determinant parity for a fully algebraic Tate block & Proposition~\ref{res:A17}\\
A17a & Sharp arithmetic ambiguity away from one prime & Proposition~\ref{res:A17a}\\
A17b & A Tate isocrystal need not be an admissible subobject & Proposition~\ref{res:A17b}\\
A18b & Realization independence after one potential Tate direction & Proposition~\ref{res:A18b}\\
A18c & A necessary filtered test for a class, not just a representative & Corollary~\ref{res:A18c}\\
A18d & A common kernel for finite-group blocks & Corollary~\ref{res:A18d}\\
A19 & The orthogonal block criterion & Theorem~\ref{res:A19}\\
A19a & A tame elementary two-group criterion & Corollary~\ref{res:A19a}\\
A19b & Finite-group matrix idempotents & Corollary~\ref{res:A19b}\\
A20 & The affine $S_3$ axis family & Theorem~\ref{res:A20}\\
A21 & Monodromy on the three rational multiplicity spaces & Theorem~\ref{res:A21}\\
A21a & Actual closed axes with three residual Tate directions & Corollary~\ref{res:A21a}\\
A23 & Higher-dimensional symmetry-separated axis signs & Theorem~\ref{res:A23}\\
A24 & One residual direction over a totally real field & Theorem~\ref{res:A24}\\
A24a & The polynomial hypothesis from a finite symmetry algebra & Corollary~\ref{res:A24a}\\
A25 & An actual totally real coefficient-field application & Theorem~\ref{res:A25}\\
A26 & Dihedral axes with unbounded residual potential rank & Theorem~\ref{res:A26}\\
A31c & Three diagnostics for rational class transfer & Proposition~\ref{res:A31c}\\
A31d & Finite special-fibre representatives & Lemma~\ref{res:A31d}\\
A31e & Primitive restriction to fixed finite thickenings & Proposition~\ref{res:A31e}\\
A31f & Exclusion of ramification two in characteristic three & Theorem~\ref{res:A31f}\\
A31g & One fewer prescribed order at the PD boundary & Corollary~\ref{res:A31g}\\
A31h & Uniform primitive jet restriction & Proposition~\ref{res:A31h}\\
A31i & The next ramification index in characteristic three & Theorem~\ref{res:A31i}\\
A31j & Exclusion through absolute ramification $p$ & Theorem~\ref{res:A31j}\\
A31k & Exclusion through ramification $p+1$ & Theorem~\ref{res:A31k}\\
A31l & Supplied support at order $\lceil e/p\rceil$ & Theorem~\ref{res:A31l}\\
A31m & Exclusion through $e=2p-1$ for $p\geq5$ & Theorem~\ref{res:A31m}\\
A31n & Arbitrary-pole primitive testing modulo closed functions & Proposition~\ref{res:A31n}\\
A31o & Supplied support at order $\lceil e/(2p-1)\rceil$ & Theorem~\ref{res:A31o}\\
A31p & One open for every finite pole bound & Theorem~\ref{res:A31p}\\
A31q & The range $e\leq3p-1$ and its supplied-support form & Theorem~\ref{res:A31q}\\
A31r & Ambient closed-layer removal & Proposition~\ref{res:A31r}\\
A31s & No class-lifting model with $e\leq2p$ for $p=5$, or $e\leq3p$ for $p\geq7$ & Theorem~\ref{res:A31s}\\
A31t & No class-lifting model with $e\leq5$ in characteristic three & Theorem~\ref{res:A31t}\\
A31u & Higher Cartier detection & Proposition~\ref{res:A31u}\\
A31v & A finite colimit under ample conormal & Proposition~\ref{res:A31v}\\
A33a & The actual sixfold-axis lattice & Proposition~\ref{res:A33a}\\
A33b & The remaining global test & Proposition~\ref{res:A33b}\\
A34 & Quaternion control of the algebraic Tate form & Theorem~\ref{res:A34}\\
A34a & An actual axis criterion with two residual Tate dimensions & Corollary~\ref{res:A34a}\\
A34b & The remaining rank-four sign is invisible to the comparison data & Section~\ref{sec:b16}\\
A35 & Genuine Lefschetz axes with two residual directions & Theorem~\ref{res:A35}\\
A36 & A special-fibre non-Tate correspondence suffices & Theorem~\ref{res:A36}\\
A36a & Whole-variable actual-axis form & Corollary~\ref{res:A36a}\\
A36b & No automatic quaternion action & Proposition~\ref{res:A36b}\\
A36c & An actual quaternion complement & Theorem~\ref{res:A36c}\\
A37 & The split-prime quaternion comparison & Theorem~\ref{res:A37}\\
A37a & Split-prime actual-axis criterion & Corollary~\ref{res:A37a}\\
A37b & The integral axis splitting at $p=5$ & Proposition~\ref{res:A37b}\\
A38 & Split-prime axes with a positive three-dimensional span & Theorem~\ref{res:A38}\\
A39 & An integral eigenspace without the ambient inverse & Proposition~\ref{res:A39}\\
A39a & The characteristic-three sign criterion & Corollary~\ref{res:A39a}\\
A40 & Free cyclic axes in characteristic three & Theorem~\ref{res:A40}\\
A41 & The even-lattice dyadic descent calculation & Proposition~\ref{res:A41}\\
A41a & The dyadic quaternion signature congruence & Theorem~\ref{res:A41a}\\
A41b & A full-middle cyclic block on an actual axis & Corollary~\ref{res:A41b}\\
A42 & A characteristic-two family & Theorem~\ref{res:A42}\\
A42a & Six prescribed classes in characteristic two & Proposition~\ref{res:A42a}\\
A42b & The full original-pencil height & Corollary~\ref{res:A42b}\\
F08 & The relative Fermat motive over $\mathbf Z[1/d,\zeta_{2d}]$ as a summand of motives of Jacobian powers & Proposition~\ref{res:F08}\\
F09 & Relative primitive projectors for Fermat hypersurfaces and their products & Lemma~\ref{res:F09}\\
F10 & Fermat positivity under (HSA) & Corollary~\ref{res:F10}\\
F11 & A degree-seven Fermat block with extra special classes & Section~\ref{sec:b54}\\
F12 & Frobenius symmetry removes the rank-six sign ambiguity & Section~\ref{sec:b55}\\
F13 & Explicit ruled surfaces give the extra classes & Section~\ref{sec:b56}\\
F14 & All Tate classes of the degree-seven fourfold & Section~\ref{sec:b57}\\
S01 & Supersingular Fermat hypersurfaces have the required sign & Proposition~\ref{res:S01}\\
S02 & An explicit smooth Segre hyperplane & Proposition~\ref{res:S02}\\
S03 & The sign on the square and the conditions of the weighted proposition of cote~16 & Theorem~\ref{res:S03}\\
W01 & A characteristic-free intersection bound on an abelian variety & Proposition~\ref{res:W01}\\
W02 & The signed Weil-plane Gram matrix in any characteristic & Proposition~\ref{res:W02}\\
W03 & A quadratic detector bound in characteristic $p$ & Theorem~\ref{res:W03}\\
W04 & The precise balanced-signature hypothesis over a finite field & Proposition~\ref{res:W04}\\
W05 & A bad-order ambiguity in the word signature & Proposition~\ref{res:W05}\\
W12 & A sharp algebraic complementary-cycle estimate & Proposition~\ref{res:W12}\\
W13 & Refined Gram and division constants & Theorem~\ref{res:W13}\\
\end{longtable}

\section{The setting}\label{sec:setup}
Put $m=r+1$, so that $\dim X=2r+2=2m$ and $\dim B=2r$. Write $L_X$ and
$L_B$ for multiplication by $h$ and by $h_B=\kappa^*h$. All cycle
groups have rational coefficients, and $\Alg^j$ is the image of the
rational cycle class map for one fixed $\ell\ne p$. For a genuine
Lefschetz pencil with axis $B$, generic member $Y$ and blow-up
$M=\operatorname{Bl}_BX$, put
\[
 \mathcal H=\CH^m(Y)_{\mathrm{hom},\Q},\qquad
 \mathcal H_0=\operatorname{im}\bigl(\CH^m(M)_{\mathrm{hom},\Q}
              \longrightarrow\CH^m(Y)_{\Q}\bigr),
\]
and let $A_X=\ker\bigl(L_X:\Alg^m(X)\to H^{2m+2}(X)\bigr)$. The height
isometry \cite[Theorem~17.3]{TomeIIB} is
\[
 A_X\oplus A_B\simeq\mathcal H/\mathcal H_0,
 \qquad Q\bigl((z,w),(z',w')\bigr)=(-1)^m\int_Xzz'+(-1)^{m-1}\int_Bww',
\]
with $h_BA_B=0$; the specialization theorem
\cite[Proposition~17.1]{TomeIIB} makes it available over a finite
field. The ambient term is positive definite under (HSA), and
unconditionally for the powers of elliptic curves of A42b. The axis
term is $q_B$ on $A_B$, the subject of Question~\ref{q:axis}.

\section{Smooth nonliftable centres and the primitive cancellation}\label{sec:b1}\label{s:1}
\subsection*{A14. A smooth surface with an intrinsic lifting obstruction}

\textbf{Theorem.}
Let $k=\overline{\mathbf F}_3$ and $E/k$ be the supersingular elliptic
curve $y^2=x^3-x$. There is a smooth connected surface
$i:S\hookrightarrow A=E^4$, defined over a finite subfield of $k$,
with the following properties:
\[
 h^1(S,\mathcal O_S)=4,\qquad
 i^*:H^1(A,\mathbf Q_5)\xrightarrow{\sim}H^1(S,\mathbf Q_5).
                                                               \tag{A14.1}
\]
The intrinsic top cup form
\[
 f_S:\bigwedge^4 H^1(S,\mathbf Q_5)\longrightarrow
                 H^4(S,\mathbf Q_5)\simeq\mathbf Q_5(-2)
                                                               \tag{A14.2}
\]
has zero infinitesimal stabilizer in
$\operatorname{End}(H^1(S,\mathbf Q_5))$. Consequently $S$ admits
no abstract smooth projective lift to characteristic zero, even
after extension of the residue field.

Embed $S'=S\times\{0\}^2$ in $X=E^6$. For every sufficiently high
power of an ample line bundle on $X$, there are genuine Lefschetz
axes $B\subset X$ containing $S'$. For each such axis, the
uncorrected algebraic class
\[
                   \gamma=[S']_B\in H^4(B,\mathbf Q_5(2))
                                                               \tag{A14.3}
\]
cannot lift to an algebraic class under any abstract smooth
projective characteristic-zero lift of $B$. The primitive class
\[
 w=\gamma-\kappa^*(L_h^2)^{-1}[S']_X\in A_B,
 \qquad h=c_1(L),\quad B\in|L|\cap|L|,                         \tag{A14.4}
\]
is nonzero for all sufficiently high powers, by \cite[Proposition~15.14]{TomeIIB}.
The argument below does \emph{not} prove that $w$ is nonliftable.
Its known obstruction vanishes exactly under this projection.

\paragraph{1. The tensor input, including the lifting quantifier.}
Use the explicit integral divisor-product cycle
\[
 z=\sum_{a<b<c<d}c_{abcd}F_{ab}F_{cd}\in\operatorname{CH}^2(A)
\]
of \cite[Theorem~15.26]{TomeIIB}. The integers $c_{abcd}$ and the integral divisors
$F_{ab}$ are specified there. Its modulo-five cohomology tensor
is $\lambda^2u_0$ in an eight-dimensional exterior algebra, where
$\lambda\in\mathbf F_5^\times$ and the derivative map
\[
 \mathcal D_{u_0}:\operatorname{End}(\mathbf F_5^8)
                     \longrightarrow\bigwedge^4\mathbf F_5^8,
 \qquad T\longmapsto T\cdot u_0
                                                               \tag{A14.5}
\]
has a $64$-by-$64$ minor with determinant $3$ modulo five
\cite[Theorem~15.26]{TomeIIB}. We use the actual residue class of the integral cycle,
not a claim about unspecified higher $5$-adic coordinates.

Every integral degree-four class whose reduction equals
$\operatorname{cl}_5(z)$ therefore has zero infinitesimal
stabilizer over $\mathbf Q_5$. Indeed, lift the selected
modulo-five basis to a $\mathbf Z_5$ basis.
\cite[I, Theorem~12.1]{MilneAV}
identifies integral cohomology with the exterior algebra and
gives torsion freeness. The same minor of the actual derivative
matrix is a $5$-adic unit. Changing its higher $5$-adic entries
cannot destroy this conclusion.

\paragraph{2. A split ample bundle with the required second Chern class.}
For divisor classes $x,y$ modulo five,
\[
                  xy=3\big((x+y)^2-x^2-y^2\big).
                                                               \tag{A14.6}
\]
The sum of a line bundle $M$ and its inverse has
$c_1(M\oplus M^{-1})=0$ and $c_2(M\oplus M^{-1})=-c_1(M)^2$.
Thus a direct sum of such pairs realizes
$\operatorname{cl}_5(z)$ as its second Chern class. For complete
explicitness, for each summand $cF_{ab}F_{cd}$ put
$x=c_1(\mathcal O(F_{ab}))$ and $y=c_1(\mathcal O(F_{cd}))$.
Take the following numbers of inverse pairs, using the least
representatives in $\{0,1,2,3,4\}$:
\[
 \begin{array}{c|c}
 \text{line bundle in the inverse pair}&\text{number of pairs}\\ \hline
 \mathcal O(F_{ab}+F_{cd})&-3c\bmod5\\
 \mathcal O(F_{ab})&3c\bmod5\\
 \mathcal O(F_{cd})&3c\bmod5 .
 \end{array}
                                                               \tag{A14.7}
\]
Each pair has zero first Chern class, so different pairs have no
cross term in the second Chern class. Equations (A14.6)--(A14.7)
give the asserted residue class.

Fix an ample line bundle $H$ on $A$. Replace each line summand
$M_j$ by
\[
                        L_j=M_j\otimes H^{\otimes5n_j}
\]
for a sufficiently large positive integer $n_j$. Every $L_j$
can then be chosen very ample. These changes preserve all Chern
classes modulo five. Write
\[
 \mathcal E=\bigoplus_{j=1}^R L_j,\qquad
 c_2(\mathcal E)\equiv\operatorname{cl}_5(z)\pmod5 .             \tag{A14.8}
\]
Here $R\ge2$ is a finite even integer. Each summand is very ample,
so its sections prescribe arbitrary first jets at any one point
of the smooth variety $A$.

\paragraph{3. A smooth determinantal surface, without an unproved
transversality assumption.}
Choose a general homomorphism
\[
                         \psi:\mathcal O_A^{R-1}\longrightarrow
                                      \mathcal E .
                                                               \tag{A14.9}
\]
All its entries vary independently in the corresponding spaces
of global sections. At a fixed point of $A$, evaluation and
first-jet evaluation are surjective. The space of $R$-by-$(R-1)$
matrices of rank at most $R-3$ has codimension
$3\cdot2=6>4$. The incidence dimension estimate consequently
excludes this rank locus for a general $\psi$.

The matrix stratum of rank exactly $R-2$ is smooth of codimension
two. At a point of that stratum the normal space is
$\operatorname{Hom}(\ker\psi,\operatorname{coker}\psi)$, of
dimension two. The map from the four-dimensional tangent space
of $A$ to this normal space can be prescribed arbitrarily by
the first jets of the entries of $\psi$. Failure of its
surjectivity is the rank-at-most-one locus for a $2$-by-$4$
matrix, which has codimension three. Including the two
conditions on the value gives a bad incidence of codimension
five. Varying the point of the fourfold still leaves a proper
bad locus in the parameter space. Together with the preceding
rank estimate, this proves that a general $\psi$ has a smooth
rank-drop locus
\[
                    S=\{x:\operatorname{rank}\psi_x=R-2\}
                                                               \tag{A14.10}
\]
of pure dimension two, if nonempty. These dimension counts use
first jets and hold in characteristic three without generic
smoothness for a possibly inseparable map.

The locus is nonempty. Otherwise $\psi$ is everywhere of rank
$R-1$ and its cokernel is a line bundle, whence
$c_2(\mathcal E)=0$. This contradicts (A14.8), since the certified
modulo-five tensor is nonzero.

For clarity, its cycle class can be computed directly. On
$A\times\mathbf P^{R-2}$ the incidence
\[
                    \{(x,[v]):\psi_x(v)=0\}
                                                               \tag{A14.11}
\]
is the zero locus of a section of
$\operatorname{pr}_A^*\mathcal E\otimes
 \operatorname{pr}_{\mathbf P}^*\mathcal O(1)$.
There is no deeper rank stratum, so (A14.11) is isomorphic to
$S$: the kernel line is unique and varies algebraically.
It is a regular zero locus of codimension $R$. If
$\xi=c_1(\mathcal O(1))$, pushforward of its top Chern class
takes the coefficient of $\xi^{R-2}$ in
$\prod_{j=1}^R(c_1(L_j)+\xi)$. It follows that
\[
                    [S]_A=c_2(\mathcal E).
                                                               \tag{A14.12}
\]
This proves the class formula directly, without relying on a
generality assertion in a degeneracy-locus formula.

\paragraph{4. Connectedness and coherent irregularity.}
The maximal-minor complex gives an exact sequence
\[
 0\longrightarrow
       \big((\det\mathcal E)^{-1}\big)^{\oplus(R-1)}
   \longrightarrow \mathcal E\otimes(\det\mathcal E)^{-1}
   \longrightarrow I_S\longrightarrow0.                      \tag{A14.13}
\]
One can verify exactness locally here. Where an $(R-2)$-minor
is invertible, row and column operations reduce $\psi$ to an
identity block and a single two-entry column $(a,b)$.
The rank-drop ideal is the regular sequence $(a,b)$, and
(A14.13) reduces to its Koszul resolution plus split acyclic
summands. Away from $S$ a maximal minor is invertible and the
complex is split exact. This covers $A$.

Both left terms are direct sums of inverses of ample line
bundles: the summands of
$\mathcal E\otimes(\det\mathcal E)^{-1}$ are
$(\bigotimes_{k\ne j}L_k)^{-1}$. On an abelian fourfold an
anti-ample line bundle has zero cohomology in every degree
strictly less than four. This follows from Serre duality,
$\omega_A\simeq\mathcal O_A$, and ample vanishing \cite[I, Theorem~11.1(c)]{MilneAV}.
The long exact sequence of (A14.13) gives
\[
          H^0(A,I_S)=H^1(A,I_S)=H^2(A,I_S)=0.
                                                               \tag{A14.14}
\]
The sequence $0\to I_S\to\mathcal O_A\to\mathcal O_S\to0$
therefore gives
\[
             H^0(S,\mathcal O_S)=k,\qquad
             H^1(S,\mathcal O_S)\simeq H^1(A,\mathcal O_A).
                                                               \tag{A14.15}
\]
Thus $S$ is connected and $h^1(\mathcal O_S)=4$.
As a smooth connected variety over an algebraically closed
field, it is irreducible.

\paragraph{5. The intrinsic cup form and the necessary
\'etale comparison.}
Set $V=H^1(A,\mathbf Q_5)$, of dimension eight, and
$u=[S]_A\in\bigwedge^4V$, suppressing Tate twists after choosing
a nonzero generator. Equations (A14.8) and (A14.12), together
with the unit-minor certificate, imply
\[
                         \ker\mathcal D_u=0.
                                                               \tag{A14.16}
\]
Let $\operatorname{vol}:\bigwedge^8V\to\mathbf Q_5$ be the
trace pairing, and define
$f_u(\alpha)=\operatorname{vol}(u\wedge\alpha)$ for
$\alpha\in\bigwedge^4V$.
This covariant four-form also has zero infinitesimal stabilizer.
Indeed the derivative of the contragredient action is
\[
                  T\cdot f_u=f_{\,T\cdot u-(\operatorname{tr}T)u}.
                                                               \tag{A14.17}
\]
If it is zero, nondegeneracy of the exterior trace pairing gives
$T\cdot u=(\operatorname{tr}T)u$. Scalar multiplication by the
identity acts on $\bigwedge^4V$ by four. Hence
$T-(\operatorname{tr}T)I/4$ annihilates $u$ and is zero by
(A14.16). Taking traces in dimension eight gives
$\operatorname{tr}T=2\operatorname{tr}T$, and therefore $T=0$.

In particular the contraction radical of $f_u$ is zero.
Otherwise a nonzero endomorphism whose image is a nonzero line
in this radical would annihilate $f_u$.
Projection formula identifies $f_u$ with
\[
     (v_1,\ldots,v_4)\longmapsto
                 \int_S i^*v_1\,i^*v_2\,i^*v_3\,i^*v_4 .
                                                               \tag{A14.18}
\]
Every element of $\ker i^*:H^1(A,\mathbf Q_5)\to H^1(S,\mathbf Q_5)$
would thus belong to this radical. Consequently $i^*$ is injective.

Coherent irregularity alone would not justify an \'{e}tale
isomorphism. The additional required bound is
\[
 \dim H^1(S,\mathbf Q_5)
       =2\dim\operatorname{Pic}^0_{S/k,\mathrm{red}}
       \le2\dim T_0\operatorname{Pic}_{S/k}
       =2h^1(S,\mathcal O_S)=8.                              \tag{A14.19}
\]
For the equality, the Kummer sequence identifies the rational
$5$-adic Tate module of the Picard variety with
$H^1(S,\mathbf Q_5(1))$; the N\'eron--Severi torsion disappears
after tensoring with $\mathbf Q_5$. This is stated in
\cite[Exp.~XI, Cor.~6.6 and the paragraph following it]{SGA1}.
The tangent-space identity is recalled in \cite[Exp.~XI, Rem.~6.11]{SGA1}. Dimension of a group scheme
at its identity is at most the dimension of its tangent space.
The injection and (A14.19) prove (A14.1), and (A14.18) then
proves that the intrinsic form (A14.2) has zero infinitesimal
stabilizer.

\paragraph{6. Abstract nonliftability of the surface.}
Suppose $S$ were the special fibre of a smooth projective
mixed-characteristic lift. Smooth proper base change preserves
the rational cohomology and cup tensor. Spread the generic fibre
to a finitely generated characteristic-zero field and embed that
field into $\mathbf C$. Betti--\'etale comparison identifies
the complex fibre's rational top cup form after scalar extension
with (A14.2). Its infinitesimal stabilizer therefore remains
zero. This is a rank condition on a rational derivative matrix,
so it can be checked over $\mathbf Q_5$ or over $\mathbf R$.

On the real $H^1$ of a smooth projective complex surface, the
Hodge circle has a nonzero infinitesimal generator $J$ with
$J^2=-I$. The top cohomology $H^4$ has type $(2,2)$, so the
circle acts trivially on it. Compatibility of cup product with
Hodge structures implies that $J$ annihilates the top fourfold
cup form. This contradicts its zero infinitesimal stabilizer.
No embedded lift, preservation of the selected abelian
fourfold, or Hodge conjecture is assumed.

All choices involved finitely many equations over $k$.
The nonempty parameter opens used above have $k$-points; each
chosen point and all defining data lie in a finite extension of
$\mathbf F_3$. The surface therefore descends to a finite
field. This proves the first part of the theorem.

\paragraph{7. The class on an axis and the exact cancellation.}
Embed $S'=S\times\{0\}^2$ in $X=E^6$. The imposed-centre
construction in \cite[Proposition~15.14]{TomeIIB} gives, for every sufficiently high
power of an ample polarization, a genuine Lefschetz pencil
whose smooth axis $B$ contains $S'$. Weak Lefschetz identifies
$H^1(B,\mathbf Q_5)$ with
\[
       H^1(X,\mathbf Q_5)=V\oplus U,\qquad\dim V=8,\quad\dim U=4.
\]
For the class $\gamma=[S']_B$ consider the intrinsic form
\[
 f_\gamma(v_1,\ldots,v_4)=\int_B\gamma v_1v_2v_3v_4.
                                                               \tag{A14.20}
\]
It is the pullback of $f_S$ from $V$, because restriction to
$S'$ kills the last two elliptic factors. Its radical is
exactly $U$, and its induced form on the quotient by the radical
has zero infinitesimal stabilizer.

If $\gamma$ lifted to an algebraic class in an arbitrary
abstract smooth projective lift of $B$, the generic rational
Betti class would have type $(2,2)$. Cup product and top trace
would make the transported form (A14.20) Hodge-circle invariant.
Its radical is intrinsic and hence stable under that circle.
The quotient of $H^1$ by the radical inherits a weight-one
Hodge structure. Its real infinitesimal generator still
satisfies $J^2=-I$ and is nonzero, while annihilating the induced
four-form. This contradicts the certified zero stabilizer.
Thus the \emph{cohomology class} $\gamma$ is nonliftable;
the claim is stronger than failure to lift its chosen support.

Hard Lefschetz on $X$ and algebraicity of its inverse give
(A14.4), a rational algebraic element of the exact kernel
$A_B=\ker\kappa_*$. \cite[Proposition~15.14]{TomeIIB} makes it nonzero and positive for
all sufficiently high powers. However, for every
$w\in\ker\kappa_*$ and every four $v_i\in H^1(X)$, projection
formula gives
\[
       \int_B w\,\kappa^*v_1\kappa^*v_2\kappa^*v_3\kappa^*v_4
          =\int_X\kappa_*w\,v_1v_2v_3v_4=0.                  \tag{A14.21}
\]
Every $H^1(B)$ class comes from $X$. Consequently the intrinsic
four-form of the projected class $w$ is identically zero.
The entire obstruction (A14.20) is carried by the subtracted
ambient class.

The same cancellation occurs for differences of translates.
Take two distinct points of the last $E^2$ and the disjoint
surfaces $S'_1,S'_2$. Their ambient cycle classes agree because
translation acts trivially on cohomology. A sufficiently ample
axis contains both, and
$[S'_1]_B-[S'_2]_B\in A_B$ is nonzero by the positive Gram
matrix of \cite[Proposition~15.14]{TomeIIB}. Both individual supports and both
uncorrected classes are nonliftable, but their four-forms agree
and cancel. Nonliftability of the supports does not exclude a
different characteristic-zero cycle representing the projected
or difference cohomology class. No such exclusion is established
here. \hfill$\square$

\paragraph{Sources.}
The explicit tensor and its arithmetic certificate are those of
\cite[Theorem~15.26]{TomeIIB}. The abelian-variety inputs are
\cite[I, Theorems~11.1(c) and~12.1]{MilneAV}; the lifting inputs are
\cite[Exp.~XI, 6.6 and~6.11]{SGA1}; the Hodge circle and the Hodge type
of algebraic classes are in \cite[Introduction and \S3]{DeligneHodgeCycles};
smooth proper base change is \cite[Exp.~XVI, 2.2]{SGA4}. The rank-stratum,
Koszul and incidence top-Chern arguments are given in full above.

This construction certifies a smooth abstractly nonliftable
centre and an individually nonliftable class on a liftable
axis. It does not produce a certified nonliftable class in
$A_B$, and it does not settle Question~\ref{q:axis}.

\section{One remaining potential Tate direction determines the axis sign}\label{sec:b2}
\label{sec:c44-a15}

\begin{theorem}[A15: a positive span and one potential Tate direction]\label{res:A15}
Let $r\geq1$ and let $X/\mathbf F_q$ be an abelian variety of dimension $2r+2$,
let $L$ be an ample line bundle with $h=c_1(L)$, and let
$\kappa:B\hookrightarrow X$ be a smooth complete intersection
of two members of $|L|$. In particular this applies to
the smooth axes of Question~\ref{q:axis}. For each prime $\ell\ne p$, set
\[
 V_\ell=\ker\bigl(\kappa_*:H^{2r}(B_{\overline{\mathbf F}_q},
             \mathbf Q_\ell(r))\longrightarrow
        H^{2r+4}(X_{\overline{\mathbf F}_q},\mathbf Q_\ell(r+2))\bigr),
 \qquad q_B(x,y)=(-1)^r\int_Bxy.
 \tag{A15.1}
\]
Fix an initial coefficient prime $\ell_0\ne p$ for the definition
of $\Alg^r(B)$ as the image of rational cycles, and put
$A_B=\Alg^r(B)\cap V_{\ell_0}$.
Suppose a finite-dimensional rational subspace $K\subset A_B$
has a positive definite Gram matrix $G$ for $q_B$; the case
$K=0$, with $\det G=1$, is allowed.

There is a common algebraic projection of cycle representatives
onto $V_\ell$ for every $\ell\ne p$. Use it on a rational basis
of $K$, and extend the finite ground field so that the resulting
cycles are all defined over it. Their span $K_\ell\subset V_\ell$
has the same Gram matrix $G$ in every realization. Write
\[
       W_\ell=K_\ell^\perp\cap V_\ell,
 \qquad
       \Phi_W(T)=\det(T-F\mid W_\ell)\in\mathbf Q[T],
 \tag{A15.2}
\]
where $F$ is normalized Frobenius on the Tate-twisted cohomology.
The polynomial is independent of $\ell$. Let $\tau$ be the total
\emph{algebraic multiplicity} of its roots that are roots of
unity. If
\[
                              \tau\leq1,
 \tag{A15.3}
\]
then $q_B$ is positive definite on all of $A_B$.
Moreover $A_B=K$ or $A_B=K\perp\mathbf Qz$ for a class $z$ of
strictly positive square. When $\tau=0$, only $A_B=K$ occurs.
The given cycles spanning $K$ need not lift to characteristic zero.
No Tate conjecture, Frobenius semisimplicity or standard conjecture
$D(B)$ is assumed.
\end{theorem}

\begin{proof}
All determinants below are ordinary Gram determinants modulo
squares, with no factor $(-1)^{d(d-1)/2}$.

\emph{One algebraic projector for all coefficient primes.}
The self-intersection formula and hard Lefschetz give
\[
 \kappa_*\kappa^*=L_h^2:
       H^{2r}(X)\xrightarrow{\sim}H^{2r+4}(X)(2).
 \tag{A15.4}
\]
There is a rational algebraic correspondence $\Gamma$ on $X$
which realizes $(L_h^2)^{-1}$ simultaneously for every $\ell\ne p$.
Indeed replace $h$ by the symmetric rational divisor
$(h+[-1]^*h)/2$, which has the same cohomology class, and apply
K\"unnemann's hard Lefschetz isomorphism for Chow motives with
$g=2r+2$ and $i=2r$. Its inverse, composed with the indicated
Chow--K\"unneth projectors, is one correspondence $\Gamma$.
The source is \cite[Theorem~5.2]{Kunnemann1993},
with the primitive decomposition
of \cite[Theorem~5.1]{Kunnemann1993}. Only the absolute theorem over
the finite ground field is needed here. No application of its
relative formulation to a mixed-characteristic base is being made.

Consequently the correspondence
\[
                 P=\Delta_B-\kappa^*\Gamma\kappa_*
 \tag{A15.5}
\]
acts on middle cohomology as the orthogonal projector onto
$V_\ell$ for every $\ell\ne p$. These statements concern its
cohomological action; no idempotence claim on all Chow groups
is needed. The ambient summand is nondegenerate, since its
pairing is $(-1)^r\int_X ab h^2$, nondegenerate by hard
Lefschetz. Thus $V_\ell$ is itself nondegenerate.

Let $C_1,\ldots,C_k$ be cycle representatives for a rational
basis of $K$. Replace them by $P_*C_1,\ldots,P_*C_k$ and retain
the names. The initial $\ell_0$-classes are unchanged. Their
intersection numbers, hence their rational Gram matrix $G$,
are unchanged as well. Now their classes lie in $V_\ell$ in
\emph{every} realization, and $\det G\ne0$ makes them independent
in every realization. This explicit replacement is important:
vanishing of $\kappa_*C_i$ in one realization alone would not
justify vanishing in all realizations without another argument.
After a finite ground-field extension all these actual rational
cycles and correspondences are defined over that field, so
normalized Frobenius fixes $K_\ell$ pointwise.

The characteristic polynomial of $V_\ell$ is the quotient of
the normalized middle characteristic polynomial of $B$ by that
of $H^{2r}(X)$; the latter is the ambient summand. These
polynomials are rational, independent of $\ell$, and have all
complex roots on the unit circle, by
\cite[Th\'eor\`eme~1.6]{DeligneWeilI}. Dividing further by $(T-1)^k$
gives $\Phi_W$. Passing to a finite field extension raises
eigenvalues to a common positive power and does not change
their total root-of-unity multiplicity.

\emph{A positive rational determinant for the full variable space.}
Use the embedded polarized characteristic-zero lift of $B\subset X$
from \cite[Proposition~15.13]{TomeIIB}. Choose a complex embedding of a field of definition
of its generic fibre. Let $V_{\rm B}$ be the rational Betti
kernel of its Gysin map and let $q_{\rm B}$ be the signed
intersection form in (A15.1). Smooth proper base change and
Betti--etale comparison identify
\[
           (V_\ell,q_B)\simeq
              (V_{\rm B},q_{\rm B})\otimes_{\mathbf Q}\mathbf Q_\ell
                \quad\hbox{for every }\ell\ne p.
 \tag{A15.6}
\]
One lift is used for all these comparisons. The kernel and its
pairing are geometric, so this step does not require the cycles
$C_i$ or the special-fibre correspondence $\Gamma$ to lift.

The Betti kernel is primitive for $h|_B$. Indeed
$\kappa_*(h|_B\,v)=h\kappa_*v=0$, and Gysin on
$H^{2r+2}(B)$ is injective, being dual to the weak Lefschetz
isomorphism on $H^{2r-2}$. Hence $h|_B\,v=0$.
The Hodge--Riemann relations make $q_{\rm B}$ positive on
type $(r,r)$ and give opposite signs on successive pairs of
off-diagonal Hodge types. Every negative real block comes
from a conjugate pair of distinct Hodge types and has even
dimension. The negative index is therefore even. It follows
that, in any rational Betti basis,
\[
                       D:=\det(q_{\rm B})>0.
 \tag{A15.7}
\]
In particular $D$ represents the determinant squareclass of
$q_B|_{V_\ell}$ simultaneously in every $\mathbf Q_\ell$.
This only uses the sign parity on the full variable space;
it does not declare $q_{\rm B}$ positive definite there.

\emph{Removing the known span by rational intersection numbers.}
For any cycle representing $x\in A_B$, first replace it by
its image under $P$, then subtract its orthogonal projection
onto the $C_i$. The coefficients of that projection are
\[
     G^{-1}\bigl(q_B(P_*x,C_1),\ldots,q_B(P_*x,C_k)\bigr)^{\rm t},
 \tag{A15.8}
\]
where $x$ denotes the chosen cycle in this formula. They are
rational intersection numbers. The resulting rational cycle
$Z$ has its class in $W_\ell$ for every $\ell\ne p$ and
represents exactly the residual component of $x$ at $\ell_0$.
Thus the same representative can be used in every realization.

Every algebraic cycle over $\overline{\mathbf F}_q$ is defined
over a finite extension. Its normalized Frobenius orbit is
therefore finite. Its class in $W_\ell$ is annihilated by
$F^e-1$ for some $e>0$, so it belongs to the sum of the
root-of-unity eigenspaces. If $\tau=0$, every residual class
vanishes, giving $A_B=K$. Assume henceforth that $\tau=1$ and
that some residual class $z=\operatorname{cl}_{\ell_0}(Z)$ is
nonzero; otherwise the same conclusion holds.

\emph{The simple potential Tate line and its complement.}
Because $\Phi_W$ is rational and has just one root of unity,
counted with multiplicity, that root is $1$ or $-1$ and is
simple. Replace $F$ by $F^2$ and call the resulting isometry
$S$. In every realization its eigenvalue $1$ is simple and
it has no other root-of-unity eigenvalue. Its one-dimensional
$1$-eigenspace $T_\ell$ is nondegenerate: the other generalized
eigenspaces are orthogonal to it, so degeneracy on this line
would contradict nondegeneracy of $W_\ell$. We have
\[
              W_\ell=T_\ell\perp U_\ell,
 \tag{A15.9}
\]
with $S|_{U_\ell}$ having no eigenvalues $1$ or $-1$.
In particular $\dim U_\ell$ is even, since eigenvalues of an
orthogonal transformation occur in reciprocal pairs away
from $1$ and $-1$.

At $\ell_0$, the class $z$ spans $T_{\ell_0}$. Therefore
\[
                           a:=q_B(Z,Z)\in\mathbf Q^*
 \tag{A15.10}
\]
is nonzero. Since it is an actual rational intersection number,
the class of this same cycle $Z$ is nonzero in every realization.
By (A15.8) it belongs to $W_\ell$ in each realization, and by
its finite Frobenius orbit it spans $T_\ell$. Thus $a$ is the
Gram determinant of $T_\ell$ in the basis supplied by $Z$
for every $\ell\ne p$. This proves the required simultaneous
nonvanishing and kernel membership without $D(B)$.

\emph{The non-Tate determinant from a skew-adjoint operator.}
Let
\[
  \psi(T)=\det(T-S\mid U_\ell)\in\mathbf Q[T],\qquad
  A=S-S^{-1}\quad\hbox{on }U_\ell.
\]
The polynomial $\psi$ is independent of $\ell$: the
characteristic polynomial after squaring is determined by
$\Phi_W$, and one divides out its simple factor $T-1$.
The operator $A$ is invertible and skew-adjoint for $q_B$.
Consequently $b(u,v)=q_B(Au,v)$ is a nondegenerate alternating
form. Its matrix determinant is a Pfaffian square, giving
\[
                   \det(q_B|_{U_\ell})\equiv\det A
                      \pmod{(\mathbf Q_\ell^*)^2}.
 \tag{A15.11}
\]
Indeed $\det b=\det A\,\det(q_B|_{U_\ell})$ is a square,
and an element and its inverse have the same squareclass.
Reciprocal eigenvalue pairing gives $\det(S|_{U_\ell})=1$.
As the dimension is even, it follows that
\[
       \delta:=\det A=\psi(1)\psi(-1)\in\mathbf Q_{>0}.
 \tag{A15.12}
\]
To verify the strict sign, all roots of $\psi$ have complex
absolute value one and avoid $1,-1$. Pairing each root with
its complex conjugate gives positive factors
$|1-\lambda|^2$ and $|1+\lambda|^2$ in these two evaluations.
If $U_\ell=0$, both the determinant and the empty product
are $1$. The calculation uses characteristic polynomials
only, and requires no semisimplicity on $U_\ell$.

\emph{The missing-$p$ squareclass argument fixes the real sign.}
Combining (A15.6), the orthogonal decomposition by $K_\ell$,
(A15.9), and (A15.11), for every prime $\ell\ne p$ we obtain
\[
            a\,\det G\,\delta/D\in(\mathbf Q_\ell^*)^2.
 \tag{A15.13}
\]
The map
\[
 \mathbf Q^*/(\mathbf Q^*)^2\longrightarrow
        \prod_{\ell\ne p}\mathbf Q_\ell^*/(\mathbf Q_\ell^*)^2
 \tag{A15.14}
\]
is injective. One proof is that a nontrivial quadratic extension
of $\mathbf Q$ has an inert prime outside any fixed finite
set. The exact squareclass implication is also explicitly
proved in \cite[proof of Corollary~4.4]{AnconaMarmora2025},
which refers to \cite[\S5.2, Theorem~3]{IrelandRosen}. Applying it to (A15.13) gives
\[
                     a=\frac{D}{\det G\,\delta}\,c^2
                       \quad\hbox{for some }c\in\mathbf Q^*.
 \tag{A15.15}
\]
All three rational factors in the denominator and numerator
on the right are positive. Hence $a>0$.

Every nonzero algebraic residual direction has just been
shown positive. If one such class $z$ exists, every other
residual class is its rational multiple: the multiple is
$q_B(z',z)/q_B(z,z)\in\mathbf Q$, and equality follows in
the one-dimensional nondegenerate $T_{\ell_0}$. Thus
$A_B=K\perp\mathbf Qz$; otherwise $A_B=K$. Positivity
on the whole space follows in either case.
\end{proof}

\begin{corollary}[A15a: the simple rank-one case]\label{res:A15a}
For any fixed axis in the theorem, if the normalized variable
Frobenius polynomial has at most one root of unity counted
with algebraic multiplicity, its entire axis form has the
required positive sign unconditionally. No algebraic
generator of the possible Tate line needs to be exhibited.
If that line contains a nonzero algebraic class, the argument
proves its positive square; it does not assert its algebraicity.
\end{corollary}

\begin{proof}
Take $K=0$ in A15. The convention $\det G=1$ gives
exactly the asserted conclusion.
\end{proof}

\paragraph{The abelian sixfold case.}
For $\dim X=6$ and $\dim B=4$, Gauss--Bonnet, weak Lefschetz
and Poincare duality give
\[
        \dim V=5\int_Xh^6-165=3600\chi(X,\mathcal O_X(h))-165,
 \tag{A15.16}
\]
which is odd. All non-root-of-unity eigenvalues of its
orthogonal Frobenius occur in reciprocal pairs. Thus the
total root-of-unity multiplicity is odd. A15a settles
the unavoidable multiplicity-one case: the fixed-axis sign
question not covered by this test now requires multiplicity
at least three. More generally, after a known positive span
of dimension $k$ has been removed, the residual multiplicity
has parity $\dim V-k$. An even-dimensional known span in a
sixfold axis can therefore be completed by this theorem
when its residual multiplicity is one. This sharpens a
cohomological sufficient test; it does not prove that every
axis satisfies the multiplicity bound.

\paragraph{Relation to Grothendieck's programme.}
This result concerns the axis form of \cite[Theorem~17.3]{TomeIIB}
in Question~\ref{q:axis}: the axis term of Grothendieck's height
formula \cite[cote~44, scan~004, Th.~5]{GrothCote44}, with the
primitive qualification of scan~008. It strengthens approach~(c)
from the exclusion of every potential Tate direction to a sign test
that allows one residual direction after a known positive span.
By the decomposition \cite[Proposition~15.7]{TomeIIB}, the
corresponding full-height and $I(B)$ statements also need the
positivity of the ambient abelian form, hypothesis~(HSA). The
arbitrary axis is not settled by this test.

\paragraph{Sources.}
The algebraic Lefschetz decomposition of an abelian scheme is
\cite[Theorems~5.1--5.2]{Kunnemann1993}, with the base-scheme
convention of its p.~86; only its case over a field is used.
Deligne's theorem is \cite[Th\'eor\`eme~1.6]{DeligneWeilI}. The
squareclass argument is that of \cite[proof of Corollary~4.4 and
Proposition~4.5]{AnconaMarmora2025}, used without that paper's CM or
supersingularity hypotheses. The geometric lift is
\cite[Proposition~15.13]{TomeIIB}; no individual test cycle and no
part of the known positive span is lifted. A bound on
the dimension of algebraic classes alone would not replace
(A15.3), which concerns the whole potential Tate part of the
Frobenius characteristic polynomial.

\section{A common cycle-class kernel and a crystalline lifting test}\label{sec:b3}
\label{sec:c44-a18b}

\begin{proposition}[A18b: realization independence after one potential Tate direction]\label{res:A18b}
Let $X/\mathbf F_q$ be an abelian variety of dimension $2r+2$,
and let $\kappa:B\hookrightarrow X$ be a smooth intersection of two
divisors of the same ample class $h$. Let $\Gamma$ be an absolute
Chow correspondence realizing the inverse of
$L_h^2:H^{2r}(X)\longrightarrow H^{2r+4}(X)(2)$, and put
\[
 P=\Delta_B-\kappa^*\Gamma\kappa_*,\qquad
 \mathscr C=P_*\mathrm{CH}^r(B_{\overline{\mathbf F}_q})_{\mathbf Q},
 \qquad q_B(z,z')=(-1)^r\deg(zz').
 \tag{A18b.1}
\]
The same correspondence is used in every realization. Choose actual
cycles $C_1,\ldots,C_s\in\mathscr C$ with nonsingular rational Gram
matrix $G=(q_B(C_i,C_j))$; $s=0$ is allowed. After extending the finite
ground field, assume these cycles and the correspondences are defined
over it. Let $K_\ell$ be their span and
\[
 V_\ell=\ker\kappa_*\subset H^{2r}(B,\mathbf Q_\ell(r)),\qquad
 W_\ell=V_\ell\cap K_\ell^\perp.
\]
Suppose the total algebraic multiplicity of root-of-unity roots of
the normalized Frobenius polynomial $\Phi_W$ is at most one.
Then the kernels, on the rational group $\mathscr C$, of every
$\ell$-adic cycle-class map ($\ell\ne p$) and of the rational
crystalline cycle-class map coincide.

Here a crystalline class over $\overline{\mathbf F}_q$ is tested after
any finite field of definition and extension of its Witt fraction
field; faithful scalar extension makes the vanishing condition
independent of that choice. The assertion is about projected cycles,
and does not assert realization independence for all cycles on $B$.
No positivity assumption on $G$ and no Tate conjecture are needed.
\end{proposition}

\begin{proof}
K\"unnemann's absolute Chow-motivic hard Lefschetz theorem
\cite[Theorem~5.2]{Kunnemann1993}, with the decomposition of
\cite[Theorem~5.1]{Kunnemann1993},
supplies one $\Gamma$. If necessary replace the divisor by its
symmetric rational symmetrization, which has the same cohomology
class. Because this is a motivic inverse, it acts as the required
inverse in rational crystalline cohomology as well as in every
$\ell$-adic realization. We use only the absolute theorem over a
field, not a relative theorem over a mixed-characteristic base.
The self-intersection formula $\kappa_*\kappa^*=L_h^2$ then shows
that $P$ is the orthogonal cohomological projector onto $V$ in
each realization. Its action on Chow groups need not be idempotent.
Both the ambient summand and its orthogonal complement $V$ are
nondegenerate, by hard Lefschetz and Poincar\'e duality.

Intersection numbers are rational and agree with cup-product
traces in each realization. Thus the $C_i$ have the same matrix
$G$, are independent in each realization, and give nondegenerate
subspaces $K$. The characteristic polynomial on $V$ is the quotient
of the normalized middle polynomial of $B$ by that on
$H^{2r}(X)$. \cite[Theorem~1]{KatzMessing1974} identifies
these characteristic polynomials in the reasonable cohomology
theories, including rational crystalline cohomology. Dividing by
$(T-1)^s$ gives the same rational polynomial $\Phi_W$ in all of them.
For crystalline cohomology over $\mathbf F_{q'}$, normalized
Frobenius means $q'^{-r}$ times the $q'$-power crystalline Frobenius,
which is linear over $W(\mathbf F_{q'})[1/p]$ and is an isometry.
Passing to a finite extension raises all normalized eigenvalues
to a common power and preserves their total root-of-unity
multiplicity.

We record the needed linear algebra without a semisimplicity
assumption. Let $F$ be an isometry of a nondegenerate symmetric
space over a characteristic-zero field, with rational
characteristic polynomial having at most one root of unity,
counted with algebraic multiplicity. If such a root exists it is
$1$ or $-1$ and is simple. Its eigenline $T$ is nondegenerate:
the generalized eigenspaces for every other eigenvalue are
orthogonal to $T$, since an isometry pairs only reciprocal
generalized eigenvalues. Were $T$ degenerate, its nonzero vector
would be orthogonal to the whole space. Moreover every vector
annihilated by some $F^e-1$ belongs to $T$; if there is no
root-of-unity root, every such vector is zero. In particular a
finite-orbit vector of square zero is zero.

Let $Z\in\mathscr C$, and first suppose its class vanishes in one
of the realizations under consideration. The cycle-theoretic
equalities
\[
                  q_B(Z,C_i)=0\quad(1\leq i\leq s),
                  \qquad q_B(Z,Z)=0
 \tag{A18b.2}
\]
follow in $\mathbf Q$. In every other realization, $Z$ lies in
$V$ because it is an actual projected cycle, and it lies in
$K^\perp$ by (A18b.2). Choose a finite field of definition for $Z$
as well. Its normalized Frobenius orbit is finite, and its square
is zero by (A18b.2). The preceding linear algebra on $W$ forces
its class to vanish. This proves all kernel equalities at once.
\end{proof}

\begin{corollary}[A18c: a necessary filtered test for a class, not just a representative]\label{res:A18c}
Keep the assumptions of A18b. Let $R$ be a complete discrete
valuation ring of mixed characteristic with finite residue field,
and suppose that, after an allowed finite residue-field extension,
there is a smooth projective lift
\[
          \mathcal B\lhook\joinrel\longrightarrow\mathcal X
                       \longrightarrow\operatorname{Spec}R
 \tag{A18c.1}
\]
of the polarized embedded complete intersection $B\subset X$,
where $\mathcal X$ is an abelian scheme and $\mathcal B$ is cut
out by two relative divisors of its lifted line bundle. Write
$K_R=\operatorname{Frac}(R)$ and $K_0=W(k)[1/p]$. For
$Z\in\mathscr C$, suppose that its class in one $\ell$-adic
realization is the specialization of the class of a rational
algebraic cycle on $\mathcal B_{\overline K_R}$. Then, under
crystalline--de Rham comparison for this lift,
\[
 \operatorname{cl}_{\mathrm{cris}}(Z)\otimes1
       \in \operatorname{Fil}^r
                H^{2r}_{\mathrm{dR}}(\mathcal B_{K_R}/K_R).
 \tag{A18c.2}
\]
Finite extensions of $R$ may be made to define the generic cycle;
membership in the displayed filtration descends by faithful
field extension. The conclusion is only a necessary condition
for this specified embedded lift. It gives neither a converse
nor a lift-independent failure of (A18c.2).
\end{corollary}

\begin{proof}
After a finite extension let $\beta$ be a generic-fibre cycle
whose class specializes to $\operatorname{cl}_\ell(Z)$.
On the generic abelian variety choose an algebraic inverse
$\Gamma_\eta$ of $L_h^2$ and form the analogous algebraic
projector $P_\eta$. Its $\ell$-adic action is the orthogonal
projector onto the generic Gysin kernel. Smooth proper base
change, together with compatibility of Gysin and cup products,
identifies that projector with the special cohomological
projector $P$. Consequently $\beta'=P_{\eta*}\beta$ has the
same specialization of its $\ell$-adic class as $\beta$.

Let $\gamma=\operatorname{sp}(\beta')$ be the specialization
as an actual rational Chow cycle. The specialized correspondence
$\operatorname{sp}(\Gamma_\eta)$ acts as the inverse of $L_h^2$
also in crystalline cohomology: crystalline--de Rham comparison
intertwines its action with the generic de Rham inverse.
That inverse is unique. Thus $\operatorname{cl}_{\mathrm{cris}}
(\gamma)$ belongs to $V_{\mathrm{cris}}$, and applying the
original special-fibre $P$ leaves it unchanged. No lifting of the
original special-fibre correspondence $\Gamma$ has been assumed.

The actual cycle $P_*\gamma-Z$ belongs to $\mathscr C$ and has
zero $\ell$-adic class. A18b gives
\[
 \operatorname{cl}_{\mathrm{cris}}(Z)
   =\operatorname{cl}_{\mathrm{cris}}(P_*\gamma)
   =\operatorname{cl}_{\mathrm{cris}}(\gamma).
 \tag{A18c.3}
\]
The right side corresponds to the de Rham class of $\beta'$,
which belongs to $\operatorname{Fil}^r$ because $\beta'$ is an
algebraic codimension-$r$ cycle. This proves (A18c.2).

For the comparison invoked here, see
\cite[Theorem~2.4, Corollary~2.5 and Proposition~2.7]{BerthelotOgusFIsoc}
(base change). \cite[Corollary~3.7 and
Remark~3.7.1]{BerthelotOgusFIsoc} give compatibility with
the Chern classes of vector bundles over the same possibly
ramified trait. This also gives the cycle compatibility used
above: take the horizontal closure of each generic integral
cycle, resolve its structure sheaf by vector bundles on the
regular projective total space, and use the degree-$r$ leading
term of its Chern character. Flatness of the horizontal closure
over the trait identifies its fibre cycle with Chow
specialization. The identical argument on the product gives
compatibility for specialized correspondences.
Compatibility with cycle
classes and specialized correspondences is the standard cycle
compatibility; \cite[\S2, (2.1) and the paragraph before
Conjecture~2.2]{EmertonCM} states the cycle compatibility,
and \cite[Remark~2.5]{EmertonCM} the correspondence compatibility.
For complete ramified traits, the same comparison is stated in
\cite[\S2.7]{LieblichOlsson2015},
with cup-product and trace compatibility. The cycle compatibility
comes from the Chern-class construction; it is not a variational
Hodge conjecture or an assertion of its converse.
\end{proof}

\paragraph{Scope.}
For the closed axes of \cite[Theorem~15.1]{TomeIIB}, these results identify
the crystalline class of a projected algebraic $\ell$-adic class
independently of its chosen projected representative. In particular,
for the axes containing the nonliftable smooth surface of A14,
it is legitimate to test the crystalline filtration of
$w_S=P_*[S]$ along any specified embedded lift. What has not been
proved is that this class fails the filtration test for every
possible lift. Nonliftability of $S$ itself, or of the uncorrected
class $[S]$, supplies no such assertion: the ambient cup tensor
cancels under $P$, as proved in A14a. These results remove a
possible gap between a class and its representative in approach~(a)
to Question~\ref{q:axis}; they prove no new sign assertion.
In Grothendieck's language they concern
the Weil realizations of the primitive axis correspondence in
cote~44, Th.~5, scan~004 and the primitive warning on scans~008--009,
without assuming condition $D(B)$ for all of $B$.

\section{Several potential Tate directions separated by geometric symmetries}\label{sec:b4}
\label{sec:c44-a19}

\begin{theorem}[A19: the orthogonal block criterion]\label{res:A19}
Let $B\subset X/\mathbf F_q$ be the smooth intersection of two
members of one ample line bundle as in A15, with
$\dim X=2r+2$. Suppose an embedded polarized lift
$\mathcal B\subset\mathcal X$ over a mixed-characteristic trait
has a characteristic-zero generic fibre admitting a complex
embedding. On its relative variable middle cohomology suppose
there are rational algebraic correspondences $e_1,\ldots,e_b$
whose realizations are pairwise orthogonal self-adjoint
idempotents summing to the identity. In particular they
preserve this variable cohomology on both fibres and in every
coefficient realization. Put
\[
 V_{i,\ell}=e_iV_\ell,\qquad
          q=(-1)^r\int_B(-)(-).
 \tag{A19.1}
\]
Assume that the normalized Frobenius polynomial on every
$V_{i,\ell}$ is rational and independent of $\ell\ne p$.
Let $K\subset A_B$ be a known positive rational algebraic
subspace stable under the $e_i$; $K=0$ is allowed. Use the
common cycle projection described below to realize
$K_i=e_iK$ in each $V_{i,\ell}$, and let $\tau_i$ be the total
root-of-unity multiplicity on $V_{i,\ell}\cap K_{i,\ell}^\perp$.
If
\[
                            \tau_i\leq1\quad(1\leq i\leq b),
 \tag{A19.2}
\]
then $q$ is positive definite on the whole rational algebraic
axis space $A_B$. Its rational dimension satisfies
\[
     \dim K\leq\dim A_B\leq\dim K+
                              \#\{i:\tau_i=1\}.
 \tag{A19.3}
\]
Every additional nonzero algebraic direction has positive
square; the existence or liftability of those directions is
not asserted. No Tate conjecture, Frobenius semisimplicity or
standard conjecture $D(B)$ is used.
\end{theorem}

\begin{proof}
All Gram determinants use the ordinary convention of A15.
The relative algebraic correspondences give rational Hodge
endomorphisms on the Betti variable space of the generic
fibre. Their images $V_{i,\mathrm B}$ are orthogonal
nondegenerate rational Hodge substructures. They are primitive
for the inherited ample class: the entire variable space is
primitive by the dual weak-Lefschetz argument of A15.
On each image the Hodge--Riemann relations make the signed
form positive on type $(r,r)$, while every negative real
summand arises from a conjugate pair of off-diagonal Hodge
types. Its negative index is therefore even. Consequently
\[
              D_i:=\det(q|V_{i,\mathrm B})>0.
 \tag{A19.4}
\]
For a zero-dimensional image take $D_i=1$. Smooth proper
base change and Betti--etale comparison for these same
relative correspondences identify this determinant
squareclass with that on $V_{i,\ell}$ for every $\ell\ne p$.
The special algebraic classes themselves need not lift.

Here is the promised correction of cycle representatives.
Use the common special-fibre algebraic projector
\[
                  P=1-\kappa^*(L_h^2)^{-1}\kappa_*
 \tag{A19.5}
\]
from A15, constructed using K\"unnemann's absolute Chow
Lefschetz inverse. Apply $e_iP$ to chosen representatives
of $K$. At the initial coefficient prime these images span
$K_i$. Choose a rational basis from these images. Its
positive rational Gram matrix $G_i$ makes the chosen
cycles independent in every realization; their classes
are in $V_{i,\ell}$ in every realization. This choice
does not infer realization-independent vanishing from
vanishing at one prime. After a finite extension all
these cycles and correspondences are defined, and their
normalized Frobenius action on $K_{i,\ell}$ is trivial.
The residual polynomial is the given block polynomial
divided by $(T-1)^{\dim K_i}$, hence remains rational and
independent of $\ell$. Field extension preserves $\tau_i$.

For an arbitrary class in $A_B$, first apply $P$ to its
cycle representative, then apply each $e_i$, and subtract
its orthogonal projection to the chosen $K_i$ using
$G_i^{-1}$ and rational intersection numbers. This gives
actual rational cycles in the residual block for every
$\ell\ne p$, whose initial classes sum to the given
class modulo $K$. Distinct blocks remain orthogonal.

The determinant proof of A15 now applies separately to
each block, as can also be seen directly. An algebraic
residual class has finite Frobenius orbit. If $\tau_i=0$
it is zero. If $\tau_i=1$, the unique cyclotomic root is
simple and is $1$ or $-1$. For $S=F^2$ its eigenspace
$T_{i,\ell}$ at $1$ is a nondegenerate line; write its
orthogonal complement as $U_{i,\ell}$. A nonzero residual
cycle $z$ at the initial prime has
$a=q(z,z)\in\mathbf Q^*$, so its realization is nonzero
and spans $T_{i,\ell}$ at every prime.

On $U_{i,\ell}$, the operator $S-S^{-1}$ is invertible
and skew-adjoint. The determinant of the resulting
alternating pairing is a square. If $\psi_i$ is the
common rational polynomial of $S$ on $U_{i,\ell}$, this
gives, exactly as in A15,
\[
 \det(q|U_{i,\ell})\equiv
      \delta_i:=\psi_i(1)\psi_i(-1)>0
                    \pmod{(\mathbf Q_\ell^*)^2}.
 \tag{A19.6}
\]
Positivity of $\delta_i$ follows by pairing conjugate
unit-circle eigenvalues, none equal to $\pm1$.
Consequently
\[
                 a\det(G_i)\delta_i/D_i
                  \in(\mathbf Q_\ell^*)^2
                         \quad\hbox{for every }\ell\ne p.
 \tag{A19.7}
\]
The missing-$p$ rational squareclass injection used in
A15 makes this a rational square. The other displayed
factors are positive, so $a>0$. Pairing any further
residual cycle with $z$ gives its rational coefficient
on the same line. Each block therefore adds at most
one positive rational direction. Orthogonality proves
both the sign and (A19.3).
\end{proof}

\begin{corollary}[A19a: a tame elementary two-group criterion]\label{res:A19a}
Let $R$ be a mixed-characteristic discrete valuation ring
with finite residue field $k$ of odd characteristic, and
let $(\mathcal X,\mathcal L)/R$ be a polarized abelian
scheme of relative dimension $2r+2$. Suppose the constant
group $G=(\mathbf Z/2\mathbf Z)^s$ acts on $\mathcal X$
and $\mathcal L$ is given an actual $G$-linearization.
Let $B\subset X_k$ be smooth and be cut out by two
simultaneous eigenvectors
\[
       s_0\in H^0(X_k,L)_{\chi_0},\qquad
       s_1\in H^0(X_k,L)_{\chi_1}.
 \tag{A19.8}
\]
They may have the same character. Assume a complex
embedding of the generic field as in A19.

Then the actual embedded $G$-axis lifts. Its rational
orthogonal character projectors are
\[
        e_\chi=\frac1{|G|}\sum_{g\in G}\chi(g)g^*,
             \qquad\chi:G\longrightarrow\{1,-1\}.
 \tag{A19.9}
\]
Their normalized Frobenius polynomials on variable
cohomology are rational and independent of $\ell\ne p$.
For any known positive $G$-stable rational algebraic
subspace $K$, condition (A19.2) on these character
blocks implies positivity on all of $A_B$.
In particular distinct character blocks can each
contribute one unknown potential Tate direction.
No extension of a special-fibre Frobenius projector
is part of this hypothesis or conclusion.
\end{corollary}

\begin{proof}
The ample special line bundle $L$ has a nonzero section.
Its polarization has finite kernel, so the index theorem
for line bundles on abelian varieties gives
$H^j(X_k,L)=0$ for $j>0$. Upper semicontinuity gives the
same vanishing on the generic fibre. Coherent base change
therefore makes $H^0(\mathcal X,\mathcal L)$ a finite
free $R$-module with surjective reduction onto
$H^0(X_k,L)$; see \cite[Theorems~13.3(c) and 4.2(c),(e)]{MilneAVs2022}.

Because $2$ is invertible in $R$, the operators (A19.9)
also act on this module. Choose arbitrary lifts of
$s_0,s_1$ and apply $e_{\chi_0},e_{\chi_1}$, respectively.
The resulting sections are actual eigensection lifts
with their prescribed reductions. Their common zero
locus $\mathcal B$ is $G$-stable. Along its special fibre
the two relative differentials have full rank, since
$B$ is smooth of codimension two. Thus $\mathcal B/R$
is smooth along the special fibre. The nonsmooth locus
is closed and proper over $R$; if nonempty its image
would contain the closed point. It is therefore empty.
This proves smoothness of the entire embedded lift.

The graph correspondences of the $G$-action are relative
algebraic correspondences. They commute with restriction,
Gysin and multiplication by $h$, and so preserve the
variable middle cohomology. An automorphism's adjoint
for cup product is its inverse. Here every element is
its own inverse, so (A19.9) are self-adjoint,
pairwise orthogonal rational idempotents summing to one.
No restriction $\ell\nmid|G|$ is needed: the coefficient
fields have characteristic zero even when $\ell=2$.

We prove degreewise rationality of the equivariant
Frobenius traces, rather than infer it from the total
characteristic polynomial. All group elements are
defined over $k$, hence commute with Frobenius. For
each $g\in G$ and each positive integer $n$, base change
$B$ to $k_n=\mathbf F_{q^n}$ and descend its base change
to $k_{2n}$ by the cocycle taking the nontrivial Galois
element to $g$. Effective projective Galois descent
gives a smooth projective twist $B^{(g,n)}/k_n$.
Its Frobenius on cohomology is $g^*F^n$ (the inverse
convention gives the same operator since $g=g^{-1}$).
\cite[Th\'eor\`eme~1.6]{DeligneWeilI} gives rational,
coefficient-independent characteristic polynomials
degree by degree for this twist. In particular
\[
       \operatorname{Tr}(g^*F^n\mid H^j(B_{\bar k}))
 \tag{A19.10}
\]
is rational and independent of $\ell$. The same argument
applies to $X$. Twisting is legitimate as a projective
scheme: finite Galois descent is effective here, and
the given linearized ample line bundle descends with
the cocycle; see \cite[Lemma~39.25.3]{Stacks}.

Weak Lefschetz and hard Lefschetz identify the ambient
middle image with $H^{2r}(X)$ in a $G$- and
Frobenius-equivariant way. Subtract its traces in
(A19.10) and divide by the Tate-normalizing factor.
Taking the rational average (A19.9) now gives all
power traces of Frobenius on each $e_\chi V_\ell$.
Newton identities recover a rational characteristic
polynomial independent of $\ell$. Its degree is also
common, by the equivariant smooth proper comparison
with the generic Betti fibre. The hypotheses of A19
are now established, including the two requirements
that are not automatic for an arbitrary special
Frobenius eigenspace: an actual extending self-dual
algebraic block and a common rational polynomial.
\end{proof}

\begin{corollary}[A19b: finite-group matrix idempotents]\label{res:A19b}
In A19a replace the elementary two-group by any finite
constant group $G$ with $p\nmid|G|$. Assume the given
$G$-action and linearized ample bundle extend over $R$.
Let $U_R$ be a free rank-two $R$-representation of $G$,
and suppose a $G$-equivariant map
$U_k\longrightarrow H^0(X_k,L)$ has a smooth
codimension-two common zero locus $B$.
Then this actual embedded axis and its $G$-action lift.
Every set of pairwise orthogonal self-adjoint rational
idempotents in $\mathbf Q[G]$ summing to one satisfies
the geometric and rational-polynomial hypotheses of A19.
Self-adjointness here is for the group-algebra involution
$g^*=g^{-1}$. The idempotents need not be central.

For $G=S_3$ and a transposition $\sigma$, one such set is
\[
 \begin{aligned}
 e_1&=\tfrac16\sum_{g\in S_3}g,&
 e_{\mathrm{sgn}}&=\tfrac16\sum_{g\in S_3}\mathrm{sgn}(g)g,\\
 e_{\mathrm{std}}&=1-e_1-e_{\mathrm{sgn}},&
 e_+&=\tfrac12e_{\mathrm{std}}(1+\sigma),\qquad
 e_- =\tfrac12e_{\mathrm{std}}(1-\sigma).
 \end{aligned}
 \tag{A19.11}
\]
The four orthogonal blocks are $e_1,e_{\mathrm{sgn}},e_+,e_-$.
The last two have the same Frobenius polynomial, that of
the standard multiplicity module. If the trivial block
has no potential Tate direction and the sign and standard
multiplicity modules each have at most one, then the
axis sign is positive even though its total potential
Tate multiplicity can be three.
\end{corollary}

\begin{proof}
The coherent base-change argument of A19a is unchanged.
Lift the given map $U_k\to H^0(X_k,L)$ arbitrarily to
an $R$-linear map. Average it by
\[
                 \varphi\longmapsto
       \frac1{|G|}\sum_{g\in G}g\varphi g^{-1}.
 \tag{A19.12}
\]
Since $|G|$ is a unit in $R$, its reduction is the
original equivariant map. The same Jacobian and properness
argument shows that its common zero locus is a smooth
embedded lift. This does not assume that an arbitrary
residue-field representation lifts: $U_R$ is given.

Every group-algebra element defines a relative graph
correspondence, and the adjoint involution is $g\mapsto g^{-1}$.
Thus the stated algebraic identities give the required
orthogonal blocks in every realization. For rationality,
the twisting argument (A19.10) works for every finite-order
$g$: use the cyclic extension of degree $\operatorname{ord}(g)$
over $k_n$, choosing the cocycle or its inverse according
to the Frobenius convention. Hence all
$\operatorname{Tr}(g^*F^n\mid H^j)$ are rational and
independent of $\ell$. For $e=\sum a_gg$ with $a_g\in\mathbf Q$,
\[
       \operatorname{Tr}(F^n\mid eV)
                    =\operatorname{Tr}(eF^n\mid V)
                    =\sum_g a_g\operatorname{Tr}(gF^n\mid V),
 \tag{A19.13}
\]
because $e$ commutes with Frobenius and is idempotent.
Newton identities again give a common rational polynomial.
Centrality of $e$ is unnecessary.

The formulas (A19.11) are self-adjoint orthogonal
idempotents by the elementary character decomposition
of $\mathbf Q[S_3]\simeq\mathbf Q\oplus\mathbf Q\oplus M_2(\mathbf Q)$.
On the standard representation
$\{(x_1,x_2,x_3)\in\mathbf Q^3:\sum x_i=0\}$ with
its usual positive dot product, the two $\sigma=(12)$
eigenlines are spanned by $(1,1,-2)$ and $(1,-1,0)$;
their squared lengths are $6$ and $2$. They tensor with
the same multiplicity module, on which Frobenius acts.
The geometric pairing on the isotypic part is this
dot product tensor a rational symmetric pairing on
that module. Thus the two block polynomials agree,
and their relative scalar factors are positive.
Applying A19 to the four blocks proves the assertion.
\end{proof}

\paragraph{An explicit source of the geometric hypotheses.}
For odd residue characteristic take the good-reduction
model of $E:y^2=x^3-x$, put $\mathcal X=\mathcal E^6$,
and use $\mathcal L=\boxtimes_{i=1}^6\mathcal O_{\mathcal E}(t[0])$.
Coordinate sign changes give a constant elementary
two-group and its natural linearization on this line
bundle. Every smooth complete intersection of two
simultaneous eigensections in its special fibre
therefore has the lift and character correspondences
required in A19a. For instance, for even $t=2d$,
the invariant subsystem is the pullback of
$|\mathcal O(d,\ldots,d)|$ on $(\mathbf P^1)^6$ under
the coordinate double covers; a general pair transverse
to the finitely many branch strata gives a smooth
complete intersection for sufficiently large $d$.
This describes actual geometry, not a postulated
relative projector. It does not by itself verify
(A19.2) for a specified finite-field member.

\paragraph{Scope of the additional test.}
A19 can settle a residual block of total potential
Tate multiplicity two or more when its directions
are separated by these extending rational orthogonal
projectors and every block satisfies (A19.2).
It does not settle two potential directions in one
character block. No explicit fixed-axis member of
total multiplicity at least three satisfying all of
these conditions is certified here. In particular
one must not declare such a member solely from the
existence of sign symmetries. A pencil spanned by
invariant sections can have simultaneous orbits of
nodes; the displayed smooth complete intersections
are not being asserted to be axes of genuine
Lefschetz pencils without a separate check.

The criterion controls the axis form of
\cite[Theorem~17.3]{TomeIIB}, that is, the axis term in
\cite[cote~44, scan~004, Th.~5]{GrothCote44} with the
primitive qualification of scan~008. Its positivity
conclusion needs only the stated geometric and Frobenius
tests; as in A15, the full height also needs (HSA) for
the ambient term. The arithmetic rank-two obstruction
of A17 is not removed for an axis without an extending
orthogonal decomposition.

\section{An affine symmetric-group family of genuine Lefschetz axes}\label{sec:b5}
\label{sec:c44-a20}

\begin{theorem}[A20: the affine $S_3$ axis family]\label{res:A20}
Let $k$ be a finite field of characteristic $p>3$, let $E/k$
be an elliptic curve, and, after a finite extension of $k$,
choose a nonzero point $T\in E[3](k)$. On
\[
       X=E^2\times E^2\times E^2,
       \qquad(a,b;u,v)\in X,
\]
put
\[
 \begin{aligned}
 R(P,Q)&=(Q,-P-Q),& S(P,Q)&=(Q,P),\\
 r(a,b;u,v)&=(a+T,b;Ru,Rv),&
 s(a,b;u,v)&=(-a,-b;Su,Sv).
 \end{aligned}                                                   \tag{A20.1}
\]
These generate a faithful action of $G=S_3$, with
$r^3=s^2=1$ and $srs=r^{-1}$. Its linear tangent
representation is $2\varepsilon\oplus2\rho$, where
$\varepsilon$ is the sign representation and $\rho$
the rational two-dimensional standard representation.
The order-three elements act freely. The loci fixed by
the three involutions are pairwise disjoint, each a
union of sixteen translates of an abelian surface.

Choose the product very ample bundle
$M=\boxtimes_{i=1}^6\mathcal O_E(3[0])$ on $X$ and put
\[
               H=\left(\bigotimes_{g\in G}g^*M\right)^{\otimes2}.
 \tag{A20.2}
\]
It has a natural $G$-linearization, and every stabilizer
acts trivially on its fibres. Allow either $Z=\varnothing$
or the following prescribed centre. Choose a point
$c\in E^2\times E^2$ with a free orbit for the linear
$S_3$-action on the last four factors, and put
\[
                  Z=\coprod_{g\in G}Z_g,
             \qquad Z_g=E^2\times\{gc\}.
 \tag{A20.3}
\]
These six surfaces are pairwise disjoint and avoid all
fixed loci. All these choices are defined after a finite
extension of $k$.

For every sufficiently large $t$, let $L=H^t$ and
\[
        \mathcal E_t=\operatorname{Hom}_G
                  (\rho,H^0(X,I_ZL)).
 \tag{A20.4}
\]
There is a nonempty open $\Omega\subset\mathcal E_t$
whose parameters give smooth fourfolds $B\subset X$,
the common zero loci of the two component sections.
Their original two-dimensional systems are genuine
Lefschetz pencils: every singular member has exactly
one ordinary quadratic singularity, outside the smooth
axis, and the generic member is smooth.
The group acts faithfully on their parameter line.

Let $h=c_1(L)$, let $F$ be one component of $X^s$, and set
\[
                 d_6=\int_Xh^6,\qquad d_2=\int_Fh^2.
\]
For the middle variable cohomology $V$, the multiplicities
of $\mathbf1,\varepsilon,\rho$ are exactly
\[
 \begin{split}
 m_1&=\frac{5d_6}{6}-8d_2-12,\\
 m_\varepsilon&=\frac{5d_6}{6}+8d_2-39,\\
 m_\rho&=\frac{5d_6}{3}-57.
 \end{split}                                                     \tag{A20.5}
\]
Their parities are respectively even, odd, odd, and
all exceed eight for large $t$.
With the six centres the positive known primitive span
$K$ is the regular rational representation of $G$;
the residual multiplicity ranks have parities odd,
even, odd and still exceed eight for large $t$.

The family also admits, in its parameter-space boundary,
a member with exactly one free orbit of six ordinary
nodes, and a member with exactly one involution-fixed
orbit of three ordinary nodes. All nodes can be chosen
outside $Z$, with no other singularities. Each admits
a transverse one-parameter smoothing within $\mathcal E_t$
with regular total space at every node and geometric
generic parameter in $\Omega$. The stabilizer of a node
in the orbit of three acts by its nontrivial character
on that node's vanishing-cycle line.

Finally the action, the linearized bundle, the prescribed
centres if present, and each of these smooth axes admit
a common mixed-characteristic lift, carrying their
actual $G$-action and their two-dimensional generator
representation. No algebraic class in the remaining
variable cohomology is asserted to lift.
\end{theorem}

\begin{proof}
\emph{The affine action and its fixed loci.}
The matrices $R,S$ satisfy $R^3=S^2=1$ and $SRS=R^{-1}$.
The translations in (A20.1) satisfy the same relation,
since $3T=0$ and $s$ negates the first coordinate.
An $r$-fixed point would have $a+T=a$, which is impossible.
The same is true of $r^2$.
The $s$-fixed locus is
\[
          E[2]^2\times\{(P,P):P\in E\}
                         \times\{(Q,Q):Q\in E\}.
 \tag{A20.6}
\]
It has sixteen components, all abelian surfaces.
The other two involutions are conjugate to $s$ and
have the same description up to an automorphism.
A point fixed by two distinct involutions would be
fixed by an element of order three. Hence their fixed
loci are disjoint, and these are all points with
nontrivial stabilizer. At every involution-fixed point
the tangent eigen-dimensions are $(2,4)$ for $(+1,-1)$.
Translation does not change tangent representations.

The norm tensor in (A20.2) has the standard permutation
linearization. Squaring makes its fibre character at
each order-two stabilizer trivial. There are no other
nontrivial stabilizers. It is very ample: all factors
are very ample, hence globally generated, and their
tensor product is very ample. A point $c$ outside the
finitely many proper fixed loci in $E^4$ has the required
free orbit. The surfaces (A20.3) are distinct parallel
fibres, hence disjoint. No point of $Z_g$ can be fixed
by an involution, because $gc$ is not fixed by it.

\emph{Compatible jets in the parameter space.}
For large $t$, sections of $I_ZH^t$ have arbitrary
bounded jets at any fixed number of points outside $Z$,
and generate the normal first jets along $Z$.
The bounds can be chosen uniformly in the points.
One elementary construction first chooses $c_0$ with
$I_ZH^{c_0}$ globally generated. A section of this
sheaf can be chosen nonzero at any prescribed bounded
set outside $Z$. Multiply it by products of hyperplanes
to interpolate the required values and derivatives;
the degree needed is bounded by the number and orders
of the jets. For normal jets along $Z$, use the
generators of $(I_Z/I_Z^2)H^{c_0}$, and the same
hyperplane interpolation. Increasing $c_0$ gives
these generators by Serre vanishing. Extra hyperplane
factors vanishing to order three at an already fixed
orbit preserve its second jets while providing all
the stated jets at another orbit.

Apply this construction to whole $G$-orbits, of length
at most six, and to two such orbits when needed.
Specify compatible translated jets, then average a
lift in $H^0(I_ZH^t)\otimes\rho^*$ by $|G|^{-1}\sum g$.
Because $p>3$, averaging is exact. Thus evaluation
from (A20.4) surjects onto every compatible jet target.
At a free point there are no restrictions on the two
component jets. At a point fixed by $s$, use an
$s$-eigenbasis of $\rho$ and local tangent coordinates
with two plus and four minus directions. The allowed
jets have the form
\[
 \begin{array}{c|c|c}
       &\text{value}&\text{first derivative}\\ \hline
 f_+&\text{arbitrary}&\text{arbitrary in the two plus directions}\\
 f_-&0&\text{arbitrary in the four minus directions}.
 \end{array}                                                    \tag{A20.7}
\]
Second derivatives have the corresponding even or odd
parity. These are exactly the compatible targets;
they are not extra assumptions on a generic section.

\emph{Smoothness of the axis and its fixed curves.}
At a free point off $Z$, singularity of the common
zero locus imposes two value conditions and rank at
most one on a $2$ by $6$ derivative matrix. The latter
has codimension five, so the total codimension is seven,
greater than the six-dimensional point space.
At an involution-fixed point, the common zero condition
is $f_+=0$. The two derivative rows belong to different
eigenspaces, so rank drops precisely if one row is zero.
The two bad conditions have codimensions $1+2=3$ and
$1+4=5$, both greater than the fixed-locus dimension two.
Along a prescribed centre, both values and tangential
derivatives vanish. The two normal rows are arbitrary
in a four-dimensional conormal fibre; rank at most one
has codimension three, greater than the centre dimension
two. These incidence counts show that the common zero
locus of a general parameter is smooth everywhere.
They also show that on each component $F$ of $X^s$
the fixed locus $B^s$ is the smooth divisor $(f_+|F=0)$
of class $h|F$. Thus $B^s$ is a union of sixteen smooth
ample curves. The same holds for the other involutions.

\emph{Why the original pencil is genuinely Lefschetz.}
The standard representation has faithful projective
$S_3$-action. There are only eight geometric points of
$\mathbf P(\rho)$ with nontrivial stabilizer: the two
order-three eigenlines and the six involution eigenlines.
For each of these finitely many lines $u$, a general
member $D_u=(\varphi(u)=0)$ is smooth.
At a free point this follows from arbitrary first jets:
a singularity imposes seven conditions while the point
varies in dimension six. At a point fixed by an
involution, an invariant eigenmember has arbitrary
value and two plus derivatives, hence three conditions
over a surface. An anti-invariant eigenmember vanishes
there identically, but has four arbitrary minus
derivatives, hence four conditions over that surface.
For any other line the two components of $u$ in (A20.7)
are nonzero, and its value and all six derivatives
are arbitrary. Along $Z$ independence of the two
normal rows makes every member smooth. Thus all eight
exceptional members can simultaneously be required
smooth on a nonempty open of $\mathcal E_t$.

Now vary a nonexceptional $u$. A member singular at a
free point imposes seven conditions; a degenerate
quadratic part imposes one more. The pair $(x,u)$ has
dimension seven, so a general parameter has no such
degenerate singularity. A singularity at a point with
involution stabilizer imposes seven conditions by
(A20.7), while $(x,u)$ has dimension three, and is absent.
Two singular points in distinct free $G$-orbits impose
fourteen independent first-jet conditions. Their points
and the parameter $u$ vary in dimension thirteen, so
a general pencil avoids them. If the second point is
$gx$ in the same orbit, singularity there is equivalent
to singularity of $\varphi(g^{-1}u)$ at $x$. Since $u$
has trivial projective stabilizer, these are two
independent components of $\varphi$, so again fourteen
conditions, now over a seven-dimensional parameter
space $(x,u)$. This case is absent as well.

The smooth axis excludes a singular point on the base
locus. The nondegenerate Hessian and the nonzero
parameter derivative at each remaining singularity
make the critical pairs isolated and reduced. They
form a finite scheme, because $X\times\mathbf P^1$ is
proper. The generic pencil member is therefore smooth,
and each singular member has just one ordinary node.
There are in fact singular members: the universal
first jet is a section of
$J^1(L)\boxtimes\mathcal O_{\mathbf P^1}(1)$ of rank
seven on $X\times\mathbf P^1$. Since $\Omega_X^1$ is
trivial, its top Chern number is
\[
            \int_{X\times\mathbf P^1}(h+\eta)^7
                        =7\int_Xh^6>0.
 \tag{A20.8}
\]
The transverse zeros just described have this length.
All required good conditions are open and their bad
incidences have the smaller dimensions verified above.
Their intersection is the nonempty open $\Omega$.

\emph{The two boundary degenerations.}
At a chosen free point off $Z$, prescribe the two
values to vanish, their derivative matrix to have
rank one, and the remaining equation after eliminating
the first to have a nondegenerate quadratic part in
five variables. The compatible orbit jets prescribe
exactly six ordinary nodes. At a chosen point $x$ fixed
by $s$, outside $Z$, prescribe
\[
      f_+(x)=0,\qquad df_+(x)=0,\qquad df_-(x)\ne0,
 \tag{A20.9}
\]
and a nondegenerate quadratic part for $f_+$ on
$\ker df_-$, with two plus and three minus variables.
This is an allowed even quadratic form. It gives one
ordinary node at $x$ and at each of its two translates,
and no additional prescribed singularities.

In either case the compatible second-jet evaluation
is surjective. Keeping these jets fixed, the remaining
point and normal-jet incidences have exactly the same
strict dimension inequalities as above away from the
chosen orbit. A general choice is consequently smooth
away from that orbit, including along $Z$. Choose an
equivariant deformation changing the surviving nodal
equation's constant term; at a fixed node this is the
allowed $f_+$ value. Its total space is regular at
every node. A general such one-parameter direction has
its generic parameter in the dense open $\Omega$.

For completeness the stabilizer character can be
calculated algebraically. Near the fixed node eliminate
the odd equation using its nonzero odd derivative.
The remaining smooth five-dimensional total space has
an invariant Morse function with tangent eigen-dimensions
$(2,3)$. An equivariant etale Morse change of coordinates
reduces it to an invariant nondegenerate quadratic form.
Here is a direct construction in odd characteristic:
choose eigen-coordinates by averaging; write the
function as $x^tA(x)x$ with symmetric $A$ and average
so $A(sx)=sA(x)s$. With $A_0=A(0)$, the matrix
$A_0^{-1}A(x)$ has a unique square root near the identity
on an etale neighbourhood, since the derivative of
$P\mapsto P^2$ there is multiplication by two.
Uniqueness makes this root $A_0$-self-adjoint and
$s$-equivariant. The change $y=P(x)x$ is etale and
puts the function into the form $y^tA_0y$.

Compactify the smooth affine quadratic fibre by one
extra coordinate. Its dimension is four and $s$ acts
on the six quadratic coordinates with determinant
$(-1)^3=-1$. It therefore negates the volume element
in the centre of the even Clifford algebra and
exchanges its two primitive idempotents. These label
the two families of maximal generators of the quadric.
Their cohomology-class difference generates primitive
middle cohomology and is negated by $s$. The affine
quadric calculation identifies this line with the
local vanishing line, so its stabilizer character is
nontrivial; see \cite[Exp.~XII, 1.4--1.5, 1.12, 3.3 and 3.5--3.7;
Exp.~XV, 2.2.3--2.2.5]{SGA7II}. \cite[Exp.~XV, 3.4]{SGA7II}
supplies the global nonzero norm and surjective quadratic inertia
for the regular smoothing.
Thus the two orbit representations of vanishing lines
are respectively $\mathbf Q[G]$ and
$\operatorname{Ind}_{\langle s\rangle}^G\varepsilon|_{\langle s\rangle}$.

\emph{Exact equivariant Euler calculation.}
The tangent bundle of $X$ is trivial and
$N_{B/X}=L|B\oplus L|B$. Consequently
\[
                  \chi(B)=\int_Bc_4(T_B)=5d_6.
 \tag{A20.10}
\]
For a finite-order automorphism of order prime to $p$,
its alternating cohomological trace equals the Euler
characteristic of its fixed locus, by
\cite[Theorem~3.2]{DeligneLusztig1976} in the tame case.
Since $r$ is free, its trace is zero. Each of the
sixteen fixed curves of $s$ is a smooth ample divisor
on an abelian surface, so has Euler characteristic
$-\int_Fh^2=-d_2$. All the components $F$ are translates
and have the same intersection number. Thus the
equivariant Euler character on the three conjugacy
classes $(1,s,r)$ is
\[
                            (5d_6,-16d_2,0).
 \tag{A20.11}
\]
Its multiplicities are
$5d_6/6-8d_2$, $5d_6/6+8d_2$, $5d_6/3$.

Translations act trivially on $H^1(X)$, whose rational
$G$-representation is $4\varepsilon\oplus4\rho$.
The exterior-power generating characters are
\[
 (1+z)^{12},\qquad(1+z)^4(1-z)^8,\qquad(1+z^3)^4.
 \tag{A20.12}
\]
The degree-four coefficients are $(495,-17,0)$;
their irreducible multiplicities are $(74,91,165)$.
The alternating sum of the coefficients in degrees
zero through three is $(-165,-5,-3)$, whose
multiplicities are $(-31,-26,-54)$.
Weak Lefschetz identifies the lower cohomology of
$B$ with that of $X$, and Poincare duality identifies
the upper cohomology with their duals. All the rational
$S_3$ representations are self-dual. Subtracting twice
this lower alternating character and the ambient
$H^4(X)$ character from (A20.11) gives (A20.5).
The sum of dimensions is $5d_6-165$, as in \cite[Theorem~15.11]{TomeIIB}.

Riemann--Roch on the abelian sixfold gives
$d_6=720\chi(L)$. Hence $5d_6/6$ and $5d_6/3$ are
even integers, and $8d_2$ is even. This proves the
claimed parities. As $L=H^t$, the leading terms are
positive multiples of $t^6$, while $d_2$ grows only
as $t^2$. Each multiplicity therefore exceeds eight
for all sufficiently large $t$.

\emph{The optional six positive classes.}
Put $h_0=c_1(H)$, let $A_0=(L_{h_0}^2)^{-1}[Z_1]_X$
be the common rational algebraic ambient correction,
and set
\[
       w_g=[Z_g]_B-t^{-2}\kappa^*A_0,\qquad
       d=\int_{Z_1}h_0^2>0,\qquad
       c_0=\int_XA_0^2h_0^2.
 \tag{A20.13}
\]
All $Z_g$ have the same ambient cohomology class. Their
normal bundles in $X$ are trivial of rank four, so the
normal exact sequence gives
$c_2(N_{Z_g/B})=3t^2h_0^2|Z_g$. The disjoint-centre
Gram calculation of \cite[Proposition~15.14]{TomeIIB} becomes the exact matrix
\[
                      3t^2d\,I_6-t^{-2}c_0J_6.
 \tag{A20.14}
\]
It is positive definite for large $t$; for example
$3t^4d>6|c_0|$ suffices. Thus the six classes are
independent. The common ambient correction is
$G$-invariant, so $G$ permutes them regularly.
Removing $K$ subtracts multiplicities $(1,1,2)$
from (A20.5), proving the residual parity assertion.

\emph{The actual equivariant lift.}
Lift the elliptic curve over a mixed-characteristic
henselian trait. Since $p>3$, its finite etale
three-torsion lifts $T$ after a finite extension;
the integer matrices in (A20.1) then give the same
affine action on the abelian scheme. The specified
product bundle $M$ extends using the zero section of
the elliptic scheme. Apply the relative norm and square
to that actual extension; its reduction is exactly
the prescribed $H$ in (A20.2), including its linearization.
When centres are present, lift
$c$ by smoothness of the abelian scheme; its free
orbit and the six disjoint fibre centres remain so
over the trait. Properness excludes a new collision
whose closure would meet the special fibre.
For large $t$, relative Serre vanishing for the
centre ideal gives reduction-surjectivity of
$H^0(I_ZH^t)$. With no centres this also follows
from the abelian line-bundle index theorem.
Average an arbitrary lift of the map (A20.4) by
$(1/6)\sum_{g\in G}g\varphi g^{-1}$. It is an actual
equivariant lift of the two generators. Smoothness
of the special complete intersection and properness
then give a smooth lift exactly as in A19b.

For a fully explicit ambient model one may use
$E:y^2=x^3-x$, over a number field containing its
three-torsion and then localize or complete at a
prime above any $p>3$. At primes $p\equiv3\pmod4$
the ambient $E^6$ is supersingular. The argument above
works over all $p>3$, after the indicated finite
field and trait extensions, without relying on
supersingularity or on an extension of any unknown
special algebraic cycle.
\end{proof}

\paragraph{Role in the programme.}
A20 supplies the geometric hypotheses, ranks and
two reflection configurations for A21; it does not
assert their monodromy conclusion without that proof.
Together with A19b and A21, the odd sign and standard
multiplicity modules can account for three residual
potential Tate directions. With the optional centres
there is already a nonzero positive regular span of
rank six, but the residual multiplicity is still
three; A15 alone cannot settle that residual space.
These are genuine original Lefschetz pencils in
the same ample system, so their axes apply to
cote 44, Theorem 5, scan 004 and its primitive
qualification in scan 008. No assertion of the
universal fixed-axis sign or of algebraicity of
the three remaining potential directions is made.

\section{Three residual Tate directions separated by an actual symmetric-group action}\label{sec:b6}
\label{sec:c44-a21}

The affine action and its smooth-pencil existence assertions in the following
statement are the explicit geometric construction A20. Its
equivariant jet argument supplies the geometric input for the moment calculation.

\begin{theorem}[A21: monodromy on the three rational multiplicity spaces]\label{res:A21}
Let $k$ be a finite field of characteristic $p>3$ and let $G=S_3$ act on
$X=E^6$ by the affine action of A20.  Its action on the tangent space has
representation $2\varepsilon\oplus2\mathrm{Std}$, where $\varepsilon$ is the
sign representation and $\mathrm{Std}$ the rational two-dimensional standard
representation.  An element of order three acts freely; the loci fixed by the
three involutions are disjoint unions of abelian surfaces.  Fix a sufficiently
large power $L$ of the $G$-linearized ample bundle in that construction.

Allow either no prescribed centre, or the single free $G$-orbit of six
abelian-surface fibres $Z_g$ specified there.  Write $Z$ for their union in
the second case.  Let
\[
 \mathcal E=H^0(X,I_Z\otimes L\otimes\mathrm{Std})^G,
 \qquad
 \Omega\subset\mathcal E                                       \tag{A21.1}
\]
be the nonempty smooth open of A20: a parameter $a$ gives a smooth axis
$B_a$ cut out by its two component sections, and their original pencil on
$X$ is a genuine Lefschetz pencil.  In the case without centres, set $K=0$.
With the six centres, let $K$ be their primitive projected cycle span.  Its
signed Gram matrix is positive definite by \cite[Proposition~15.14]{TomeIIB}; it is a constant copy
of the regular rational representation of $G$.

Let $V$ be the middle Gysin kernel, with its pairing $q(x,y)=\int_{B_a}xy$
and twist $(2)$, and put $W=K^\perp\cap V$.  Over every coefficient field
$\mathbf Q_\ell$, $\ell\ne p$, decompose
\[
 W=(\mathbf1\otimes M_1)\perp(\varepsilon\otimes M_\varepsilon)
                      \perp(\mathrm{Std}\otimes M_{\mathrm{Std}}).
                                                                  \tag{A21.2}
\]
The multiplicity sheaves are nondegenerate orthogonal lisse sheaves.
For $L$ sufficiently large their ranks exceed eight, and each has full
orthogonal geometric monodromy.  This uses no Tate conjecture and no
lifting of cycles.
\end{theorem}

\begin{proof}
We give the moment argument directly over the finite field.  All schemes,
centres and group elements are defined over $k$, after the finite extension
allowed in A20.  For the calculation, remove the twist $(2)$ and give
the multiplicity sheaves their natural weight four.  We write $Q$ for the
cardinality of a finite extension $k'/k$.

The splitting (A21.2) and its forms are actual lisse constructions.
The finite group algebra is semisimple over every $\mathbf Q_\ell$,
including $\ell=2,3$.  Its three rational irreducible representations are
absolutely irreducible and self-dual with symmetric forms: use norm one
on the one-dimensional representations and the usual dot product on
$\{(x_1,x_2,x_3):\sum x_i=0\}$ for the standard representation.
The $G$-invariant nondegenerate pairing on $W$ is orthogonal between
distinct isotypic summands, and on each summand it is the chosen form
on $\rho$ tensor a symmetric form on $\operatorname{Hom}_G(\rho,W)$.
Schur's lemma and nondegeneracy show that the latter form is itself
nondegenerate.  These operations commute with the family and Frobenius.
The fixed positive Gram projector onto $K$, when present, also commutes
with $G$ and the family.  This justifies all the orthogonal multiplicity
sheaves used below.

\paragraph{The free quotient and four-point evaluation.}
Remove from $X$ the loci fixed by nonidentity elements and also $Z$, if
present, and call the resulting smooth open $U$.  The order-three elements
have no fixed points, so the only other removed sets are surfaces.  The
quotient
\[
                            Y=U/G                               \tag{A21.3}
\]
is smooth and geometrically connected of dimension six, and $U\to Y$ is
a geometrically connected finite etale $G$-torsor.  The equivariant vector
bundle $L\otimes\mathrm{Std}$ descends to a rank-two vector bundle on $Y$.
A point $y\in Y(k')$ has a Frobenius conjugacy class $h_y\subset G$.

For every set of at most four distinct points of $Y(k')$, evaluation of
$\mathcal E\otimes k'$ onto the corresponding four descended vector-bundle
fibres is surjective.  To see this uniformly, their inverse images in $U$
are at most twenty-four distinct geometric points.  For $L$ sufficiently
large, sections of $I_ZL$ evaluate surjectively at every such collection.
One may first twist until $I_Z$ is globally generated and then multiply
by products of hyperplanes separating at most twenty-four points, as in
\cite[Lemma~15.2]{TomeIIB}.  The bound is independent of the positions of these points.
Tensor by $\mathrm{Std}$ and average over $G$.  Since $p>3$, taking
$G$-invariants is exact, and evaluation remains surjective onto the
invariants of the orbit-fibre target.  These invariants are precisely the
descended fibres.  The map is defined over $k'$; surjectivity after
algebraic closure implies surjectivity over $k'$.

For a uniformly random $a\in\mathcal E(k')$, let $I_y(a)$ be one if the
section vanishes at $y$, and zero otherwise.  Thus $I_y$ is Bernoulli with
parameter $v=Q^{-2}$, and any collection of at most four distinct such
variables is independent.  This remains true when the fibre of the
$G$-torsor at $y$ is nonsplit: the descended vector-bundle fibre is still
a two-dimensional $k'$-vector space.

\paragraph{The character-weighted trace function.}
Let $\rho$ be any of the three rational irreducible representations
$\mathbf1,\varepsilon,\mathrm{Std}$, with character $\chi_\rho$ and dimension
$d_\rho=1,1,2$, respectively.  Define, for every section, including singular
ones,
\[
 T_\rho(a,k')=\sum_{y\in Y(k')}\chi_\rho(h_y)(I_y(a)-Q^{-2}).
                                                                  \tag{A21.4}
\]
For smooth parameters in $\Omega$ this has the uniform approximation
\[
 T_\rho(a,k')=\operatorname{Tr}(F_{k',a}\mid M_\rho^{\mathrm{un}})
                                  +O(Q^{3/2}).                   \tag{A21.5}
\]
Here and below the constants may depend on the fixed large $L$, but not
on $k'$ or on the parameter in the smooth open.

We verify this approximation with the ambient contribution included.
For a $G$-stable scheme $T$, put $N_g(T)=\#\operatorname{Fix}(gF_{k'};T)$.
On a free $G$-orbit stable under Frobenius, the character projector gives
\[
 \frac1{6}\sum_{g\in G}\chi_\rho(g^{-1})N_g(T)
       =\sum_{y\in(T/G)(k')}\chi_\rho(h_y).                       \tag{A21.6}
\]
Indeed identify an orbit with $G$: Frobenius acts by a right translation,
and the sum over all fixed pairs $(g,x)$ is six times the character of
that translation.  All the characters here are real and invariant under
inversion, so the choice of inverse Frobenius convention gives the same
identity.  Applying (A21.6) to the zero locus in $U$ and to $U$ identifies
(A21.4) with the character average of
$N_g(B_a\cap U)-Q^{-2}N_g(U)$.

Weak Lefschetz for the two ample sections, its dual Gysin assertion, and
hard Lefschetz on $X$ give, for each $g$,
\[
 N_g(B_a)-Q^{-2}N_g(X)
       =\operatorname{Tr}(gF_{k',a}\mid V^{\mathrm{un}})
                                      +O(Q^{3/2}).               \tag{A21.7}
\]
To check the degrees: $H^i(B_a)$ for $i>4$ identifies by Gysin with
$H^{i+4}(X)(2)$, so its contribution cancels against the corresponding
term of $Q^{-2}N_g(X)$.  In degree four, the ambient image of $H^4(X)$
has the same Frobenius and $G$-action as $H^8(X)(2)$ by $L_h^2$; its
removal leaves $V^{\mathrm{un}}$.  All remaining terms have absolute
value $O(Q^{3/2})$.  The finite-order action of $g$ does not affect this
bound, and the smooth family has fixed cohomological ranks.  Equivalently
one may apply the ordinary trace formula to the finite-field twist by
$g$, which is smooth projective.

Each removed involution-fixed surface meets $B_a$ in a smooth curve in
the chosen open.  Its contribution to $N_g(B_a)$ is $O(Q)$, whereas that
to $Q^{-2}N_g(X)$ is $O(1)$.  All such estimates are uniform.  Their
removal therefore fits within the error in (A21.7).

If the six centres are present, their quotient is one abelian surface
$Z_0$, and its torsor is split because all six components are defined
individually over $k$.  Their subtraction from the character average is
\[
 d_\rho(1-Q^{-2})\#Z_0(k')
                         =d_\rho Q^2+O(Q^{3/2}).                 \tag{A21.8}
\]
This is exactly the leading trace of the $d_\rho$ constant weight-four
lines in the $\rho$-multiplicity of the regular representation $K$.
Subtracting them leaves $M_\rho$.  With no centres this step is empty.
Finally, averaging the right side of (A21.7) against $\chi_\rho/6$
extracts the multiplicity trace, with no extra factor $d_\rho$:
character orthogonality gives
$\frac16\sum_g\chi_\rho(g^{-1})\operatorname{Tr}(gF\mid V)
=\operatorname{Tr}(F\mid\operatorname{Hom}_G(\rho,V))$.
This proves (A21.5).

\paragraph{An exact fourth moment for each multiplicity sheaf.}
Put $w_y=\chi_\rho(h_y)$ and $S_j=\sum_yw_y^j$.  The finite-etale
character sheaf on $Y$ and the compact-support trace formula imply
\[
                        S_2=Q^6+O(Q^{11/2}),\qquad S_4=O(Q^6).
                                                                  \tag{A21.9}
\]
Here the leading coefficient of $S_2$ is
$\dim(\rho\otimes\rho)^G=1$; the connected geometric torsor has full
geometric group $G$, and every representation is absolutely irreducible
and orthogonal.  All other compact-support cohomology has weight at most
eleven.  The second bound also follows immediately from boundedness of
the three integer characters and $\#Y(k')=O(Q^6)$.  This is the usual
finite-torsor form of the Weil-II weight estimate, not a supposition of
equidistribution without an error term.

Four-wise independence, applied to (A21.4), gives the exact identity
\[
 \begin{split}
 \frac1{\#\mathcal E(k')}\sum_a T_\rho(a,k')^4
     &=3v^2(1-v)^2(S_2^2-S_4)+\mu_4S_4,\\
 \mu_4&=v(1-v)^4+(1-v)v^4,
 \qquad v=Q^{-2}.
 \end{split}                                                     \tag{A21.10}
\]
The terms with a singleton index vanish; the remaining index patterns
are the two pairs and the quadruple.  The character values may be
negative, but they occur only through their squares or fourth powers in
this formula.  By (A21.9),
\[
 Q^{-8}\frac1{\#\mathcal E(k')}\sum_aT_\rho(a,k')^4
                                  =3+O(Q^{-1/2}).                 \tag{A21.11}
\]
For example, the fourth-diagonal contribution is $O(Q^{-4})$ after
normalization.

The geometric monodromy group of $M_\rho$ is reductive, by purity.
On the smooth open, (A21.5) differs from the true trace by $O(Q^{3/2})$,
while both functions are $O(Q^2)$.  Thus normalized fourth moments differ
by $o(1)$.  \cite[Lemmas~2.1.4--2.1.6]{KatzLAMMLF} identify
the limsup on that open with the fourth monodromy moment and bound it
above by (A21.11), since adding the omitted nonnegative fourth powers
can only increase the sum.  Hence
\[
                  M_4(G_\rho,M_\rho)\leq3.                      \tag{A21.12}
\]
The three independent orthogonal contraction tensors give the reverse
inequality when the rank exceeds eight.  Therefore the moment is
exactly three.  No trace bound on singular fibres is required.

\paragraph{Reflections on the actual multiplicity spaces.}
The equivariant jet construction in A20 gives a degeneration with
one free orbit of six ordinary double points, away from every fixed
locus and centre, and no other singularity.  A transverse one-parameter
smoothing has regular total space at all six nodes.
\cite[Exp.~XV, Th\'eor\`eme~3.4(i),(iii)]{SGA7II} supplies mutually
orthogonal vanishing cycles of square two, with one inertia element
acting as minus one on their span and as one on its orthogonal
complement.  The span is the regular representation of $G$.
Consequently this inertia acts as a reflection on the one-dimensional
vanishing part of $M_1$.

There is also a degeneration with one orbit of three nodes, each fixed
by an involution, and no other singularity.  At one node the even
component of the section has zero value and zero first derivatives
along the fixed surface, while the odd component has nonzero normal
derivative.  Eliminating the latter equation leaves an ordinary
quadratic singularity in five variables, with involution eigenspaces
of dimensions two and three.  The involution acts by its determinant,
namely minus one, on the local vanishing line, as established in the
local quadratic calculation of A20.  Thus the three vanishing
cycles form
\[
                  \operatorname{Ind}_{C_2}^{S_3}\varepsilon
                          =\varepsilon\oplus\mathrm{Std}.       \tag{A21.13}
\]
The same regular smoothing and SGA~7 formula make inertia act as minus
one on this span.  It is a reflection on both $M_\varepsilon$ and
$M_{\mathrm{Std}}$.

These cycles lie in $W$, not merely in the full middle cohomology.
Every ambient class and every prescribed cycle is fixed by inertia.
The nonzero orthogonal node cycles are linearly independent; the
Picard--Lefschetz formula therefore forces each of them to be orthogonal
to the ambient image and to $K$.  The involution character and the
regular-orbit decompositions above hence apply inside $W$ itself.

Each multiplicity monodromy is orthogonal, reductive, of rank greater
than eight, has fourth moment three, and contains a reflection.
\cite[Theorem~1.4.6]{KatzLAMMLF} now gives the full orthogonal group
in all three cases.  The rank growth follows from A20's equivariant
Euler calculation.  Passing to the smaller open imposing the original
Lefschetz-pencil condition does not change geometric monodromy.
\end{proof}

\begin{corollary}[A21a: actual closed axes with three residual Tate directions]\label{res:A21a}
For each sufficiently large polarization in A20 there is a
Zariski-dense set of closed parameters in $\Omega$ for which the entire
rational algebraic axis space $A_B$ is positive definite.  Without the
six centres, the total root-of-unity multiplicity of normalized variable
Frobenius is exactly three.  With the six centres, their known positive
span has dimension six and the total root-of-unity multiplicity on its
orthogonal complement is exactly three; the full variable multiplicity
is nine.  In particular the latter examples have $\dim_{\mathbf Q}A_B\geq6$.
All these assertions are unconditional and concern genuine original
Lefschetz pencils over finite fields.
\end{corollary}

\begin{proof}
The three rational multiplicity Frobenius polynomials are independent of
$\ell$.  Indeed the traces of $gF^n$ are rational and independent of
$\ell$ by the finite-field twists used in A19, and character averaging
followed by Newton identities gives the assertion.  The known regular
cycle summand, if present, is removed by its rational Gram projector.

Let $H$ be the joint geometric monodromy closure in the product of the
three orthogonal groups.  A21 shows that each projection is onto;
therefore each projection of $H^0$ is onto the corresponding special
orthogonal group.  For every even-dimensional factor, the condition of
having no root of unity is detected by a nonzero regular polynomial on
that special orthogonal group; for every odd-dimensional factor, the
condition of having a unique simple root of unity is likewise detected
by the polynomial of A16.  One common exponent suffices: if $D$ is
the largest of the three ranks, use
$M=\operatorname{lcm}(1,\ldots,2D^2)$, since a root of unity of degree at
most $D$ has order at most $2D^2$.

Each inverse image of this nonempty open is a nonempty open in the
connected group $H^0$.  Their intersection is nonempty.  The finite
quotient and constant-field Chebotarev argument of \cite[Proposition~15.65]{TomeIIB} and A16 thus
selects a Zariski-dense set of closed parameters meeting all three
conditions simultaneously.  Independence of the three monodromy factors
is not assumed; surjectivity of the separate projections suffices.

The parity computation of A20 is
\[
 \begin{array}{c|ccc}
 &\operatorname{rank}M_1&\operatorname{rank}M_\varepsilon
                                  &\operatorname{rank}M_{\mathrm{Std}}\\\hline
 Z=\varnothing&0&1&1\\
 \#\{Z_g\}=6&1&0&1
 \end{array}\pmod2.                                               \tag{A21.14}
\]
Thus the residual potential Tate multiplicity on $W$ is, respectively,
$0+1+2\cdot1=3$ or $1+0+2\cdot1=3$.

Choose an involution $s\in G$.  The four rational self-adjoint,
mutually orthogonal idempotents
\[
 e_1,\quad e_\varepsilon,\quad
       e_{\mathrm{Std}}\frac{1+s}{2},\quad
       e_{\mathrm{Std}}\frac{1-s}{2}                              \tag{A21.15}
\]
sum to one.  They are actual correspondences extending with the affine
action and the equivariant axis over the mixed-characteristic model of
A20.  Their images on $W$ have Frobenius polynomials respectively
those of $M_1,M_\varepsilon,M_{\mathrm{Std}},M_{\mathrm{Std}}$.
Every such image has at most one residual potential Tate direction.
The known cycles split into the same orthogonal blocks, with positive
Gram matrices.  A19 applies its common-projector determinant proof
to these four extending blocks, so their full algebraic subspaces are
positive.  Their orthogonal sum is all of $A_B$.

The six known classes, when imposed, are independent by their positive
definite Gram matrix, proving the last dimension assertion.  No
algebraicity is asserted for any of the three additional potential Tate
directions, and no Tate conjecture is needed for positivity of those
which are algebraic.
\end{proof}

\paragraph{Scope.}
These axes have three residual root-of-unity directions even after the
explicit known positive span is removed.  They therefore fall outside
the multiplicity-one condition of A15; their sign comes from the four
extending rational projectors.  This answers Question~\ref{q:axis} for
a further nonempty class of axes.  It does not prove that every axis
has such projectors, prove a general Tate conjecture, or exhibit a cycle
of the wrong sign.

The monodromy inputs are \cite[Theorem~1.4.6 and
Lemmas~2.1.4--2.1.6]{KatzLAMMLF} and \cite[Exp.~XV,
Th\'eor\`eme~3.4]{SGA7II}.  The finite-torsor estimate (A21.9) is the
compact-support trace formula with Deligne's weight theorem
\cite[Th\'eor\`eme~3.3.1 and Corollaire~3.3.4]{DeligneWeilII}, applied to the finite-monodromy weight-zero character
sheaf.  The torsor averaging and exact fourth-moment identities are
proved above rather than borrowed as an unstated equivariant theorem.

In Grothendieck's language this supplies the signed axis term of
\cite[cote~44, scan~004, Th.~5]{GrothCote44} for these closed special pencils, with the
primitive qualification of scan~008.  Its setting is the
relative correspondence algebra and SGA~7 monodromy, not an abstract
choice of a positive form on a numerical-motive summand.

\section{The crystalline test with several symmetry-separated Tate directions}\label{sec:b7}
\label{sec:c44-a18d}

\begin{corollary}[A18d: a common kernel for finite-group blocks]\label{res:A18d}
Let $B\subset X/\mathbf F_q$ and $P$, $\mathscr C$ be as in
A18b. Let a finite constant group $G$ act on this embedded
complete intersection, preserving the ample class. Suppose
$e_1,\ldots,e_b\in\mathbf Q[G]$ are self-adjoint pairwise
orthogonal idempotents summing to one, where the involution
on the group algebra sends $g$ to $g^{-1}$. Let $K$ be a
$G$-stable rational algebraic subspace of the variable
cohomology at one initial coefficient prime, and suppose
its rational intersection form is nondegenerate and each
$K_i=e_iK$ is nondegenerate. A positive definite $K$, including
$K=0$, satisfies this assumption.

Use actual cycles $P_*e_{i*}P_*C$ to represent each $K_i$,
choose a rational basis in every block, and extend the finite
field to define all these cycles. Suppose that in each
orthogonal residual block
\[
       W_{i,\ell}=e_iV_\ell\cap K_{i,\ell}^{\perp}
\]
the total normalized Frobenius root-of-unity multiplicity
is at most one. Then all rational crystalline and
$\ell$-adic cycle-class kernels coincide on $\mathscr C$.
The necessary filtration test of A18c therefore holds
for a projected class along every specified embedded
polarized lift of $B\subset X$.

The finite-group action and its projectors need not extend
along the lift used for that necessary test. Their role in
the present assertion is on the special fibre. In particular
the assertion applies to the A21 axes, including those
with residual potential Tate multiplicity three. It does
not assert that a projected class on any such axis is
nonliftable.
\end{corollary}

\begin{proof}
The group action commutes with Gysin, restriction and
$L_h^2$, and hence with its unique inverse in every
cohomological realization. Thus it commutes with the
cohomological action of $P$. All the stated idempotent
and adjoint identities hold in rational crystalline
cohomology as well as in every $\ell$-adic realization.
The actual projected basis cycles have the same rational
nondegenerate Gram matrices in all these realizations;
they supply common nondegenerate subspaces $K_i$ and
orthogonal residual spaces.

The Frobenius polynomials of the blocks are common rational
polynomials also in crystalline cohomology. Indeed, for
each finite-order $g\in G$ and each $n>0$, the finite-field
twist by $g$ is smooth projective and its Frobenius acts
as $gF^n$, with the inverse cocycle chosen if the Frobenius
convention requires it. \cite[Theorem~1]{KatzMessing1974}
applies to the twist and identifies its
degreewise characteristic polynomials in crystalline and
$\ell$-adic cohomology. Subtract the ambient traces, then
take the rational linear combination specified by $e_i$.
Since $e_i$ commutes with Frobenius,
\[
  \operatorname{Tr}(F^n\mid e_iV)
       =\operatorname{Tr}(e_iF^n\mid V).
\]
Newton identities give the same rational block polynomial
in all realizations. Removing $(T-1)^{\dim K_i}$ preserves
this assertion. This is the finite-twist argument of
A19b with Katz--Messing also included; no independence
conjecture for cycle classes has been used.

If $Z\in\mathscr C$ has zero class in one realization,
set $Z_i=P_*e_{i*}Z$. Its class in that realization is
zero, so all its pairings with the actual basis cycles
of $K_i$ and its self-pairing vanish in $\mathbf Q$.
In every other realization its class lies in $W_i$,
has finite normalized Frobenius orbit, and has square
zero. The simple potential-Tate-line argument of
A18b forces that class to vanish. Summing over $i$
gives $\operatorname{cl}(Z)=0$ in every realization,
because $\sum_i P e_i$ acts as the identity on $V$.
This proves the common-kernel assertion.

The proof of A18c uses only this common-kernel
assertion on the special projected cycle group, and
an algebraic Lefschetz inverse on the generic abelian
variety. It does not use an extension of the special
finite-group action. The same proof therefore gives
the stated filtration test along any embedded polarized
lift under consideration.
\end{proof}

\paragraph{Scope.}
This gives a crystalline necessary condition, independent of
representatives, on the axis cycle classes of the three-direction
families; their sign is proved separately by A19--A21.
Failure of the filtration condition for every possible lift
is not proved, so approach~(a) to Question~\ref{q:axis} is not
completed by this corollary.

\section{The symmetric-group construction in every higher even dimension}\label{sec:b8}
\label{sec:c44-a23}

The following generalizes the construction of A19--A21 to every higher
even dimension.  We give the changed geometry, signs, moment powers and
representation parities; the common-projector determinant theorem is A19.

\begin{theorem}[A23: higher-dimensional symmetry-separated axis signs]\label{res:A23}
Let $r\geq2$, let $k$ be a finite field of characteristic $p>3$, and let
$E/k$ be an elliptic curve.  After a finite extension choose
$0\ne T\in E[3](k)$ and put
\[
 n=2r+2,\qquad a=2r-2,\qquad
 X=E_{\rm sign}^{\,a}\times E_{\rm std}^{\,2}\times E_{\rm std}^{\,2}.
 \tag{A23.1}
\]
On each standard pair use
$R(P,Q)=(Q,-P-Q)$ and $S(P,Q)=(Q,P)$.
Let the order-three generator $\rho$ translate the first sign coordinate
by $T$, act trivially on the other sign coordinates, and act by $R$ on
both standard pairs.  Let the involution $\sigma$ negate every sign
coordinate and act by $S$ on both standard pairs.  These define an
affine $G=S_3$ action.

Set
\[
 M=\mathop{\boxtimes}_{j=1}^{n}\mathcal O_E(3[0]),\qquad
 H=\left(\bigotimes_{g\in G}g^*M\right)^{\otimes2},\qquad L=H^t.
 \tag{A23.2}
\]
For all sufficiently large $t$, the equivariant standard section pairs
have a nonempty smooth parameter open whose members cut out smooth
axes $B\subset X$ of dimension $2r$, and whose original pencils are
genuine Lefschetz pencils.  One may either impose no centre, or impose
the following six centres.  Let $S_0=E^r$ be the first $r$ sign factors,
and choose a point $c$ in the remaining factors with free orbit under
the induced linear $G$ action.  After another finite extension put
\[
                       Z_g=S_0\times\{gc\}\quad(g\in G).
 \tag{A23.3}
\]
These are six disjoint abelian $r$-folds.  Their primitive projected
classes span a positive definite constant regular representation $K$;
without centres set $K=0$.

Write $V=\ker\kappa_*$ for the variable middle cohomology of the axis,
with its twist $(r)$ and signed pairing
$q_B(x,y)=(-1)^r\int_Bxy$, and put $W=V\cap K^\perp$.
The three rational multiplicity sheaves of $W$ for
$\mathbf1,\varepsilon,\mathrm{Std}$ have ranks greater than eight for
large $t$, and each has full orthogonal geometric monodromy.

Define bits $\alpha_r,\beta_r\in\{0,1\}$ by
\[
 (\alpha_r,\beta_r)=
 \begin{cases}
 (0,0),&r\text{ odd},\\
 \left(\binom{r-1}{r/2-2},\binom{r-1}{r/2-1}\right)\bmod2,
       &r\text{ even},
 \end{cases}
 \tag{A23.4}
\]
where an out-of-range binomial coefficient is zero.
There is a Zariski-dense set of closed parameters for which the entire
rational algebraic axis space $A_B$ is positive definite and the total
root-of-unity multiplicity of normalized Frobenius on $W$ is exactly
\[
 \tau(W)=
 \begin{cases}
 \alpha_r+3\beta_r,&K=0,\\
 2-\alpha_r+\beta_r,&\dim K=6.
 \end{cases}
 \tag{A23.5}
\]
With centres, the total multiplicity on $V$ is $6+\tau(W)$ and
$\dim_{\mathbf Q}A_B\geq6$.  These conclusions are unconditional.
They do not assert algebraicity of any residual potential Tate line.
\end{theorem}

\begin{proof}
We verify every dimensional change to A20--A21.

\paragraph{The action, fixed loci, and actual equivariant lifts.}
The identities $R^3=S^2=1$ and $SRS=R^{-1}$ are unchanged.  Negation
conjugates translation by $T$ to translation by $-T$, so the affine
generators satisfy the same relations.  Both order-three elements act
freely.  The fixed locus of $\sigma$ has
\[
                 2^{2a}=2^{4r-4}
 \tag{A23.6}
\]
components, each an abelian surface: the sign coordinates are two-torsion
and both standard pairs lie on their diagonals.  Fixed loci of distinct
involutions are disjoint, since an intersection would contain a point
fixed by an order-three element.  At a fixed point the tangent
eigenspace dimensions are $2$ and $2r$.

The specified norm-square $H$ is very ample, has a natural
$G$ linearization, and has trivial stabilizer character on every fixed
surface.  The last assertion follows from squaring the order-two fibre
character.  The standard representation has one even and one odd
component at an involution.  Thus, at such a point, the even section
has arbitrary value and two arbitrary tangent derivatives, whereas
the odd section has zero value and $2r$ arbitrary normal derivatives.
The corresponding second jets have exactly the invariant parity.

There are at least $r$ sign factors, because $2r-2\geq r$.
The translation by $T$ is inside $S_0$, so the quotient by these factors
carries the stated linear action.  Its free locus is nonempty because
it contains the two standard factors.  Consequently the six fibres
in (A23.3) are disjoint, form a regular orbit, and avoid all involution
fixed loci.  They may all be defined over a finite extension.

Lift $E$ to a smooth elliptic scheme over a mixed-characteristic trait,
and lift its prime-to-$p$ three-torsion section after an allowed finite
extension.  The integer matrices and affine translation extend.  The
\emph{specified} product bundle $M$ extends by the zero section, and
the same norm and square extend $H$.  The point $c$ lifts by smoothness
after completion; its six distinct fibres remain disjoint.  For large
$t$, relative Serre vanishing and averaging by $1/6$ lift the actual
standard section pair, including the prescribed vanishing if the
centres are imposed.  Properness of the nonsmooth locus then gives a
smooth embedded polarized lift of every chosen smooth special axis.
This is precisely the lift needed for A19; it is not a claim that
an arbitrary polarization on a supersingular product extends.

\paragraph{Smooth axes and genuine original pencils.}
The uniform compatible-jet argument of A20 works in dimension $n$:
first globally generate the fixed ideal by an ample twist, then use
products of separating hyperplanes for a bounded number of points and
jets, and average.  Along the smooth prescribed centres, the same
Serre argument applies to their conormal jets.  The bounds depend on
the fixed data, but are uniform in points and orbit configurations.

At a free point the bad complete-intersection jet has two zero values
and a rank-at-most-one $2$-by-$n$ derivative matrix.  Its codimension
is $2+(n-1)=n+1>n$.  On a fixed surface, the bad even derivative has
codimension $1+2=3>2$, and the bad odd derivative, together with the
zero even value, has codimension $1+2r>2$.  Along each $r$-dimensional
centre, the two rows in its $(r+2)$-dimensional normal space fail to
have rank two in codimension $r+1>r$.  These estimates prove the
nonempty smooth-axis open and ensure that every pencil member is
smooth along the centres.

The faithful projective standard action on the pencil has eight
exceptional parameters: two order-three eigenlines and the six
involution eigenlines.  They can all be chosen to give smooth members.
At a free point a critical section has codimension $n+1>n$.
For an involution eigenmember the critical-point codimensions on its
fixed surface are $3$ for the even member and $2r$ for the odd member;
both exceed two.  A member with neither eigencharacter has all $n$
derivatives available, so has critical-point codimension $n+1$ there.
These arguments cover all eight members, even at fixed loci of the
other involutions.

At a nonexceptional parameter, a degenerate critical point imposes
$n+2$ conditions on the $(n+1)$-dimensional point--parameter space.
Two critical points in distinct free orbits impose $2(n+1)$ conditions
on a space of dimension $2n+1$.  If they lie in one free orbit, the
parameter and its translate are distinct; the two independent section
components then both have zero first jet at one point, again imposing
$2(n+1)$ conditions, now on dimension $n+1$.  A fixed-point critical
pair imposes $n+1$ conditions on dimension three.  Each of these bad
loci is avoided.  Smoothness of the base prevents a critical point on
the base; a nondegenerate Hessian and the nonzero pencil derivative
make the remaining critical scheme reduced and finite.  Properness
gives finiteness without any unaccounted boundary points.

This scheme is nonempty.  The first-jet bundle on $X$ has an extension
of $L$ by $L^{\oplus n}$, so the top Chern number for the universal
pencil on $X\times\mathbf P^1$ is
\[
 \int_{X\times\mathbf P^1}(h+\eta)^{n+1}
                =(n+1)\int_Xh^n>0.
 \tag{A23.7}
\]
Thus every singular member has exactly one ordinary double point,
and the original pencil is a genuine Lefschetz pencil.

\paragraph{The two node orbits and their signed norms.}
At a free orbit one may prescribe a rank-one complete-intersection
jet and a nondegenerate remaining quadratic form in $n-1=2r+1$
variables.  This gives exactly one orbit of six nodes.  At an
involution-fixed point, prescribe zero value and derivative for the
even component and a nonzero odd derivative.  Elimination of one odd
variable leaves an invariant quadratic form with eigenspace dimensions
\[
                              (2,2r-1).
 \tag{A23.8}
\]
A nondegenerate such form gives exactly one orbit of three nodes.
In both cases the same bounded-jet independence at other points and
the preceding strict codimension inequalities exclude every other
singularity.  Varying the remaining constant term gives a transverse
smoothing regular at all the nodes; its general member lies in the
smooth-axis open and may also be required to lie in the genuine-pencil
open.

The equivariant etale Morse and even-quadric calculation in A20
applies in every odd number $2r+1$ of quadratic variables.  The
involution determinant in (A23.8) is $(-1)^{2r-1}=-1$; after
compactification it exchanges the two generator families of the
even-dimensional quadric, hence negates its primitive line.  The
three-node vanishing representation is therefore again
$\operatorname{Ind}_{C_2}^{S_3}\varepsilon=\varepsilon\oplus\mathrm{Std}$.
The free orbit gives the regular representation.  SGA~7 supplies
pairwise orthogonal node cycles with ordinary cup square
$2(-1)^r$, hence \emph{signed} square two for $q_B$.  A common quadratic
tame inertia acts by minus one on their span.  It gives reflections
on the trivial and sign multiplicities from the free orbit and on the
standard multiplicity from the three-node orbit.  Ambient classes and
prescribed centre classes are fixed by inertia, so these node cycles
lie in the residual $W$, by their nonzero norms and independence.

\paragraph{The prescribed positive regular span.}
Write $h_0=c_1(H)$ and
\[
 d=\int_{Z_1}h_0^r>0,\qquad
 A_0=(L_{h_0}^2)^{-1}[Z_1]_X,\qquad
 c_0=\int_XA_0^2h_0^2.
 \tag{A23.9}
\]
The inverse is represented by the absolute abelian Chow correspondence
of A15.  All six parallel fibres have the same ambient class.
Their primitive cycles are
$w_g=[Z_g]_B-t^{-2}\kappa^*A_0$.
Their normal bundle in $X$ is trivial, and the two defining divisors
give
$c(N_{Z_g/B})=(1+th_0|Z_g)^{-2}$.
Thus their signed Gram matrix is
\[
        (r+1)t^r d\,I_6-(-1)^r t^{-2}c_0J_6.
 \tag{A23.10}
\]
It is positive definite, for example when
$(r+1)t^{r+2}d>6|c_0|$.  Hence the $w_g$ are independent and form a
constant regular $G$ representation in every realization.  This also
checks the sign change when $r$ is odd.

\paragraph{Fourth moments in the changed dimension.}
Remove the fixed surfaces and the centres from $X$ and take the free
quotient $Y$.  It is a smooth geometrically connected $n$-fold with
connected $G$-torsor.  Four quotient points still require at most
twenty-four geometric points upstairs.  Equivariant evaluation and
descent therefore give the same four-wise independent Bernoulli
variables of parameter $v=Q^{-2}$ as in A21.

For each character $\chi$ define
$T_\chi=\sum_{y\in Y(\mathbf F_Q)}\chi(h_y)(I_y-Q^{-2})$.
The trace identity in A21, now in degree $2r$, is
\[
 T_\chi=\operatorname{Tr}(F\mid M_\chi^{\rm un})
                                  +O(Q^{r-1/2}).
 \tag{A23.11}
\]
Indeed the terms above degree $2r$ cancel by Gysin against the ambient
terms shifted by four, the ambient middle image cancels by $L_h^2$,
and every remaining term has weight at most $2r-1$.  The removed fixed
surfaces meet $B$ in curves, costing only $O(Q)$.  A centre quotient is
one $r$-fold with split torsor, so its subtraction is
$\dim(\chi)Q^r+O(Q^{r-1/2})$, exactly the regular $K$ contribution.
The character average still has factor $1/6$ and no extra dimension
factor.

The finite-character local system gives
$S_2=Q^n+O(Q^{n-1/2})$ and $S_4=O(Q^n)$.
The exact Bernoulli fourth moment remains
\[
                 3v^2(1-v)^2(S_2^2-S_4)+\mu_4S_4.
 \tag{A23.12}
\]
After division by $Q^{4r}$ it tends to three; the diagonal contribution
is $O(Q^{-2r})$.  The trace error in (A23.11) tends to zero after
normalization by $Q^r$.  The nonnegative fourth powers on the singular
parameter locus give the same upper bound on the smooth open.  Purity,
the three orthogonal contraction tensors, the displayed reflections
and Katz's rank-greater-than-eight theorem yield full orthogonal
monodromy in each multiplicity space.  Their ranks grow like a positive
multiple of $t^n$, as the next calculation also shows.

\paragraph{An exact representation-ring parity calculation.}
The equivariant Euler characters of the smooth axis at the three
conjugacy classes $1,\sigma,\rho$ are
\[
 \left((2r+1)\int_Xh^n,
              -2^{4r-4}\int_Fh^2,0\right),
 \tag{A23.13}
\]
where $F$ is any fixed-surface component.  The first entry follows
from $c(T_B)=(1+h)^{-2}$; the second is the Euler characteristic of
the fixed smooth curves; the third is zero because $\rho$ acts freely.
The primary tame fixed-point trace theorem used in A20 applies
unchanged.  All multiplicities of this Euler representation are even:
$\int_Xh^n=n!\chi(L)$, $n\geq6$, and the factor $2^{4r-4}$ gives
the required divisibility in the trivial and sign multiplicities.
Their leading $t^n$ coefficients are positive.

By weak Lefschetz and duality, removing the ambient cohomology changes
this Euler representation by twice the alternating lower cohomology
and by $H^{2r}(X)$.  Consequently the multiplicity parities on $V$
are precisely those on $H^{2r}(X)$.
In the rational representation ring modulo two, write $U=\mathrm{Std}$.
The relations $U^2=1+\varepsilon+U$ and $\varepsilon U=U$ give
$U^4=1+\varepsilon+U$ modulo two.  Since
$H^1(X)=4(r-1)\varepsilon+4U$ as a $G$ representation, its full exterior
algebra has generating series
\[
 \lambda_z H^1(X)
   =(1+\varepsilon z)^{4(r-1)}(1+Uz+\varepsilon z^2)^4
   \equiv(1+z^4)^{r-1}
             \bigl(1+(1+\varepsilon+U)z^4+z^8\bigr)\pmod2.
 \tag{A23.14}
\]
For odd $r$, the coefficient of $z^{2r}$ is zero.  For $r=2s$ it has
sign and standard coefficients $\binom{r-1}{s-1}$; its trivial
coefficient is
\[
 \binom{r-1}{s}+\binom{r-1}{s-1}+\binom{r-1}{s-2}
       \equiv\binom{r-1}{s-2}\pmod2,
 \tag{A23.15}
\]
because $\binom{2s}{s}$ is even for $s\geq1$.
This proves (A23.4): the three multiplicity parities on $V$ are
$(\alpha_r,\beta_r,\beta_r)$.
Removing the regular $K$ subtracts multiplicities $(1,1,2)$, leaving
$(1-\alpha_r,1-\beta_r,\beta_r)$.

\paragraph{Simultaneous Frobenius selection and the full algebraic sign.}
The rational multiplicity Frobenius polynomials are common across
coefficient primes by the finite-order twists of A19.
Each projection of the connected joint geometric monodromy group is
the appropriate special orthogonal group.  The even-rank no-root
selector of \cite[Proposition~15.65]{TomeIIB} and odd-rank simple-root selector of A16 have
nonempty inverse-image opens in this one connected group.  Their
intersection is nonempty.  The same constant-field finite-quotient
Chebotarev argument as in A21 therefore gives a Zariski-dense set
of closed parameters at which all three multiplicities are minimal
at once.  No independence of the three factors is asserted or needed.

The parity list gives (A23.5), remembering that the standard
multiplicity contributes twice to $W$.  The four actual relative
self-adjoint projectors
$e_1,e_\varepsilon,e_U(1+\sigma)/2,e_U(1-\sigma)/2$
each have residual potential Tate multiplicity at most one.
Their embedded polarized lifts have already been constructed, and
the positive $K$ splits into positive orthogonal pieces.
A19 proves the sign on each complete algebraic block, so on their
sum $A_B$.  The positive Gram matrix proves the six-dimensional
lower bound when centres are imposed.  This proves the theorem.
\end{proof}

\paragraph{Concrete dimensions and scope.}
For $r=2$ this recovers A21.  For every odd $r\geq3$, the six-centre
construction has residual multiplicity exactly two and full potential
Tate multiplicity eight.  For $r=2^j\geq4$, all binomial coefficients
in (A23.4) are odd: modulo two,
$(1+x)^{2^j-1}=1+x+\cdots+x^{2^j-1}$.
Thus the construction without centres has multiplicity four, while
the six-centre construction has residual multiplicity two and full
multiplicity eight.  All these entire algebraic axis forms are
positive, even though the unsplit residual block has more than one
potential Tate direction.

The arguments are valid for every $E$ in characteristic $p>3$.
Taking $E:y^2=x^3-x$ and $p\equiv3\pmod4$ gives the same supersingular
ambient examples as A20, after finite extensions.  No claim is made
that any residual direction contains an algebraic cycle, or that these
known centres or their primitive classes are nonliftable.

The inputs are those of A20 and A21: the absolute abelian
Chow Lefschetz inverse \cite[Theorem~5.2]{Kunnemann1993}; tame
fixed-point traces \cite[Theorem~3.2]{DeligneLusztig1976};
\cite[Exp.~XII, Th\'eor\`eme~3.3]{SGA7II} with the subsequent affine-quadric comparison,
and \cite[Exp.~XV, Th\'eor\`eme~3.4]{SGA7II}; \cite[Theorem~1.4.6 and
Lemmas~2.1.4--2.1.6]{KatzLAMMLF}; and the finite-character weight estimate
\cite[Th\'eor\`eme~3.3.1 and Corollaire~3.3.4]{DeligneWeilII}.
These theorems apply in the indicated arbitrary dimensions; no
additional equivariant monodromy theorem or mixed-characteristic
cycle-lifting converse is being imported.

This extends the same family of answers to Question~\ref{q:axis} to
genuine pencils of every higher even dimension.

\section{A totally real coefficient field can separate several Tate directions}\label{sec:b9}
\label{sec:c44-a24}

\begin{theorem}[A24: one residual direction over a totally real field]\label{res:A24}
Let $B\subset X/\mathbf F_q$ be a smooth intersection of two members of
one ample line bundle, with $\dim X=2r+2$, and set
\[
 V_\ell=\ker\kappa_*\subset H^{2r}(B,\mathbf Q_\ell(r)),\qquad
 q_B(x,y)=(-1)^r\int_Bxy.
 \tag{A24.1}
\]
Assume the polarized embedded complete intersection has a smooth
mixed-characteristic lift with a complex generic fibre as in A19.
Let $e$ be an actual relative rational algebraic correspondence whose
actions on the variable cohomologies are self-adjoint idempotents, and
put $U=eV$.  Suppose a totally real number field $F$ acts on $U$ through
actual relative rational algebraic correspondences, with identity $e$,
and every element of $F$ is self-adjoint for $q_B$.  The field and
projector identities are required on both fibres and in the coefficient
realizations; no assertion that they hold as equalities of Chow cycles
is necessary.

Assume the normalized Frobenius on $U$ has a common polynomial
$\Phi_F(T)\in F[T]$: on every component $U_v$ for a finite place
$v\mid\ell\ne p$, its characteristic polynomial is the image of
$\Phi_F$ in $F_v[T]$.  The $F_v$-ranks are the common $F$-rank of the
Betti space.  All special correspondences are defined after an allowed
finite extension of the finite ground field.

Let $K$ be a known positive rational algebraic subspace of the initial
realization of $U$, stable under $F$; $K=0$ is allowed.  Use the common
cycle representatives constructed below to realize it everywhere.
Suppose the residual polynomial on $K^\perp\cap U$ has at most one
root of unity, counted with algebraic multiplicity, over any, equivalently
every, embedding of $F$ into an algebraic closure.  Then $q_B$ is
positive definite on the complete rational algebraic subspace of $U$.
If $d=[F:\mathbf Q]$ and $\tau_F$ is that residual multiplicity, then
\[
 \dim_{\mathbf Q}K\ \leq\
 \dim_{\mathbf Q}\operatorname{Alg}(U)
       \ \leq\ \dim_{\mathbf Q}K+d\tau_F.
 \tag{A24.2}
\]
When the residual algebraic part is nonzero it is an $F$-line and its
$F$-valued form is totally positive.  The cycles on that line need not
lift.  No Tate conjecture, standard conjecture $D(B)$, Frobenius
semisimplicity or CM action is used.

The same assertion applies to several orthogonal relative blocks with
possibly different totally real fields.  If they sum to $V$, positivity
on their complete algebraic subspaces proves positivity on all of $A_B$.
\end{theorem}

\begin{proof}
We keep the field $F$ distinct from the normalized Frobenius operator
$\mathsf F$.  After a finite extension all chosen cycles and
correspondences are defined, so $\mathsf F$ commutes with $F$.

\paragraph{The actual $F$-valued form and its cycle values.}
Choose a rational basis $f_1,\ldots,f_d$ of $F$ and its trace-dual basis
$f_1^\vee,\ldots,f_d^\vee$.  On the Betti space define
\[
             b(x,y)=\sum_{j=1}^d q_B(f_jx,y)f_j^\vee.
 \tag{A24.3}
\]
Then $\operatorname{Tr}_{F/\mathbf Q}(a b(x,y))=q_B(ax,y)$ for
every $a\in F$.  Nondegeneracy of the trace pairing, commutativity of
$F$, and self-adjointness imply that $b$ is symmetric and $F$-bilinear,
and that $q_B=\operatorname{Tr}_{F/\mathbf Q}b$.
It is nondegenerate because $q_B$ is nondegenerate on $U$.
The same construction over $F\otimes\mathbf Q_\ell$ gives its local
forms $b_v$; their trace is the corresponding rational pairing.

For actual rational cycles in the block, (A24.3) lies in $F$ itself:
each coefficient is a rational intersection number of actual cycles.
These elements of $F$ have exactly the same images in every $F_v$.
This gives more information than the rational trace of a norm; no
realization independence of arbitrary vanishing classes is assumed.

To put all representatives in the block, first use the common absolute
special-fibre projector
\[
       P=1-\kappa^*(L_h^2)^{-1}\kappa_*
 \tag{A24.4}
\]
from A15 and then apply $e$.  These are actual rational algebraic
correspondences.  The field operations in (A24.3), and below, mean
applications of chosen rational correspondences realizing the
specified elements of $F$, with $P$ and $e$ inserted if necessary.
Their cohomological identities hold everywhere by hypothesis.  Chow
idempotence is not required.

Choose an $F$-basis $C_1,\ldots,C_s$ of the known space $K$, represented
by these actual projected cycles, and put
\[
                         G=(b(C_i,C_j))\in M_s(F).
 \tag{A24.5}
\]
It is nonsingular.  Positivity of the rational form on $K$ makes every
real conjugate of $G$ positive definite, so $\det G$ is totally positive.
The same matrix in every $F_v$ makes the actual cycles $F_v$-independent
and gives common nondegenerate subspaces $K_v$ of rank $s$.
After defining the finitely many $f_jC_i$ over a finite field, their
normalized Frobenius is the identity.  The common residual polynomial
is therefore $\Phi_F(T)/(T-1)^s$.

For any additional algebraic cycle in $U$, subtract its $b$-orthogonal
projection onto $K$, using $G^{-1}$ and the elements of $F$ in (A24.3).
This operation is a finite rational combination of actual cycle
correspondences.  It gives one actual rational cycle whose class lies
in $K_v^\perp\cap U_v$ in every realization, and represents the intended
residual class initially.  This is the field-valued version of the
common-representative repair in A19.

\paragraph{A totally positive Betti determinant at every embedding.}
For a real embedding $\sigma:F\hookrightarrow\mathbf R$, let
$U_\sigma=U_{\mathrm B}\otimes_{F,\sigma}\mathbf R$.
The relative algebraic correspondences preserve Hodge types.  The
space $U_\sigma$ is therefore a real Hodge substructure of primitive
middle cohomology.  Self-adjointness makes the distinct real-embedding
summands orthogonal, and the restriction of $q_B$ is $\sigma b$.
The Hodge--Riemann relations are positive on type $(r,r)$; all negative
real directions come in conjugate off-diagonal pairs.  Thus the
negative index of $\sigma b$ is even for \emph{each} $\sigma$, not
only for their rational trace form.
In any $F$-basis of the Betti space this proves that
\[
                            D=\det_F b_{\mathrm B}\in F^*
              \quad\hbox{is totally positive}.
 \tag{A24.6}
\]
This is an ordinary $F$-determinant; it is not the determinant of the
rational trace form, and no discriminant-of-$F$ factor is omitted.
For a zero-dimensional block the conclusion is empty.

Smooth proper base change and Betti--etale comparison respect these
same relative correspondences.  They are consequently $F_v$-linear
and preserve $b_v$, which is characterized by its trace identities.
It follows that $D$ gives the determinant squareclass of $b_v$ for
every finite $v\nmid p$.  The known special cycle space $K$ does not
need to extend to the Betti fibre for this assertion.

\paragraph{One potential Tate line over $F$, with common cycle values.}
The root-of-unity condition is unchanged under any embedding of the
coefficient field: an extension of that embedding to the algebraic
closure permutes roots and preserves roots of unity and their
multiplicities.  If the multiplicity is one, its root is $1$ or $-1$.
Indeed the polynomial at a real embedding has real coefficients,
so any nonreal root of unity would have a second conjugate.  The
corresponding equality at $1$ or $-1$ is then an equality in $F$,
and its simple multiplicity is common to every place.

If $\tau_F=0$, every algebraic residual class is zero: its normalized
Frobenius orbit is finite.  Suppose instead $\tau_F=1$ and set
$S=\mathsf F^2$ on each residual local space.  Its eigenline $T_v$ at
one is simple and nondegenerate.  For completeness, an isometry pairs
only reciprocal generalized eigenspaces.  If the simple line at one
were degenerate, it would be orthogonal to the whole space.  Every
finite-orbit vector lies on this line, without any semisimplicity
assumption on the remaining generalized eigenspaces.

Let $z$ be an actual residual cycle nonzero at the initial coefficient
prime.  It is nonzero in at least one $F_v$ component, and the
nondegenerate line there gives
\[
                              a=b(z,z)\in F^*.
 \tag{A24.7}
\]
Because this is one nonzero element of $F$, its image is nonzero at
\emph{every} finite place.  Therefore the same actual cycle is nonzero
and spans $T_v$ at every $v\nmid p$.  This is the needed repair of the
cross-place nonvanishing issue; it is stronger than just knowing that
the rational self-intersection has a given sign or trace.

\paragraph{The non-Tate determinant and the missing finite places.}
Let $N_v=T_v^\perp$ inside the residual space.  On $N_v$ the isometry
$S$ has no eigenvalue $1$ or $-1$.  Its common $F$-polynomial is denoted
$\psi(T)$.  It is obtained from the common residual polynomial by
squaring eigenvalues and removing the simple factor $T-1$.
The dimension of $N_v$ is even, and $\det S=1$ there, because all
eigenvalues occur in reciprocal pairs.

The operator $A=S-S^{-1}$ is invertible and skew-adjoint for $b_v$.
The form $b_v(Ax,y)$ is therefore nondegenerate alternating.  Its
determinant is a square.  Consequently
\[
 \det b_v|N_v\equiv \det A
       =\delta:=\psi(1)\psi(-1)
                              \pmod{(F_v^*)^2}.
 \tag{A24.8}
\]
The equality for $\det A$ uses the even dimension and $\det S=1$;
it includes the empty complement, with $\delta=1$.
The common rational Frobenius polynomial on the underlying block is
the field norm of $\Phi_F$.  Purity therefore puts every root of every
real conjugate of $\psi$ on the unit circle.  None is $1$ or $-1$,
so conjugate reciprocal pairs show that $\delta$ is totally positive.

The orthogonal decomposition into $K_v$, $T_v$ and $N_v$ gives
\[
              \frac{a\det(G)\delta}{D}\in(F_v^*)^2
                             \qquad(v\nmid p).
 \tag{A24.9}
\]
The map
\[
 F^*/(F^*)^2\longrightarrow
             \prod_{v\notin\mathcal S}F_v^*/(F_v^*)^2
 \tag{A24.10}
\]
is injective for any finite set $\mathcal S$ of finite places.  Here
is the exact proof needed.  If $c$ is a nonsquare in $F$, the quadratic
extension $F(\sqrt c)/F$ is nontrivial.  Number-field Chebotarev gives
infinitely many unramified primes with nontrivial Frobenius, and one
can choose such a prime outside $\mathcal S$.  At that prime the
extension is a quadratic field extension, so $c$ is not a local square.
Apply this with $\mathcal S=\{v:v\mid p\}$ to (A24.9).

The ratio in (A24.9) is thus a square in $F^*$.  All its other factors
are totally positive by (A24.5), (A24.6) and (A24.8).  Hence $a$ is
totally positive.  The form on the rational space $Fz$ is
\[
                          q_B(fz,fz)
                            =\operatorname{Tr}_{F/\mathbf Q}(a f^2),
 \tag{A24.11}
\]
which is positive definite.

Finally, if $y$ is any other actual residual cycle, then
$b(y,z)/a\in F$.  At every place both $y$ and $z$ lie on the same
line and $z$ is nonzero, so
$y=(b(y,z)/a)z$ cohomologically in the initial realization and in all
the other realizations.  Thus the complete residual algebraic space
has $F$-dimension at most one.  Adding the known positive space $K$
proves positivity and (A24.2).  Orthogonality proves the stated
multiple-block version.
\end{proof}

\begin{corollary}[A24a: the polynomial hypothesis from a finite symmetry algebra]\label{res:A24a}
Suppose the relative action and embedded equivariant lift come from
a finite constant group $G$ as in A19b.  Let $e\in\mathbf Q[G]$
be self-adjoint, and suppose the corner $e\mathbf Q[G]e$ contains a
totally real field $F$, with unit $e$, fixed pointwise by the adjoint
involution $g\mapsto g^{-1}$.  Then the common $F$-valued Frobenius
polynomial required in A24 exists.  In particular that theorem
applies once its known-positive-space and residual multiplicity tests
are satisfied.
\end{corollary}

\begin{proof}
The relative Betti $F$-module is finite-dimensional and free, and
comparison gives its common rank in every $F_v$ realization.
For $f_j$ in a rational basis of $F$, the element $f_j=e f_j e$ is a
rational linear combination of group elements.  The finite-field
twists in A19b give rational, coefficient-independent numbers
\[
             t_{j,n}=\operatorname{Tr}_{\mathbf Q_\ell}
                       (f_j\mathsf F^n\mid U_\ell)
                         \qquad(n\geq1).
 \tag{A24.12}
\]
In detail the trace on $U$ equals the trace of the same group-algebra
element times Frobenius on $V$; each group-element trace is obtained
degreewise from its smooth projective twist, and the ambient traces
are subtracted.  Centrality of $e$ or of $f_j$ in the whole group
algebra is unnecessary.

Trace transitivity for a free $F\otimes\mathbf Q_\ell$-module gives
\[
      t_n:=\sum_jt_{j,n}f_j^\vee\in F,
       \qquad t_n\mapsto\operatorname{Tr}_{F_v}
                              (\mathsf F^n\mid U_v)
                                  \quad\hbox{for every }v\mid\ell.
 \tag{A24.13}
\]
Indeed pairing both sides with every $f_j$ under the field trace
recovers (A24.12), and the trace pairing is nondegenerate.
Newton identities in characteristic zero now reconstruct one
polynomial $\Phi_F\in F[T]$ with the required images.  This is an
actual reconstruction of the $F$-coefficients, rather than an
inference from rationality of the norm polynomial alone.
\end{proof}

\paragraph{The dihedral algebra giving a nonsplit rational example of the criterion.}
For $G=D_5=\langle\rho,\sigma:\rho^5=\sigma^2=1,
\sigma\rho\sigma=\rho^{-1}\rangle$, put
\[
 e_1=\frac1{10}\sum_g g,\qquad
 e_\varepsilon=\frac1{10}\sum_g\varepsilon(g)g,\qquad
 e_0=1-e_1-e_\varepsilon,\qquad
 e_\pm=\frac12e_0(1\pm\sigma).
 \tag{A24.14}
\]
These are the four self-adjoint orthogonal rational projectors.
The nontrivial rational simple component is
\[
              e_0\mathbf Q[D_5]\simeq M_2(F),
                         \qquad F=\mathbf Q(\sqrt5).
 \tag{A24.15}
\]
One direct verification uses $\alpha^2+\alpha-1=0$ and the matrices
\[
       \rho\longmapsto
          \begin{pmatrix}0&-1\\1&\alpha\end{pmatrix},\qquad
       \sigma\longmapsto
          \begin{pmatrix}0&1\\1&0\end{pmatrix}.
 \tag{A24.16}
\]
They satisfy the dihedral relations.  The two real embeddings of $F$
give the two distinct absolutely irreducible two-dimensional
representations; together with $1,\varepsilon$ their squared degrees
sum to ten.  These explicit split representations verify (A24.15).
The central element $\rho+\rho^{-1}$ acts as $\alpha$ and is
self-adjoint.  Thus
$e_\pm\mathbf Q[D_5]e_\pm\simeq F$ is fixed pointwise by the adjoint
involution.

If a geometric axis supplies this actual relative symmetry algebra,
each of the two $e_\pm$ blocks can have residual $F$-rank one, hence
residual rational potential Tate dimension two.  A24 still proves
its complete algebraic sign.  The available rational group-algebra
projectors cannot split either corner further, since a field has no
nontrivial idempotents.  Consequently this case is not obtained by
applying the rational multiplicity-one test A19 to the supplied
group-algebra projectors.  No nonexistence of other geometric
projectors is asserted, and no smooth-pencil or closed-point example
is inferred from this algebra calculation alone.

\paragraph{Sources.}
The geometric comparison and the common-cycle inverse are those of
A15 and A19.  The number-field squareclass argument uses only the
quadratic case of Chebotarev's theorem \cite[V, Theorem~3.23 and
Corollary~3.24]{MilneCFT}; see also \cite[Theorem~8.31]{MilneANT}.
The deletion of finitely many places is proved in (A24.10); the
statement of Ancona and Marmora over $\mathbf Q$ is not used over
number fields.  The trace-dual reconstruction, the determinant sign at
every embedding and the dihedral algebra calculation are proved above.

This gives a further sufficient test for the axis form of
Question~\ref{q:axis}.  It requires an extending self-adjoint field of
correspondences and a common field-valued polynomial; it does not turn
a special Frobenius eigenspace into a relative factor.

\section{A dihedral family with five residual potential Tate directions}\label{sec:b10}
\label{sec:c44-a25}

\begin{theorem}[A25: an actual totally real coefficient-field application]\label{res:A25}
Let $k$ be a finite field of odd characteristic $p\ne5$, and let
$E/k$ be an elliptic curve. After finite extensions there are genuine
Lefschetz pencils on $X\simeq E^6$, with smooth axes $B$ of dimension
four, for which the following hold on a Zariski-dense set of closed
parameters. Write $V=\ker\kappa_*$ with twist $(2)$ and its ordinary
intersection pairing.

One can arrange either no prescribed cycle space $K$, or a positive
constant rational algebraic space $K$ of dimension ten. In both cases
the root-of-unity multiplicity of normalized Frobenius on
$W=V\cap K^\perp$ is exactly five. The entire rational algebraic axis
space $A_B$ is nevertheless positive definite. With centres,
\[
                 \dim_{\mathbf Q}A_B\geq10,\qquad \tau(V)=15.
                 \tag{A25.1}
\]
The construction carries an actual extending action of the dihedral
group of order ten. Its two nontrivial minimal rational matrix blocks
have coefficient field $F=\mathbf Q(\sqrt5)$ and residual potential
Tate dimension one over $F$, hence two over $\mathbf Q$.
A24 proves their signs. The result is unconditional; it does not
assert algebraicity or liftability of any of the five residual
potential directions.
\end{theorem}

\begin{proof}
We give the geometry and all changes to the affine-$S_3$
construction A20--A21. No monodromy or smooth-pencil assertion is
inferred merely from the group algebra.

\paragraph{An integral affine dihedral action.}
Index five coordinates by $\mathbf Z/5\mathbf Z$ and set
\[
 A=\ker\left(\Sigma:E^5\longrightarrow E\right),\qquad
 X=E^2\times A.
 \tag{A25.2}
\]
The map $(z_1,z_2,z_3,z_4)\mapsto
(-\sum_{i=1}^4z_i,z_1,z_2,z_3,z_4)$ identifies $A$ with $E^4$.
Let $R$ cyclically permute the five coordinates and let $S$ send the
coordinate with index $j$ to the coordinate with index $-j$.
Choose $0\ne T\in E[5](k)$ after a finite extension and define
\[
 \rho(a,b;z)=(a+T,b;Rz),\qquad
 \sigma(a,b;z)=(-a,-b;Sz).
 \tag{A25.3}
\]
These satisfy $\rho^5=\sigma^2=1$ and
$\sigma\rho\sigma=\rho^{-1}$. Every nonidentity rotation is free,
because its translation on the first factor is nonzero.
The fixed locus of $S$ in $A$ is exactly
\[
                  (-2u-2v,u,v,v,u),\qquad (u,v)\in E^2.
 \tag{A25.4}
\]
It is connected even in characteristic three. Thus $X^\sigma$ is a
union of sixteen abelian surfaces, with tangent eigenspaces of
dimensions two and four. The five reflection fixed loci are pairwise
disjoint: a common fixed point would be fixed by a nonidentity
rotation. These observations use only $p\ne2,5$.

Use the displayed coordinates $X\simeq E^6$ to define the particular
product bundle $M=\boxtimes_{j=1}^6\mathcal O_E(3[0])$, and put
\[
 H=\left(\bigotimes_{g\in D_5}g^*M\right)^{\otimes2},\qquad L=H^t.
 \tag{A25.5}
\]
It is very ample with its natural group linearization. Its fibre
character on every reflection fixed surface is trivial, because the
norm has been squared. We use this specified extending polarization,
not an arbitrary divisor on a supersingular product.

After another finite extension choose a root
$\alpha^2+\alpha-1=0$ in the residue field. The two-dimensional
representation $U$ with matrices
\[
 R_U=\begin{pmatrix}0&-1\\1&\alpha\end{pmatrix},\qquad
 S_U=\begin{pmatrix}0&1\\1&0\end{pmatrix}
 \tag{A25.6}
\]
is absolutely irreducible and faithful on its projective line.
Its rotations have eigenvalue ratio of order five, and its
reflections have two distinct eigenvalues. The representation
extends over an unramified mixed-characteristic ring containing the
lifted root $\alpha$, since the discriminant five is a unit.

For the ten-centre version choose $c\in A$ with free $D_5$ orbit and
put
\[
                     Z_g=E^2\times\{gc\}\qquad(g\in D_5).
 \tag{A25.7}
\]
The free locus is nonempty; each nonidentity fixed locus in $A$ is
proper. These ten surfaces are disjoint and avoid all fixed loci in
$X$. Their union is denoted $Z$; in the other version let $Z$ be empty.
The section parameter space is
\[
                 \mathcal E_t=\operatorname{Hom}_{D_5}
                                  (U,H^0(X,I_ZL)).
 \tag{A25.8}
\]
Its common zero locus is the axis and its original two-dimensional
section space defines the pencil.

\paragraph{Smooth axes and genuine original pencils.}
The compatible-jet proof of A20 applies with ten-point free orbits
and five-point reflection orbits. Here is why no new restriction on
jets is introduced. The order ten is invertible, so averaging projects
the usual evaluation maps onto their equivariant parts. For large
$t$, products of separating hyperplanes give simultaneous prescribed
jets at any bounded number of distinct points; the bound is uniform
as the points vary. Vanishing along the fixed union $Z$ is handled by
first globally generating its ideal and by relative Serre vanishing
for its conormal jets. On a free orbit the two section components
therefore have arbitrary prescribed jets at one representative. At a
reflection fixed point they have exactly the even and odd jets for
the tangent decomposition $(2,4)$, as the fibre of $L$ is trivial.

At a free point, failure of axis smoothness has two zero values and
a rank-at-most-one $2$-by-$6$ derivative matrix. Its codimension is
seven, greater than six. At a fixed surface, the even component must
vanish; its zero derivative has codimension three in all, and zero
odd derivative has codimension five in all. Both exceed the dimension
two of the fixed locus. Along a centre, rank failure of the two rows
in its four-dimensional normal space has codimension three, again
greater than two. Thus a nonempty parameter open has smooth axes,
and every pencil member is smooth along the centres and along the
smooth base of the pencil.

There are exactly twelve exceptional parameters on the projective
pencil line: the two common eigenlines of the rotations and the ten
eigenlines of the five reflections. A nontrivial stabilizer is cyclic
of order five or two. Distinct reflection eigenline sets cannot meet,
since the product of two reflections is a rotation and a reflection
interchanges the two rotation eigenlines. All twelve members can be
required to be smooth. At a free point a fixed member has critical
jet codimension seven. At a reflection fixed surface an eigenmember
has critical codimension three if even and four if odd. Both exceed
two. A member not an eigenmember of that reflection has all six
first derivatives available and critical codimension seven there.
This also treats fixed loci of other reflections at an exceptional
parameter.

For the other parameters, a degenerate critical point imposes eight
conditions on the seven-dimensional point--parameter incidence.
Two critical points in distinct free orbits impose fourteen conditions
on dimension thirteen. For two distinct points in the same free
orbit, the parameter and its translate are distinct; the two section
components then have zero first jet at one representative, imposing
fourteen conditions on dimension seven. A fixed-point critical pair
has codimension seven on a three-dimensional incidence. The compatible
jet maps above justify these counts simultaneously with the imposed
centres. Thus a general parameter has only nondegenerate critical
points, no two in the same member. The smooth base excludes critical
points there. The nondegenerate Hessian and nonzero parameter derivative
make the critical scheme reduced; properness makes it finite.

It is nonempty. On $X\times\mathbf P^1$ the first-jet bundle tensored
by $\mathcal O(1)$ has top Chern number
\[
                   \int_{X\times\mathbf P^1}(h+\eta)^7
                             =7\int_Xh^6>0,
 \tag{A25.9}
\]
where $h=c_1(L)$. The section given by the pencil has its zero scheme
exactly at these critical pairs. This proves the claimed genuine
Lefschetz-pencil open, denoted $\Omega$.

The exact action, polarization and section pair lift. Lift $E$ and
its prime-to-$p$ torsion point, the coordinate maps defining $A$, the
specified product bundle and the norm-square. Lift $c$ by smoothness;
the centres remain disjoint. Relative Serre vanishing lifts the given
section pair, and averaging by $1/10$ makes it equivariant for the
lift of (A25.6). The nonsmooth locus is closed in the proper family;
its empty special fibre makes the generic axis smooth. These are
actual extending correspondences and embedded lifts of the kind
required in A24.

\paragraph{Positive regular centres and exact character ranks.}
Write $h_0=c_1(H)$, $d=\int_{Z_1}h_0^2$, and
$A_0=(L_{h_0}^2)^{-1}[Z_1]_X$, using the absolute abelian Chow
inverse from A15. Put $c_0=\int_X A_0^2h_0^2$.
All centre classes have the same ambient class. Their projected
classes $w_g=[Z_g]_B-t^{-2}\kappa^*A_0$ have Gram matrix
\[
                         3t^2d I_{10}-t^{-2}c_0 J_{10}.
 \tag{A25.10}
\]
Indeed the normal bundle of a centre in $X$ is trivial, whereas its
normal bundle in $B$ has total Chern class $(1+th_0)^{-2}$; disjoint
centres have zero mutual intersections before projection. The matrix
is positive definite whenever $3t^4d>10|c_0|$. Thus their span $K$ is
a constant regular rational representation of dimension ten in every
realization. The same construction supplies its actual cycle basis.

Let $d_6=\int_Xh^6$ and $d_2=\int_{F_0}h^2$, where $F_0$ is any
reflection fixed surface. In the four
conjugacy classes $(1,\sigma,\rho^{\pm1},\rho^{\pm2})$ the equivariant
Euler characteristic of $B$ is
\[
                         (5d_6,-16d_2,0,0).
 \tag{A25.11}
\]
The first entry follows from $c(T_B)=(1+h)^{-2}$. The fixed locus of
a reflection on $B$ is a smooth divisor in each of its sixteen fixed
abelian surfaces, hence has Euler characteristic $-16d_2$. Rotations
have no fixed points. The tame fixed-point trace theorem used in
A20 gives precisely these alternating cohomology traces.

On $H^1(X)$ the exterior-character generating polynomials are
\[
 \begin{gathered}
 (1+z)^{12},\qquad (1+z)^4(1-z)^8,\\
 (1+z)^2(1+z^5)^2,\qquad (1+z)^2(1+z^5)^2.
 \end{gathered}
 \tag{A25.12}
\]
For a rotation the augmentation representation contributes
$(1+z^5)/(1+z)$, twice in cohomology, while the sign factors contribute
$(1+z)^4$. It follows that $H^4(X)$ has character
$(495,-17,0,0)$ and absolute multiplicities $(41,58,99,99)$.
The alternating sum of degrees zero through three has character
$(-165,-5,0,0)$ and multiplicities $(-19,-14,-33,-33)$.
Weak Lefschetz, duality and the ambient middle image therefore give
\[
 \begin{aligned}
 m_1&=d_6/2-8d_2-3,\\
 m_\varepsilon&=d_6/2+8d_2-30,\\
 m_{U_1}=m_{U_2}&=d_6-33.
 \end{aligned}
 \tag{A25.13}
\]
Here $U_1,U_2$ are the two real conjugate two-dimensional irreducibles.
For example their characters at the rotation classes are respectively
$(\alpha,-1-\alpha)$ and $(-1-\alpha,\alpha)$; their reflection
characters are zero. The displayed multiplicities follow directly
by character inner products, using class sizes $1,5,2,2$.
Since $d_6=720\chi(L)$, their parities are $(1,0,1,1)$, and all ranks
exceed eight for sufficiently large $t$. Removing the regular $K$
subtracts $(1,1,2,2)$, so the residual parities are $(0,1,1,1)$.
The standard rational isotype is a module over $M_2(\mathbf Q(\sqrt5))$,
with the two conjugate multiplicity spaces coming from one module over
that coefficient field.

\paragraph{Full orthogonal monodromy from real character moments.}
Remove all fixed surfaces and all centres from $X$ and take the free
quotient $Y$. It is a smooth geometrically connected sixfold with a
connected $D_5$-torsor. For a rational point $y$ over $\mathbf F_Q$,
write $g_y$ for the conjugacy class of its torsor Frobenius. A section
in (A25.8) descends to a section of a rank-two bundle on $Y$.
Simultaneous evaluation at four quotient points uses at most forty
geometric points upstairs. The uniform jet argument therefore gives
four-wise independent zero indicators $I_y$ with probability $v=Q^{-2}$,
including nonsplit torsor fibres.

For each of the four real irreducible characters $\chi$, put
\[
              T_\chi=\sum_{y\in Y(\mathbf F_Q)}
                                  \chi(g_y)(I_y-Q^{-2}).
 \tag{A25.14}
\]
Choose either real embedding when $\chi$ is field-valued. The elementary
orbit identity underlying the character trace is
\[
 \frac1{10}\sum_{g\in D_5}\chi(g^{-1})\#\operatorname{Fix}(gF;T)
                       =\sum_{y\in(T/D_5)(\mathbf F_Q)}\chi(g_y)
 \tag{A25.15}
\]
for a free finite set or variety $T$, interpreted pointwise. It follows
by counting the elements conjugating $g_y$ to $g^{-1}$ in its ten-point
orbit. This is a multiplicity trace: there is no extra factor $\dim\chi$.

Apply (A25.15) to $B$ minus its fixed and prescribed loci, and subtract
$Q^{-2}$ times the corresponding ambient trace. As in A21, Gysin
cancels degrees above four against ambient degrees shifted by four;
$L_h^2$ cancels the ambient middle image. All remaining terms have
weight at most three. Fixed surfaces cost only $O(Q)$, since their
intersection with $B$ is a curve. In the centre case the torsor on
$Z\to Z/D_5$ is split, with quotient one $E^2$; its subtraction is
$\dim(\chi)(1-Q^{-2})\#E^2(\mathbf F_Q)
=\dim(\chi)Q^2+O(Q^{3/2})$, precisely the constant regular $K$ term.
On the smooth parameter open this gives the uniform estimate
\[
                  T_\chi=\operatorname{Tr}(F\mid M_\chi^{\rm un})
                                     +O(Q^{3/2})
 \tag{A25.16}
\]
where $M_\chi$ is the residual multiplicity sheaf. On the complement
we retain the real point-count expression $T_\chi$ from (A25.14),
without asserting any lisse-sheaf trace interpretation there.

The finite-monodromy character sheaf and orthogonality give
\[
       S_2:=\sum_y\chi(g_y)^2=Q^6+O(Q^{11/2}),\qquad
       S_4:=\sum_y\chi(g_y)^4=O(Q^6).
 \tag{A25.17}
\]
The leading coefficient is one, because the invariant space of the
square of an irreducible real character has dimension one and
arithmetic Frobenius fixes that canonical invariant. This applies to
each real embedding of the standard character, not just to their sum.
Four-wise independence gives the exact fourth moment
\[
 \operatorname{Avg}_{\mathcal E_t(\mathbf F_Q)}T_\chi^4
       =3v^2(1-v)^2(S_2^2-S_4)
            +\bigl(v(1-v)^4+(1-v)v^4\bigr)S_4.
 \tag{A25.18}
\]
Dividing by $Q^8$ gives limit three. The weights and all point-count
expressions are real in either real embedding, so their fourth powers
are nonnegative even off $\Omega$. The same extension argument and
Katz moment lemmas used in A21 bound the smooth-open monodromy
fourth moment by three. The three independent orthogonal contraction
tensors give the reverse inequality. Thus the fourth moment is three
in each multiplicity sheaf. Self-duality gives a symmetric
nondegenerate form on each multiplicity space, since all four
irreducibles are of real orthogonal type. Purity supplies the
reductivity needed in Katz's criterion.

For completeness the required reflections also occur in this actual
family. At a free orbit prescribe a rank-one derivative and a
nondegenerate remaining quadratic form in five variables. This gives
exactly ten nodes. At a reflection fixed point set the even value and
its derivative to zero, keep the odd derivative nonzero, and impose
a nondegenerate invariant quadratic form after eliminating that odd
variable. Its tangent signs are $(2,3)$, so this gives exactly five
nodes. Independent compatible jets and the strict inequalities above
exclude all other singularities. Varying the constant even or remaining
component gives a regular transverse smoothing, with general member
in $\Omega$.

The same equivariant etale Morse calculation as in A20 applies
because only two must be inverted. The determinant of the reflection
on the five remaining variables is minus one; on the compactified
even quadric it interchanges the two generator families and acts by
minus one on the vanishing line. Consequently the ten-node orbit is
the regular representation, and the five-node orbit is
\[
                  \operatorname{Ind}_{C_2}^{D_5}(\mathrm{sgn})
                                   =\varepsilon\oplus U_1\oplus U_2.
 \tag{A25.19}
\]
The node cycles are orthogonal and each has square two. They are
independent and lie in $W$, because ambient and centre classes are
fixed by inertia. Tame inertia gives reflections on the trivial and
sign multiplicities from the free orbit, and on each standard
multiplicity from (A25.19). Katz's rank-greater-than-eight, fourth-moment
and reflection theorem therefore gives full orthogonal geometric
monodromy in every multiplicity factor.

\paragraph{Closed-point selection with the correct coefficient degree.}
The common field-valued polynomials and actual field action are those
of A24a and its explicit dihedral calculation. Choose an auxiliary
coefficient prime different from $p$ which splits
$\mathbf Q(\sqrt5)$. Let $D$ be the total rational rank of $W$ and use
\[
                          N=\operatorname{lcm}(1,2,\ldots,2D^2).
 \tag{A25.20}
\]
This bounds the orders of every possible root of unity in the rational
Frobenius polynomial. In particular it uses rational degree, not the
possibly smaller degree of an $F$-polynomial.

Let $\mathcal H$ be the joint geometric monodromy group in the four
absolute orthogonal multiplicity factors. Every projection is onto;
therefore every projection of its connected component is onto the
corresponding special orthogonal group. In each even-rank factor the
no-root selector of \cite[Proposition~15.65]{TomeIIB} is a nonempty open, and in each odd-rank
factor the simple-root selector of A16 is a nonempty open. Their
inverse images intersect in the connected irreducible group
$\mathcal H^0$. The same finite-quotient Chebotarev argument, after a
constant-field extension, selects a Zariski-dense set of closed
parameters with all multiplicities minimal simultaneously. No product
independence of the factors is assumed.

The parities in (A25.13) give total multiplicity
$1+2+2=5$ with no centres and $1+2+2=5$ after removing the regular
centre space, now with the one-dimensional contribution in the sign
factor. All ten centre directions are Frobenius-fixed, giving total
multiplicity fifteen in the latter case.

Finally apply the four actual self-adjoint projectors of (A24.14).
The trivial and sign blocks have at most one residual rational Tate
direction. Each of the two standard matrix blocks has at most one
residual direction over $\mathbf Q(\sqrt5)$, hence rational residual
dimension two. The known space $K$ is stable under the group algebra
and decomposes orthogonally with positive restrictions. The embedded
lifts, common field polynomials and self-adjoint field actions have
all been supplied. A24 proves positivity on the whole algebraic
subspace of every block, hence on all of $A_B$. The Gram matrix gives
the lower bound ten. This proves the theorem.
\end{proof}

\paragraph{Checks and sources.}
The program \texttt{verify\_d5\_data.py} (Section~\ref{sec:authorship}) checks the four
self-adjoint orthogonal rational projectors, the polynomial
$(\rho+\rho^{-1})^2+(\rho+\rho^{-1})-1$ on the standard block,
the exterior-character multiplicities, and enumerated field-valued
Bernoulli fourth moments by exact rational arithmetic. These are
arithmetic certificates, not substitutes for the geometric proof.

The geometric inputs are those of A20--A21:
\cite[Theorem~3.2]{DeligneLusztig1976} for tame fixed-point Euler traces;
\cite[Exp.~XII, 3.3, and Exp.~XV, 3.4]{SGA7II} for the affine-quadric
comparison, the pairing at ordinary double points and the local
monodromy; \cite[Theorem~1.4.6 and Lemmas~2.1.4--2.1.6]{KatzLAMMLF}
for orthogonal monodromy from moments and a reflection;
\cite[Th\'eor\`eme~3.3.1 and Corollaire~3.3.4]{DeligneWeilII} for the
character estimates. The quotient, lifting, common-polynomial and
number-field sign arguments are A19, A24 and A24a.

This family is available also in characteristic three, and in the
supersingular case whenever such an $E$ is chosen. It answers
Question~\ref{q:axis} for these closed families, which lie beyond the
multiplicity-one test for rational blocks. It does not prove the sign
for every axis and does not exclude other geometric projectors.

\section{Unbounded residual multiplicities across dimensions}\label{sec:b11}
\label{sec:c44-a26}

This generalizes the mechanism of A24--A25 in the dimension and in the
coefficient field. The following choice of dimensions allows both an unbounded totally
real field degree and an explicit nonzero known positive cycle space.

\begin{theorem}[A26: dihedral axes with unbounded residual potential rank]\label{res:A26}
Fix an odd characteristic $p$.  For every odd prime $\nu\geq5$ with
$\nu\ne p$, put
\[
 d=(\nu-1)/2,\quad r=\nu-2,\quad a=\nu-1,\quad n=2\nu-2,
 \qquad \epsilon_\nu=(-1)^d.
 \tag{A26.1}
\]
Over a finite extension of a finite field of characteristic $p$, there
are smooth axes $B$ of dimension $2r$ in $X\simeq E^n$, cut out by
two members of one ample line bundle, whose original pencils are
genuine Lefschetz pencils.  For each sufficiently large degree the
parameter family contains a Zariski-dense set of closed members with
positive definite entire rational algebraic axis space $A_B$.

One may arrange either of the following two versions.  Without a
prescribed centre space the total root-of-unity multiplicity of the
normalized variable Frobenius is exactly $\nu-\epsilon_\nu$.
With prescribed centres there is a constant positive algebraic
subspace $K\subset A_B$ of dimension $2\nu$, and
\[
 \tau(V\cap K^\perp)=\nu+\epsilon_\nu,\qquad
 \tau(V)=3\nu+\epsilon_\nu,\qquad
                  \dim_{\mathbf Q}A_B\geq2\nu.
 \tag{A26.2}
\]
The sign is for $q_B(x,y)=(-1)^r\int_Bxy$.
These are unconditional assertions.  The residual directions are
potential Tate directions; their algebraicity is not asserted.
The residual multiplicities are unbounded as the dimension grows,
even with the characteristic $p$ fixed.  No unbounded-rank assertion
in a fixed ambient dimension is being made.
\end{theorem}

\begin{proof}
We prove all changes from A25.

\paragraph{Integral geometry and the actual field of correspondences.}
Let $E$ be any elliptic curve over the finite field and set
\[
 A=\ker\left(\Sigma:E^\nu\longrightarrow E\right)\simeq E^{\nu-1},
 \qquad X=E_{\rm sign}^{a}\times A.
 \tag{A26.3}
\]
Index the augmentation coordinates by $\mathbf Z/\nu\mathbf Z$.
Let $R$ rotate these coordinates and $S$ send index $j$ to $-j$.
After a finite extension choose an order-$\nu$ point $T$ on $E$.
The generator $\rho$ translates the first sign coordinate by $T$
and acts by $R$ on $A$; the generator $\sigma$ negates every sign
coordinate and acts by $S$ on $A$.
They satisfy the dihedral relations, giving a group of order $2\nu$.
All nonidentity rotations act freely.  The reflection fixed locus
in $A$ is connected and isomorphic to $E^d$: its paired coordinates
are $u_1,\ldots,u_d$, and its remaining coordinate is
$-2\sum_j u_j$.  Hence each reflection fixes $2^{2a}$ disjoint
abelian $d$-folds, and distinct reflection fixed loci are disjoint.
The tangent signs there have dimensions
\[
                            (d,a+d)=(d,3d).
 \tag{A26.4}
\]

Using the explicit product coordinates on $X$, choose
$M=\boxtimes_{i=1}^n\mathcal O_E(3[0])$ and
$H=(\bigotimes_{g\in D_\nu}g^*M)^{\otimes2}$, with its natural
linearization.  It is very ample and its reflection stabilizer
characters are trivial.  Set $L=H^t$.

After a finite extension let the residue field contain a primitive
$\nu$th root $\zeta$, and set $\alpha=\zeta+\zeta^{-1}$.
Use the rank-two generator representation
\[
 \rho\longmapsto\begin{pmatrix}0&-1\\1&\alpha\end{pmatrix},\qquad
 \sigma\longmapsto\begin{pmatrix}0&1\\1&0\end{pmatrix}.
 \tag{A26.5}
\]
Its rotation eigenvalue ratio has order $\nu$, and reflections
interchange the distinct rotation eigenlines.  It is absolutely
irreducible and projectively faithful in every $p\ne2,\nu$.
The root of unity lifts over an unramified mixed-characteristic
extension because $\nu$ is invertible.  Thus the actual representation,
elliptic variety, affine action and specified norm-square polarization
all lift.

The characteristic-zero coefficient field is
\[
              F_\nu=\mathbf Q(\zeta_\nu+\zeta_\nu^{-1}),
                  \qquad [F_\nu:\mathbf Q]=d.
 \tag{A26.6}
\]
For clarity, irreducibility of $1+x+\cdots+x^{\nu-1}$ follows from
Eisenstein after replacing $x$ by $x+1$; adjoining the real sum has
index two in the cyclotomic field.  The matrices (A26.5) over $F_\nu$
give the $d$ distinct real two-dimensional irreducibles $U_j$ under
its real embeddings.  Together with $1,\varepsilon$, their squared
dimensions sum to $2\nu$, so they give the explicit split algebra
\[
               \mathbf Q[D_\nu]\simeq
                      \mathbf Q\oplus\mathbf Q\oplus M_2(F_\nu).
 \tag{A26.7}
\]
The sum $\rho+\rho^{-1}$ is central and self-adjoint and generates
the last centre.  If $e_0$ is its central isotypic idempotent, the
self-adjoint idempotents $e_\pm=e_0(1\pm\sigma)/2$ have corners
isomorphic to $F_\nu$, fixed pointwise by the adjoint involution.
These are the actual relative field blocks of A24, not merely
special Frobenius eigenspaces.

\paragraph{Optional centres, compatible jets and original pencils.}
There are $a=r+1$ sign factors.  Let $S_0=E^r$ be the first $r$ of
them and choose a point $c$ with free orbit in the complementary
$E\times A$.  The translation by $T$ is inside $S_0$, so this
complement carries the linear dihedral action and has a nonempty
free locus.  The $2\nu$ fibres
\[
                            Z_g=S_0\times\{gc\}
 \tag{A26.8}
\]
are disjoint, avoid every fixed locus, and form a regular orbit.
Define them all over a finite extension, and let $Z$ be their union,
or the empty set in the version without centres.
The parameter space is $\operatorname{Hom}_{D_\nu}
(U,H^0(X,I_ZL))$, where $U$ is (A26.5).

All compatible jets at a bounded number of orbits are available for
large $t$, by the global-generation, separating-hyperplane and
averaging argument of A25.  Here the orbit sizes are $2\nu$ and
$\nu$, and averaging divides by $2\nu$, a unit.  The conormal-jet
argument along the fixed smooth centres is unchanged.

At a free point a singular axis imposes codimension $n+1>n$.
On a fixed $d$-fold the bad even derivative imposes $1+d>d$
conditions including the even value; the bad odd derivative imposes
$1+3d>d$.  Along an $r$-fold centre the normal space in $X$ has rank
$r+2$, and a two-row rank failure has codimension $r+1>r$.
Thus a nonempty open has smooth axes and all pencil members smooth
along the centres and the smooth base.

The projective generator representation has $2+2\nu$ exceptional
parameters: two rotation eigenlines and the two eigenlines of each
reflection.  They are distinct by the same product-of-reflections
argument as in A25.  At a fixed locus the critical codimensions
for an even and an odd eigenmember are $d+1$ and $3d$, respectively;
both exceed $d$.  A member not an eigenmember has all $n$ derivatives
available.  At a free point a fixed member has critical codimension
$n+1$.  All exceptional members can therefore be made smooth.

For the other parameters, a degenerate critical point has codimension
$n+2$ on dimension $n+1$; two points in distinct free orbits have
codimension $2(n+1)$ on dimension $2n+1$; and two points in one free
orbit give the same codimension on dimension $n+1$, since their two
parameters are distinct.  A fixed-point critical pair has codimension
$n+1$ on dimension $d+1$.  These strict inequalities, and the smooth
base, leave a proper reduced finite critical scheme with no two
critical points in one member.  Its length is the positive number
\[
                            (n+1)\int_Xh^n.
 \tag{A26.9}
\]
This is the first-jet top Chern calculation of A23 in dimension
$n$.  The original pencil is therefore genuinely Lefschetz.

Lift $c$ by smoothness, so its orbit centres lift disjointly.  Relative
Serre vanishing and averaging lift each actual equivariant section
pair.  The proper nonsmooth locus has empty special fibre and is
empty.  Thus every selected smooth special axis has the actual
embedded polarized equivariant lift required in A24.

\paragraph{The known Gram matrix and the two reflection configurations.}
Put $h_0=c_1(H)$, $b_0=\int_{Z_1}h_0^r>0$,
$A_0=(L_{h_0}^2)^{-1}[Z_1]_X$, and
$c_0=\int_XA_0^2h_0^2$.  The inverse is the absolute abelian Chow
inverse of A15.  All centres are parallel fibres.  Their actual
primitive classes have signed Gram matrix
\[
            (r+1)t^r b_0 I_{2\nu}-(-1)^r t^{-2}c_0J_{2\nu}.
 \tag{A26.10}
\]
Indeed $N_{Z_g/X}$ is trivial and
$c(N_{Z_g/B})=(1+th_0|Z_g)^{-2}$.  The matrix is positive for
$(r+1)t^{r+2}b_0>2\nu|c_0|$.  Its span is a constant regular
rational representation $K$ of dimension $2\nu$.

Prescribing compatible two-jets gives a degeneration with exactly
one free orbit of $2\nu$ nodes, and another with exactly one
reflection-fixed orbit of $\nu$ nodes, all off the centres.  At the
latter, eliminate a nonzero odd derivative.  The remaining quadratic
variables have signs
\[
                              (d,3d-1).
 \tag{A26.11}
\]
Both invariant quadratic blocks can be nondegenerate in odd
characteristic.  The other-point jet inequalities exclude all other
singularities, and varying the remaining constant term yields a
regular transverse smoothing with general member in the required
open.

The determinant action on the local vanishing line, proved by the
equivariant quadric calculation in A20, is
$(-1)^{3d-1}=(-1)^{d+1}$.  Thus the $\nu$-node representation is
\[
 \operatorname{Ind}_{C_2}^{D_\nu}(\mathrm{sgn})
       =\varepsilon\oplus\bigoplus_{j=1}^{d}U_j\quad(d\text{ even}),
 \qquad
 \operatorname{Ind}_{C_2}^{D_\nu}(1)
       =1\oplus\bigoplus_{j=1}^{d}U_j\quad(d\text{ odd}).
 \tag{A26.12}
\]
The free orbit is the regular representation.  Each node has ordinary
square $2(-1)^r$, hence signed square two; different node cycles are
orthogonal.  They lie in $W=V\cap K^\perp$ because ambient and centre
classes are inertia-fixed.  The unique quadratic tame inertia gives
reflections on $1,\varepsilon$ from the free orbit and on every $U_j$
multiplicity from (A26.12).

\paragraph{The moments retain the full orthogonal groups.}
Remove the fixed loci and the centres and take the free quotient $Y$.
It is a smooth geometrically connected $n$-fold with connected
dihedral torsor.  Four quotient points lift to at most $8\nu$
geometric points, so rank-two section evaluation gives four-wise
independent Bernoulli indicators of parameter $Q^{-2}$.
For each of the $d+2$ real characters, the weighted centred sum
$T_\chi$ has, on the smooth parameter open,
\[
              T_\chi=\operatorname{Tr}(F\mid M_\chi^{\rm un})
                                      +O(Q^{r-1/2}).
 \tag{A26.13}
\]
The character average has factor $1/(2\nu)$ and no dimension factor.
Gysin and $L_h^2$ cancel the ambient contributions as in A23.
The removed fixed $d$-folds meet the axis in $(d-1)$-folds, costing
$O(Q^{d-1})$, which is smaller than the displayed error since
$d\leq r$.  The centre quotient is one $r$-fold with split torsor;
its leading subtraction $\dim(\chi)Q^r$ removes exactly the regular
$K$ contribution.

The square-character local system has one invariant fixed by
arithmetic Frobenius.  Consequently
$S_2=Q^n+O(Q^{n-1/2})$ and $S_4=O(Q^n)$.
The exact centred fourth moment is the formula of A23 with
$v=Q^{-2}$.  Dividing by $Q^{4r}$ gives limit three, with diagonal
error $O(Q^{-2r})$.  Every character value is real in each embedding
of $F_\nu$, so nonsmooth parameters still contribute nonnegative
fourth powers.  Purity, the orthogonal contraction tensors, the
reflections just exhibited, and Katz's criterion give full orthogonal
geometric monodromy in all $d+2$ absolute multiplicity factors once
their ranks exceed eight.  The following rank calculation proves
that growth.

\paragraph{Exact multiplicity parities.}
For a fixed-locus component $F_0$, the equivariant Euler traces are
\[
 E_1=(2r+1)\int_Xh^n,\qquad
 E_\sigma=(-1)^{d-1}2^{2a}\int_{F_0}h^d,\qquad
 E_{\rho^j}=0\quad(1\leq j<\nu).
 \tag{A26.14}
\]
The fixed components are parallel translates and have the same
intersection degree.  Tame fixed-point traces give the displayed
Euler values.  The scalar multiplicities are
$E_1/(2\nu)\pm E_\sigma/2$, and every $U_j$ multiplicity is
$E_1/\nu$.  All are even, because
$\int_Xh^n=n!\chi(L)$, $n\geq\nu+1$, and $a\geq2$.
They have positive leading coefficients of degree $n$ in $t$;
the fixed-locus contribution has lower degree $d$.

Twice the lower ambient cohomology makes no parity change.  Thus
the multiplicity parities of $V$ are those of $H^{2r}(X)$.
Let $D$ be the latter's dimension and $c$ its trace at any nonidentity
rotation.  The exterior-character polynomials are
\[
 (1+z)^{4\nu-4},\qquad
 (1+z)^{\nu-1}(1-z)^{3\nu-3},\qquad
 (1+z)^{2\nu-4}(1+z^\nu)^2,
 \tag{A26.15}
\]
at identity, reflection and rotation, respectively.  The last formula
is the same for every nonidentity rotation because $\nu$ is prime.
In degree $2r=2\nu-4$ it gives
\[
       D\equiv0\pmod2,\qquad
       c=1+2\binom{2\nu-4}{\nu-4}\equiv1\pmod2.
 \tag{A26.16}
\]
For the first parity, reduce
$(1+z)^{4\nu-4}$ to $(1+z^4)^{\nu-1}$ modulo two; the required
degree is two modulo four.
Since $\sum_{j=1}^{\nu-1}\chi_{U_i}(\rho^j)=-2$ and reflection
characters vanish, each standard multiplicity is
\[
                              m_U=(D-c)/\nu,
 \tag{A26.17}
\]
and is odd.

The negative eigenspace of a reflection on $H^{2r}(X)$ has even
dimension.  Its binomial expression sums terms with an odd number
of factors from the $3\nu-3$ negative eigenvectors and an odd number
from the $\nu-1$ positive eigenvectors.  Both ambient numbers are
even, so both odd-index binomial coefficients are even; each product
is divisible by four.  On restriction to a reflection, every $U_i$
contributes one negative dimension.  Hence the sign multiplicity
has parity $d$, and the trivial multiplicity has the same parity
because $D$ is even.  If $b=d\bmod2$, the full parity list is
\[
                 (b,b,\underbrace{1,\ldots,1}_{d}).
 \tag{A26.18}
\]
Removing regular $K$ subtracts $(1,1,2,\ldots,2)$, giving
$(1-b,1-b,1,\ldots,1)$.

\paragraph{Selection and the complete sign.}
Choose an auxiliary coefficient prime splitting $F_\nu$ and different
from $p$.  The $d+2$ absolute factors are then available over that
coefficient field.  Their common rational or $F_\nu$-valued
Frobenius polynomials follow from A24a.
Use a root-order exponent bounded by the \emph{total rational rank}
of $W$, as in A25, so no coefficient-field degree is lost.
The separate projections of the connected joint geometric group
onto the special orthogonal factors are surjective.  Their finitely
many nonempty minimum-Tate selector opens therefore intersect in
that one connected group.  The constant-field finite-quotient
Chebotarev argument gives dense closed parameters attaining every
minimum simultaneously, without assuming product independence.

From (A26.18), their total residual multiplicities are
$2b+2d=\nu-\epsilon_\nu$ without centres and
$2(1-b)+2d=\nu+\epsilon_\nu$ with centres.
The $2\nu$ known directions are Frobenius-fixed, giving (A26.2).
The two scalar projectors have at most one residual rational Tate
direction each.  The two self-adjoint field corners $e_+,e_-$ each
have at most one residual direction over $F_\nu$.  Their actual
extending actions, lifts, common polynomials and positive known
subspaces satisfy A24.  That theorem proves positivity on every
complete algebraic block, and therefore on $A_B$.
The Gram matrix proves its stated nonzero dimension bound.

There are infinitely many primes $\nu\ne2,p$, so the residual
multiplicities are unbounded.  All dimension increases and all
field extensions are explicit in this construction.  This proves
the theorem.
\end{proof}

\paragraph{Sources.}
The compatible-jet, tame fixed-point, local quadric, SGA~7 node-pairing,
Katz moment, character-weight and Chebotarev inputs are those of
A23--A25, used in the displayed dimensions.  The trace-dual field form
and the number-field squareclass step are A24.  Formulae
(A26.14)--(A26.18) prove the new parity calculation directly.  No
equivariant monodromy theorem and no general lifting theorem for
algebraic cycles is used.

The axes and their entire algebraic signs are actual closed examples,
not a formal choice of forms on abstract motive summands.  The known
centre span is nonzero, but no algebraicity or nonliftability of the
additional potential directions is asserted.  This extends the same
family of answers to Question~\ref{q:axis} across dimensions; it does
not settle the question for every axis.

\section{The central slope lattice of a sixfold axis}\label{sec:b12}

\begin{proposition}[A33a: the actual sixfold-axis lattice]\label{res:A33a}
Let $B\subset A$ be a smooth intersection of two members of
one ample $|L|$, with $\dim A=6$, over
$\overline{\mathbf F}_p$. Assume
\[
                 p\ge7,\qquad p\nmid c,\qquad
                 c=\chi(A,L).
 \tag{A33a.1}
\]
Let $V$ be the actual variable middle cohomology, equipped
with $q(x,y)=\int_Bxy$, and use normalized crystalline
Frobenius $\Phi=p^{-2}F$. Its crystalline realization contains
a self-dual integral lattice to which \cite[Proposition~15.40]{TomeIIB} applies.
If $D_\lambda$ are its normalized Newton slope spaces, then
\[
 \epsilon_p\bigl((D_0)^{\Phi=1}\bigr)
       =(-1)^{\,\sum_{\lambda>0}\lambda\dim D_\lambda}.
 \tag{A33a.2}
\]
To interpret this as the Hasse invariant of the rational
algebraic axis form, one must additionally know that the
crystalline classes of rational variable cycles span the \emph{whole}
central space $D_0$ and are nondegenerate. A sufficient
certificate is $\dim D_0$ rational cycles in the image of
the common algebraic correspondence
\[
 P=\Delta_B-\kappa^*\Gamma\kappa_*,
 \qquad \Gamma=(L_h^2)^{-1}
 \quad\hbox{on }H^4(A),
\]
with nonsingular intersection Gram matrix. Here $\Gamma$ is
the absolute Chow-motivic inverse used in A15/A18b; the
same $P$ acts in every realization. Under that certificate their
rational span $T$ satisfies
$T\otimes_{\mathbf Q}\mathbf Q_p=(D_0)^{\Phi=1}$, and
(A33a.2) is the actual invariant of $q_T$.
The certificate also makes $T$ the full potential Tate part
in every realization, with its actual rational cycle form.
No such certificate follows merely from central eigenvalues
being roots of unity.
\end{proposition}

\begin{proof}
We first justify the integral hypotheses, rather than
applying a rational orthogonal projector to a lattice.
By \cite[Proposition~15.13]{TomeIIB} choose an embedded mixed-characteristic lift
of $(A,L,B)$; its trait is allowed to be ramified.
\cite[Proposition~15.29]{TomeIIB} gives constant Hodge numbers, degeneration of
the special Hodge--de Rham spectral sequence, and
\[
                  \dim H^i_{\mathrm{dR}}(B/k)=b_i(B)
 \tag{A33a.3}
\]
in every degree. Rational crystalline comparison gives
$\operatorname{rank}_W H^i_{\mathrm{cris}}(B/W)=b_i(B)$.
The crystalline universal coefficient sequence gives
\[
 \dim H^i_{\mathrm{dR}}(B/k)
       =b_i(B)+t_i+t_{i+1},
 \tag{A33a.4}
\]
where $t_i$ is the number of nonzero torsion invariant
factors in $H^i_{\mathrm{cris}}(B/W)$.
Thus every $t_i$ is zero. Integral crystalline Poincare
duality now makes the middle cup-product lattice self-dual.
The same facts hold for the abelian variety.

We must also split the ambient sublattice integrally.
The crystalline cohomology of $A$ is the exterior algebra
on its free $H^1$, and the prime-to-$p$ polarization condition
$p\nmid c$ makes $h=c_1(L)$ a unimodular symplectic bivector.
On $\bigwedge^4H^1$, let $L_h$ be exterior multiplication
and let $\Lambda_h$ be contraction with its integral inverse.
The usual exterior-algebra commutator identities show that
$\Lambda_h L_h$ has eigenvalues $12,6,2$ on
$L_h^2P^0,L_hP^2,P^4$, respectively.
Their differences have prime factors only $2,3,5$.
Thus the three spectral projectors are integral under
(A33a.1). On these summands
$\Lambda_h^2L_h^2$ acts by $144,36,4$, respectively.
It is consequently an integral automorphism. Hence
\[
        L_h^2:H^4_{\mathrm{cris}}(A/W)
                     \longrightarrow H^8_{\mathrm{cris}}(A/W)
 \tag{A33a.5}
\]
is an integral isomorphism.
By the projection formula the ambient pairing in $H^4(B)$
is the perfect form
$(x,y)\mapsto\int_Axyh^2$. Therefore
\[
 H^4_{\mathrm{cris}}(B/W)=
      \kappa^*H^4_{\mathrm{cris}}(A/W)\perp M_V
 \tag{A33a.6}
\]
is an integral orthogonal direct sum and $M_V$ is self-dual.
The summands are Frobenius-stable. This proves the required
integral assertion, including the denominators that would
have been hidden by a rational Lefschetz inverse.

Mazur's theorem identifies Frobenius elementary-divisor
multiplicities with the Hodge numbers when crystalline
cohomology is torsion-free and the Hodge spectral sequence
degenerates. Apply it to $B$ and $A$ and use the integral
direct sum (A33a.6). The positive normalized exponents
on $M_V$ are $1$ with multiplicity $h^{3,1}(V)$ and $2$
with multiplicity $h^{4,0}(V)$.
For completeness, Koszul and Riemann--Roch give
\[
 \chi(\mathcal O_B)=62c,\quad
 \chi(L^{-1}|B)=602c,\quad
 \chi(\Omega_B^1)=6(62c)-2(602c)=-832c.
\]
Weak Lefschetz and duality give
$h^{1,0}=6,h^{1,1}=36,h^{1,2}=90,h^{1,4}=20$,
so $h^{3,1}(B)=832c+80$ and $h^{4,0}(B)=62c+10$.
Subtracting the corresponding ambient numbers $120,15$
gives
\[
 h^{3,1}(V)=832c-40,\qquad h^{4,0}(V)=62c-5.
 \tag{A33a.7}
\]
Consequently
\[
                H(M_V,\Phi)=956c-50\equiv0\pmod2.
 \tag{A33a.8}
\]
Gauss--Bonnet and weak Lefschetz give
$\dim V=5\int_Ah^6-165=3600c-165$, which is odd.
The symmetry of the Newton slopes therefore ensures $D_0\ne0$.
\cite[Proposition~15.40]{TomeIIB} gives (A33a.2).

Finally, crystalline cycle classes of codimension two are
fixed by $p^{-2}F$. If the indicated Gram matrix is
nonsingular, those classes are independent in crystalline
cohomology. Their number equals $\dim D_0$, so they span
$D_0$ after extension to $K$ and span its fixed space over
$\mathbf Q_p$. All pairings are the same rational
intersection numbers. This proves the asserted geometric
interpretation without a Tate-conjecture or $D(B)$ assumption.

For the last assertion, put $d=\dim D_0$. The common Chow
correspondence $P$ and the nonsingular Gram matrix give $d$
independent variable cycle classes in every realization.
They are fixed after a finite extension of the field of
definition, so the common potential Tate multiplicity
$\tau$ is at least $d$. The common characteristic-polynomial
comparison of A18b, using \cite[Theorem~1]{KatzMessing1974},
identifies this multiplicity with its crystalline value.
Every normalized root of unity has $p$-adic slope zero,
so $\tau\le\dim D_0=d$. Equality follows. The cycle basis
therefore spans the entire potential Tate space in every
realization. For any further variable cycle its projection
onto this basis has rational coefficients, obtained by
inverting the same rational Gram matrix; its orthogonal
remainder vanishes in every realization. This also justifies
the use of the actual rational cycle form in the next result.
\end{proof}

\paragraph{Independent integral check.}
The integral Lefschetz calculation above can be checked
directly. In a symplectic basis, sort the degree-four
exterior monomials by the factors in which they use just
one of the two basis vectors. There are $s=4,2,0$ such
factors. Apart from a unimodular matrix pairing those
single choices with their complements, the ambient Gram
blocks are twice the disjointness matrices on $j$-subsets
of a $(2j+2)$-element set, for $j=(4-s)/2=0,1,2$.
These matrices are $[1]$, $J_4-I_4$, and the adjacency
matrix of $KG(6,2)$. Their eigenvalues are respectively
$1$; $3,-1,-1,-1$; and $6$ once, $-3$ five times,
$1$ nine times. Thus no prime other than $2,3$ occurs
in the principal symplectic Gram determinant. This
independently verifies the perfectness used above.

\begin{proposition}[A33b: the remaining global test]\label{res:A33b}
Keep the actual-axis hypotheses and the full central
algebraicity certificate of A33a. Let $K_{\mathrm{alg}}$
be a known positive nondegenerate rational algebraic
span and let $R=K_{\mathrm{alg}}^\perp\cap T$.
Suppose $2\le\dim R\le3$.
Write $d_K=\det q_{K_{\mathrm{alg}}}$,
$d_R=\det q_R$, and
$S=\sum_{\lambda>0}\lambda\dim D_\lambda$.
Then
\[
 \epsilon_p(q_R)=
       (-1)^S\epsilon_p(q_{K_{\mathrm{alg}}})
                         (d_K,d_R)_p,
 \tag{A33b.1}
\]
with the evident empty-span convention.
The determinant of $q_R$ is positive by A17.
The form $q_R$ is positive definite if and only if
\[
 \left[
 (-1)^S\epsilon_p(q_{K_{\mathrm{alg}}})(d_K,d_R)_p
 \right]\prod_{\ell\ne p}\epsilon_\ell(q_R)=+1.
 \tag{A33b.2}
\]
The away-from-$p$ invariants in this formula are those
of the actual orthogonal Tate subspaces. They are not
asserted to be determined by the Frobenius polynomial.
\end{proposition}

\begin{proof}
The central certificate gives $T=K_{\mathrm{alg}}\perp R$
with the actual rational cycle forms, so the orthogonal
sum formula for Hasse invariants and (A33a.2) give
(A33b.1). A17 applies to the fully algebraic
nondegenerate potential Tate part after subtraction of
the known positive span and gives positive determinant.
Therefore the real negative index of $R$ is even.
In rank two or three it is either zero or two. Its
real Hasse invariant is $+1$ in the first case and
$-1$ in the second. Hilbert reciprocity gives
$\epsilon_\infty(q_R)=\prod_{\ell<\infty}\epsilon_\ell(q_R)$,
which is exactly (A33b.2). Only finitely many factors
are nontrivial.
\end{proof}

\paragraph{Why the central algebraicity condition cannot be omitted.}
Even a non-Tate unit-root isocrystal becomes trivial as
an isocrystal over $W(\overline{\mathbf F}_p)[1/p]$.
Thus its $\Phi$-fixed vectors also occur in $T_0$.
If a proper algebraic subspace $T_{\mathrm{alg}}\subset T_0$
has a central nonalgebraic orthogonal complement $U$,
the formula $\epsilon_p(T_0)=(-1)^{H-S}$ of \cite[Proposition~15.40]{TomeIIB} determines only the invariant of
$T_{\mathrm{alg}}\perp U$. The independent factor
$\epsilon_p(U)$ remains. Roots of unity in a characteristic
polynomial and a spanning family of algebraic classes are
distinct hypotheses.

\paragraph{Why Frobenius graph pairings do not supply the missing global factor.}
On a regular reciprocal summand, let $E/E^+$ be its
etale algebra with involution and write the local form as
\[
       q_a(x,y)=\operatorname{Tr}_{E/\mathbf Q_\ell}
                                      (a x\overline y),
                  \qquad a\in(E^+)^\times .
 \tag{A33b.10}
\]
The adjoint of multiplication by $u\in E$ is multiplication
by $\overline u$, independently of $a$. Consequently the
trace pairing on the actual Frobenius-correspondence algebra
is $\operatorname{Tr}_{E/\mathbf Q_\ell}(u\overline v)$,
again independently of $a$. Actual algebraicity of the
graphs does not detect the hermitian norm class of $a$.
Positive Gram matrices of Frobenius graphs therefore
do not determine the away-from-$p$ factors of (A33b.2).

\paragraph{Checks against established supersingular examples.}
For a supersingular K3 crystal the normalized Hodge exponents
are $-1,0^{20},1$ and all Newton slopes are zero.
The formula of \cite[Proposition~15.40]{TomeIIB} gives Hasse invariant $-1$, agreeing with
the basic orthogonal calculation of \cite[Proposition~4.2.5]{HowardPappas2017}.
For the primitive cohomology of a supersingular Fermat cubic
fourfold at an odd prime $p\equiv2\pmod3$, the exponents
are $-1,0^{20},1$ again, and the primitive lattice is
self-dual at $p\ne3$. The formula again gives $-1$.
This agrees independently with its established positive
algebraic primitive form: its complex reference has
signature $(20,2)$, the other finite local forms agree,
and Hilbert reciprocity forces the change at $p$.
For the full middle cohomology of a supersingular abelian
fourfold, the positive Hodge sum is $16+2=18$ and the
formula gives $+1$. These are consistency checks, not
new fixed-axis examples or new positivity claims.

\paragraph{Sources.}
\cite[Proposition~4.2.5 and \S4.1.1]{HowardPappas2017} give the
central fixed-space invariant used in \cite[Proposition~15.40]{TomeIIB}
and the self-dual reference normalization;
\cite[Propositions~5.4 and~6.2]{Kottwitz1985} give the classification
of basic isocrystals and the slope Levi; \cite[Theorem~4.2(i)]{RapoportRichartz1996}
gives the identity between the invariant and the relative position,
which is also proved directly by spinor norms above.

The Frobenius--Hodge identification is Mazur's theorem
\cite[Theorem~8.26]{BerthelotOgusNotes}, in the form
\cite[(0.0.1)]{Ogus2001}. The crystalline base change and
perfectness inputs are \cite[Tags~07MU and~07MX]{Stacks};
they give the universal coefficient sequence used in (A33a.4),
for proper smooth schemes and the structure crystal.
Integral crystalline duality is \cite[VII, Th\'eor\`eme~2.1.3]{BerthelotCristalline};
see also \cite[Theorem~6.4 and Remark~6.6]{Tang2024}.
The Fermat cubic sign check uses \cite[Proposition~A.9]{Ancona2021}.

\paragraph{Scope.}
A33a computes this local datum under explicit geometric
conditions, without lifting the central projector. It
does not prove that an arbitrary axis has a fully
algebraic central slope space, does not compute the
complementary norm classes away from $p$, and does not
produce a closed axis of residual rank two or three
satisfying (A33b.2).

\section{Further limits of ramified class transfer}\label{sec:b13}
\label{sec:c44-a31c}

The following calculations concern possible extensions of \cite[Counterexample~15.37]{TomeIIB} to the
existing A14 class. They supply neither a ramified lift of
that class nor an all-ramification nonliftability theorem.

\begin{proposition}[A31c: three diagnostics for rational class transfer]\label{res:A31c}
The following statements hold.

\begin{enumerate}
\item The ambient tensor obstruction of A14 is preserved under
isogeny. For a fixed smooth axis $\kappa:B\hookrightarrow X$ and
$w=P[S]$, where
\[
 P=1-\kappa^*(L_h^2)^{-1}\kappa_*,
\]
a different rational cycle class $z$ satisfies $Pz=nw$, for
$n\in\mathbf Q^\times$, exactly when
\[
 z-n[S]=\kappa^*(a_z-na_S),\qquad
 a_z=(L_h^2)^{-1}\kappa_*z,\quad
 a_S=(L_h^2)^{-1}[S]_X.
 \tag{A31c.1}
\]
Equality of ambient pushforwards alone does not imply this identity.

\item Let $X=M\times N$, where $M,N$ are abelian threefolds.
Let $D_1,\ldots,D_s$ be distinct smooth integral divisors of $M$,
and suppose a smooth intersection $B\in|H|^2$, with $H$ ample, contains
$Z_i=D_i\times\{0\}$ for every $i$. Write
$h=c_1(H)|_M$ and $d_i=[D_i]$. Then
\[
 \int_B[Z_i][Z_j]
   =3\delta_{ij}\int_Mh^2d_i-2\int_Mhd_id_j.
 \tag{A31c.2}
\]
Pairwise intersections of the $D_i$ are allowed to be nonreduced.
If $\sum_i x_id_i=0$ in rational cohomology of $M$, then
$v=\sum_i x_i[Z_i]_B$ belongs to $A_B$ and
\[
       \int_Bv^2=3\sum_i x_i^2\int_Mh^2d_i>0
       \qquad\text{if }(x_1,\ldots,x_s)\ne0.
 \tag{A31c.3}
\]
Thus an ambient divisor relation produces a nonzero primitive class in
this construction, not an equality of the surface classes on $B$.
For fixed supports and $H=H_0^{\otimes t}$, their primitive projections
are linearly independent for all sufficiently large $t$, whenever a
smooth such $B$ exists.

\item Fix $p\equiv3\pmod4$. There are elliptic schemes $E_n$ over finite
ramified extensions of $W(\overline{\mathbf F}_p)$ and actual rational
divisor classes $\rho_n$ on their generic squares, for every $n\ge1$,
with the following properties. Their specializations are the same
class $R(i)$ on $E^2$, where $E:y^2=x^3-x$ and $i^2=-1$.
Each $\rho_n$ is primitive for the product principal polarization and
has polarized norm
\[
                         -\int_{E_n^2}\rho_n^2=2.
 \tag{A31c.4}
\]
Its minimal integral Betti denominator at $p$ is exactly $p^n$.
Gross's corresponding level-$n$ quasi-canonical formal lift has
minimal ramification degree $p^{n-1}(p+1)$.
This is an ambient divisor example. It makes no assertion about a
primitive axis class of A14.
\end{enumerate}
\end{proposition}

\begin{proof}
For the first statement, begin with the fourfold construction of A14 and
write $\tau=[S]\in H^4(A_4)$. Let $\phi:A_4\to A'_4$ be an isogeny,
let $T$ be the reduced image of $S$, and let $d$ be the generic degree of
$S\to T$. Proper pushforward and isogeny pullback give
\[
 \phi_*[S]=d[T],\qquad
 \phi^*[T]=\frac{\deg\phi}{d}[S].
 \tag{A31c.5}
\]
The map on $H^1(-,\mathbf Q_5)$ is invertible. Consequently the Lie
stabilizer of the transported four-tensor is conjugate to the zero Lie
stabilizer of \cite[Theorem~15.26]{TomeIIB} and A14; a nonzero scalar does not change it.
The same Hodge-circle contradiction excludes an algebraic lift of this
ambient class on every abelian-scheme model, including ramified ones.
For the sixfold version, the intrinsic tensor-support formulation in \cite[Theorem~15.26]{TomeIIB}
is likewise invariant under an invertible change of the $H^1$ coordinates.
This does not require $T$ to be smooth or a lift of its chosen support.

Equation (A31c.1) is exactly the expansion of
$Pz=nP[S]$. In contrast, the condition
$\kappa_*z=n[S]_X$ only says that $z-n[S]$ is primitive.
If $z$ is the specialization of an actual generic cycle on a lift of
$B$, the relative Albanese construction of \cite[Lemma~15.34]{TomeIIB} makes its ambient
pushforward a liftable class. Since $[S]_X$ in A14 is not liftable,
the ambient correction in (A31c.1) must cancel that full ambient
obstruction. Neither the existence of the projector nor a relation of
ambient pushforwards constructs such a $z$.

We next prove the exact intersection formula. The normal sequence for
$Z_i\subset B\subset X$ and the product embedding of $M$ give
\[
 N_{Z_i/X}=\mathcal O_{D_i}(D_i)\oplus\mathcal O_{D_i}^{\oplus3},
 \qquad N_{B/X}|_{Z_i}=H|_{Z_i}^{\oplus2}.
\]
Thus
\[
             c_2(N_{Z_i/B})=3h^2-2hd_i,
\]
and the self-intersection formula gives the diagonal terms of
(A31c.2). If $i\ne j$, the scheme
$C_{ij}=Z_i\cap Z_j$ is a Cartier divisor in $Z_i$:
the distinct integral divisors $D_i,D_j$ have no common component.
Its normal line is $\mathcal O_{C_{ij}}(D_j)$. The Cartesian square
of the regular immersion $Z_j\hookrightarrow B$ and $Z_i\to B$
therefore has excess bundle of rank one, with first Chern class
\[
 c_1(N_{Z_j/B}|_{C_{ij}})-c_1(N_{C_{ij}/Z_i})
                   =(d_j-2h)-d_j=-2h.
\]
The excess-intersection formula gives
\[
                  \int_B[Z_i][Z_j]
                     =-2\int_{C_{ij}}h=-2\int_Mhd_id_j.
\]
Only the regularity of the embedding $C_{ij}\hookrightarrow Z_i$
is used here. A Cartier intersection may be nonreduced, so no
transversality or smoothness of $C_{ij}$ has been silently assumed.

If $\sum_i x_id_i=0$, its pushforward from $M$ to $X$ is zero.
Hence $v\in A_B$. Summing (A31c.2) gives
\[
 \int_Bv^2
   =3\sum_i x_i^2\int_Mh^2d_i
                      -2\int_Mh\Bigl(\sum_i x_id_i\Bigr)^2.
\]
The last term vanishes, while each $\int_Mh^2d_i$ is positive
because $H$ is ample and $D_i$ is a nonzero effective surface.
This proves (A31c.3).

For the last assertion in part (2), put
\[
 d'_i=\int_Mh_0^2d_i>0,\qquad
 C_{ij}=\int_Mh_0d_id_j,\qquad
 a_i=(L_{h_0}^2)^{-1}[Z_i]_X,
 \quad G_{ij}=\int_Xa_ia_jh_0^2.
\]
The projection formula gives the exact projected Gram matrix
\[
 \left(\int_B P[Z_i]\,P[Z_j]\right)_{ij}
       =3t^2\operatorname{diag}(d'_i)-2tC-t^{-2}G.
 \tag{A31c.6}
\]
The first term is positive definite and dominates the two fixed
matrices as $t\to\infty$. Thus this matrix is positive definite
for all sufficiently large $t$. This is a conditional calculation
for any smooth $B$ containing the indicated supports; no existence
assertion about an extra family is needed.

For part (3), use the canonical CM elliptic curve
$E_0:y^2=x^3-x$, with $\mathcal O=\mathbf Z[i]$.
Its $p$-adic CM algebra is the unramified quadratic extension of
$\mathbf Q_p$. Choose a primitive cyclic subgroup of order $p^n$
in the generic fibre, and form the quotient
$q_n:E_0\to E_n$. After a finite extension its closure is finite
flat, and the quotient is an actual elliptic scheme, exactly as in \cite[Counterexample~15.37]{TomeIIB}.
The choice can be made so that, in the rank-one
$\mathcal O_p$ Tate lattice, the quotient lattice is
\[
       \Lambda_n=\mathcal O_p+p^{-n}\mathbf Z_p
                =p^{-n}(\mathbf Z_p+p^n\mathcal O_p).
\]
Its stabilizer order is
$\mathcal O_{p,n}=\mathbf Z_p+p^n\mathcal O_p$:
after multiplication by $p^n$ it is the order itself, whose
endomorphisms by multiplication are exactly its own elements.
The geometric generic CM endomorphism order therefore has conductor
$p^n$ at $p$. This assertion concerns the geometric endomorphism ring,
so it remains valid after every further field extension.

The special isogeny is purely inseparable of degree $p^n$ and hence
is the $n$th Frobenius followed by an isomorphism. Use that isomorphism
to identify the special fibre with $E$. Since
$F^ni=(-1)^niF^n$, the actual generic endomorphism
\[
       f_n=q_n\bigl((-1)^ni\bigr)\widehat q_n
\]
has special fibre $p^ni$. The rational endomorphism
\[
        v_n=p^{-n}f_n
              =q_n\bigl((-1)^ni\bigr)q_n^{-1}
\]
has degree one. The stabilizer-order calculation says that
$p^av_n$ is an integral geometric generic endomorphism exactly when
$a\ge n$.

For an actual endomorphism $u$ of an elliptic curve, set
\[
 D_1=\{0\}\times E_n,\quad D_2=E_n\times\{0\},\qquad
 R(u)=[\Gamma_u]-(\deg u)D_1-D_2.
\]
This is the $H^1\otimes H^1$ component of the graph class and is
additive in $u$ in cohomology. Consequently
\[
                  \rho_n=\frac{1}{p^n}R(f_n)
 \tag{A31c.7}
\]
is an actual rational divisor class specializing to $R(i)$.
It is orthogonal to both $D_1$ and $D_2$, hence primitive for
$D_1+D_2$. The graph intersection numbers are
\[
 \Gamma_u^2=D_1^2=D_2^2=0,\quad
 D_1D_2=1,\quad \Gamma_uD_1=1,
 \quad\Gamma_uD_2=\deg u.
\]
They give $R(u)^2=-2\deg u$. Since $\deg f_n=p^{2n}$,
equation (A31c.4) follows.

Finally choose a complex embedding of the generic CM data. The product
principal polarization identifies the integral cross-term lattice in
$H^2(E_n^2,\mathbf Z)$ with integral endomorphisms of $H^1(E_n,\mathbf Z)$.
The class $\rho_n$ corresponds to the rational Hodge endomorphism $v_n$.
If $p^a\rho_n$ were integral, then $p^av_n$ would preserve that lattice.
A complex-linear map preserving the lattice descends to an endomorphism
of the complex elliptic curve, contradicting the order calculation
unless $a\ge n$. Conversely $p^n\rho_n=R(f_n)$ is integral.
Thus its least denominator is exactly $p^n$, and integral multiples
obtained by clearing it have polarized norm $2p^{2n}$.

\cite[Proposition~5.3]{Gross1986} constructs the corresponding quasi-canonical
formal lift at every level $n$ and gives its minimal ramification
$p^{n-1}(p+1)$. The quotient construction above may be carried out after
a further finite extension if needed to define the elliptic curve and
the chosen isogeny together. The denominator and norm conclusions do not
depend on choosing the minimal field.
\end{proof}

\paragraph{The graph relation of \cite[Counterexample~15.37]{TomeIIB}.}
Take $M=E^2\times E$ and the four divisors given by
$\Gamma_i$, $\Gamma_{pi}$, $\{0\}\times E$, and
$E\times\{0\}$ in the first two factors, each times the third $E$.
The ambient divisor relation of \cite[Counterexample~15.37]{TomeIIB} has coefficients
\[
                  \left(1,-\frac1p,p-1,-\frac{p-1}{p}\right).
\]
If a smooth axis contains these four supports, part (2) makes the
corresponding primitive class $v$ nonzero. A lift of the rational
combination of the last three graph supports would therefore specialize,
after primitive projection, to $P[Z_1]-v$, not to $P[Z_1]$.
For a sufficiently high fixed power of the polarization,
(A31c.6) even makes the four projected classes independent.
Thus that construction cannot give a nonzero rational multiple of the
first primitive class by substituting the ambient graph identity.

\paragraph{The extendable liaison attempt.}
If a residual construction gives $[S]+[T]=\kappa^*a$ on $B$, then
$P[T]=-w$. However, if the full ambient class
$\gamma=\kappa_*\kappa^*a$ lifts on the chosen abelian model,
an algebraic lift of $[T]_X=\gamma-[S]_X$ would give an algebraic lift of
$[S]_X$ by subtraction. This contradicts A14.
In particular, liaison using only extendable ambient divisor data does
not supply the desired different representative. Nonliftable ambient
correction data are not ruled out by this observation, but they do not
by themselves construct a generic cycle satisfying (A31c.1).

\paragraph{Sources.}
The excess intersection formula is \cite[Theorem~6.3 and
Corollary~6.3]{Fulton}; its hypothesis is a Cartesian square of
regular immersions, and the intersection scheme need not be smooth or
reduced. The quasi-canonical lifts are \cite[Proposition~5.3]{Gross1986},
where the stabilizer-order construction and the orbit count are
explicit. The elliptic quotient and the additive graph cross term are
those of \cite[Counterexample~15.37]{TomeIIB}. No surjectivity from
special to generic homomorphisms is used.

The existing A14 class remains unresolved on arbitrary
ramified models. The diagnostics above preserve the distinction between
a chosen support, an ambient class, a primitive projection, and a
different actual cycle representative.

\section{An imaginary quadratic action reversed by finite-field Frobenius}\label{sec:b14}
\label{sec:c44-a34}

The two Frobenius operations in this section are different.
On crystalline cohomology over
$K=W(\overline{\mathbf F}_p)[1/p]$, normalized absolute Frobenius
$\Phi$ is semilinear and commutes with every geometric algebraic
correspondence of degree zero. The normalized geometric Frobenius endomorphism
$F$ of a model over $\mathbf F_{p^f}$ is $K$-linear. It can conjugate
a geometric endomorphism defined only over a quadratic extension.
Both operators act on the same crystalline realization, and $F$
commutes with $\Phi$. The slopes of $\Phi$ are the valuations of
the eigenvalues of $F$, divided by $f$.

We use the ordinary Hasse invariant and the signed geometric
primitive pairing throughout. An imaginary quadratic action will
be written
\[
 E=\mathbf Q(u),\qquad u^2=-d,\quad d>0,\qquad u^\dagger=-u.
 \tag{A34.1}
\]
We choose $d$ to be a positive squarefree integer.
Here $\dagger$ is the adjoint for the pairing. The endomorphism
$u$ is required to be algebraic, and the action on the Betti
realization below is required to come from an actual extension
in mixed characteristic.

\begin{theorem}[A34: quaternion control of the algebraic Tate form]\label{res:A34}
Let $p$ be odd, unramified and inert in $E$, and let $f$ be odd.
Suppose a geometric cohomology block has the following comparison
data.
\begin{enumerate}
\item Its rational Betti realization $(V_{\rm B},q_{\rm B})$
is a primitive polarized Hodge substructure of weight $2r$,
with the signed geometric pairing. Its $E$-action is by Hodge
endomorphisms satisfying (A34.1). For every $\ell\ne p$ its
special-fibre realization $(V_\ell,q_\ell)$ is identified with
$(V_{\rm B},q_{\rm B})\otimes\mathbf Q_\ell$, including this action.
The rational space $V_{\rm B}\otimes\mathbf Q_p$ admits a
self-dual $\mathbf Z_p$-lattice.
\item Its crystalline realization $(D,q_D,\Phi)$ contains an
self-dual $W(\overline{\mathbf F}_p)$-lattice $M$ stable under $u$.
Stability refers to this integral generator, not to multiplication
by every element of the field $E$.
Write $H=\sum_{a>0}a h_a$ for its positive elementary-divisor
sum as in \cite[Proposition~15.40]{TomeIIB}. Its Hodge comparison identifies
$h_a=h^{r+a,r-a}(V_{\rm B})$. In particular
\[
                  \epsilon_\infty(q_{\rm B})=(-1)^H.
 \tag{A34.2}
\]
\item Normalized geometric Frobenius $F$ is an isometry on
every special-fibre realization, satisfies $Fu=-uF$, and has one common
rational characteristic polynomial, including crystalline
cohomology. All complex conjugates of its eigenvalues have
absolute value one. On $D$, both $u$ and $F$ commute with the
absolute semilinear operator $\Phi$, and the slope normalization
is the one stated above.
\item There is a nondegenerate rational space $T$ of actual
algebraic cycle classes, with its rational intersection form,
whose realization is the entire generalized potential Tate
part of $F$ in every $V_\ell$ and in $D$. Thus the eigenvalues
on this part are precisely the roots of unity, with their
full multiplicities. The same classes identify
$T\otimes\mathbf Q_p$ with a subspace of $D_0^{\Phi=1}$.
\end{enumerate}
Then the negative index of the actual rational form $q_T$ is
divisible by four. In particular, if $T$ contains a known
positive subspace of codimension at most three, then $q_T$
is positive definite.

The whole slope-zero space $D_0$ is not required to be algebraic.
No semisimplicity conjecture for Frobenius and no extension of
the projector onto $T$ are assumed.
\end{theorem}

\begin{proof}
The assertion is immediate if $T=0$, so suppose $T\ne0$.
The full potential-Tate property makes $T$ stable under $u,F$:
their images are algebraic and in the same realized subspace,
and pairing with a rational Gram basis reconstructs rational
coordinates for those images.
The potential Tate and non-Tate generalized primary spaces
are orthogonal and nondegenerate: the pairing pairs an
eigenvalue only with its reciprocal. They are stable under
$u$, because $Fu=-uF$. Denote the non-Tate part by $U$.

\emph{Step 1: common semisimple operators.}
The semisimple part $F_s$ is a rational polynomial in $F$,
chosen using the common characteristic polynomial. Indeed,
the usual lifting of the roots modulo powers of each separable
irreducible factor constructs one polynomial that gives the
Jordan semisimple part for every operator annihilated by that
characteristic polynomial. This is the ordinary additive
Jordan decomposition in characteristic zero. Its uniqueness
gives
\[
       F_s^\dagger=F_s^{-1},\qquad F_su=-uF_s.
 \tag{A34.3}
\]
For example the first equality follows by taking semisimple
parts in $F^\dagger=F^{-1}$; the second follows by conjugating
the decomposition by $u$. On crystalline cohomology this
rational polynomial still commutes with $\Phi$.

On $U$ put
\[
                    z=F_s-F_s^{-1},\qquad c=z^2.
 \tag{A34.4}
\]
Then $u,z,uz$ are skew-adjoint, $uz=-zu$, and $c$ is
self-adjoint and commutes with both $u$ and $z$.
Every eigenvalue $\lambda$ of $F_s$ in $U$ belongs to a quartet
\[
          \{\lambda,-\lambda,\lambda^{-1},-\lambda^{-1}\}.
 \tag{A34.5}
\]
The four members are distinct, since $\pm1,\pm i$ are roots
of unity and have been removed. Their common $c$-value is
$(\lambda-\lambda^{-1})^2$. It is strictly negative at every
complex embedding, by purity. Consequently the common
squarefree algebra generated by $c$ is a product
\[
                      C=\prod_i C_i
 \tag{A34.6}
\]
of totally real number fields. Its distinguished elements
$c_i$ are totally negative. All these fields and packet
multiplicities are determined by the common rational
Frobenius characteristic polynomial.

\emph{Step 2: the packet calculation, including repetitions.}
On a factor over a characteristic-zero field $k$, write
$A=C_i\otimes k$. Trace duality recovers from $q$ a unique
$A$-bilinear symmetric form $b$ with $q=\operatorname{Tr}_{A/k}b$.
Its adjoint identities for $u,z$ are the same as for $q$.
It suffices to work on a field factor $L$ of $A$.
Choose $v$ with $a=b(v,v)\ne0$. The four vectors
\[
                         v,\quad uv,\quad zv,\quad uzv
 \tag{A34.7}
\]
are pairwise orthogonal, since $u,z,uz$ are skew-adjoint.
Their respective norms are
\[
                         a,\quad da,\quad -c_i a,\quad -dc_i a.
 \tag{A34.8}
\]
Each is nonzero. The four vectors are therefore independent,
and their span is stable under $u,z$. Its orthogonal
complement is stable as well. Induction proves that $b$ is
an orthogonal sum of scalar multiples of
\[
     n_i=\langle1,d,-c_i,-dc_i\rangle,
 \tag{A34.9}
\]
the norm form of the quaternion algebra $(-d,c_i)$.
This argument works whether that algebra splits or is a
division algebra, and for arbitrary packet multiplicity.
Write $m_i$ for the number of norm-form summands. In particular
the packet rank over $C_i$ is $4m_i$.

Here is the precise trace-form invariant used below. If
$L/k$ is finite separable of degree $e$, $a,c\in L^\times$
and $d\in k^\times$, then
\[
 \begin{split}
 \det\operatorname{Tr}_{L/k}
       \langle a,da,-ac,-dac\rangle&\in k^{\times2},\\
 \epsilon_k\left(\operatorname{Tr}_{L/k}
       \langle a,da,-ac,-dac\rangle\right)
      &=(-1,-1)_k^e\,(-d,N_{L/k}c)_k.
 \end{split}
 \tag{A34.10}
\]
For the Hasse identity, put
$\theta=\operatorname{Tr}_{L/k}\langle a,-ac\rangle$.
It has rank $2e$ and determinant
$\delta=(-1)^eN_{L/k}c$ modulo squares: the two field
trace discriminants cancel, as does $N(a)^2$.
The form in (A34.10) is $\theta\perp d\theta$.
The diagonal definition of the Hilbert symbol gives
\[
 \epsilon(\theta\perp d\theta)
  =(d,\delta)_k(d,-1)_k^e(\delta,-1)_k
  =(-1,-1)_k^e(-d,Nc)_k.
\]
Its determinant is visibly a square. This proves (A34.10)
without a transfer theorem. It proves, in particular, that
the unknown scalar $a$ changes neither invariant.
The same calculation applies to products of fields and to
orthogonal sums; all cross determinant symbols are trivial.

Define the positive rational comparison space
\[
          N^+=\mathop{\perp}\limits_i
                \left(\operatorname{Tr}_{C_i/\mathbf Q}n_i\right)^{m_i}.
 \tag{A34.11}
\]
It is positive definite because $d>0$ and all real
embeddings of $c_i$ are negative. Its determinant is a square.
For every $\ell\ne p$, the actual non-Tate space $U_\ell$
has the same dimension, determinant and Hasse invariant as
$N^+\otimes\mathbf Q_\ell$. No rational isometry between a
nonexistent Betti Frobenius space and $N^+$ is asserted.

\emph{Step 3: retain the central non-Tate summands at $p$.}
Over $\mathbf Q_p$, split the factors of $C$ into those for
which $v_p(c_i)\ge0$ and those for which $v_p(c_i)<0$.
Call the corresponding parts of $N^+$ respectively $N_0^+$
and $N_{\ne0}^+$. The first factors have only slope-zero
eigenvalues: if $v_p(\lambda)\ne0$, then
\[
             v_p\big((\lambda-\lambda^{-1})^2\big)
                          =-2|v_p(\lambda)|<0.
 \tag{A34.12}
\]
Conversely valuation zero for $\lambda$ makes $c_i$ integral.

The commuting actions of $u,F_s$ on the absolute fixed space
$D_0^{\Phi=1}$ have the same adjoint identities for its actual
$\mathbf Q_p$-valued form.
The cycle space $T\otimes\mathbf Q_p$ is a nondegenerate
summand, and its orthogonal complement $U_0$ has exactly the
central non-Tate packets. Apply the calculation of Step 2
directly to this descended space. It gives
\[
             \det U_0\in\mathbf Q_p^{\times2},\qquad
             \epsilon_p(U_0)=\epsilon_p(N_0^+).
 \tag{A34.13}
\]
Thus no assertion that a slope-zero non-Tate vector is
algebraic has entered the argument.

Set $S=\sum_{\lambda>0}\lambda\dim D_\lambda$, where these
$\lambda$ are normalized slopes of the absolute $\Phi$.
For a noncentral quartet with $c$-valuation $v<0$, the two
positive slopes are both $-v/(2f)$, with the packet's
multiplicity. Hence
\[
       \sum_{i,\,v_p(c_i)<0}m_i\,
                    v_p\bigl(N_{C_{i,p}/\mathbf Q_p}c_i\bigr)
                              =-fS.
 \tag{A34.14}
\]
The notation here sums over the individual local field
factors of $C_i\otimes\mathbf Q_p$.
Since $p$ is odd and inert in $E$, $-d$ represents an
unramified nonsquare unit and
$(-d,x)_p=(-1)^{v_p(x)}$. Also $(-1,-1)_p=1$.
Equations (A34.10) and (A34.14), and the oddness of $f$, imply
\[
                       \epsilon_p(N_{\ne0}^+)=(-1)^S.
 \tag{A34.15}
\]
\cite[Proposition~15.40]{TomeIIB} applies to the actual integral crystal $M$ and gives
$\epsilon_p(D_0^{\Phi=1})=(-1)^{H-S}$.
Using (A34.13), and then (A34.15), yields
\[
 \epsilon_p(T)
   =(-1)^{H-S}\epsilon_p(N_0^+)
   =(-1)^H\epsilon_p(N^+).
 \tag{A34.16}
\]
This is the missing rational $p$-adic comparison. It uses the
absolute semilinear descent; passing first to an even power
of finite-field Frobenius would lose the required parity.

\emph{Step 4: global reciprocity.}
For every $\ell\ne p$, the Betti comparison and the square
determinant of the non-Tate norm packets give
\[
             \epsilon_\ell(T)
                =\epsilon_\ell(q_{\rm B})\epsilon_\ell(N^+).
 \tag{A34.17}
\]
A self-dual quadratic $\mathbf Z_p$-lattice, for odd $p$,
diagonalizes with unit coefficients, so
$\epsilon_p(q_{\rm B})=1$.
Hilbert reciprocity for the rational forms $q_{\rm B}$ and
$N^+$, together with (A34.2) and positivity of $N^+$, gives
\[
            \prod_{\ell\ne p}\epsilon_\ell(T)
                         =(-1)^H\epsilon_p(N^+).
 \tag{A34.18}
\]
Multiplying by (A34.16) and applying reciprocity to the
actual rational form $T$ proves $\epsilon_\infty(T)=1$.
Finally its negative index is even: the $E$-action gives
the orthogonal complex structure $u/\sqrt d$ on $T_{\mathbf R}$,
so both positive and negative indices are even. For an even
negative index $b$, the real Hasse invariant is $(-1)^{b/2}$.
It follows that $b$ is divisible by four. A positive subspace
of codimension at most three bounds $b$ by three, forcing
$b=0$ as claimed.
\end{proof}

\begin{corollary}[A34a: an actual axis criterion with two residual Tate dimensions]\label{res:A34a}
Let $B$ be a smooth intersection of two members of one ample
$|L|$ in an abelian sixfold $X/\mathbf F_{p^f}$, with
$p\ge7$, $p\nmid\chi(X,L)$ and $f$ odd. Suppose that the
geometric pair $(X,L,B)$ has an automorphism $g$ of order three
preserving $L$, and that
\[
          FgF^{-1}=g^{-1},\qquad p\equiv2\pmod3.
 \tag{A34a.1}
\]
Assume the actual pair and this automorphism admit an embedded
mixed-characteristic lift, with the given polarization.
On the variable middle cohomology put
\[
               e=1-\frac{1+g+g^2}{3},\qquad u=g-g^2.
 \tag{A34a.2}
\]
Let $K$ be a known positive, nondegenerate rational span of
actual variable cycle classes in $eV$, stable under $u$ and $F$.
Allow $K=0$. If the generalized potential Tate multiplicity
of $F$ on $eV\cap K^\perp$ is at most two, then the actual
algebraic intersection form on $eV$ is positive definite.

If, in addition, the complementary invariant block
$(1-e)V$ satisfies the one-direction criterion A19
after removing a known positive span, the whole fixed-axis
form on $A_B$ is positive definite. Thus the two-dimensional
imaginary-quadratic residual block is allowed in addition
to one unresolved rational Tate direction in the other block.
No algebraicity of those possible residual directions is
part of the conclusion.
\end{corollary}

\begin{proof}
We first verify the integral and comparison conditions, and
then justify the cycle-spanning step; the latter is necessary
because no Tate conjecture is assumed.
The automorphism preserves the geometric pairing and the
variable space. The idempotent $e$ is self-adjoint; on its
image $u^2=-3$ and $u^\dagger=-u$. The assumed lift makes this
an actual imaginary-quadratic Hodge action on the Betti block.
A33a supplies a self-dual variable crystalline lattice.
Because $3$ is a unit and $g$ is integral, its orthogonal
decomposition by $e,1-e$ is integral, and $eM$ is self-dual.
The lattice $eM$ is stable under $u$, and its rational span
is stable under absolute Frobenius. The normalized $\Phi$
need not preserve the lattice itself.

The Betti $p$-lattice is self-dual for the same concrete
reason. Integral weak Lefschetz identifies $H_3(B,\mathbf Z)$
with the free group $H_3(X,\mathbf Z)$; the universal coefficient
sequence and Poincare duality make the free middle lattice
unimodular. The integral exterior-algebra proof of A33a
applies to $H^1(X,\mathbf Z_p)$: since $p\nmid\chi(L)$ and
$p\ge7$, $L_h^2:H^4(X,\mathbf Z_p)\to H^8(X,\mathbf Z_p)$
is an isomorphism with perfect induced pairing. Its orthogonal
variable complement, and then its $e$-summand, are self-dual.

The Hodge modules in the lift are free and constant by
\cite[Proposition~15.29]{TomeIIB}. Taking the direct summand of a tame idempotent
preserves that fact and the degeneration of the Hodge
spectral sequence. Mazur's elementary-divisor theorem,
in the form used in A33a, identifies the Hodge
numbers of this summand with those of the integral crystal.
Hodge--Riemann gives
\[
  b_-(eV_{\rm B})=2\sum_{j>0,\,j\text{ odd}}h^{2+j,2-j}(eV_{\rm B}),
\]
so (A34.2) follows with this block's own $H$. It is not
necessary for that $H$ to have the parity of the whole variable
space. Normalized Frobenius is an isometry, (A34a.1) reverses
$u$, and $\mathbf Q(\sqrt{-3})$ is unramified inert at $p$.
Absolute crystalline Frobenius commutes with $u$ by naturality.

The characteristic polynomials of this block are common
rational polynomials in all the stated realizations. Here one
can use actual algebraic Kunneth projectors, rather than assume
that individual $g$ commute with finite-field Frobenius.
\cite[Theorem~2(1)]{KatzMessing1974} supplies a common rational
polynomial in a finite-field Frobenius that projects onto each
cohomological degree. The traces of an algebraic correspondence
composed with that projector are rational intersection numbers
and independent of the cohomology theory. Apply this to
$ePF^n$, for every $n$, where
\[
 P=\Delta_B-\kappa^*\Gamma\kappa_*,\qquad
                  \Gamma=(L_h^2)^{-1}
 \tag{A34a.3}
\]
is the common Chow-motivic inverse used in A15/A18b.
Newton identities give the common polynomial. The crystalline
statement uses the same trace formula and cycle correspondences;
\cite[Theorems~1 and~2(1)]{KatzMessing1974} provide their common projectors.
Purity follows because this is a subspace of middle cohomology.
Removing $K$ by its rational Gram projector preserves all
these comparisons and the $u,F$ actions.

Let $R$ be the potential Tate part in this orthogonal complement.
It has even dimension: over an algebraically closed coefficient
field, $u$ has two opposite eigenspaces paired perfectly by the
form, so their dimensions are equal. Hence $\dim R=0$ or $2$.
If its algebraic cycle image is zero, rational Gram projection
identifies the entire algebraic block with the known $K$, and
there is nothing further to prove.

Otherwise fix one $\ell\ne p$ at which that image is nonzero.
When $\dim R=2$, its two $u$-eigenspaces are lines. The
semisimple part $F_s$ exchanges them. In a basis in which their
pairing is $\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$,
it has matrix
\[
              \begin{pmatrix}0&a\\a^{-1}&0\end{pmatrix}.
 \tag{A34a.4}
\]
In particular $F_s^2=1$. The operators $u,F_s$ generate the
split quaternion algebra $(-3,1)=M_2(\mathbf Q_\ell)$ on $R$,
so no nonzero proper subspace is stable under both. The algebraic
cycle image is stable under both operators: they are rational
polynomials in actual algebraic correspondences. It therefore
spans $R$. Choose a rational linear combination $v$ of these
actual cycles with $a_0=q(v,v)\ne0$; one exists because the
form on $R$ is nondegenerate and the coefficient field has
characteristic zero. Then $v,uv$ have rational Gram matrix
\[
                         \operatorname{diag}(a_0,3a_0).
 \tag{A34a.5}
\]

Apply the common correspondence $eP$ and the rational Gram
projection off $K$ to all representatives in this argument.
Thus their membership in the indicated subspaces holds in
every realization. The nonzero rational Gram determinant in
(A34a.5) proves independence at every $\ell$ and in crystalline
cohomology. Dimension comparison with the common Frobenius
polynomial then shows that these cycles together with $K$
span the entire potential Tate space everywhere. Their
crystalline classes are fixed by normalized absolute Frobenius,
as all geometric algebraic cycle classes are. They consequently
supply exactly the space $T$ required in A34, even if the
central slope space also has non-Tate summands.

A34 makes the negative index of this actual $T$ divisible
by four. Its positive subspace $K$ has codimension two, so
the index is zero. For any further algebraic class, its
coefficients in this basis are rational: pair with the basis
and invert its rational nonsingular Gram matrix. This proves
positivity on the whole rational algebraic block, without
assuming homological and numerical equivalence coincide.
Finally the $e,1-e$ summands are geometrically orthogonal;
A19 supplies the asserted complementary sign.
\end{proof}

\paragraph{Sources.}
The quaternion decomposition and the trace--Hasse formula above
are proved directly, including repetitions and split local
quaternion algebras. The reciprocity input is the product formula
for rational Hilbert symbols, with the Hasse convention of A17 and
\cite[Proposition~15.40]{TomeIIB}. The crystalline descent input is
\cite[Proposition~15.40]{TomeIIB}, with \cite[Proposition~4.2.5]{HowardPappas2017}
and Kottwitz's rational Newton--Levi decomposition \cite{Kottwitz1985}.
The torsion-freeness and Hodge degeneration hypotheses of the
elementary-divisor identification are verified above; it is not
inferred from weak admissibility alone. The comparison inputs are
\cite[Theorem~1 and Theorem~2(1)]{KatzMessing1974}. No transfer
of a polarization on numerical motives is used.

The corollary is a geometric sufficient criterion; A35 below
constructs closed axes with this residual multiplicity.
The possible two residual Tate classes are not asserted to
be algebraic, and no standard conjecture
for every fixed axis follows from this section alone.

\section{Actual cyclic axes with an imaginary-quadratic residual Tate line}\label{sec:b15}
\label{sec:c44-a35}

This construction instantiates A34a. The two possible residual
algebraic directions are kept together in one imaginary-quadratic
block. No relative projector onto either of those individual
directions is assumed.

\begin{theorem}[A35: genuine Lefschetz axes with two residual directions]\label{res:A35}
Let $p\ge11$ be a prime with $p\equiv2\pmod3$. There are smooth
axes $B\subset X=E^6$ over finite fields of odd degree over
$\mathbf F_p$, where $E:y^2=x^3+1$, with the following properties.
\begin{enumerate}
\item The axis is the smooth intersection of two members of the
same ample system, and their original pencil on $X$ is a genuine
Lefschetz pencil: every singular member has exactly one ordinary
double point.
\item The variable algebraic space contains an explicit positive
Frobenius-fixed line $K=\mathbf Qw$. On its orthogonal complement
the total generalized root-of-unity multiplicity of normalized
Frobenius is exactly two. Both dimensions belong to the same
$\mathbf Q(\sqrt{-3})$ block, on which finite-field Frobenius
conjugates the quadratic field.
\item The entire rational algebraic axis space $A_B$ is positive
definite. Its dimension is either one or three; algebraicity of
the two additional potential Tate directions is not asserted.
\end{enumerate}
More precisely these conclusions hold for a Zariski-dense set
of closed parameters of odd degree in the nonempty family
constructed below, for every sufficiently large integer $t$
prime to $p$. They use no Tate conjecture.
\end{theorem}

\begin{proof}
Write $\zeta$ for a primitive cube root in $\mathbf F_{p^2}$,
and put $\chi(g)=\zeta$. On $X=E^6$ define
\[
 g=(1,\zeta,\zeta,\zeta^{-1},\zeta^{-1},\zeta^{-1}).
 \tag{A35.1}
\]
Here $\zeta$ denotes $(x,y)\mapsto(\zeta x,y)$ on the elliptic
curve. Thus $g^3=1$ and arithmetic Frobenius over $\mathbf F_p$
conjugates $g$ to $g^{-1}$. The tangent characters, up to
interchanging the names $\chi,\bar\chi$, are
\[
                         1\oplus2\chi\oplus3\bar\chi.
 \tag{A35.2}
\]
The coordinate formula defines an action of the diagonalizable
group scheme $\mu_3$ over $\mathbf F_p$. Its two nonzero
weights on sections are defined over $\mathbf F_p$ itself.
Explicitly, if $g^*s=\zeta s$, conjugation of both $g$ and
$\zeta$ shows $g^*\sigma(s)=\zeta\sigma(s)$; thus each
section weight space descends separately. This distinction
will matter below: finite-field Frobenius on cohomology,
whose coefficient field is fixed, interchanges the two
geometric $g$-eigenspaces.

Let $\eta_i$ be the pullback of the point class on the $i$th
elliptic factor. Start with
$M=\boxtimes_{i=1}^6\mathcal O_E(3[0])$, and give
\[
 H=M\otimes g^*M\otimes(g^2)^*M,
 \qquad L=H^t,\qquad a=9t,
 \qquad h=c_1(L)=a\sum_{i=1}^6\eta_i
 \tag{A35.3}
\]
the norm linearization. This linearization has trivial fibre
character at every fixed point: the action cyclically
permutes three identical one-dimensional factors. The bundle
and its linearization have their natural quadratic descent.
The underlying bundle is the product of
$\mathcal O_E(9t[0])$, and
\[
                 c=\chi(X,L)=a^6=3^{12}t^6,
                 \qquad p\nmid c.
 \tag{A35.4}
\]

Prescribe the abelian surface
\[
              S=E_1\times\{0\}_2\times\{0\}_3
                    \times\{0\}_4\times\{0\}_5\times E_6.
 \tag{A35.5}
\]
The choice of a $\bar\chi$ factor in (A35.5) is material.
Over $\mathbf F_{p^2}$ take section pairs
\[
 \mathcal P=H^0(X,I_SL)_\chi\oplus H^0(X,I_SL)_{\bar\chi}.
 \tag{A35.6}
\]
Each summand is preserved by coefficient descent, as just
checked; their direct sum is the base change of an affine
space over $\mathbf F_p$, denoted by the same symbol. A pair
$(s_\chi,s_{\bar\chi})$ defines its common zero locus and its
two-dimensional pencil. At a rational point of the descended
parameter space the two sections, their eigenmembers, the
pencil, and its base are all rational over that field.

\paragraph{Uniform jets and the fixed curves.}
We take $t$ sufficiently large once and for all. The following
jet generation can be imposed simultaneously. Sections of
$I_SL$ separate jets of order at most two at any bounded
number of points off $S$, and their normal first jets along
$S$ have the corresponding fibrewise generation and bounded
pointwise independence. One direct uniform justification is
relative Serre vanishing on the proper schemes of bounded
length subschemes and on the normal-jet targets: after
twisting by a fixed power, the relevant evaluation maps are
surjective in every fibre. Equivalently, first make the
coherent ideal and normal-jet sheaves globally generated and
multiply by products of hyperplanes separating the bounded
sets of points. In particular the bound can cover twelve
geometric points, second jets at a free orbit, two distinct
free orbits, and four quotient-point evaluations used below.
At a fixed point take the corresponding equivariant jet
target. Averaging over $C_3$, with $3$ invertible, preserves
these surjections onto each character component.

The fixed locus of $g$ is the disjoint union
\[
       X^g=E_1\times\ker(\zeta-1)^5
                         =\coprod_{243}E_1.
 \tag{A35.7}
\]
Every such curve lies in the base of every pair, because the
fibre of $L$ is trivial as a representation while the sections
have nontrivial characters. On a fixed curve disjoint from
$S$, the available first derivatives of the two sections lie
in the two normal character spaces of ranks $2$ and $3$.
On each of the three fixed curves contained in $S$, requiring
vanishing on $S$ leaves normal ranks $2$ and $2$.
For either section the locus where its allowed derivative
vanishes has codimension at least two in the parameter
space, while a fixed curve has dimension one. A general pair
therefore has both derivatives nonzero at every fixed point.
They occupy different character spaces, so are independent.
This proves smoothness of the common base along all fixed
curves and smoothness there of both eigenmembers.

Away from the fixed curves the action is free. On $S$ the
normal derivatives give an arbitrary $2\times4$ matrix;
rank at most one has codimension three, larger than
$\dim S=2$. Thus a general base is smooth along all of $S$.
Off $S\cup X^g$, the failure of smoothness of a common zero
requires two zero values and a rank drop of a $2\times6$
derivative matrix. These have total codimension
$2+(6-1)=7>6$. The same equivariant jet calculation at a
free orbit therefore excludes every other singular point
for a general pair. Each eigenmember is also smooth away
from the prescribed loci: vanishing of a value and all six
derivatives again gives seven conditions in dimension six.
All these assertions are open conditions on the parameter
space and hold simultaneously on a nonempty open.

\paragraph{The original pencil has one node per singular member.}
For clarity this is the pencil on $X$, not a pencil in the
parameter space of axes. Its two eigenmembers are smooth by
the preceding paragraph. At every point of the base the two
gradients are independent, so every pencil member is smooth
there, including along $S$ and $X^g$.

For a nonexceptional member and a point outside the base,
the conditions that its value and its six derivatives vanish
impose seven independent jet conditions. The incidence
space has the six point variables and one member variable;
therefore its general parameter fibre is finite. A
degenerate quadratic part imposes one further condition,
which can be avoided by the second-jet surjectivity. Since
$p\ne2$, the remaining critical points are ordinary double
points. Two critical points in distinct free $C_3$-orbits
for the same member impose fourteen conditions on the
thirteen variables consisting of the two points and the
member. They can therefore be avoided. If two points in the
same orbit were critical for the same nonexceptional member,
then at one point two distinct pencil members would have
zero first jet. Their two generators would both have zero
first jet, contradicting the already established smooth
base. Nonexceptional parameters have free $C_3$-orbits;
this is why an orbit of points causes no repeated critical
point in a single original member.

There is at least one critical point. Indeed the first-jet
bundle has rank seven and
$c(J^1L)=(1+h)^7$, since $\Omega_X^1$ is trivial. The rank
drop of the two pencil sections in $J^1L$ is, for the just
constructed transverse pencil, a reduced zero-dimensional
scheme of degree
\[
                            \int_Xc_6(J^1L)=7\int_Xh^6>0.
 \tag{A35.8}
\]
There is no contribution from the smooth base, where the
two first jets are independent. This also verifies the
usual nonempty singular-fibre condition. Denote by
$\Omega\subset\mathcal P$ the nonempty descended open of
pairs with these smooth-base and genuine-pencil properties.

\paragraph{An explicit positive invariant cycle and exact ranks.}
Let $Q_0=\{1,6\}$ and $R_0=\{2,3,4,5\}$. In the squarefree
algebra generated by the $\eta_i$ put
\[
 \alpha=\frac1{12a^2}\left(
    3\eta_1\eta_6
    -\sum_{i\in Q_0,\ j\in R_0}\eta_i\eta_j
    +\sum_{i<j,\ i,j\in R_0}\eta_i\eta_j\right).
 \tag{A35.9}
\]
Multiplication using $\eta_i^2=0$ gives
$h^2\alpha=[S]_X$. For any smooth base in this family,
\[
       w=[S]_B-\kappa^*\alpha\in V_B,
       \qquad q(w,w)=6a^2-\frac1{4a^2}>0.
 \tag{A35.10}
\]
For completeness the first term is the self-intersection
$\int_Sc_2(N_{S/B})=3\int_Sh^2=6a^2$:
$N_{S/X}$ is trivial and its quotient is $(L|S)^{\oplus2}$.
The correction is $\int_X\alpha[S]_X=1/(4a^2)$.
The line $K=\mathbf Qw$ is constant, $g$-invariant and
Frobenius-fixed after twist $(2)$. All its representatives
and its rational Gram projector are actual algebraic
correspondences.

Write $V$ for the variable middle sheaf, with pairing
$q(x,y)=\int_Bxy$ and twist $(2)$, and put
$W=V\cap K^\perp$. Over split coefficients and the quadratic
constant-field extension,
\[
              W=W_0\oplus W_\chi\oplus W_{\bar\chi}.
 \tag{A35.11}
\]
Here $W_0$ is orthogonal and $W_{\bar\chi}=W_\chi^\vee$ by
the geometric pairing; the other character pairings vanish.
The latter two sheaves together form the rational
$E_0=\mathbf Q(\sqrt{-3})$ block. We use $E_0$ for this
coefficient field to distinguish it from the elliptic curve.

The exact rank calculation is as follows. On $H^1(X)$ the
character multiplicities are $(2,5,5)$ for
$(1,\chi,\bar\chi)$. Taking exterior powers gives
\[
\begin{array}{c|rrr}
 j&1&\chi&\bar\chi\\\hline
 0&1&0&0\\
 1&2&5&5\\
 2&26&20&20\\
 3&70&75&75\\
 4&165&165&165
\end{array}
 \tag{A35.12}
\]
These are the coefficients of
$(1+z)^2(1+\chi z)^5(1+\bar\chi z)^5$ in
$\mathbf Z[\chi]/(\chi^3-1)$.
The tangent-normal sequence for $B$ gives
$\chi(B)=5\int_Xh^6=3600c$. The tame fixed-point Euler
formula gives $\chi(B;g)=\chi(B^g)=0$, because
$B^g=X^g$ is the union (A35.7) of elliptic curves. Hence
the three Euler-character multiplicities are all $1200c$.
Weak Lefschetz and its dual identify all degrees other
than the middle with the ambient exterior powers. Their
lower alternating multiplicities are $(-45,-60,-60)$.
Subtracting twice these numbers and then the ambient
degree-four multiplicities gives
\[
 \operatorname{rank}V_0=1200c-75,\qquad
 \operatorname{rank}V_\chi=
 \operatorname{rank}V_{\bar\chi}=1200c-45.
 \tag{A35.13}
\]
Consequently
\[
           m=\operatorname{rank}W_0=1200c-76\ \text{is even},
 \qquad n=\operatorname{rank}W_\chi=1200c-45\ \text{is odd}.
 \tag{A35.14}
\]
Both ranks exceed eight.

\paragraph{The free quotient and its character moments.}
For this calculation extend constants to $\mathbf F_{p^2}$,
so that $g$ and its characters are defined. Remove
$S\cup X^g$ and put
\[
      U_X=X\setminus(S\cup X^g),\qquad Y=U_X/C_3.
 \tag{A35.15}
\]
The scheme $Y$ is smooth and geometrically connected of
dimension six, and $U_X\to Y$ is a connected finite etale
$C_3$-torsor. The two-character section bundle descends to
a rank-two bundle on $Y$. For a finite extension with
$Q$ elements and any four distinct rational points of $Y$,
evaluation of $\mathcal P(\mathbf F_Q)$ onto their four
two-dimensional fibres is surjective. Indeed their inverse
images consist of at most twelve geometric points; use the
uniform evaluation above and then take the prescribed
character components. Surjectivity descends from the
algebraic closure. This also handles nonsplit torsor fibres.

For a uniformly random parameter in the entire affine
space $\mathcal P(\mathbf F_Q)$, let $I_y$ be the indicator
that the descended section vanishes at $y$. Then the
$I_y$ are four-wise independent Bernoulli variables of
parameter $v=Q^{-2}$. Put $X_y=I_y-v$ and
\[
       T_0=\sum_{y\in Y(\mathbf F_Q)}X_y,
       \qquad T_\chi=\sum_{y\in Y(\mathbf F_Q)}w_yX_y,
       \qquad w_y=\chi(h_y),
 \tag{A35.16}
\]
where $h_y$ is the torsor Frobenius. Replacing $\chi$ by
its inverse merely conjugates the second expression; we
choose the convention matching the trace on $W_\chi$.
Write $M_Q=\#Y(\mathbf F_Q)$ and $A_Q=\sum_yw_y^2$.
The compact-support trace formula and weights for the
connected torsor imply
\[
        M_Q=Q^6+O(Q^{11/2}),\qquad A_Q=O(Q^{11/2}).
 \tag{A35.17}
\]
The second assertion follows because $\chi^2$ is nontrivial
on the geometric torsor, so the degree-twelve compact-support
invariants vanish. All remaining weights are at most
eleven. Also $|w_y|=1$ in the chosen complex embedding.

Let $\sigma^2=v(1-v)$ and
$\mu_4=v(1-v)^4+(1-v)v^4$. Expanding the two-pair and
four-equal index patterns gives the exact identities
\[
\begin{split}
 \mathbf E(T_0^4)
    &=3M_Q(M_Q-1)\sigma^4+M_Q\mu_4,\\
 \mathbf E(|T_\chi|^4)
    &=2M_Q^2\sigma^4+|A_Q|^2\sigma^4
                         +M_Q(\mu_4-3\sigma^4).
\end{split}
 \tag{A35.18}
\]
Every pattern with a singleton index has zero expectation.
In the second formula two of the pairings contribute
$M_Q^2-M_Q$, while the remaining one contributes
$|A_Q|^2-M_Q$. Thus, without assuming independence of more
than four points,
\[
        Q^{-8}\mathbf E(T_0^4)\longrightarrow3,
        \qquad Q^{-8}\mathbf E(|T_\chi|^4)\longrightarrow2.
 \tag{A35.19}
\]

We next identify the actual trace functions, including
the prescribed cycle. Temporarily omit the Tate twist and
write $W_\rho^{\rm un}$ for weight four. On the smooth open,
uniformly in the parameter and in $Q$,
\[
      T_\rho=\operatorname{Tr}(F_Q\mid W_\rho^{\rm un})
                                      +O(Q^{3/2}),
                   \qquad \rho=0,\chi.
 \tag{A35.20}
\]
Here is a direct verification. For a $C_3$-stable scheme
$T$ let $N_j(T)=\#\operatorname{Fix}(g^jF_Q;T)$. The
character average $\frac13\sum_j\chi^{-j}N_j(T)$ on a
free torsor is its weighted point count on the quotient.
Apply this to the zero locus and subtract $Q^{-2}$ times
the count on $U_X$. For the full proper varieties, weak
Lefschetz, its dual Gysin map and hard Lefschetz on $X$
give
\[
       N_j(B)-Q^{-2}N_j(X)
        =\operatorname{Tr}(g^jF_Q\mid V^{\rm un})
                                                +O(Q^{3/2}).
 \tag{A35.21}
\]
In fact $H^i(B)$ for $i>4$ cancels with
$H^{i+4}(X)(2)$, and the ambient part in degree four
cancels with $H^8(X)(2)$ by $L_h^2$. All the remaining
terms have weight at most three after the displayed
normalization. Finite-field twists by $g^j$ justify the
same trace formula for each $j$.

The removed fixed elliptic curves contribute $O(Q)$ to
$B$ and $O(Q^{-1})$ after the $Q^{-2}$ ambient factor;
these are within the error. For the removed surface $S$,
its invariant top cohomology contributes exactly
$Q^2+O(Q^{3/2})$ to the invariant average of
$(1-Q^{-2})N_j(S)$. This removes the line $K$. Its
nontrivial character average has no degree-four term,
because $g$ acts trivially on the top cohomology of the
geometrically connected surface $S$; it is
$O(Q^{3/2})$. Intersections of $S$ with the fixed curves
are also of order $O(Q)$. This proves (A35.20).

Purity makes geometric monodromy reductive. On the smooth
open both normalized traces and the corresponding
$T_\rho/Q^2$ are uniformly bounded, so (A35.20) changes
their fourth absolute moments by $o(1)$. Katz's
Lemmas 2.1.4--2.1.6 identify the limiting upper fourth
moment with the dimension of the geometric invariant
tensors. Omitting the other parameters can only decrease
the sums in (A35.18), since their summands are nonnegative.
The density of the smooth open tends to one. Consequently
\[
            M_4(G_0,W_0)\le3,
            \qquad M_4(G_\chi,W_\chi)\le2.
 \tag{A35.22}
\]
There is no estimate here for the cohomology of a singular
fibre. The three orthogonal contraction tensors in the
first space and the two general linear contraction tensors
in the second are independent, since their ranks exceed
eight. They give the opposite inequalities. Thus both
inequalities in (A35.22) are equalities.

Here the use of a limiting upper moment does not suppose
that all geometric invariant tensors are arithmetically
fixed. More explicitly, for $Q=p^{2j}$ the trace formula
on the smooth parameter open has leading term the trace
of the $j$th power of arithmetic Frobenius on the
geometric invariant tensors of
$W_\rho^{\otimes2}\otimes(W_\rho^\vee)^{\otimes2}$.
Its eigenvalues have complex absolute value one by
purity. Along a subsequence their finitely many phases
simultaneously tend to one, so the limiting upper
average is the dimension of that invariant space.
All lower compact-support terms tend to zero. This is
the limsup statement of the cited Katz lemmas and
justifies the inequalities even when those phases
are nontrivial.

\paragraph{Reflections in the variable character sheaves.}
At one free point outside $S\cup X^g$, use the independent
equivariant second jets to impose a rank-one derivative
matrix for the two equations and a nondegenerate quadratic
part after eliminating one equation. The base then has an
ordinary double point of dimension four. Equivariance
imposes the same singularity at its free orbit of three
points. The remaining jet and dimension arguments above,
now with this finite orbit prescribed, make the base smooth
everywhere else and along $S\cup X^g$. Vary the transverse
constant term at the chosen point; the resulting local
one-parameter smoothing is regular at all three nodes.
Its generic parameter can be chosen in the dense open
$\Omega$. This degeneration of axes is allowed to have
three nodes; it is distinct from the original pencil on
$X$, whose one-node condition has already been proved.

\cite[Exp.~XV, Th\'eor\`eme~3.4(i),(iii)]{SGA7II} gives three
mutually orthogonal vanishing cycles of square $\pm2$,
permuted regularly by $C_3$. They are nonzero and independent
because these squares are nonzero. One tame inertia element
acts as the product of their three reflections: all three
smoothing parameters are nonzero unit multiples of the
same local parameter. It acts as $-1$ on their span and
as $1$ on the orthogonal complement. The cycles belong to
$W$: ambient classes and the globally prescribed cycle
$w$ are fixed, and the Picard--Lefschetz formula forces
their pairings with all three independent node cycles to
vanish. The regular three-dimensional representation has
one line in each character. Hence this inertia element is
a reflection on $W_0$ and an order-two pseudoreflection
on $W_\chi$ (and on $W_{\bar\chi}$).

\cite[Theorem~1.4.6]{KatzLAMMLF} now gives
$G_0=O(W_0)$; \cite[Theorem~1.4.2(5)]{KatzLAMMLF} gives
\[
                         G_\chi\supset SL(W_\chi).
 \tag{A35.23}
\]
The hypotheses in the latter theorem are exactly
reductivity, fourth moment two, a reflection and rank
greater than eight. In particular no unproved determinant
finiteness or additional irreducibility hypothesis is
needed. Passing to the open with the original-pencil
condition does not change these geometric images:
restriction to a dense open of a normal connected base
surjects on its etale fundamental group.

\paragraph{A nonempty good open in an odd arithmetic coset.}
Return to the descended family over $\mathbf F_p$, and use
normalized weight-zero Frobenius. Let $\mathcal H$ be the
joint geometric monodromy closure on $W_0$ and the
imaginary-quadratic block. Over an algebraically closed
coefficient field its identity component projects onto
$SO(W_0)$ and its projection to $GL(W_\chi)$ contains
$SL(W_\chi)$, by (A35.23). We do not require these
projections to be independent.

Choose an element of the actual arithmetic image whose
constant-field degree is odd. It interchanges the two
nontrivial character spaces. In bases making their pairing
\(\bigl(\begin{smallmatrix}0&I\\I&0\end{smallmatrix}\bigr)\),
every such isometry has the form
\[
       F_E=\begin{pmatrix}0&A\\A^{-t}&0\end{pmatrix},
       \qquad F_E^2|W_\chi=AA^{-t}.
 \tag{A35.24}
\]
Multiplying the chosen element by the geometric inertia
reflection above, if necessary, makes its determinant on
$W_0$ equal to $+1$. This multiplication preserves its odd
constant-field degree and the anti-quadratic form (A35.24).
Denote the resulting element by $F_*$. Its connected
geometric coset $F_*\mathcal H^0$ is irreducible.

For any prescribed finite set of roots of unity there
is a nonempty open in this coset where $F|W_0$ avoids
that set. Indeed $m$ is even,
the determinant is $+1$, and the projection of this coset
contains a full translate of $SO_m$. On an even-dimensional
special orthogonal group choose a torus element with
generic reciprocal eigenvalue pairs; this avoids every
prescribed finite set of roots of unity.

On the imaginary-quadratic part there are necessarily at
least two root-of-unity eigenvalues. The matrix
$C=AA^{-t}$ is similar to $C^{-1}$ (for example
$A^{-1}CA=A^{-t}A$, which is the transpose of $C^{-1}$),
and has determinant one. Since $n$ is odd, the reciprocal
pairing of its eigenvalues forces an eigenvalue $1$:
the multiplicity of $-1$ is even by the determinant.
The characteristic polynomial of $F_E$ is
$\det(T^2I-C)$, so it has both $+1$ and $-1$.

This is the only forced root-of-unity pair; for a finite
prescribed set the additional exclusions form an open.
In every
coset with prescribed determinant of $A$, choose
\[
       A=\operatorname{diag}\left(
         b,\begin{pmatrix}0&t_1\\1&0\end{pmatrix},\ldots,
                  \begin{pmatrix}0&t_{(n-1)/2}\\1&0\end{pmatrix}
                                      \right).
 \tag{A35.25}
\]
Then $C$ has eigenvalues
$1,t_1,t_1^{-1},\ldots,t_{(n-1)/2},t_{(n-1)/2}^{-1}$.
The scalar $b\ne0$ adjusts the determinant of $A$ without
affecting these eigenvalues. Choosing the $t_i$ to avoid
the prescribed finite root-of-unity conditions makes
$+1,-1$ the only such eigenvalues of $F_E$, both simple.
Multiplication by the geometric $SL_n$ allows every $A$
with a fixed determinant. Thus this nonempty open occurs
on the projection of every odd coset
$F_*\mathcal H^0$.

To make the exclusions uniform at all closed points,
let $D=\operatorname{rank}V=3600c-165$ and take
\[
                      N=\operatorname{lcm}(1,\ldots,2D^2).
 \tag{A35.26}
\]
The full normalized Frobenius polynomial is rational.
A root of unity in it has degree at most $D$ and hence
order at most $2D^2$, as in \cite[Proposition~15.65]{TomeIIB}. Thus it is an
$N$th root of unity. The invariant exclusion is detected
by $\det(F^N-I\mid W_0)\ne0$. The minimal imaginary
exclusion is detected by nonvanishing of the coefficient
of $(T-1)^2$ in
\[
                         \det(TI-F^N\mid W_\chi\oplus W_{\bar\chi}).
 \tag{A35.27}
\]
On the odd coset there are always at least two eigenvalues
one for $F^N$. That coefficient is nonzero precisely when
their total algebraic multiplicity is two. These are
regular conjugacy-invariant polynomial conditions.
Each pulls back to a nonzero function on the irreducible
coset $F_*\mathcal H^0$ by the preceding constructions.
Their product is therefore nonzero. This proves that the
two required opens meet simultaneously, without a product
monodromy assertion.

The actual geometric image is Zariski dense in
$\mathcal H$; its intersection with the identity component
is dense there. It follows that an element of the actual
odd arithmetic coset meets both conditions. The
polynomials are continuous in the $\ell$-adic topology, so
an open congruence neighbourhood of this element continues
to satisfy them. Include both the quadratic constant-field
cover and the invariant determinant character in the
finite quotient defining this neighbourhood. The finite
quotient Chebotarev argument of \cite[Proposition~15.65]{TomeIIB} then gives a
closed point of odd degree in the desired conjugacy
classes. Repeating the argument after removing any
proper closed subset proves Zariski density. Thus for
these closed axes
\[
           \tau(W_0)=0,\qquad
           \tau(W_\chi\oplus W_{\bar\chi})=2,
           \qquad \tau(V)=3.
 \tag{A35.28}
\]
Here $\tau$ denotes the full generalized root-of-unity
multiplicity, with no semisimplicity assumption.

\paragraph{Actual lifting data and the sign conclusion.}
The product elliptic curve, its order-three action, the
bundle (A35.3), and the surface (A35.5) lift together over
the Witt vectors of the quadratic residue-field extension.
Use the same equation $y^2=x^3+1$, the Teichmuller lift of
$\zeta$, and the same product point bundles and surface.
The norm linearization and its descent lift as well.
For large $t$, relative Serre vanishing makes sections of
$I_SL$ lift modulo the maximal ideal. Taking each
character component is exact because $3$ is invertible.
Equivalently use the two $\mu_3$-weight direct summands of
the free section module over the Witt vectors of the
odd-degree field; their reduction is (A35.6). Hence the
actual selected pair lifts with all
these data. Smoothness of its proper special base and
of its two eigenmembers makes the corresponding relative
schemes smooth over the trait. The variable projector,
the tame self-adjoint idempotent
\[
          e=1-\frac{1+g+g^2}{3},\qquad u=g-g^2,
                   \qquad u^2=-3\quad\text{on }eV,
 \tag{A35.29}
\]
therefore have exactly the extending geometric and Hodge
meaning required in A34a. The base field has odd
degree over $\mathbf F_p$, so normalized finite-field
Frobenius reverses $u$. The prime $p\equiv2\pmod3$ is
unramified inert in $E_0$. Finally (A35.4) and $p\ge11$
verify the self-dual integral lattice conditions of that
corollary.

Apply A34a to $eV$ with its known positive subspace
equal to zero. Its potential Tate multiplicity is exactly
two by (A35.28); hence its entire actual algebraic space
is positive. The invariant block has potential Tate
space exactly $K$, whose Gram value is (A35.10).
Every algebraic invariant class is a rational multiple
of $w$: its coefficient is its rational intersection
with $w$ divided by $q(w,w)$. Thus it is positive too.
The two blocks are orthogonal and sum to $V$, proving
positivity on all of $A_B$.

If the algebraic image in $eV$ is nonzero, the actual
$u,F_s$ argument in A34a spans both residual
dimensions and gives a rational nondegenerate Gram
basis. Otherwise that image is zero. Together with the
line $K$, these alternatives prove the asserted
dimensions one or three. They do not decide whether
either of the two additional potential Tate eigenvectors
is algebraic.
\end{proof}

\paragraph{Sources.}
The tame alternating trace formula used in (A35.13) is
\cite[Theorem~3.2]{DeligneLusztig1976}. The character
moment estimate uses the weight bound for compact supports
\cite[Corollaire~3.3.4]{DeligneWeilII}. The weighted fourth
moments, the rank counts and the odd arithmetic coset
calculation are proved above.

The monodromy inputs are \cite[Theorems~1.4.2(5) and~1.4.6,
Lemmas~2.1.4--2.1.6]{KatzLAMMLF}. The nonzero local vanishing
cycles and their simultaneous quadratic inertia are
\cite[Exp.~XV, 3.4(i),(iii)]{SGA7II}, in odd characteristic.
The jet arguments and the Lefschetz condition on the original
pencil are proved above; they are not inferred from the
smoothness of the base.

These closed axes have two residual potential Tate
dimensions after their explicit positive line is removed.
Their sign follows from the imaginary-quadratic Frobenius
reversal and the quaternion packet calculation of A34, not
from the one-direction criterion A15. In Grothendieck's
terms this answers Question~\ref{q:axis} for a further
nonempty family: the axis term of
\cite[cote~44, scan~004, Th.~5]{GrothCote44}, with the
primitive restriction of scans~008--009. It does not prove
positivity for an arbitrary fixed axis, and it exhibits
neither a cycle of the wrong sign nor an algebraic
representative of every Tate eigenvector. No product-form
assertion of \cite[cote~16, scan~049]{GrothCote16} follows.

\section{The remaining rank-four sign is invisible to the comparison data}\label{sec:b16}
\label{sec:c44-a34b}

\paragraph{A34b: scope.}
The following is a formal rational-form and orthogonal-crystal diagnostic.
It is not an actual motive, family of varieties, or space of algebraic
cycle classes, and hence is not a counterexample to a geometric standard
conjecture. It tests the linear, integral, Hodge, and finite-field-descent
data used in A34. Those data allow an all-negative residual space of
rank four, both when the normalized Frobenius eigenvalues are $\pm1$
and when they are $\pm i$. Thus an exclusion of that case must use an
additional input beyond the comparisons proved there.

Put
\[
 E=\mathbf Q(I),\quad I^2=-3,\qquad
 B=(-3,-1)=E\oplus EJ,\quad J^2=-1,\quad Ja=\overline aJ.
\]
Let $\mathcal O=\mathbf Z[(-1+I)/2]$ and
$\mathcal R=\mathcal O\oplus\mathcal OJ$. This is an order in $B$.
On its rational vector space define the two symmetric forms
\[
 q_+(x,y)=\operatorname{Trd}(x\overline y),\qquad
 q_-(x,y)=-\operatorname{Trd}(x\overline y).
 \tag{A34b.1}
\]
Thus $q_\pm(x,x)=\pm2\operatorname{Nrd}(x)$.
In the basis $1,(-1+I)/2$ on each of the two $E$-summands,
the Gram matrix of $q_+$ is the orthogonal sum of two copies of
$\bigl(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\bigr)$.
Its determinant is $9$. The form $q_+$ is positive definite and
$q_-$ is negative definite of rank four.

Write $u=L_I$ for left multiplication by $I$. Consider either of
the following integral operators on $\mathcal R=E\oplus EJ$:
\[
 F_+(x+yJ)=\overline x+\overline yJ,
 \qquad
 F_-(x+yJ)=J(x+yJ)=-\overline y+\overline xJ.
 \tag{A34b.2}
\]
Both preserve both forms, satisfy $Fu=-uF$, and have finite order.
The two common rational characteristic polynomials are respectively
\[
             (t-1)^2(t+1)^2,\qquad (t^2+1)^2.
 \tag{A34b.3}
\]
Here $F_+^2=1$ and $F_-^2=-1$. Also $u^\dagger=-u$ for either
choice of sign of the form.

\paragraph{Finite-place comparisons, including the integral lattices.}
At every finite prime $\ell$ there is an element
$b_\ell\in\mathcal R\otimes\mathbf Z_\ell$ with reduced norm $-1$.
For odd $\ell$, choose $x,y\in\mathbf Z_\ell$ with
$x^2+y^2=-1$ and take $b_\ell=x+yJ$.
Such a pair exists: over $\mathbf F_\ell$ the sets of squares and
$-1$ minus the squares each have $(\ell+1)/2$ elements, so they
intersect. At least one coordinate of a resulting solution is
nonzero. Fixing the other coordinate, the nonzero partial
derivative is a unit; successive correction of that coordinate
modulo $\ell^n$ lifts the solution. At $\ell=2$, take
\[
                  b_2=2+tI,\qquad t^2=-5/3.
 \tag{A34b.4}
\]
The indicated $2$-adic unit has a square root since $-5/3\equiv1
\pmod8$: given an odd solution modulo $2^n$, $n\ge3$, adding
$0$ or $2^{n-1}$ changes its square by $0$ or $2^n$ modulo
$2^{n+1}$, giving a compatible convergent sequence.
Thus $\operatorname{Nrd}(b_2)=4+3t^2=-1$.
In every case $b_\ell^{-1}=-\overline{b_\ell}$ belongs to the
same order. Right multiplication by $b_\ell$ therefore gives an
integral isometry
\[
 (\mathcal R\otimes\mathbf Z_\ell,q_+)
             \xrightarrow{\ \sim\ }
 (\mathcal R\otimes\mathbf Z_\ell,q_-).
 \tag{A34b.5}
\]
It commutes with the left $E$-action. For $F_-=L_J$ it also
commutes with $F_-$ at every prime. Thus in the $\pm i$ example
even the two indicated operators are preserved by all finite-place
comparisons. For $F_+$ this extra compatibility at $2$ is not
needed: A34 requires the Betti comparisons to intertwine $E$,
and does not posit a Betti Frobenius operator. The special-fibre
operators $F_+$ themselves are the same rational operator at all
coefficient primes.

\paragraph{Absolute crystal and genuine finite-field descent data.}
Fix $p\ge7$ with $p\equiv2\pmod3$, and fix an odd $f$.
Set $W=W(\overline{\mathbf F}_p)$, $K=W[1/p]$ and
\[
 M=\mathcal R\otimes W,\quad D=M[1/p],\quad
 q_D=q_-,\quad \Phi=1\otimes\sigma.
 \tag{A34b.6}
\]
The lattice $M$ is self-dual because $p\nmid9$. It is stable under
$u$ and $\Phi$. The latter is a semilinear isometry commuting with
both choices of $F$. All normalized slopes and elementary-divisor
exponents are zero, so $H=S=0$ and
\[
     D^{\Phi=1}=(\mathcal R\otimes\mathbf Q_p,q_-).
 \tag{A34b.7}
\]
In particular its Hasse invariant is $+1$, as predicted by \cite[Proposition~15.40]{TomeIIB}.

This is also compatible with the full finite-field descent relation,
not just with the valuations of the Frobenius eigenvalues. Let
$m=2$ for $F_+$ and $m=4$ for $F_-$, and on
$\mathcal R\otimes W(\mathbf F_{p^{fm}})$ put
\[
                       \delta=F^{-1}\sigma^f.
 \tag{A34b.8}
\]
Its $m$th power is the identity. It is the semilinear descent datum
for the finite unramified extension of degree $m$ over
$W(\mathbf F_{p^f})$. Finite etale descent therefore gives a free
self-dual lattice $M_f$ over $W(\mathbf F_{p^f})$, whose extension
to $W$ is $M$. Since $F$ has rational matrices, $\Phi$ commutes
with $\delta$ and preserves $M_f$. On this descended module,
\[
                            \Phi^f=F.
 \tag{A34b.9}
\]
Indeed, $\delta v=v$ means $\sigma^fv=Fv$.
Furthermore $\delta u\delta^{-1}=-u$, so the geometric $E$-action
is defined after the quadratic extension. Its integral order-three
generator $g=(-1+u)/2$ satisfies
$\delta g\delta^{-1}=g^{-1}$, exactly as in the inversion pattern
of A34a. No claim that this formal descent comes from a variety
is made.

\paragraph{Hodge data and the missing real sign.}
Give $(\mathcal R\otimes\mathbf Q,q_+)$ the pure weight-four Hodge
structure of type $(2,2)^4$. The signed primitive form is a
polarization, and the $E$-action is by Hodge endomorphisms.
Its $p$-lattice is self-dual. The normalized Hodge multiplicities
are $h_0=4$ and $h_a=0$ for $a\ne0$, agreeing with (A34b.6).
Equivalently the unnormalized crystal is $p^2\Phi$ and has all
Hodge and Newton slopes equal to two. The filtration with
$\operatorname{Fil}^2=D$ and $\operatorname{Fil}^3=0$ is weakly
admissible: every subisocrystal has equal Hodge and Newton
numbers. The unnormalized finite-field Frobenius has eigenvalues
$p^{2f}$ times those in (A34b.3), so it has the required purity.
Take $T=(\mathcal R\otimes\mathbf Q,q_-)$ as a \emph{formal}
rational space in the role of the full potential Tate part, and
take its scalar extensions as all special-fibre realizations.
Equations (A34b.5)--(A34b.9) give their common rational pairings,
operators and absolute fixed-space identification. The designation
of $T$ does not manufacture algebraic cycle representatives.

All these forms and lattices meet the stated comparison constraints,
but $T$ has negative index four. In the $F_-$ example, the adjoint
on the quaternion endomorphism algebra is the canonical involution
for both $q_+$ and $q_-$; its positive adjoint trace form consequently
does not distinguish the two signs either. The missing invariant
is the ordered real sign of the scalar multiplying the definite
quaternion norm form. Its local reduced-norm classes at every
finite prime are trivial, as proved explicitly above. A global
rational change of basis cannot remove the sign, since the two
real forms have opposite definite signatures.

It shows why the finite-place, integral, Hodge and descent tests
above do not by themselves exclude the all-negative rank-four case:
geometric or motivic positivity would be an additional input. It
gives neither a counterexample to that positivity nor a new closed
axis.

For the descent step see \cite[Tags~023N and~05B2]{Stacks}
(descent of modules and finite local freeness). The perfect
pairing and its inverse descend as morphisms. This limits one
approach to Question~\ref{q:axis}; it proves no failure of that
geometric sign or of \cite[cote~16, scan~049]{GrothCote16}.

\section{The quaternion correspondence need act only on the non-Tate space}\label{sec:b17}
\label{sec:c44-a36}

The extending imaginary-quadratic action in A34 is stronger
than the arithmetic proof needs. What must have an actual Betti
and integral crystalline comparison is the whole quadratic block.
The skew correspondence itself may exist only on the special
fibre, and may vanish on the entire potential Tate space.
The distinction is useful because it avoids both an extending
Tate projector and any assertion that a numerical polarization
is the geometric pairing.

\begin{theorem}[A36: a special-fibre non-Tate correspondence suffices]\label{res:A36}
Let $p$ be odd, $f$ odd, and $d$ a positive squarefree integer
such that $p$ is unramified and inert in
$E=\mathbf Q(\sqrt{-d})$.
Let a signed geometric primitive cohomology block of weight
$2r$ over $\mathbf F_{p^f}$ have the following data.
\begin{enumerate}
\item A nondegenerate rational Betti form $q_{\rm B}$ from an
actual mixed-characteristic lift, with its Hodge--Riemann sign,
and isometries
$q_{\rm B}\otimes\mathbf Q_\ell\simeq q_\ell$ for every $\ell\ne p$.
The rational $p$-adic form $q_{\rm B}\otimes\mathbf Q_p$
has a self-dual $\mathbf Z_p$-lattice.
\item An absolute normalized orthogonal crystal
$(D,q_D,\Phi)$ with a self-dual
$W(\overline{\mathbf F}_p)$-lattice $M$.
Writing $H=\sum_{a>0}a h_a$ for its positive elementary-divisor
sum, assume the actual Hodge comparison gives
\[
           \epsilon_\infty(q_{\rm B})=(-1)^H.
 \tag{A36.1}
\]
In particular this holds when the elementary-divisor
multiplicities are the Hodge numbers of the primitive block.
\item Normalized geometric Frobenius $F$ is an isometry and
has one common rational characteristic polynomial in all
$\ell$-adic and crystalline realizations, with all complex
eigenvalue absolute values equal to one. Its relation with
absolute crystalline Frobenius is the one in A34:
$F$ is linear, commutes with $\Phi$, and its eigenvalue
valuations divided by $f$ are the slopes of $\Phi$.
\item There is a nondegenerate rational space $T$ of actual
cycle classes which spans the full generalized potential
Tate space in every realization. Its crystalline classes
identify $T\otimes\mathbf Q_p$ with a subspace of
$D_0^{\Phi=1}$.
\item Let $U$ be the non-Tate generalized primary complement.
There is one actual special-fibre rational algebraic
correspondence inducing on $U$, in every realization, an
operator $u$ with
\[
               u^\dagger=-u,\qquad u^2=-d,
               \qquad Fu=-uF.
 \tag{A36.2}
\]
No action of $u$ on $T$ is required. No extension of this
correspondence or of the projector onto $U$ is required,
and $u$ need not preserve any integral lattice.
\end{enumerate}
Then the negative index of the actual rational intersection
form $q_T$ is divisible by four. A positive subspace of $T$
of codimension at most three consequently makes $q_T$
positive definite.

The identities in (A36.2) are simultaneous realization
conditions. Identities of the actual correspondences in
the Chow category suffice. Their validity in one cohomology
theory alone is not extended to all realizations.
\end{theorem}

\begin{proof}
If $T=0$ there is nothing to prove. The root-of-unity and
non-root-of-unity generalized primary spaces are orthogonal,
since the pairing pairs only reciprocal eigenvalues.
Their common cohomological projectors are rational
polynomials in $F$, obtained by the Chinese remainder
theorem from the common characteristic polynomial.
Thus, if desired, replace the given correspondence by
$P_UuP_U$. It is then zero on $T$ and still satisfies
(A36.2) on $U$ in every realization. These are actual
polynomial correspondences with common cohomological
idempotent realizations; no Chow-idempotence assertion is
needed. Absolute crystalline Frobenius commutes with this
degree-zero algebraic correspondence by naturality.

\emph{The non-Tate calculation uses no Betti action.}
Replace $F$ by its rational Jordan semisimple part $F_s$,
using the common polynomial as in A34, and put
$z=F_s-F_s^{-1}$ on $U$. Then $u^2=-d$, $z^2=c$,
$uz=-zu$, and
\[
                 u^\dagger=-u,\quad z^\dagger=-z,
                       \quad (uz)^\dagger=-uz.
 \tag{A36.3}
\]
The eigenvalues of $F_s$ occur in distinct quartets
$\{\lambda,-\lambda,\lambda^{-1},-\lambda^{-1}\}$.
Consequently the algebra generated by $c$ is a product of
totally real fields $C_i$, with totally negative distinguished
elements $c_i$ and packet ranks $4m_i$.

For clarity, the local form calculation can be made directly.
Trace duality gives a $C_i$-bilinear symmetric form $b$.
For any $v$ of nonzero norm $a$, the four vectors
$v,uv,zv,uzv$ are pairwise orthogonal with respective norms
\[
                         a,\quad da,\quad -c_i a,\quad -dc_i a.
 \tag{A36.4}
\]
Their span and its orthogonal complement are stable under
$u,z$. Induction gives scalar multiples of the quaternion
norm form $n_i=\langle1,d,-c_i,-dc_i\rangle$, including
split quaternion algebras and repeated packets. For every
finite local extension $L/k$ of degree $e$,
\[
 \begin{split}
 \det\operatorname{Tr}_{L/k}(a n_i)&\in k^{\times2},\\
 \epsilon_k\bigl(\operatorname{Tr}_{L/k}(a n_i)\bigr)
       &=(-1,-1)_k^e(-d,N_{L/k}c_i)_k.
 \end{split}
 \tag{A36.5}
\]
Indeed write the trace form as $\theta\perp d\theta$,
where $\theta=\operatorname{Tr}_{L/k}\langle a,-ac_i\rangle$
has rank $2e$ and determinant $(-1)^eN(c_i)$ modulo squares,
and expand the diagonal Hilbert symbols. In particular the
invariant is independent of every unknown scalar $a$.

Define the positive rational comparison form
\[
        N^+=\mathop{\perp}\limits_i
                \bigl(\operatorname{Tr}_{C_i/\mathbf Q}n_i\bigr)^{m_i}.
 \tag{A36.6}
\]
It has square determinant. For each $\ell\ne p$, (A36.5)
shows that the actual $U_\ell$ has the same determinant
and Hasse invariant as $N^+\otimes\mathbf Q_\ell$.
This is only a special-fibre calculation; $u$ was not
applied to $V_{\rm B}$ at any point.

\emph{The central non-Tate part descends by absolute Frobenius.}
Both $u$ and $F_s$ commute with $\Phi$, so they act on
the actual fixed space $D_0^{\Phi=1}$, with (A36.2)--(A36.3)
on its non-Tate orthogonal complement to $T$.
Apply the same norm calculation there. If $N_0^+$ denotes
the factors in (A36.6) with $p$-adic $c_i$-valuation at
least zero, this gives
\[
    D_0^{\Phi=1}=T_{\mathbf Q_p}\perp U_0,\qquad
    \det U_0\in\mathbf Q_p^{\times2},\qquad
    \epsilon_p(U_0)=\epsilon_p(N_0^+).
 \tag{A36.7}
\]
The remaining factors have $v_p(c_i)<0$. Each corresponding
quartet has two positive absolute slopes
$-v_p(c_i)/(2f)$. For
$S=\sum_{\lambda>0}\lambda\dim D_\lambda$ it follows that
\[
       \sum_{i,\,v_p(c_i)<0}m_i v_p(Nc_i)=-fS.
 \tag{A36.8}
\]
At an odd inert prime $(-d,x)_p=(-1)^{v_p(x)}$ and
$(-1,-1)_p=1$. Since $f$ is odd, the noncentral factors
of $N^+$ have Hasse invariant $(-1)^S$.
\cite[Proposition~15.40]{TomeIIB} applies to the whole integral crystal $M$, not
to an unproved integral projection onto $U$ or $T$.
It gives
\[
              \epsilon_p(T)=(-1)^H\epsilon_p(N^+).
 \tag{A36.9}
\]
This uses (A36.7), the invariant $(-1)^{H-S}$ of the
whole central fixed space, and (A36.8). It makes no
algebraicity assertion about $U_0$.

\emph{Real Hasse invariant and determinant.}
At every $\ell\ne p$, orthogonality and the square norm
determinants give
\[
 \epsilon_\ell(T)=\epsilon_\ell(q_{\rm B})\epsilon_\ell(N^+),
 \qquad
 \det T=\det q_{\rm B}\pmod{\mathbf Q_\ell^{\times2}}.
 \tag{A36.10}
\]
The self-dual Betti $p$-lattice has Hasse invariant one.
Using (A36.1), positivity of $N^+$, and rational Hilbert
reciprocity in (A36.9)--(A36.10), exactly as in A34,
therefore gives
\[
                            \epsilon_\infty(T)=1.
 \tag{A36.11}
\]

It remains to prove that the negative index is even,
without putting a nonexistent $E$-action on $T$.
Both determinants in (A36.10) are rational. Their ratio
is a square in every $\mathbf Q_\ell$ except possibly
$\mathbf Q_p$. The deleted-one-place squareclass
injection used in A15 therefore makes this ratio
a square in $\mathbf Q$. To recall why, a nonsquare
rational ratio defines a nontrivial quadratic number
field; Chebotarev supplies an inert finite prime outside
the one excluded prime, where the ratio is not a square.
Hodge--Riemann makes the negative index of $q_{\rm B}$
even, so its ordinary determinant is positive. Hence
\[
                                \det T>0.
 \tag{A36.12}
\]
The negative index $b$ of $T$ is consequently even.
Its real Hasse invariant is then $(-1)^{b/2}$; (A36.11)
forces $4\mid b$. A positive subspace of codimension
at most three makes $b\le3$, proving the last assertion.
\end{proof}

\begin{corollary}[A36a: whole-variable actual-axis form]\label{res:A36a}
Let $B\subset X$ be a smooth $(L,L)$ axis in an abelian
sixfold over $\mathbf F_{p^f}$, with $p\ge7$, $f$ odd,
and $p\nmid\chi(X,L)$. On its whole variable middle
cohomology suppose that the full potential Tate space has
an actual nondegenerate rational cycle Gram certificate.
Suppose also that its non-Tate complement has a common
special-fibre algebraic correspondence satisfying (A36.2)
for a positive squarefree $d$ with $p$ inert in
$\mathbf Q(\sqrt{-d})$.

Then the actual algebraic variable form has negative index
divisible by four. In particular it is positive definite
if the certificate contains a known positive subspace of
codimension at most three. Neither the correspondence
$u$ nor the certificate is required to lift.
\end{corollary}

\begin{proof}
\cite[Proposition~15.13]{TomeIIB} supplies an embedded lift of the underlying axis,
without $u$ or the cycles. \cite[Proposition~15.29]{TomeIIB} and A33a give free
crystalline cohomology, the actual self-dual variable lattice,
the integral ambient orthogonal splitting, and its Hodge
elementary divisors. The same exterior-algebra argument
on the integral Betti lattice gives a self-dual
$\mathbf Z_p$-lattice, as in A34a. For the whole variable
space the positive Hodge sum is $956\chi(L)-50$, an even
integer. Thus all comparison and integral hypotheses of
A36 hold independently of the special correspondence.

Use the common variable correspondence
$P=\Delta_B-\kappa^*(L_h^2)^{-1}\kappa_*$ on all certificate
representatives and on $u$. The common Frobenius primary
projectors then isolate the stated spaces in every
realization. A nonzero rational Gram determinant proves
independence in every realization; the certificate's full
potential-Tate dimension proves that it spans there.
The common polynomial and purity are the geometric
comparison of A15 and A18b and the
Katz--Messing trace argument in A34a. Algebraic
crystalline classes are fixed by normalized absolute
Frobenius. A36 now applies.
As before, pairing with the rational nonsingular Gram
basis reconstructs rational coordinates for every further
algebraic class; no assumption $D(B)$ is introduced.
\end{proof}

\paragraph{Scope of the relaxation.}
The proof requires only the non-Tate quaternion relation on
the special fibre. It removes an extending-field-action
hypothesis and does not replace it by an extending Tate
projector. Its determinant argument uses the deleted-place
squareclass statement in the proof of
\cite[Corollary~4.4]{AnconaMarmora2025}; the crystalline and
local norm inputs are \cite[Proposition~15.40]{TomeIIB} and A34.

It does not produce $u$ from a reciprocal or even Frobenius
polynomial alone. Such a polynomial specifies stable
conjugacy data, whereas (A36.2) constrains the actual local
coefficient forms. It also does not make an arbitrary
subspace of the potential Tate block algebraic or
nondegenerate. The full cycle certificate in A36a must
be supplied, or a separate argument must prove the
all-or-nothing algebraicity used in A34a.

No closed-axis family with a correspondence that exists
only on the special fibre is constructed here. The tame
order-three family A35 already has a geometric extending
action.

\section{A geometric boundary of the quaternion method}\label{sec:b18}
\label{sec:c44-a36b}

\begin{proposition}[A36b: no automatic quaternion action]\label{res:A36b}
Take any of the actual closed axes selected in \cite[Theorem~15.1]{TomeIIB}, and retain its
nonzero residual primitive block $W$, its common algebraic projector
$P_W$, and normalized Frobenius $F$. Thus
\[
 \dim W=d=3600t^6-166,\qquad
 \operatorname{Spec}(F)=
 \{\lambda_1,\lambda_1^{-1},\ldots,
                         \lambda_{d/2},\lambda_{d/2}^{-1}\},
\]
and a product $\prod_i\lambda_i^{n_i}$ is a root of unity only when
every $n_i$ is zero. These are the maximal-connected-Frobenius-torus
axes of \cite[Theorem~15.1]{TomeIIB}, with their known positive variable class; no additional
assumption is made here.

For every positive integer $a$, the following statements hold.
\begin{enumerate}
\item $F^a$ has distinct eigenvalues and no eigenvalue which is a root
of unity. Its spectrum contains no pair $\{\mu,-\mu\}$.
\item The image on $W$ of all rational algebraic correspondences over
the algebraic closure is precisely the commutative algebra
\[
                  \operatorname{End}_{\rm alg}(W)=\mathbf Q[F].
 \tag{A36b.1}
\]
Here the left side means the image in the chosen Weil realization,
with the same equality in every such realization. It is not an
assertion that homologically trivial Chow correspondences vanish.
\item No nonzero linear operator on $W$ can satisfy
$uF^a=-F^a u$. In particular there is no faithful action on $W$ of a
quaternion algebra by geometric algebraic correspondences.
\end{enumerate}
Thus an anticommuting quaternion structure cannot be deduced merely
from the fact that a variety is a smooth fixed axis in an abelian
sixfold. This is a method boundary on actual axes, not a negative
intersection example; the axes in question already have the positive
form proved in \cite[Theorem~15.1]{TomeIIB}.
\end{proposition}

\begin{proof}
Suppose two eigenvalues of $F^a$ agree, or are negatives of one
another. In either case their quotient is a root of unity. In the
notation of the statement this is a relation between two of the
weights $e_i,-e_i$ of the maximal torus. Distinct weights give a
nonzero relation, contrary to \cite[Theorem~15.1]{TomeIIB}. Equal weights cannot give a
negative pair in characteristic zero. Similarly an eigenvalue which
is a root of unity would give a nonzero multiple of one weight as a
relation. This proves the first assertion. In particular $F^a$ is
regular semisimple and
\[
 \mathbf Q[F^a]=\mathbf Q[F],\qquad
 Z_{\operatorname{End}(W_\ell)}(F^a)
                       =\mathbf Q_\ell[F].
 \tag{A36b.2}
\]
The first equality follows because both rational algebras have
dimension $d$ and one is contained in the other. The second is the
centralizer of an operator with $d$ distinct eigenvalues. The same
argument works with the crystalline coefficient field.

Let $A$ be the action of a rational algebraic correspondence
$P_W\Gamma P_W$ over the algebraic closure. The finitely many
components of $\Gamma$ and the projector are defined over a finite
extension of the base field. Accordingly $A$ commutes with $F^b$ for
some positive integer $b$. By (A36b.2), over any coefficient field
it has a unique expression
\[
                         A=\sum_{i=0}^{d-1}c_i F^i.
 \tag{A36b.3}
\]
The coefficients are rational, as follows. Put
\[
 G_{ij}=\operatorname{Tr}_W(F^{i+j}),\qquad
 b_j=\operatorname{Tr}_W(AF^j),\qquad 0\leq i,j<d.
 \tag{A36b.4}
\]
All these numbers are rational intersection numbers of algebraic
correspondences. The projector vanishes on the other cohomological
degrees, and degree four is even, so the usual alternating
correspondence trace is the ordinary trace displayed here.
The matrix $G$ is the trace matrix of the finite etale algebra
$\mathbf Q[F]$. Equivalently it is the product of a Vandermonde
matrix on the distinct roots with its transpose. It is nonsingular.
The system $Gc=b$ therefore gives $c\in\mathbf Q^d$.
Conversely each rational polynomial in $F$, with $P_W$ on both
sides, is induced by an actual rational algebraic correspondence.
This proves (A36b.1), without a new appeal to a Tate conjecture or
to numerical--homological equivalence.

Finally $uF^a=-F^a u$ sends the $\mu$-eigenline into the
$-\mu$-eigenspace. That space is zero by the first assertion, so
$u=0$. Quite independently, a nonzero unital action of a quaternion
algebra would embed a noncommutative simple algebra into the
commutative algebra (A36b.1), which is impossible. This includes
split quaternion algebras. All arguments persist after any finite
extension of the field of definition.
\end{proof}

\paragraph{Why the canonical positive involution does not repair this.}
Purity gives the positive involution $F\mapsto F^{-1}$ on the
commutative algebra $\mathbf Q[F]$. Its positivity is a statement
about $\operatorname{Tr}(aa^\dagger)$ in that algebra. It does not
recover the coefficient of the geometric form on a simple
Frobenius component. Explicitly, on a one-dimensional space over
a CM field $C$ with maximal real subfield $C^+$, all forms
\[
          q_h(x,y)=\operatorname{Tr}_{C/\mathbf Q}(h x\bar y),
                       \qquad h\in(C^+)^\times,
 \tag{A36b.5}
\]
give the same adjoint $a^\dagger=\bar a$ to multiplication by $a$.
Choosing $h$ positive or negative at a real embedding changes the
real signature without changing that involution. Over a local
field the corresponding hermitian norm class likewise remains
extra information. Formula (A36b.5) is a statement about the method's
input, not a construction of geometrically negative algebraic
classes. The quaternion packet argument succeeds because its
four-dimensional norm form removes precisely this scalar dependence;
the commutative Frobenius algebra alone does not do so.

\paragraph{An automatic Artin doubling, and its exact limitation.}
There is an actual way to manufacture the anticommuting operator
without an automorphism of the original axis. Tensor a quadratic
cohomology block $(V,q,F)$ with the two-point Artin motive
$h^0(\operatorname{Spec}\mathbf F_{q^2})$ over $\mathbf F_q$.
In the geometric point basis its form and Frobenius are
\[
 q'=q\perp q,\qquad
 F'=\begin{pmatrix}0&F\\F&0\end{pmatrix},\qquad
 u=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
 \tag{A36b.6}
\]
The matrix units are actual correspondences on the two geometric
points, defined over the quadratic constant extension. Direct
multiplication gives
\[
              u^2=-1,\qquad u^\dagger=-u,\qquad uF'=-F'u.
 \tag{A36b.7}
\]
This supplies $\mathbf Q(i)$, not an arbitrary imaginary field.
For an application of the existing comparison the residue prime
must be odd and the other hypotheses of A34/A36, or the split-prime
version A37, must still be checked. In particular this construction
does not meet the unramified quadratic-field hypothesis of A41 at
two. It does not by itself supply a full nondegenerate cycle
certificate or repair a degenerate algebraic span.

If the original full potential Tate space is a nondegenerate actual
cycle space $T$, the new one is exactly $T\oplus T$: multiplying a
Frobenius eigenvalue by $-1$ does not change whether it is a root of
unity. Its actual form is $q_T\perp q_T$, and hence
\[
                       \nu(T\oplus T)=2\nu(T).
 \tag{A36b.8}
\]
Even when every remaining comparison hypothesis is satisfied, the
quaternion conclusion $4\mid\nu(T\oplus T)$ gives only
$2\mid\nu(T)$. This is the determinant parity already supplied by
A15/A17. It does not exclude a negative plane in the original
algebraic space. Thus the automatic Artin construction supplies the
algebra, but loses exactly the factor of two needed to settle the
sign in residual rank two or three.

\paragraph{Sources.}
The selected axes are those of \cite[Theorem~15.1 and
Lemma~15.49]{TomeIIB}, which rest on Chin's maximal-torus theorem
\cite[Theorem~5.7 and Corollary~5.8]{Chin2004}. For the difference
between a positive involution on the Frobenius algebra and a
geometric intersection form, see \cite[\S2]{MilneTateStandard2019}.
The countervariation of $h$ displayed above gives the elementary
verification needed here.

These observations leave Question~\ref{q:axis} open in general. A
different construction would have to control the local hermitian
coefficient forms, or supply a geometric input of the same strength,
without merely doubling the unknown sign.

\section{Split coefficient primes and the characteristic-five lattice}\label{sec:b19}
\label{sec:c44-a37}

\begin{theorem}[A37: the split-prime quaternion comparison]\label{res:A37}
In A34 or A36, replace the assumptions that $p$ is
unramified inert in $E=\mathbf Q(\sqrt{-d})$ and $f$ is odd
by the assumptions that $p$ is odd and split in $E$, with
arbitrary positive residue degree $f$.
Retain all the other hypotheses, including the actual
self-dual Betti and crystalline lattices and the full
potential-Tate cycle space $T$. Then the conclusions of
those theorems still hold: the negative index of $q_T$ is
divisible by four, and a positive subspace of codimension
at most three forces positivity.

This applies also in the setting of A36: the
special-fibre skew correspondence need exist only on
the non-Tate space $U$, and need not lift or preserve a
lattice. No action on the Tate space is required.
\end{theorem}

\begin{proof}
If $T=0$, the conclusion is immediate; otherwise $D_0\ne0$.
Only the rational $p$-adic comparison changes. All
non-Tate quaternion packets and the positive rational
comparison form $N^+$ are constructed exactly as in
A34, or in the non-Tate-only proof A36.

Choose $\alpha\in\mathbf Q_p^\times$ with $\alpha^2=-d$.
On $U$ the two $u$-eigenspace projectors have coefficients
in $\mathbf Q_p$:
\[
                     U=U_+\oplus U_-,
                    \qquad u|U_\pm=\pm\alpha.
 \tag{A37.1}
\]
Because $\alpha$ is fixed by the absolute Witt Frobenius,
and $u\Phi=\Phi u$, each eigenspace is an absolute
$F$-isocrystal. The linear geometric Frobenius $F$
anticommutes with $u$ and commutes with $\Phi$.
It therefore induces isomorphisms of absolute
$F$-isocrystals
\[
                          F:U_+\xrightarrow{\sim}U_-.
 \tag{A37.2}
\]
These isomorphisms preserve every normalized Newton
slope, not just the total dimensions.

Every nonzero slope of $D$ lies in $U$, because roots
of unity have valuation zero. If
\[
       S_+=\sum_{\lambda>0}\lambda
                    \dim_K(U_+\cap D_\lambda),
\]
then (A37.2) gives
\[
       S=\sum_{\lambda>0}\lambda\dim_KD_\lambda
                            =2S_+\in2\mathbf Z.
 \tag{A37.3}
\]
Here $S_+$ is an integer. One may take the determinant
of the entire positive-slope isocrystal inside $U_+$:
its slope is $S_+$ and is the valuation of the determinant
of a semilinear matrix over $K=W(\overline{\mathbf F}_p)[1/p]$.
The valuation group of $K$ is $\mathbf Z$. This argument
requires neither an integral $u$-stable lattice nor an
assumption about a filtered subobject.

At this split prime $-d$ is a square. The elementary
trace-Hasse formula proved in (A34.10) gives, for every
local packet, every scalar, and every multiplicity,
\[
    \epsilon_p\bigl(\operatorname{Tr}_{L/\mathbf Q_p}
           \langle a,da,-ac,-dac\rangle\bigr)
       =(-1,-1)_p^{[L:\mathbf Q_p]}(-d,Nc)_p=1.
 \tag{A37.4}
\]
All these packet determinants are squares. In particular
\[
         \epsilon_p(N^+)=\epsilon_p(N_0^+)
                           =\epsilon_p(N_{\ne0}^+)=1.
 \tag{A37.5}
\]
The same calculation applies directly on the actual
absolute fixed non-Tate space $U_0\subset D_0^{\Phi=1}$.
No inference from an unramified base extension back to
$\mathbf Q_p$ is used.

\cite[Proposition~15.40]{TomeIIB} gives
$\epsilon_p(D_0^{\Phi=1})=(-1)^{H-S}$.
Using (A37.3) and the orthogonal decomposition
$D_0^{\Phi=1}=T_{\mathbf Q_p}\perp U_0$ therefore yields
\[
                \epsilon_p(T)=(-1)^H
                              =(-1)^H\epsilon_p(N^+).
 \tag{A37.6}
\]
This is the same rational $p$-adic identity used in
(A34.16) and (A36.9), now with no condition on $f$.
The other finite-place comparisons, the self-dual
Betti $p$-lattice, and Hilbert reciprocity consequently
give $\epsilon_\infty(T)=1$ exactly as before.
For the A34 formulation the rational quadratic action
on $T$ makes its negative index even. For the A36
formulation, comparison of its determinant with the
positive Betti determinant at every finite prime other
than $p$, followed by the deleted-place squareclass
injection, gives that evenness. Thus in either formulation
the negative index is divisible by four, proving the
theorem and the positive-codimension consequence.
\end{proof}

\begin{corollary}[A37a: split-prime actual-axis criterion]\label{res:A37a}
Let the actual axis, polarization and order-three
automorphism satisfy the hypotheses of A34a,
except that
\[
                         p\equiv1\pmod3
 \tag{A37a.1}
\]
and the residue degree $f$ is unrestricted.
In particular retain the actual relation
$FgF^{-1}=g^{-1}$, the embedded lift of the given data,
$p\ge7$, and $p\nmid\chi(L)$.
Then the same conclusion holds: a known positive
$u,F$-stable algebraic span in the imaginary-quadratic
block, with at most two residual potential Tate
dimensions, makes its full algebraic form positive.
The complementary invariant block may be handled by
A19, exactly as in A34a.

The whole-variable criterion A36a likewise holds
when its coefficient prime is split, with arbitrary $f$,
under its hypothesis of a full cycle Gram certificate.
\end{corollary}

\begin{proof}
The actual integral, Hodge and common-realization
checks in A34a do not use inertness or odd residue
degree. The field $\mathbf Q(\sqrt{-3})$ is now split
at $p$. Its special linear Frobenius must still reverse
$u=g-g^2$; this is an explicit hypothesis, not a
consequence of the residue congruence. Apply A37
in place of A34. The residual two-dimensional
space is still irreducible under $u,F_s$, which generate
$(-3,1)=M_2(\mathbf Q_\ell)$ there. Thus the same
all-or-nothing algebraic spanning and rational Gram
repair supply the full $T$ exactly when needed. A
positive subspace of codimension two and the divisibility
by four finish the proof. For A36a, retain its
full Gram certificate and apply the non-Tate-only
version of A37 directly.
\end{proof}

\begin{proposition}[A37b: the integral axis splitting at $p=5$]\label{res:A37b}
The actual-axis integral and Hodge assertion A33a
holds with $p\ge5$ in place of $p\ge7$, under the same
condition $p\nmid\chi(X,L)$. Consequently the actual-axis
versions A34a, A36a and A37a have the same
range improvement whenever their other hypotheses hold.

In particular the actual family and every conclusion
of A35 also hold for $p=5$. It gives genuine
Lefschetz axes with a known positive line and two
remaining potential Tate dimensions in the imaginary
quadratic block, and proves their positivity.
No assertion for $p=2$ or $p=3$ is made by this extension.
\end{proposition}

\begin{proof}
The earlier exclusion of $5$ came from separately
forming spectral projectors for three Lefschetz
eigenvalues. The inverse itself does not require those
projectors.

Let $R$ be $\mathbf Z_p$ or
$W(\overline{\mathbf F}_p)$, and let $H^1$ be the free
rank-twelve module with the unimodular polarization
bivector $h$. This unimodularity follows from
$p\nmid\chi(L)$; the polarization degree is $\chi(L)^2$.
Write $L=L_h$ for multiplication by $h$ and
$\Lambda=\Lambda_h$ for contraction by its integral
inverse. On $\bigwedge^4H^1$ set
\[
                              A=\Lambda L.
 \tag{A37b.1}
\]
Over the fraction field its eigenvalues on
$L^2P^0,LP^2,P^4$ are $12,6,2$. Hence
\[
              A^3-20A^2+108A-144I=0.
 \tag{A37b.2}
\]
The integral module is free, so this rational
exterior-algebra identity is an identity over $R$.
For $p\ge5$, $144$ is a unit and
\[
                A^{-1}=\frac{A^2-20A+108I}{144}.
 \tag{A37b.3}
\]
This only inverts $2$ and $3$.

There is also an exact integral commutator calculation.
Let $H=[\Lambda,L]$, which acts by $6-k$ on degree
$k$. Then on degree four
\[
    A^2=\Lambda L\Lambda L
       =\Lambda(\Lambda L-H)L
       =\Lambda^2L^2-\Lambda HL
       =\Lambda^2L^2,
 \tag{A37b.4}
\]
because $L$ carries degree four into degree six, where
$H=0$. Thus
\[
                  (L^2)^{-1}=A^{-2}\Lambda^2
       :\bigwedge^8H^1\longrightarrow\bigwedge^4H^1.
 \tag{A37b.5}
\]
The displayed map is a left inverse by (A37b.4).
Its source and target are free of the same rank $495$;
equivalently their determinants multiply to a unit,
so it is the full inverse. No factor $5$ is inverted.

All subsequent arguments of A33a now apply
unchanged. The cohomology and Hodge freeness of
\cite[Proposition~15.29]{TomeIIB}, integral Poincare duality, and the above
integral ambient inverse give the self-dual actual
variable lattice. The same proof on Betti $p$-adic
cohomology gives its self-dual integral complement.
Mazur's identification uses the verified torsion-free
crystalline cohomology and Hodge spectral-sequence
degeneration; it has no further exclusion of $5$ in
this scope. In addition the fibre dimension is four,
strictly less than $5$. The orthogonal-crystal sources
in \cite[Proposition~15.40]{TomeIIB} require $p$ odd, which $5$ satisfies.
The Hodge sum $956\chi(L)-50$ and every rational
correspondence calculation are unaffected.

For the promised actual characteristic-five family,
repeat A35 with $p=5$ and $5\nmid t$.
The elliptic equation is smooth, $3$ remains invertible,
the order-three fixed points are etale, and the norm
polarization has $\chi(L)=(9t)^6$ prime to $5$.
The fixed-curve derivative ranks, the surface normal
rank-drop counts, and the uniform equivariant jet
surjections are valid in this characteristic. Ordinary
quadratic nodes and their simultaneous tame reflections
require $p\ne2$, not $p\ge7$.
The positive critical-point degree $7\int h^6$ can
be divisible by $5$ without making the transverse
critical scheme nonreduced; its reducedness comes
from the independently imposed jet conditions.
The exact character ranks, the fourth moments,
Katz's characteristic-zero monodromy criteria on
$\ell$-adic coefficients, and the finite-quotient
Chebotarev selection therefore remain valid.

The actual $j=0$ product, the surface, the norm bundle,
and the two $\mu_3$-weight sections still lift over
the same unramified Witt model. The just-proved
lattice calculation supplies the sole missing
characteristic-five input to A34a. Since $5$
is inert in $\mathbf Q(\sqrt{-3})$ and the selected
degree is odd, that criterion proves precisely the
sign and dimension conclusions in A35.
\end{proof}

\paragraph{Scope of the extensions.}
The split-prime argument retains the actual semilinear
descent datum. It does not obtain a rational Hasse
invariant merely by extending scalars to split a
quadratic field. Its evenness assertion (A37.3) is
an isocrystal determinant calculation on two
$\mathbf Q_p$-defined eigenspaces. The integral
improvement (A37b.3)--(A37b.5) is an exterior-algebra
identity over $\mathbf Z[1/6]$, not an appeal to an
unproved integral hard-Lefschetz theorem.

\section{Twisted cyclic axes at split primes}\label{sec:b20}
\label{sec:c44-a38}

The split-prime version A37 of the quaternion sign criterion
has actual geometric instances. Here the Frobenius reversal is
provided by a quadratic twist of the ambient abelian variety.
The descent of the defining sections differs from that in
A35, and the distinction is included explicitly in the proof.

\begin{theorem}[A38: split-prime axes with a positive three-dimensional span]\label{res:A38}
Let $p\ge7$ satisfy $p\equiv1\pmod3$. There are smooth
$(L,L)$ axes in abelian sixfolds over finite fields of odd
degree over $\mathbf F_p$ which are bases of genuine
Lefschetz pencils and for which the following hold.
\begin{enumerate}
\item Three explicit surface classes have primitive
projections spanning a positive definite space $K$ of
dimension three.
\item On $K^\perp$ inside the middle Gysin kernel the
generalized potential Tate multiplicity is exactly two.
These two dimensions form one imaginary-quadratic line,
with finite-field Frobenius reversing the field action.
The full variable potential Tate multiplicity is five.
\item The entire algebraic axis space is positive
definite, and has rational dimension either three or
five. No algebraicity assertion for the two possible
additional Tate directions is made.
\end{enumerate}
For every sufficiently large chosen polarization of the
form below, a Zariski-dense set of closed parameters of
odd degree has these properties. The sign is unconditional.
\end{theorem}

\begin{proof}
Let $E:y^2=x^3+1$ over $\mathbf F_p$, and fix
$\zeta\in\mathbf F_p$ of order three. Over an algebraic
closure put $\widetilde X=E^6$ and define
\[
      g=(\zeta,\zeta,\zeta,\zeta^{-1},\zeta^{-1},\zeta^{-1}),
      \qquad
      \tau(x_1,x_2,x_3,x_4,x_5,x_6)
                  =(x_4,x_5,x_6,x_1,x_2,x_3).
 \tag{A38.1}
\]
Then $\tau^2=1$ and $\tau g\tau=g^{-1}$. Let $X$ be
the quadratic twist of $E^6$ by $\tau$. It is an abelian
variety; equivalently it is
$\operatorname{Res}_{\mathbf F_{p^2}/\mathbf F_p}
 (E_{\mathbf F_{p^2}}^3)$. Under the geometric identification
with $E^6$, its finite-field Frobenius is the product of
$\tau$ with the ordinary coordinate Frobenius. Thus at
every odd-degree field it reverses $g$.

Choose a finite field $k/\mathbf F_p$ of odd degree and
$P\in E(k)$ with $\zeta P\ne P$. Such a choice exists:
the fixed subgroup has three geometric points, whereas
the numbers of points over odd-degree extensions tend
to infinity. We may enlarge $k$ by an odd-degree extension
once and fix this datum. The twist remains nontrivial as
a quadratic descent over $k$.

Let $S_0$ be the following translate of an abelian surface
in the geometric coordinates:
\[
 S_0=\{(x_1,P,0,x_4,P,0):x_1,x_4\in E\},
 \qquad S_i=g^iS_0\quad(i=0,1,2),
 \qquad Z=S_0\amalg S_1\amalg S_2.
 \tag{A38.2}
\]
These three surfaces are disjoint: their second-coordinate
offsets are the three distinct points $P,\zeta P,\zeta^2P$.
They avoid every point fixed by $g$, for the same reason.
The automorphism $\tau$ preserves $S_0$ and takes $S_i$
to $S_{-i}$. Coordinate Frobenius over $k$ fixes the
offsets. Hence $Z$ descends to $X/k$, and the Frobenius
permutation of its three geometric components is
\[
                             i\longmapsto-i.
 \tag{A38.3}
\]

Take $M=\boxtimes_{i=1}^6\mathcal O_E(3[0])$, its
$C_3$-norm $H$, and $L=H^t$ for a sufficiently large
integer $t$ prime to $p$. The product bundle and its
norm linearization are $\tau$-equivariant and descend
to the twist. On every $g$-fixed point the fibre character
of $H$ is trivial. Write
\[
          a=9t,\qquad h=a\sum_{i=1}^6\eta_i,
          \qquad c=\chi(X,L)=a^6,
          \qquad p\nmid c.
 \tag{A38.4}
\]
Over the quadratic extension of $k$ consider
\[
        \mathcal P=H^0(\widetilde X,I_ZL)_\chi
                         \oplus H^0(\widetilde X,I_ZL)_{\bar\chi}.
 \tag{A38.5}
\]
The twisted descent is $s\mapsto\tau^*\sigma(s)$, where
$\sigma$ is the coefficient automorphism of that quadratic
extension. Since $\sigma(\zeta)=\zeta$ and
$\tau g\tau=g^{-1}$, it interchanges the two section
weight spaces. Their dimensions agree by $\tau$.
Consequently (A38.5) descends to an affine parameter
space over $k$. An odd-degree rational parameter has a
pair of conjugate eigenmembers; their two-dimensional
span, pencil and common base are defined over its field.
After geometric base change the parameter space is still
the full direct sum in (A38.5). In particular no
$\tau$-invariance is imposed on an individual geometric
axis. Such an extra invariance would be a different
construction and is not used here.

\paragraph{Smoothness and the original pencil.}
The fixed locus now consists of $3^6=729$ points,
and the normal tangent character ranks there are $3,3$.
All these points are forced into the base, since the
bundle fibre character is trivial and both section
characters are nontrivial. Uniform equivariant jets
of $I_ZL$, obtained by the bounded-length Serre argument
of A35, give nonzero derivatives in both character
spaces at every one of these finitely many points.
They are independent. Along the free smooth surface
union $Z$, the two normal derivatives give an arbitrary
$2\times4$ matrix. Its rank-drop locus has codimension
three, greater than the dimension two of $Z$. Away
from $Z$ and the fixed points, the action is free and
the usual two-value plus derivative-rank-drop condition
has codimension seven in dimension six. Thus the
generic base is smooth. Each of the two eigenmembers
is smooth as well: at a free point singularity imposes
seven first-jet conditions, and at a fixed point its
available three-dimensional derivative is nonzero.

Every member is smooth along the base. Off the base,
the seven first-jet conditions for a singular point
of a specified member have a seven-dimensional
incidence parameter consisting of the point and the
member. Second jets exclude degenerate quadratic
parts. Two points in different free $g$-orbits in one
member would impose fourteen conditions on thirteen
variables, so are absent generically. Two points in
the same orbit would force two distinct members to
have zero first jet at one point, and hence both
generators to have zero first jet at a base point,
contradicting smoothness of the base. The character
ratio $\chi/\bar\chi$ has order three, so the
nonexceptional member parameters have free orbits.
The exceptional eigenmembers are smooth, as checked.
Finally $c_6(J^1L)=7h^6$ gives a nonempty finite
critical scheme of positive degree, exactly as in
A35. We have therefore obtained a nonempty descended
open $\Omega\subset\mathcal P$ of genuine original
Lefschetz pencils. Twisting introduced no simultaneous
node symmetry on any individual geometric pencil.

\paragraph{The positive orbit of surfaces.}
The three surfaces are parallel translates with
varying coordinates $1,4$. Let $Q_0=\{1,4\}$ and
$R_0=\{2,3,5,6\}$. The class
\[
 \alpha=\frac1{12a^2}\left(
    3\eta_1\eta_4
    -\sum_{i\in Q_0,\ j\in R_0}\eta_i\eta_j
    +\sum_{i<j,\ i,j\in R_0}\eta_i\eta_j\right)
 \tag{A38.6}
\]
satisfies $h^2\alpha=[S_i]_X$ for each $i$.
Put $w_i=[S_i]_B-\kappa^*\alpha$ and
$K=\operatorname{span}_{\mathbf Q}\{w_0,w_1,w_2\}$.
The same squarefree calculation as A35, together with
the disjointness of the supports, gives its exact Gram
matrix
\[
                     6a^2 I_3-\frac1{4a^2}J_3.
 \tag{A38.7}
\]
Its two eigenvalues on the augmentation space are
$6a^2$, and its invariant eigenvalue is
$6a^2-3/(4a^2)>0$. In particular all three classes
are independent. The group $C_3$ acts regularly on
$K$, and normalized Frobenius acts by (A38.3), with
eigenvalues $1,1,-1$. Both the pairing and its rational
Gram projector commute with these actions. The invariant
part $K_0$ has dimension one; the imaginary part $K_E$
has dimension two and is positive, $g$-stable and
Frobenius-stable.

\paragraph{Exact variable ranks.}
The character multiplicities of $H^1(\widetilde X)$
are $(0,6,6)$. The traces of $g$ on exterior degrees
zero through four are the first five coefficients of
$(1-z+z^2)^6$, namely
\[
                            1,-6,21,-50,90.
 \tag{A38.8}
\]
Since the fixed locus of the base is all 729 fixed
points, the tame fixed-point formula gives its
alternating trace at $g$ equal to 729. The ordinary
Euler characteristic is $3600c$. Subtracting lower
and upper ambient cohomology and the ambient middle
part as in A35 gives
\[
      \operatorname{Tr}(g\mid V)=729-90-2(1+6+21+50)=483,
      \qquad \dim V=3600c-165.
 \tag{A38.9}
\]
Thus
\[
       \dim V_0=1200c+267,
       \qquad \dim V_\chi=\dim V_{\bar\chi}=1200c-216.
 \tag{A38.10}
\]
On $W=V\cap K^\perp$ the invariant rank is
$1200c+266$, which is even, and each character rank
is $1200c-217$, which is odd. All exceed eight.

\paragraph{Moments, reflections and geometric monodromy.}
Over the quadratic constant-field extension the action
and all three centres are individually defined.
Remove $Z$ and the 729 fixed points, and divide by
$C_3$. The resulting smooth connected sixfold $Y$
has a connected finite etale $C_3$-torsor above it.
Four-point evaluation of (A38.5) onto the descended
rank-two bundle is onto, by the same twelve-point
equivariant evaluation used in A35. Thus the centred
zero indicators have Bernoulli parameter $Q^{-2}$
and are four-wise independent.

For the invariant character their exact normalized
fourth moment tends to three. For either nontrivial
character, with weights $w_y\in\mu_3$, the exact
formula is
\[
 \mathbf E\left|\sum_yw_y(I_y-Q^{-2})\right|^4
     =2M_Q^2\sigma^4+\left|\sum_yw_y^2\right|^2\sigma^4
                         +M_Q(\mu_4-3\sigma^4),
 \tag{A38.11}
\]
with the notation of (A35.18). The connected torsor
gives $M_Q=Q^6+O(Q^{11/2})$ and
$\sum_yw_y^2=O(Q^{11/2})$, so division by $Q^8$ gives limit two.

The trace comparison is the same cancellation
$N_j(B)-Q^{-2}N_j(X)$ as in (A35.21). The removed
fixed points contribute only $O(1)$. There is one
changed surface contribution which must be retained:
over the quadratic split field the torsor
$Z\to Z/C_3=S_0$ is split, because its three
components are individually rational. Its character
weighted count is $\#S_0(\mathbf F_Q)$ for
\emph{each} character, and its removal subtracts
\[
                 (1-Q^{-2})\#S_0(\mathbf F_Q)
                                      =Q^2+O(Q^{3/2}).
 \tag{A38.12}
\]
This removes precisely the one weight-four constant
line in each character of the regular representation
$K$. Hence the mock traces approximate those of
$W_0,W_\chi$ with uniform error $O(Q^{3/2})$.
The nonnegative moment argument of A35, including
the simultaneous-phase limsup for invariant tensors,
therefore gives exact fourth monodromy moments
three and two respectively.

Prescribing one free orbit of three ordinary double
points away from $Z$ and the fixed locus gives a
regular one-parameter smoothing. Independent second
jets and the same rank counts give no other
singularities. Its three nonzero, pairwise orthogonal
vanishing cycles are the regular representation of
$C_3$, and are orthogonal to the ambient image and
to $K$. One inertia element is a reflection on
$W_0$ and an order-two pseudoreflection on
$W_\chi$. Katz's criteria therefore give
\[
             G_0=O(W_0),\qquad G_\chi\supset SL(W_\chi).
 \tag{A38.13}
\]
All moment, purity and reflection inputs are those
of A35; the three-centre subtraction
(A38.12) is the only new trace term.

\paragraph{Odd arithmetic selection.}
An odd-degree Frobenius on the descended family
reverses the two character spaces. Its matrix on
their sum is
$\bigl(\begin{smallmatrix}0&A\\A^{-t}&0\end{smallmatrix}\bigr)$.
Their common rank is odd by (A38.10) after removing
$K$, so $+1,-1$ are forced. The block construction
(A35.25) shows that every anti-$SL$ coset contains
an open avoiding any other prescribed finite set
of roots of unity, with those two eigenvalues
simple. The even-dimensional invariant block has
an open avoiding the same finite set of roots of
unity in its determinant-one component. Multiplying an odd arithmetic element
by the geometric node reflection if needed selects
that component without changing oddness.

The projections of the connected joint geometric
group dominate $SO(W_0)$ and contain $SL(W_\chi)$.
The two polynomial exclusions therefore meet in
the irreducible connected coset; no product
monodromy assertion is required. Bound orders by
$2(3600c-165)^2$, take one common exponent, and use
the determinant test on $W_0$ and the coefficient
of $(T-1)^2$ for the $N$th power on the two-character
block, exactly as in (A35.26)--(A35.27). A finite
congruence quotient retaining the quadratic
constant-field cover and determinant character
then gives, by Chebotarev, a Zariski-dense set of
odd-degree closed points with
\[
                   \tau(W_0)=0,
             \qquad\tau(W_\chi\oplus W_{\bar\chi})=2.
 \tag{A38.14}
\]
Adding the Frobenius-finite regular space $K$
gives $\tau(V)=5$.

\paragraph{Integral lifting and positivity.}
Lift the same elliptic equation, its cube-root
automorphism, and the triple-swap involution over
Witt vectors. The twist is defined by finite etale
quadratic descent, so is an actual abelian scheme.
Smoothness of $E$ lifts $P$ to a point over the
Witt vectors of $k$. The product point bundles,
norm linearization and all three surface centres
then lift with their $g,\tau$ actions. For large
$t$, relative Serre vanishing and tame averaging
lift the two character section modules. Their
exchange descent gives a free descended module,
whose reduction is (A38.5); thus the actual
selected pair also lifts. The resulting proper
base and eigenmembers are smooth over the trait
because their special fibres are smooth.

The actual block
$eV=(1-(1+g+g^2)/3)V$ has its extending skew
operator $u=g-g^2$, with $u^2=-3$. Its known
positive subspace is $K_E$. Its residual
potential Tate multiplicity is two by (A38.14).
Here $p$ splits in $\mathbf Q(\sqrt{-3})$,
but the split-prime criterion A37 applies:
absolute Frobenius preserves the two quadratic
eigenspaces and the linear reversing Frobenius
identifies them, making the positive Newton
sum even. The ordinary Hilbert-symbol packet
calculation then supplies the same sign conclusion.
The integral hypotheses hold by $p\ge7$ and
$p\nmid c$ in (A38.4). Consequently the whole
algebraic space in $eV$ is positive.

The invariant algebraic space is exactly the
positive line $K_0$, since its residual potential
Tate part is zero. Rational Gram inversion
identifies any other invariant algebraic class
with a rational multiple of that line. Orthogonal
summation proves positivity on $A_B$. The residual
two-dimensional algebraic image is either zero
or the entire imaginary-quadratic line by the
actual $u,F_s$ argument of A34a, unchanged in
A37. This gives dimensions three or five as
claimed, without a Tate conjecture.
\end{proof}

\paragraph{Sources.}
This is the split-prime extension of the quaternion
argument of A34--A35. The general inputs are those
of A35: the tame Deligne--Lusztig Euler formula,
the weights of Weil~II for compact supports, Katz's
fourth-moment criteria and the nonzero node cycles
of SGA~7. The section descent, the centre Gram
matrix, the rank changes and all new boundary terms
are proved here. The sign conclusion uses A37 only
in the split-prime setting just stated.

This answers Question~\ref{q:axis} for further
axes. There is no assertion for every fixed axis
and no product-form conclusion for
\cite[cote~16, scan~049]{GrothCote16}.

\section{The order-four variable block in characteristic three}\label{sec:b21}
\label{sec:c44-a39}

\begin{proposition}[A39: an integral eigenspace without the ambient inverse]\label{res:A39}
Let $X/\mathbf F_{3^f}$ be an abelian sixfold, with $f$ odd,
let $L$ be ample, and let
$\kappa:B\hookrightarrow X$ be a smooth intersection of two
members of $|L|$. Let $g$ be an order-four geometric
automorphism of $(X,L,B)$ such that
\[
             g^2=[-1]_X,\qquad FgF^{-1}=g^{-1}
                 \quad\hbox{on cohomology},
 \tag{A39.1}
\]
where $F$ is normalized geometric Frobenius.
Suppose the given data admit an actual smooth embedded
mixed-characteristic lift, including $g$, the ample bundle,
and the relation $g^2=[-1]$. Set
\[
 V=\ker\bigl(\kappa_*:H^4(B)(2)\longrightarrow H^8(X)(4)\bigr),
 \qquad e=\frac{1-g^2}{2},\qquad u=g|eH^4(B).
 \tag{A39.2}
\]
The harmless Tate twists here record normalized weights;
the pairing on $V$ is the actual intersection form
$q(x,y)=\int_Bxy$.

Then
\[
                         eH^4(B)=eV
 \tag{A39.3}
\]
in every realization. This block has a self-dual integral
crystalline lattice at $3$, a self-dual Betti
$\mathbf Z_3$-lattice, and the Hodge--Frobenius
elementary-divisor comparison required in A34.
The action $u$ preserves the crystalline lattice and
satisfies
\[
                    u^2=-1,\qquad u^\dagger=-u,\qquad Fu=-uF.
 \tag{A39.4}
\]
All characteristic polynomials of $F$ on this block
are one common rational polynomial, including the
crystalline realization. Its eigenvalues are pure
of normalized weight zero.

No condition $3\nmid\chi(X,L)$ and no integral inverse
of the ambient map $L_h^2:H^4(X)\to H^8(X)$ is needed
for these assertions.
\end{proposition}

\begin{proof}
We first identify the actual integral subspace.
The automorphism $[-1]$ acts by $(-1)^j$ on $H^j(X)$,
because the cohomology of an abelian variety is the
exterior algebra on $H^1$. In particular, $e$ kills
both $H^4(X)$ and $H^8(X)$. Equivariance of Gysin gives
\[
                        \kappa_*e=e\kappa_*=0.
 \tag{A39.5}
\]
This proves (A39.3) directly. The same calculation is
valid for the actual generic lift and its Betti
realization.

This is also a primitive block for $h_B=\kappa^*c_1(L)$.
Indeed weak Lefschetz identifies $H^2(B)$ with
$\kappa^*H^2(X)$. If $x\in eH^4(B)$ and $y\in H^2(B)$,
the class $h_By$ is ambient, so
$\int_B xh_By=0$ by (A39.5) and the projection formula.
Poincare duality implies $h_Bx=0$.
Thus Hodge--Riemann applies to the actual primitive
pairing on the Betti block, with positive sign in
codimension two.

The Hodge modules of the embedded lift are free,
commute with base change, and have a degenerating
Hodge--de Rham spectral sequence by \cite[Proposition~15.29]{TomeIIB}.
That proposition has no restriction on the residue
characteristic or on the ramification of the trait:
its exterior resolution uses divided powers.
In particular, in every degree
\[
                  \dim H^j_{\rm dR}(B)=b_j(B).
 \tag{A39.6}
\]
Rational crystalline comparison identifies
$\operatorname{rank}_W H^j_{\rm cris}(B/W)$ with
$b_j(B)$, where $W=W(\overline{\mathbf F}_3)$.
If $t_j$ is the number of nonzero torsion invariant
factors in that crystalline cohomology, derived
base change over the DVR gives
\[
 \dim H^j_{\rm dR}(B)=b_j(B)+t_j+t_{j+1}.
 \tag{A39.7}
\]
Consequently all these crystalline modules are
torsion free. Integral Poincare duality makes
\[
                         M=H^4_{\rm cris}(B/W)
 \tag{A39.8}
\]
a self-dual cup-product lattice.

Since $2$ is a unit in $W$, $e$ is an integral
idempotent on $M$. The automorphism $g$ is an isometry,
and $g^2$ is its own inverse, so $e^\dagger=e$.
It follows that
\[
                         M=eM\perp(1-e)M
 \tag{A39.9}
\]
is an integral orthogonal decomposition into free
self-dual lattices. This uses the full middle lattice
and bypasses the ambient Lefschetz map altogether.
The lattice $eM$ is stable under $g$. On it $g^2=-1$
and $g^\dagger=g^{-1}=-g$, proving the first two
identities of (A39.4).

For the Betti lattice, integral weak Lefschetz
identifies $H_3(B_{\mathbf C},\mathbf Z)$ with
the free group $H_3(X_{\mathbf C},\mathbf Z)$.
The universal coefficient theorem therefore makes
$H^4(B_{\mathbf C},\mathbf Z)$ torsion free, and
integral Poincare duality makes its middle
intersection form unimodular. The same integral
self-adjoint projector $e$ over $\mathbf Z_3$
splits off a self-dual lattice in $eH^4_{\rm B}$.
Smooth proper comparison identifies the special
$\ell$-adic block with this actual Betti block,
including its form and $g$-action, for every
$\ell\ne3$.

We spell out the small-characteristic Hodge input.
Mazur's elementary-divisor theorem assumes
torsion-free crystalline cohomology and degeneration
of the Hodge spectral sequence. Under those hypotheses
it identifies the Frobenius Hodge filtration with the
geometric Hodge filtration. There is no additional
assumption $\dim B<p$. That inequality is a sufficient
condition for a separate degeneration theorem and
is unnecessary after (A39.6)--(A39.7) and \cite[Proposition~15.29]{TomeIIB}.
All the comparisons are natural for $g$.
Taking the integral direct summand $e$ in the free
Hodge modules and in (A39.9) therefore gives the
same elementary-divisor statement on $eM$ itself.

For normalized absolute Frobenius $\Phi=3^{-2}\Phi_{\rm cris}$,
its elementary exponents on $eM$ are $j-2$, with
multiplicity $h^{j,4-j}(eH^4_{\rm B})$. If
\[
 H_e=h^{3,1}(eH^4_{\rm B})+
                         2h^{4,0}(eH^4_{\rm B}),
 \tag{A39.10}
\]
then Hodge--Riemann gives
\[
 b_-(q_{e,\rm B})=2h^{3,1}(eH^4_{\rm B}),
 \qquad
                 \epsilon_\infty(q_{e,\rm B})=(-1)^{H_e}.
 \tag{A39.11}
\]
Here the Hodge numbers are those of this block.
No parity calculation for the entire variable space
is substituted for (A39.10). The rational span of
$eM$ is $\Phi$-stable; the normalized operator need
not preserve the lattice.

Naturality of absolute crystalline Frobenius gives
$\Phi u=u\Phi$. The linear normalized finite-field
endomorphism $F$ commutes with $\Phi$, while (A39.1)
gives $Fu=-uF$. These are distinct Frobenius
operations. The quadratic field $\mathbf Q(i)$
is unramified inert at $3$, and $f$ is odd, exactly
as required in A34.

Finally the characteristic polynomials are common
and rational without supposing that $F$ commutes
with $g$. It does commute with $e$. Use a common
algebraic Kunneth projector $\pi_4$ for $B$, provided
by \cite[Theorem~2(1)]{KatzMessing1974}. The trace of
$eF^n\pi_4$ is the rational intersection number of
the associated algebraic correspondence with the
diagonal, independent of the chosen realization.
It is precisely $\operatorname{Tr}(F^n|eH^4(B)(2))$,
with the common rational normalization included.
Newton identities yield a single rational
characteristic polynomial for all $n$, in all
$\ell$-adic theories and crystalline cohomology.
Purity follows from middle cohomology. This argument
needs no ambient inverse even as a projector on
cycle representatives: applying $e$ already places
them in the common variable subspace by (A39.5).
\end{proof}

\begin{corollary}[A39a: the characteristic-three sign criterion]\label{res:A39a}
In A39, let $K\subset eV$ be a positive
nondegenerate rational span of actual algebraic
cycle classes, stable under $u$ and $F$; allow $K=0$.
If the generalized potential Tate multiplicity of
$F$ on $eV\cap K^\perp$ is at most two, then the
intersection form on the entire rational algebraic
subspace of $eV$ is positive definite, unconditionally.

For the complementary block define the rational
self-adjoint projectors
\[
 e_+=\frac{(1+g^2)(1+g)}4,\qquad
 e_-=\frac{(1+g^2)(1-g)}4.
 \tag{A39a.1}
\]
They are geometrically orthogonal, extend in the
given lift, and $e_++e_-+e=1$.
If each $e_\pm V$ satisfies A19 after removing
a known positive span, then the whole fixed-axis
form on $A_B$ is positive definite.
The possible remaining Tate directions are not
asserted to be algebraic.
\end{corollary}

\begin{proof}
All comparison and lattice hypotheses of the general
theorem A34 have just been proved, directly at
$p=3$. We use that theorem, not the earlier
order-three corollary A34a.
We must still supply its full cycle space $T$ whenever
the residual algebraic image is nonzero.

Let $R$ denote the potential Tate part on $eV\cap K^\perp$.
Its pairing is nondegenerate: a root of unity pairs
only with its reciprocal, so the generalized
root-of-unity part is orthogonal to its complement.
The two $u$-eigenspaces are paired perfectly with
one another. Consequently $\dim R$ is even and
equals zero or two. If its algebraic cycle image
vanishes, Gram projection onto $K$ identifies the
whole algebraic block with $K$.

Otherwise work first in one $\ell$-adic realization.
The semisimple part $F_s$, a rational polynomial
in the actual algebraic endomorphism $F$, interchanges
the two isotropic $u$-eigenlines of $R$ and is an
isometry. Its matrix in a paired basis is
\[
                       \begin{pmatrix}0&a\\a^{-1}&0\end{pmatrix}.
 \tag{A39a.2}
\]
Hence $F_s^2=1$, and $u,F_s$ generate
$(-1,1)=M_2(\mathbf Q_\ell)$ on $R$.
The algebraic image is stable under these
correspondences, so a nonzero image is all of $R$.
Choose a rational linear combination $v$ of
actual cycles with $a_0=q(v,v)\ne0$.
Then $v,uv$ have rational Gram matrix
\[
                             \operatorname{diag}(a_0,a_0).
 \tag{A39a.3}
\]

Apply $e$ and the rational Gram projector off $K$
to these cycle representatives. They lie in the
same indicated subspace in every realization.
Their nonzero rational Gram determinant proves
independence at every prime and in crystalline
cohomology. The common Frobenius polynomial then
shows that these cycles together with $K$ span
the entire potential Tate space in every realization.
Their normalized absolute crystalline classes are
fixed by $\Phi$. Thus they provide exactly the
actual rational space $T$ required in A34;
no algebraicity of a larger central Newton summand
has been assumed.

That theorem makes the negative index of $q_T$
divisible by four. Its positive subspace $K$ has
codimension two, so the index is zero. Every other
algebraic class has rational coefficients in this
basis by pairing and rational Gram inversion.
This proves positivity without a Tate conjecture
or an identification of numerical and homological
equivalence.

The three displayed projectors are rational
polynomials in $g$, are self-adjoint and mutually
orthogonal, and commute with $F$ by (A39.1).
The given lift supplies their actual Hodge actions.
The rational one-direction result A19 therefore
applies on $e_\pm V$ under its stated hypotheses.
It requires no integral ambient splitting at $3$.
The orthogonal direct sum proves the final claim.
\end{proof}

\paragraph{Sources.}
The Hodge calculation in every characteristic is
\cite[Proposition~15.29]{TomeIIB}. The crystalline
torsion and duality argument is the full-middle part
of A33a, before its ambient splitting; its base change
and integral duality inputs are \cite[Tags~07MU
and~07MX]{Stacks} and \cite[Theorem~6.4 and
Remark~6.6]{Tang2024}. The hypotheses of Mazur's
theorem \cite[Theorem~8.26]{BerthelotOgusNotes} are
those stated in \cite[(0.0.1)]{Ogus2001}; the following
paragraph uses $\dim X<p$ only to obtain degeneration
automatically. The common-projector comparison uses
\cite[Theorems~1 and~2(1)]{KatzMessing1974}.

The proposition isolates the small-characteristic
input for an order-four axis family. It does not
assert that every axis has such an automorphism;
a family with genuine Lefschetz pencils and the
required residual multiplicities is constructed
in A40.

\section{Actual characteristic-three axes with a quaternion-controlled block}\label{sec:b22}
\label{sec:c44-a40}

The integral input here is a summand of the full middle cohomology.
It is not an integral splitting off of the ambient middle image.
This distinction permits characteristic three, where an ambient
Lefschetz inverse used in earlier constructions need not be integral.

\begin{theorem}[A40: free cyclic axes in characteristic three]\label{res:A40}
Let $E:y^2=x^3-x$ over $\mathbf F_3$ and $X=E^6$.
For every sufficiently large integer $t$ prime to three, there
are smooth $(L,L)$ axes $B\subset X$ over finite fields of odd
degree over $\mathbf F_3$, with $c_1(L)=16t\sum_{j=1}^6\eta_j$,
having the following properties.
\begin{enumerate}
\item Their original pencils are genuine Lefschetz pencils.
The geometric order-four automorphism $g=(i,i,i,i,i,i)$
acts freely on $B$ and is reversed by finite-field Frobenius.
\item Four explicit parallel abelian surfaces have primitive
projections spanning a positive definite space $K$ of dimension four.
On $W=V\cap K^\perp$, where $V$ is the middle Gysin kernel,
the generalized potential Tate multiplicities are zero in the
trivial character, one in the sign character, and two in the
imaginary-quadratic character pair. The total potential Tate
multiplicity of $V$ is seven.
\item The actual rational algebraic axis space is positive
definite and has dimension between four and seven. Its possible
additional imaginary-quadratic contribution has dimension zero
or two. No algebraicity of the remaining potential Tate classes
is asserted.
\end{enumerate}
These conclusions hold on a Zariski-dense set of closed
parameters of odd degree in the family constructed below.
The axis positivity is unconditional.
\end{theorem}

\begin{proof}
\leavevmode\par
\paragraph{The action, the centres, and their descent.}
The action of $\mu_4$ on $E$ is given over $\mathbf F_3$ by
\[
             z\cdot(x,y)=(z^2x,zy),\qquad z^4=1.
 \tag{A40.1}
\]
It preserves the equation. Its diagonal action on $X$ has
geometric generator $g=i$, with $g^2=[-1]_X$.
Write $\chi(g)=i$. The tangent character is $\chi$ on all
six coordinates. Frobenius over every odd-degree field
conjugates $g$ to $g^{-1}$.

Take $k=\mathbf F_{27}=\mathbf F_3(\theta)$, where
$\theta^3-\theta-1=0$. The polynomial has no root in
$\mathbf F_3$, hence is irreducible. The point
\[
                         P=(\theta,1)\in E(k)
 \tag{A40.2}
\]
lies on $E$ and is not in $E[2]$, since its $y$-coordinate
is nonzero. Put
\[
 S_j=E_1\times E_2\times\{i^jP\}_3\times\{0\}_4
                  \times\{0\}_5\times\{0\}_6,
 \qquad Z=\coprod_{j=0}^3 S_j.
 \tag{A40.3}
\]
These surfaces are disjoint. Their third coordinates are
$(\theta,1),(-\theta,i),(\theta,-1),(-\theta,-i)$.
They avoid the entire nonfree locus
\[
                        F=X^{g^2}=E[2]^6,
 \tag{A40.4}
\]
which is finite and reduced. The union $Z$ descends to $k$.
Indeed the $k$-Frobenius fixes $P$, sends $i$ to $-i$,
and therefore permutes its components by $j\mapsto-j$.
After every odd-degree extension of $k$, that permutation
is unchanged.

Let $M=\boxtimes_{j=1}^6\mathcal O_E(4[0])$ and give
\[
 H=\bigotimes_{j=0}^3(g^j)^*M,\qquad L=H^t,
 \qquad a=16t,\qquad h=a\sum_j\eta_j,
 \qquad c=\chi(X,L)=a^6
 \tag{A40.5}
\]
the norm linearization. Reindexing the four factors gives
its descent under $g\mapsto g^{-1}$. At every point with
nontrivial stabilizer the stabilizer acts trivially on
the fibre of $H$: its action only permutes the identical
one-dimensional factors in each stabilizer orbit. This
also applies to points fixed by $g^2$ but not by $g$.

Over $k_2=\mathbf F_{27^2}$ form
\[
       \mathcal P=H^0(X,I_ZL)_1\oplus H^0(X,I_ZL)_\chi.
 \tag{A40.6}
\]
Both summands descend separately to $k$. In explicit
semilinear terms, if $g^*s=is$, then
$g^*\sigma(s)=\sigma((g^{-1})^*s)=\sigma(-is)=i\sigma(s)$.
The invariant summand is preserved as well. Equivalently,
these are the weights zero and one of the $\mu_4$-action,
which are defined over $k$. Thus $\mathcal P$ is an affine
space over $k$, with no constraint relating its two geometric
section coordinates. A parameter gives two actual sections
$s_0,s_1$, their pencil, and their common base.

\paragraph{Smooth bases and genuine original pencils.}
Choose $t$ sufficiently large. The uniform Serre-vanishing
jet argument used in A35 applies to $I_ZH^t$: it supplies
second jets at bounded sets of points away from $Z$, normal
first jets along $Z$, and simultaneous values on at least
sixteen geometric points. The latter number covers four
points in the free quotient and all their inverse images.
Taking the prescribed character summands is exact because
four is invertible. Hence equivariant jets with these
characters have precisely the allowed surjectivity.

At every point of $F$, the section $s_1$ vanishes, while
$s_0$ can be chosen nonzero simultaneously at all these
finitely many points. Thus the common base avoids $F$.
At a $g$-fixed point all six tangent directions have
character $\chi$, so the available differential of $s_1$
has rank-six target. At a point fixed only by $g^2$, its
stabilizer acts by $-1$ on all six tangent directions
and on the section character, giving the same available
target; its derivative at the other point of that orbit
is determined equivariantly. A general $s_1$ therefore
has nonzero derivative at every point of $F$.

Along $Z$ the group action is free. The two normal
derivatives form an arbitrary $2\times4$ matrix; rank
at most one has codimension three, exceeding $\dim Z=2$.
Away from $Z\cup F$, singularity of the common zero locus
requires two zero values and rank drop of a $2\times6$
matrix, of total codimension seven in dimension six.
These incidences are avoided by a general parameter.
Each eigenmember is also smooth: the normal derivative
failure along $Z$ has codimension four, the failure off
$Z\cup F$ imposes seven first-jet conditions, and the
points of $F$ were already handled. This proves a
nonempty open of smooth bases with smooth eigenmembers.

Every pencil member is smooth along the base because
its two defining gradients are independent there.
A noneigenmember avoids $F$, since $s_0$ is nonzero there.
Off the base a singular point of a specified member
imposes seven independent first-jet conditions. The six
point variables and the member variable give a finite
critical locus for a general pair. Second jets exclude
degenerate quadratic parts; characteristic three is odd,
so the remaining points are ordinary double points.
Two points in distinct free orbits in the same member
impose fourteen conditions on thirteen variables and
are absent generically. Two points of the same orbit
in one noneigenmember would give zero first jets for
two distinct members at one point. Their generators
would then both have zero first jet, contradicting
smoothness of the base. Here the character ratio
$\chi/1$ has order four, so every noneigenmember has
a free orbit in the pencil. The two eigenmembers
are smooth as already proved.

There is a singular member: the reduced rank-drop
scheme of the two sections in $J^1L$ has degree
\[
              \int_Xc_6(J^1L)=7\int_Xh^6>0,
 \tag{A40.7}
\]
since $c(J^1L)=(1+h)^7$ on the abelian sixfold.
It has no contribution along the smooth base. We have
therefore obtained a nonempty descended open
$\Omega\subset\mathcal P$ of genuine original
Lefschetz pencils. The bases are free $C_4$-varieties.

\paragraph{The exact positive centre space.}
Let $Q_0=\{1,2\}$ and $R_0=\{3,4,5,6\}$. The class
\[
 \alpha=\frac1{12a^2}\left(
  3\eta_1\eta_2-\sum_{u\in Q_0,\ v\in R_0}\eta_u\eta_v
                 +\sum_{u<v,\ u,v\in R_0}\eta_u\eta_v\right)
 \tag{A40.8}
\]
satisfies $h^2\alpha=[S_j]_X$ in every Weil cohomology
for every $j$, by multiplication in the squarefree
algebra $\eta_j^2=0$ and translation invariance of point classes.
For $\kappa:B\hookrightarrow X$ put
\[
       w_j=[S_j]_B-\kappa^*\alpha,\qquad
       K=\operatorname{span}_{\mathbf Q}\{w_0,w_1,w_2,w_3\}.
 \tag{A40.9}
\]
These are actual rational cycles in the Gysin kernel.
The normal sequence gives
$[S_j]_B^2=\int_{S_j}3h^2=6a^2$.
Distinct surfaces are disjoint, while
$\int_X\alpha[S_j]_X=1/(4a^2)$. Hence their Gram matrix is
\[
                       G=6a^2I_4-\frac1{4a^2}J_4.
 \tag{A40.10}
\]
Its eigenvalues are $6a^2$ on the augmentation space
and $6a^2-a^{-2}$ on the invariant line, all positive.
Thus $K$ is four-dimensional and carries the regular
$C_4$-representation. Its rational Gram projector is
an algebraic correspondence. It commutes with $g$ and
normalized Frobenius, which acts by $w_j\mapsto w_{-j}$.
In particular $K$ has potential Tate multiplicity four.

\paragraph{The character ranks.}
Work over split coefficient fields and the quadratic
constant-field extension, and index characters by
$0,1,2,3$ modulo four. The character multiplicities
in $H^j(X)$, for $0\le j\le4$, are
\[
\begin{array}{c|rrrr}
 j&0&1&2&3\\\hline
 0&1&0&0&0\\
 1&0&6&0&6\\
 2&36&0&30&0\\
 3&0&110&0&110\\
 4&255&0&240&0
\end{array}
 \tag{A40.11}
\]
These are the coefficients of
$(1+\chi z)^6(1+\chi^{-1}z)^6$ modulo $\chi^4-1$.
The ordinary Euler characteristic of $B$ is
$5\int_Xh^6=3600c$. The tame fixed-point Euler
formula gives zero at $g,g^2,g^3$, since all those
fixed loci on $B$ are empty. Thus every Euler-character
multiplicity is $900c$. The lower alternating
multiplicities are $(37,-116,30,-116)$.
Weak Lefschetz and duality supply the same upper
multiplicities. Subtracting these twice and then the
ambient degree-four row yields
\[
 \begin{aligned}
 \dim V_0&=900c-329,& \dim V_2&=900c-300,\\
 \dim V_1&=900c+232,& \dim V_3&=900c+232.
 \end{aligned}
 \tag{A40.12}
\]
After subtracting the regular centre space, the ranks are
\[
 m_0=900c-330\ \hbox{even},\qquad
 m_2=900c-301\ \hbox{odd},\qquad
 n=900c+231\ \hbox{odd}
 \tag{A40.13}
\]
for $W_0,W_2,W_1$ respectively; $W_3=W_1^\vee$.
All these ranks exceed eight. The full rank is
$D=\dim V=3600c-165$.

\paragraph{Fourth moments and geometric monodromy.}
Over $k_2$ put $U=X\setminus(Z\cup F)$ and $Y=U/C_4$.
The map $U\to Y$ is a geometrically connected finite
etale torsor, and $Y$ is smooth of dimension six.
The pair of section characters descends to a rank-two
bundle. Evaluation at any four distinct rational
points of $Y$ is onto: after base change its inverse
image has at most sixteen points, covered by the
uniform evaluation above, and equivariant averaging
gives the prescribed targets. This includes nonsplit
torsor fibres.

For a field with $Q$ elements containing $k_2$, a
uniformly random parameter in $\mathcal P(\mathbf F_Q)$
therefore gives four-wise independent zero indicators
$I_y$ of probability $v=Q^{-2}$. Set $X_y=I_y-v$ and
\[
 T_j=\sum_{y\in Y(\mathbf F_Q)}\chi^j(h_y)X_y,
       \qquad j=0,1,2,
 \tag{A40.14}
\]
where $h_y$ is torsor Frobenius, with the convention
matching the chosen character trace. Let
$M_Q=\#Y(\mathbf F_Q)$ and $A_Q=\sum_y\chi^2(h_y)$.
The compact-support weight estimate gives
\[
            M_Q=Q^6+O(Q^{11/2}),\qquad A_Q=O(Q^{11/2}).
 \tag{A40.15}
\]
For the second bound the nontrivial quadratic character
of the connected geometric torsor has no top
compact-support invariants.

Put $\sigma^2=v(1-v)$ and
$\mu_4=v(1-v)^4+(1-v)v^4$. The real weights in
$T_0,T_2$ square to one. Four-wise independence and
the two-pair/four-equal index expansion give
\[
 \begin{split}
 \mathbf E(T_j^4)&=3M_Q(M_Q-1)\sigma^4+M_Q\mu_4
                                      \qquad(j=0,2),\\
 \mathbf E(|T_1|^4)&=2M_Q^2\sigma^4+|A_Q|^2\sigma^4
                             +M_Q(\mu_4-3\sigma^4).
 \end{split}
 \tag{A40.16}
\]
Consequently their fourth moments divided by $Q^8$
tend to $3,3,2$ respectively.

These are moments of the residual cohomology. Indeed,
the equivariant trace formula and weak Lefschetz give
\[
 \#\operatorname{Fix}(g^bF_Q;B)
  -Q^{-2}\#\operatorname{Fix}(g^bF_Q;X)
    =\operatorname{Tr}(g^bF_Q\mid V^{\rm un})+O(Q^{3/2}).
 \tag{A40.17}
\]
The upper ambient cohomology cancels by Gysin, and its
middle part cancels by rational hard Lefschetz on $X$;
the remaining terms have weight at most three.
Removing $Z$ removes $(1-Q^{-2})$ times its point
counts. Its top cohomology is the regular representation,
so in every character it removes exactly the leading
$Q^2$ contribution of $K_j$, with error $O(Q^{3/2})$.
The finite locus $F$ contributes only $O(Q^{-2})$,
since $B$ avoids it. Thus on the smooth parameter open
\[
                    T_j=\operatorname{Tr}(F_Q\mid W_j^{\rm un})
                                      +O(Q^{3/2}).
 \tag{A40.18}
\]
The error is uniform. Purity bounds the normalized
traces. Katz's limiting-upper-moment lemmas therefore
give $M_4(W_0)\le3$, $M_4(W_2)\le3$, and
$M_4(W_1)\le2$. Removing nonsmooth parameters can
only decrease the nonnegative fourth-moment sums.
The independent orthogonal contraction tensors give
the reverse inequalities three for both real blocks;
the two general-linear contractions give the reverse
inequality two for $W_1$. These are equalities.

To supply reflections, prescribe an ordinary quadratic
singularity of the base at one free point off $Z\cup F$.
The independent second jets impose the same singularity
at its four-point orbit. The remaining jet incidences
avoid all other singularities. Varying its transverse
constant term gives a regular simultaneous smoothing.
This is a degeneration of bases, separate from the
one-node condition on each original pencil member.
Its four nonzero, mutually orthogonal vanishing cycles
have squares $\pm2$ and form the regular representation.
The local inertia acts as the product of their four
reflections. The cycles are perpendicular to ambient
classes and to $K$, which are fixed by this inertia.
Thus inertia is a reflection in each real block and
an order-two pseudoreflection on $W_1$.
The moment criteria now yield
\[
           G_0=O(W_0),\qquad G_2=O(W_2),\qquad
                         G_1\supset SL(W_1).
 \tag{A40.19}
\]
Restricting to $\Omega$ does not change these geometric
images, since a dense open of a normal connected base
surjects on its etale fundamental group. This uses
precisely the geometric argument and primary inputs
already isolated in A35, now with four-node orbits
and the additional real character.

\paragraph{Simultaneous selection in an odd arithmetic coset.}
Use normalized Frobenius and let $\mathcal H$ be the
joint geometric monodromy closure of the three blocks.
Its connected component projects onto $SO(W_0)$ and
$SO(W_2)$, and its $W_1$-projection contains $SL(W_1)$.
Choose an element of the actual arithmetic image with
odd constant-field degree. Multiplying by the inertia
element just constructed, if necessary, makes its
$W_0$ determinant $+1$. This may also change its
$W_2$ determinant, which is harmless. Denote the result
by $F_*$; the coset $F_*\mathcal H^0$ is irreducible.

On $W_0$ its projection contains an even-dimensional
special orthogonal coset with determinant $+1$, which
has elements avoiding any prescribed finite set of
roots of unity. On the odd-dimensional $W_2$, every
orthogonal element has the forced eigenvalue equal
to its determinant, either $1$ or $-1$. In each
determinant component a reciprocal-pair torus makes
this the only root of unity, and makes it simple.

On $W_1\oplus W_3$, odd Frobenius reverses the character
spaces and, in dual bases, has the form
\[
 F_E=\begin{pmatrix}0&A\\A^{-t}&0\end{pmatrix},\qquad
             F_E^2|W_1=AA^{-t}.
 \tag{A40.20}
\]
The latter matrix has reciprocal spectrum and
determinant one. Since $n$ is odd, it has eigenvalue
one; hence $F_E$ has both eigenvalues $1$ and $-1$.
There need be no others from a prescribed finite root
set. At fixed determinant of $A$, choose
\[
 A=\operatorname{diag}\left(
 b,\begin{pmatrix}0&t_1\\1&0\end{pmatrix},\ldots,
   \begin{pmatrix}0&t_{(n-1)/2}\\1&0\end{pmatrix}\right).
 \tag{A40.21}
\]
The eigenvalues of $AA^{-t}$ are $1,t_1,t_1^{-1},\ldots$.
Choose the $t_j$ generically and use $b$ to adjust the
determinant. The $SL(W_1)$ projection supplies these
choices in every odd arithmetic coset.

Take $N=\operatorname{lcm}(1,\ldots,2D^2)$. The full
normalized Frobenius polynomial on $V$ is rational and
has degree $D$. Every root of unity in it has order
at most $2D^2$ by \cite[Proposition~15.65]{TomeIIB}, hence is an $N$th root.
The three desired conditions are the nonvanishing of
\[
 \det(F^N-I\mid W_0),\qquad
 [(T-1)^1]\det(TI-F^N\mid W_2),\qquad
 [(T-1)^2]\det(TI-F^N\mid W_1\oplus W_3).
 \tag{A40.22}
\]
Here the bracket means the coefficient in the
expansion at $T=1$. The forced multiplicities are
respectively zero, at least one, and at least two.
Each displayed condition is a nonempty open on the
projection of the irreducible coset $F_*\mathcal H^0$,
by the preceding explicit matrices. Their pullbacks
therefore meet. No independence of the three
monodromy projections is needed.

Zariski density of the actual geometric image gives
an actual arithmetic element in this open. A finite
congruence neighbourhood preserves these polynomial
inequalities. Include the quadratic constant-field
cover in the finite quotient. The finite-quotient
Chebotarev argument of \cite[Proposition~15.65]{TomeIIB} then gives a closed
parameter of odd degree meeting all three conditions.
It applies after deleting any proper closed subset,
so these parameters are Zariski dense. We obtain
\[
            \tau(W_0)=0,\qquad \tau(W_2)=1,
       \qquad \tau(W_1\oplus W_3)=2,\qquad \tau(V)=7.
 \tag{A40.23}
\]
These are full generalized multiplicities. In particular
the two residual imaginary eigenvalues are simple.

\paragraph{The actual lift and the integral middle summand.}
Use the same elliptic equation over the Witt vectors.
The point $P$ lifts explicitly to $(\widetilde\theta,1)$,
where $\widetilde\theta^3-\widetilde\theta-1=0$ is its
Hensel lift; the derivative $3\widetilde\theta^2-1$ is a
unit. The action, norm bundle, four centres and their
quadratic descent all lift. Relative Serre vanishing
for $I_ZH^t$ and tame averaging lift each of the two
section weight modules, so the actual selected sections
lift with their prescribed reductions. Their proper
common base and their eigenmembers are smooth over the
trait by the Jacobian criterion and properness. A
complex generic fibre can be obtained by the finite-type
descent used in \cite[Proposition~15.13]{TomeIIB}.

The rational orthogonal idempotents are
\[
 e_0=\tfrac14(1+g+g^2+g^3),\qquad
 e_2=\tfrac14(1-g+g^2-g^3),\qquad
                       e_E=\tfrac12(1-g^2).
 \tag{A40.24}
\]
They extend over the lift and are fixed by Frobenius
conjugation, so their special blocks have common rational
Frobenius polynomials. More explicitly, their compositions
with Frobenius powers are rational algebraic correspondences;
the degree-four projector and trace argument of A34a
give rational, coefficient-independent power traces,
including crystalline traces. Newton identities give
the asserted block polynomials. The cycle Gram projector
onto $K$ has the same property.

On ambient cohomology $g^2=[-1]_X$ acts by $+1$ in
every even degree. Consequently
\[
           e_EH^4(X)=e_EH^8(X)=0,
          \qquad e_EH^4(B)=e_EV.
 \tag{A40.25}
\]
The latter space is primitive; its product with the
ample class lies in the $e_E$ part of $H^6(B)$, which
is zero by dual weak Lefschetz.

The crucial integral fact is that $e_E$ is a self-adjoint
idempotent over $\mathbf Z_3$. On the full middle Betti
lattice it therefore cuts out a self-dual direct
summand. The full lattice is torsion free and unimodular:
integral weak Lefschetz gives the free degree-three
homology of the ambient abelian variety, universal
coefficients give torsion-free degree-four cohomology,
and Poincare duality gives the middle perfect pairing.
On the crystalline side, \cite[Proposition~15.29]{TomeIIB} gives all Hodge
freeness and first-page degeneration for this actual
embedded lift in characteristic three. Crystalline
universal coefficients and the de Rham comparison
give torsion-free crystalline cohomology and its full
middle perfect pairing. Applying the integral
self-adjoint $e_E$ again gives a self-dual summand.
The elementary exponents of Frobenius on it are the
actual block Hodge numbers by Mazur's theorem and
functoriality of its filtrations. There is no condition
$\dim B<3$ in that theorem once freeness and degeneration
have been supplied. These are also the integral
hypotheses isolated in A39.

In particular no integral ambient Lefschetz inverse
is invoked. Nor is the generally nonunimodular known
cycle space $K_E=e_EK$ removed before applying the
quaternion theorem. On the full block $e_EH^4(B)$ put
$u=g$. Then $u^2=-1$, $u^\dagger=-u$, and the actual
odd-degree finite-field Frobenius satisfies $Fu=-uF$.
The prime three is unramified and inert in $\mathbf Q(i)$.
All comparison and lattice hypotheses of A34
therefore hold on this full block.

\paragraph{The algebraic sign, without a Tate assertion.}
The real blocks are covered by A19: their known
positive subspaces $K_0,K_2$ each have dimension one,
and their residual multiplicities are zero and one.
Thus their entire actual algebraic spaces are positive.

The imaginary block contains the positive space
$K_E$ of dimension two. Its residual potential Tate
space $R$ has rank two and simple eigenvalues $1,-1$.
If its actual algebraic image is zero, only $K_E$
contributes and positivity is immediate. Otherwise
the actual operators $u$ and the semisimple part
$F_s$, projected off $K_E$ using its rational Gram
matrix, act on $R$ with
\[
           u^2=-1,\qquad F_s^2=1,\qquad F_su=-uF_s.
 \tag{A40.26}
\]
They generate the full matrix algebra on this plane.
Their action on any nonzero cycle therefore makes
the span of actual cycle classes the entire realized
plane. Its nondegenerate pairing permits a rational
combination $v$ of these cycles with $b=q(v,v)\ne0$.
The actual cycles $v,uv$ have Gram matrix
$\operatorname{diag}(b,b)$, so form a common nondegenerate
rational basis in every realization. Their Gram
determinant ensures independence at every coefficient
prime and in crystalline cohomology; the common
potential Tate rank two ensures exhaustiveness.
Any further class has rational coordinates recovered
from its rational pairings with that basis.

Thus, in the nonzero case, the full potential Tate
space in $e_EH^4(B)$ is an actual rational cycle space
of dimension four containing $K_E$ positively.
A34 applies to this full block. Its negative
index is divisible by four and is at most two,
because it contains the positive two-plane $K_E$.
It must therefore be zero. This proves positivity
in both cases, and the residual algebraic dimension
is either zero or two. Orthogonal summation with
the two real blocks proves the theorem.
\end{proof}

\paragraph{Sources.}
The general inputs are those of A35:
\cite[Theorem~3.2]{DeligneLusztig1976} for the tame
fixed-point Euler trace; \cite[Corollaire~3.3.4]{DeligneWeilII}
for weights with compact supports; \cite[Exp.~XV,
3.4(i),(iii)]{SGA7II} for the nonzero quadratic vanishing
cycles; and \cite[Theorems~1.4.2(5) and~1.4.6,
Lemmas~2.1.4--2.1.6]{KatzLAMMLF}. In small characteristic,
torsion-freeness and first-page degeneration are the
hypotheses of Mazur's theorem, see \cite[(0.0.1)]{Ogus2001};
a dimension bound is only a sufficient condition for
degeneration, which \cite[Proposition~15.29]{TomeIIB}
proves directly.

This gives positive axis forms in characteristic
three, answering Question~\ref{q:axis} for these axes.
It gives no assertion for an arbitrary fixed axis, no
algebraic representative for every remaining Tate
vector, and no product-form statement for
\cite[cote~16, scan~049]{GrothCote16}.

\section{The dyadic quaternion comparison with an even lattice}\label{sec:b23}
\label{sec:c44-a41}

At the prime two we retain the ordinary Hasse invariant of a
symmetric bilinear form $q$. An even unimodular lattice means
that $q$ is perfect on the lattice and $q(x,x)$ belongs to twice
the coefficient ring for every lattice vector. The associated
integral quadratic form is
\[
                              Q(x)=q(x,x)/2.
 \tag{A41.1}
\]
Its polar form is $q$ and is nondegenerate modulo two.
The reductive integral special orthogonal group is the
Dickson-kernel group of this quadratic form. It is not the
naive kernel of the determinant on the special fibre.

\begin{proposition}[A41: the even-lattice dyadic descent calculation]\label{res:A41}
Let $W=W(\overline{\mathbf F}_2)$, $K=W[1/2]$, and let
$(D,q,\Phi)$ be an even-dimensional quadratic isocrystal.
Assume that $D$ contains an even unimodular $W$-lattice $M$.
Write
\[
 H=\sum_{a>0}a h_a,\qquad
 S=\sum_{\lambda>0}\lambda\dim_K D_\lambda,\qquad
 s=\dim_K\bigoplus_{\lambda>0}D_\lambda,
 \tag{A41.2}
\]
where the $a$ are the elementary exponents of $\Phi$ on $M$
and the $\lambda$ are the Newton slopes. Both $H,S$ are integers.

There is an orientation-compatible unramified even unimodular
rational reference form $q_*$ of dimension $\dim D$.
It has a rational orthogonal decomposition
\[
                         q_*=q_{*,0}\perp\mathbb H^{s},
 \tag{A41.3}
\]
where $\mathbb H$ denotes the bilinear hyperbolic plane.
For the actual rational fixed form
$T_0=D_0^{\Phi=1}$ one has
\[
 \det T_0=\det q_{*,0}\quad\bmod\mathbf Q_2^{\times2},
 \qquad
 \epsilon_2(T_0)=\epsilon_2(q_{*,0})(-1)^{H-S}.
 \tag{A41.4}
\]
In particular, if $s=2m$ is even, then
\[
 \det T_0=\det q_*\quad\bmod\mathbf Q_2^{\times2},
 \qquad
 \epsilon_2(T_0)=\epsilon_2(q_*)(-1)^{m+H-S}.
 \tag{A41.5}
\]
The reference is specified in the proof; it is not
automatically the rational Betti form of a lift.
\end{proposition}

\begin{proof}
We give the dyadic basic calculation explicitly; the
calculation of \cite{HowardPappas2017} is for odd primes and is not used.

\paragraph{The integral reference and its orientation.}
An even unimodular quadratic lattice over $\mathbf Z_2$
has, rationally, one of the two forms
\[
 \mathbb H^m,\qquad
 \mathbb H^{m-1}\perp A,\qquad
        A=\begin{pmatrix}2&1\\1&2\end{pmatrix}.
 \tag{A41.6}
\]
Here and below matrices represent bilinear forms.
For clarity, this elementary assertion can be seen by
reducing $Q$ modulo two. A primitive isotropic vector
lifts by Hensel's lemma because its polar differential
is nonzero. If $v$ is such a lift and $q(v,w)=1$, replacing
$w$ by $w-Q(w)v$ splits an integral hyperbolic plane.
Iterate until at most an anisotropic binary form remains.
In that binary case a Gram matrix is
$\bigl(\begin{smallmatrix}2a&b\\b&2c\end{smallmatrix}\bigr)$
with $a,b,c$ odd. Its signed discriminant is the unramified
quadratic squareclass, and its quadratic form is a unit
multiple of the norm of the unramified quadratic extension.
Every unit is a norm in that extension, so it is rationally
isometric to $A$. This proves (A41.6).
The two possibilities have distinct determinant squareclasses,
whose ratio is $-3$. Thus even unimodular rational forms
of a fixed even dimension and determinant are isometric.
Over $W$ the residue field is algebraically closed, so the
same isotropic-vector argument splits the entire lattice.

Choose an integral isometry over $W$ with a split reference.
Relative to its coefficient Frobenius, $\Phi$ is an
orthogonal matrix followed by Frobenius, and the determinant
of that matrix is $+1$ or $-1$. In the first case use the
split reference over $\mathbf Q_2$. In the second case
use the second reference in (A41.6): over the unramified
quadratic extension its last plane is hyperbolic, and
coefficient Frobenius interchanges its two isotropic lines.
This changes the orientation sign. In both cases we obtain
\[
                  \Phi=b\sigma_*,\qquad b\in SO(q_*)(K),
 \tag{A41.7}
\]
with $M$ identified with the scalar extension of the even
unimodular reference lattice and $\sigma_*$ preserving it.
This is the asserted orientation-compatible reference.
Its special orthogonal group is unramified and quasi-split.
The smooth integral group is valid also at two: for an
even-rank nonsingular quadratic form it is the kernel
of the Dickson invariant.

\paragraph{Hodge parity and the rational slope Levi.}
The hyperspecial Cartan decomposition has diagonal
cocharacters with exponents
$(a_1,-a_1,\ldots,a_m,-a_m)$ on a hyperbolic basis.
The coroot lattice of type $D_m$ consists of the integral
vectors with even coordinate sum. Consequently the
Kottwitz invariant is
\[
                           \kappa(b)=H\pmod2.
 \tag{A41.8}
\]
Changing the sign of one coordinate by the unramified
outer action preserves this parity. This calculation is
also the hyperspecial Hodge-point identity of
\cite[Theorem~4.2(i)]{RapoportRichartz1996}; that theorem includes
residue characteristic two. In rank two one can stabilize
by an additional fixed hyperbolic plane.

Kottwitz's rational Newton-Levi theorem applies because
$SO(q_*)$ is quasi-split. It realizes the nonzero slope
spaces as hyperbolically paired rational weight spaces
and gives (A41.3). The remaining rational reference
$q_{*,0}$ is again an unramified even unimodular form:
removing hyperbolic planes from either form in (A41.6)
has that property. The general-linear factors contribute
the valuations of their determinants to the Kottwitz
invariant. The sum of those positive-slope determinants is
$S$, an integer because each determinant is an isocrystal
of integral valuation over $K$. The central zero-slope
orthogonal factor therefore has invariant
\[
                            \kappa_0=H-S\pmod2.
 \tag{A41.9}
\]
This also follows directly from the map on cocharacter
lattices: each general-linear determinant maps to its
parity in the type-$D$ quotient.

\paragraph{The basic comparison at two.}
We verify that changing $\kappa_0$ changes the ordinary
Hasse invariant by $-1$, while keeping the determinant.
For an unramified even reference of rank at least four,
split off an integral quadratic hyperbolic plane with
basis $e,f$ and $Q(xe+yf)=xy$. In its orthogonal
complement choose an integral vector $x_3$ with
$Q(x_3)=a\in\mathbf Z_2^\times$; such a vector exists
in either remaining hyperbolic or unramified norm plane.
Set
\[
             v=2^{-1}e+f,\qquad b_1=r_{x_3}r_v,
 \tag{A41.10}
\]
where $r_z$ is the reflection in the vector $z$.
The two vectors are orthogonal. Thus $b_1^2=1$,
$b_1$ is rational of determinant one, and $b_1\sigma$
has Newton slope zero. Reflection in $x_3$ is integral,
since its quadratic norm is a unit. Reflection in $v$
interchanges $e,f$ with coefficients $-2,-2^{-1}$.
Its relative elementary exponents are therefore
$1,-1,0,\ldots,0$, and (A41.8) gives $\kappa(b_1)=1$.

Take a unit $\Delta$ defining the unramified quadratic
extension of $\mathbf Q_2$, for example $\Delta=5$,
and choose $\eta^2=\Delta$ in $K$ with $\sigma(\eta)=-\eta$.
On the rational three-space spanned by $e,f,x_3$,
the actual fixed space of $b_1\sigma$ has quadratic
diagonal form
\[
           \langle-2,\ 2\Delta,\ a\Delta\rangle;
       \quad\hbox{the reference is }
           \mathbb H\perp\langle a\rangle.
 \tag{A41.11}
\]
Indeed $w=-2^{-1}e+f$ is fixed by $b_1$ whereas
$v,x_3$ change sign. The fixed basis $2w,2\eta v,\eta x_3$
gives the displayed diagonal. The determinants agree
modulo squares. Direct multiplication of Hilbert symbols,
using the reference diagonal $\langle-2,2,a\rangle$, gives
\[
       \frac{\epsilon_2(\langle-2,2\Delta,a\Delta\rangle)}
            {\epsilon_2(\langle-2,2,a\rangle)}
                       =(-2a,\Delta)_2=-1.
 \tag{A41.12}
\]
The last equality is the norm criterion for an unramified
quadratic extension: units are norms and an element is
a norm exactly when its valuation is even.
These are diagonals for $Q$; multiplying both forms by
two returns to the bilinear convention $q$. Their equal
dimension and determinant make the Hasse \emph{ratio}
unchanged. Orthogonally adding the unchanged complement
also leaves that ratio unchanged.

There are exactly two basic classes for this $SO$.
This is \cite[Proposition~5.6]{Kottwitz1985}, or equivalently its
proof via \cite[Proposition~5.4]{Kottwitz1985} for $GSpin$, whose derived
group is simply connected and whose spinor similitude
has valuation in $\mathbf Z$, with scalar multiplication
changing it by two. Both statements are over arbitrary
$p$-adic fields. Since the reference class and (A41.10)
have invariants zero and one, (A41.12) proves
\[
      \epsilon_2(\text{basic fixed form})
           =\epsilon_2(\text{reference})(-1)^{\kappa_0}.
 \tag{A41.13}
\]
The determinant is unchanged because the descent takes
place through $SO$, equivalently because its top exterior
form is fixed. A zero-slope factor of rank two is covered
by adding a fixed hyperbolic plane to both sides and then
cancelling it; equality of the determinants makes the
cross Hilbert symbols identical. The zero-dimensional
case has both invariant and Hasse ratio zero and one,
respectively. This proves (A41.4) in every central rank.

Finally
$\det\mathbb H^{2m}=1$ modulo squares and
\[
                   \epsilon_2(\mathbb H^{2m})
                     =(-1,-1)_2^{m(2m-1)}=(-1)^m.
 \tag{A41.14}
\]
The determinant cross symbol with $q_{*,0}$ is then one.
Combining (A41.3), (A41.4), and (A41.14) proves (A41.5).
\end{proof}

\begin{theorem}[A41a: the dyadic quaternion signature congruence]\label{res:A41a}
Retain the common-realization, algebraic correspondence,
purity, actual full potential-Tate cycle space $T$, and
two-Frobenius hypotheses of A34, with the following
dyadic replacements.
The prime is $2$, the imaginary quadratic field
$E=\mathbf Q(\sqrt{-d})$ is unramified inert there, and
the finite-field degree $f$ is odd. The crystalline lattice
and the rational Betti $\mathbf Z_2$-lattice are
\emph{even} unimodular. The crystalline lattice is stable
under the integral skew generator $u$.

The actual Betti form need not be primitive; in particular,
the equality (A34.2) is replaced by its actual real Hasse
invariant below. Denote its negative index by $\nu_{\rm B}$,
and retain the verified
Hodge comparison for the positive normalized elementary
sum $H$. Its extending $E$-action is skew for this actual
form. Then
\[
                            \nu(T)\equiv\nu_{\rm B}+2H\pmod4.
 \tag{A41a.1}
\]
In the primitive Hodge--Riemann situation
$\nu_{\rm B}\equiv2H\pmod4$, so the negative index is
divisible by four, as in A34.
More generally, if a known nondegenerate algebraic
summand $A\subset T$ has negative index $\nu(A)$ and
\[
 \nu_{\rm B}+2H\equiv\nu(A)\pmod4,\qquad
                        \dim(T\cap A^\perp)\le3,
 \tag{A41a.2}
\]
then the actual form on $T\cap A^\perp$ is positive
definite.
\end{theorem}

\begin{proof}
The rational semisimple Frobenius, repeated quaternion
packets, and the positive rational comparison form
$N^+$ on the non-Tate part $U$ are exactly the algebraic
constructions in A34. They did not exclude two.
Every packet has square determinant at every finite
place and obeys the already proved trace formula
\[
 \epsilon_2\!\left(
       \operatorname{Tr}_{L/\mathbf Q_2}
              \langle a,da,-ac,-dac\rangle\right)
             =(-1,-1)_2^{[L:\mathbf Q_2]}(-d,Nc)_2.
 \tag{A41a.3}
\]
Here $c=(F_s-F_s^{-1})^2$ on its coefficient factor.
It is totally negative at the real embeddings, which
makes the norm model $N^+$ positive.

\paragraph{Matching the actual reference determinant.}
At every finite prime $\ell\ne2$ the common comparison
and the square determinant of $U$ show that
$\det T/\det q_{\rm B}$ is a square in $\mathbf Q_\ell$.
Deleted-place squareclass injectivity therefore makes
it a square in $\mathbf Q$: a nonsquare rational number
would define a quadratic field with infinitely many
nonsplit primes away from two. Thus
\[
                  \det T=\det q_{\rm B}
                          \quad\bmod\mathbf Q_2^{\times2}.
 \tag{A41a.4}
\]

At two split the coefficient factors of the non-Tate
packets according as $v_2(c)\ge0$ or $v_2(c)<0$.
The former are the actual central non-Tate fixed
space $U_0$; the latter have total dimension $4m$
for some integer $m$. Therefore $s=2m$ in A41.
The actual operators $u,F_s$ act on $U_0$ and commute
with absolute Frobenius, so the same packet argument
gives $\det U_0$ a square over $\mathbf Q_2$.
Since
\[
                         T_0=T_{\mathbf Q_2}\perp U_0,
 \tag{A41a.5}
\]
(A41.5) gives $\det q_*=\det T$. By (A41a.4) the
orientation-compatible reference and the Betti form
have the same determinant. Both admit even unimodular
$\mathbf Z_2$-lattices and have the same dimension.
The classification (A41.6) consequently identifies them:
\[
                              q_*\simeq q_{\rm B,\mathbf Q_2}.
 \tag{A41a.6}
\]
This proves the reference comparison; it was not
assumed from an isometry over $W[1/2]$.

\paragraph{The extra dyadic Hasse factors.}
Write $N_0^+,N_{\ne0}^+$ for the local positive models
corresponding to the central and noncentral factors.
On $U_0$ the scalar-independent packet formula gives
$\epsilon_2(U_0)=\epsilon_2(N_0^+)$.
For the noncentral factors the exact slope accounting
of A34 gives
\[
                \sum_i m_i v_2(N_{L_i/\mathbf Q_2}c_i)=-fS,
                 \qquad \sum_i m_i[L_i:\mathbf Q_2]=m.
 \tag{A41a.7}
\]
Because $E/\mathbf Q_2$ is unramified,
$(-d,x)_2=(-1)^{v_2(x)}$. Also $(-1,-1)_2=-1$.
Thus (A41a.3), the oddness of $f$, and the square
packet determinants give
\[
                       \epsilon_2(N_{\ne0}^+)=(-1)^{m+S}.
 \tag{A41a.8}
\]
Apply (A41.5) and (A41a.6) to (A41a.5).
All cross determinants with a packet form are squares.
The result is
\[
 \begin{aligned}
 \epsilon_2(T)
   &=\epsilon_2(q_{\rm B})(-1)^{m+H-S}
                                  \epsilon_2(N_0^+)\\
   &=\epsilon_2(q_{\rm B})(-1)^H\epsilon_2(N^+).
 \end{aligned}
 \tag{A41a.9}
\]
The extra $(-1)^m$ from the hyperbolic slope pairs
is essential: it cancels the extra $(-1,-1)_2^m$
in the quaternion packets. Neither factor can be
discarded by substituting $p=2$ into the odd-prime proof.

At every other finite place the actual comparison
still gives
$\epsilon_\ell(T)=\epsilon_\ell(q_{\rm B})\epsilon_\ell(N^+)$.
Hilbert reciprocity and positivity of $N^+$ therefore give
\[
                     \epsilon_\infty(T)
                           =(-1)^H\epsilon_\infty(q_{\rm B}).
 \tag{A41a.10}
\]
The skew imaginary quadratic action makes both
$\nu(T)$ and $\nu_{\rm B}$ even; rational stability
of $T$ follows by the same cycle Gram inversion as
in A34. For an even negative index $\nu$ the real
ordinary Hasse invariant is $(-1)^{\nu/2}$.
Equation (A41a.10) is precisely (A41a.1).
Orthogonal subtraction of $A$ proves (A41a.2):
the residual negative index is divisible by four
and lies between zero and three, hence vanishes.
\end{proof}

\begin{corollary}[A41b: a full-middle cyclic block on an actual axis]\label{res:A41b}
Let $X/\mathbf F_{2^f}$, with $f$ odd, be an abelian
sixfold and $B\subset X$ a smooth $(L,L)$ axis.
Suppose an order-three geometric automorphism $g$
preserves these data, satisfies $FgF^{-1}=g^{-1}$,
and extends with the actual bundle and axis to a
smooth embedded mixed-characteristic lift. Put
\[
       e=1-\frac{1+g+g^2}{3},\qquad u=g-g^2,\qquad
       A=\kappa^* eH^4(X)\subset eH^4(B).
 \tag{A41b.1}
\]
Assume $A$ has a common nondegenerate rational
cycle basis in all realizations, with known
negative index $\nu(A)$. If
\[
 \nu(A)\equiv h^{1,1}(eH^2(X_{\mathbf C}))
                 -2h^{2,0}(eH^2(X_{\mathbf C}))\pmod4
 \tag{A41b.2}
\]
and the potential Tate multiplicity on $eV$ is
at most two, then the actual algebraic form on
$eV$ is positive definite.
The invariant variable block may independently
be handled by A19 under its one-direction
hypothesis.
\end{corollary}

\begin{proof}
We work on the full block $eH^4(B)$ until the final
rational orthogonal subtraction. \cite[Proposition~15.29]{TomeIIB}, the
crystalline universal coefficient argument, and
integral Poincare duality give the full self-dual
crystalline lattice. Integral weak Lefschetz and
the universal coefficient theorem give the full
self-dual Betti middle lattice. The projector $e$
is integral at two and self-adjoint, so it splits
both lattices into self-dual summands.
For any vector $x$ in either $e$-summand,
$x+gx+g^2x=0$ and the isometry of $g$ give
\[
                         q(x,x)=-2q(x,gx).
 \tag{A41b.3}
\]
Thus these summands are even unimodular, exactly
as required in A41a. No integral ambient
Lefschetz inverse has been used.

The skew action has $u^2=-3$. Its field is the
unramified quadratic extension at two, it preserves
the crystalline lattice, and the two Frobenius
relations are those of A34. Free Hodge modules
and first-page degeneration from \cite[Proposition~15.29]{TomeIIB} give the
natural Mazur comparison on this direct summand.
The common rational Frobenius polynomials, including
the crystalline one, follow from the algebraic
Kunneth projector and trace argument of
A34 and A39. A rational ambient projector is available
from the abelian Lefschetz inverse; no integrality
of that inverse is asserted.

We calculate the nonprimitive Hodge correction.
The $e$-part of $H^0$ is zero, and $H^2(B)=H^2(X)$.
The Betti Lefschetz decomposition on the full block is
\[
                eH^4(B)=P^4_e\perp h\,eH^2(X).
 \tag{A41b.4}
\]
The middle intersection form is positive on the
$(2,2)$ primitive part and has negative index
$2h^{3,1}(P^4_e)$ on the primitive summand.
On the second summand it is negative on its
$(1,1)$ primitive source and positive on its
$(2,0)+(0,2)$ source. Consequently
\[
 \begin{aligned}
 \nu_{\rm B}&=2h^{3,1}(P^4_e)+h^{1,1}(eH^2(X)),\\
 H&=h^{3,1}(P^4_e)+h^{2,0}(eH^2(X))
                                      +2h^{4,0}(P^4_e).
 \end{aligned}
 \tag{A41b.5}
\]
This proves that $\nu_{\rm B}+2H$ is congruent modulo
four to the right side of (A41b.2). It does not
incorrectly apply the primitive sign to the full
middle block.

Rational hard Lefschetz gives the orthogonal decomposition
$eH^4(B)=A\perp eV$ with $A$ nondegenerate.
Its assumed cycle basis is entirely potential Tate.
If the residual algebraic image in $eV$ is zero,
the conclusion is immediate. Otherwise the at-most-two
potential Tate dimensions form an imaginary-quadratic
plane. Exactly as in A34a, $u$ and $F_s$ generate
$(-3,1)=M_2(\mathbf Q_\ell)$ there. Their actual
correspondences make any nonzero algebraic image
span the plane. After applying the common variable
projector, a rational nonisotropic vector $v$
and $uv$ have Gram matrix
$\operatorname{diag}(a,3a)$, $a\ne0$.
Together with the assumed basis of $A$, these are
common actual cycles spanning the full potential
Tate space of $eH^4(B)$ in every realization.

Apply A41a to this full space with its even
unimodular lattice still intact. Equations
(A41b.2) and (A41b.5) make the negative index after
orthogonally subtracting $A$ divisible by four.
The remaining plane has dimension two, so it is
positive. Rational Gram inversion accounts for
every further algebraic class. No Tate or numerical
versus homological equivalence conjecture is used.
Finally the invariant block is orthogonal and is
covered by A19 when its separately stated hypotheses
hold.
\end{proof}

\paragraph{Sources.}
Kottwitz \cite{Kottwitz1985} allows every $p>0$, with
no oddness restriction (pp.~201 and~203). Its
\S4.5 identifies Newton slope zero with rational
descent; its Propositions~5.4 and~5.6 give the
classification of basic isocrystals, and its
Proposition~6.2 the rational Newton--Levi
decomposition. The explicit calculation
(A41.10)--(A41.12) gives the dyadic Hasse
normalization independently.

\cite[\S4.1 and Theorem~4.2(i)]{RapoportRichartz1996}
gives the hyperspecial relative-position identity in
the unramified quasi-split setting used here. For the
integral group at two, \cite[Definition~C.2.10,
Theorem~C.2.11 and Proposition~C.3.10]{ConradLuminy}
give the smooth special orthogonal group and its root
datum of type~$D$.

The full-middle criterion needs an algebraic ambient
form and the stated residual multiplicity; the local
formula alone says nothing about an arbitrary fixed
axis. A characteristic-two family, with its wild
vanishing-cycle monodromy, is constructed in A42.

\section{A characteristic-two cyclic family and its wild reflection}\label{sec:b24}
\label{sec:c44-a42}

\begin{theorem}[A42: a characteristic-two family]\label{res:A42}
Let $E/\mathbf F_2$ have equation $y^2+y=x^3$, and put $X=E^6$.
For every sufficiently large odd integer $t$, there is a
Zariski-dense set of closed parameters of odd degree giving
smooth complete intersections $B=(L,L)\subset X$, with
$c_1(L)=9t\sum_{j=1}^6\eta_j$, such that:
\begin{enumerate}
\item the original pencil is a genuine Lefschetz pencil;
\item the diagonal geometric order-three action is free on $B$;
\item the potential Tate multiplicities of the variable space
are one in its invariant block and two in its imaginary
quadratic block;
\item the actual rational algebraic axis form is positive definite.
\end{enumerate}
The dimension of that algebraic space is one of $0,1,2,3$;
its imaginary contribution has dimension zero or two.
No algebraicity of a remaining potential Tate direction is asserted.
The arithmetic sign step uses the characteristic-two
comparison A41.
\end{theorem}

\begin{proof}
\leavevmode\par
\paragraph{The family and its original pencils.}
Let $\zeta$ be a geometric primitive cube root of unity and set
$g(x_j,y_j)=(\zeta x_j,y_j)$ in every factor. This is the
geometric generator of a $\mu_3$-action defined over $\mathbf F_2$.
It acts by $\zeta$ on all six tangent directions at a fixed point.
Its fixed locus is
\[
 F=(E^g)^6,\qquad \#E^g=3,\qquad \#F=729.
 \tag{A42.1}
\]
Indeed $E^g$ consists of infinity and the two points with $x=0$;
the equation for $y$ there is separable. All these points are
already $\mathbf F_2$-rational. Since the group has prime order,
$F$ is its entire nonfree locus.

Take $M=\boxtimes_{j=1}^6\mathcal O_E(3[0])$ and
\[
 H=\bigotimes_{j=0}^2(g^j)^*M,\qquad
 L=H^t,\qquad a=9t,\qquad h=a\sum_j\eta_j,\qquad
 c=\chi(X,L)=a^6.
 \tag{A42.2}
\]
The norm linearization has trivial fibre character at every
point of $F$. It descends under Frobenius, which reverses $g$.
Let $\chi(g)=\zeta$ and use the affine parameter space
\[
 \mathcal P=H^0(X,L)_1\oplus H^0(X,L)_\chi.
 \tag{A42.3}
\]
Each weight module descends separately to $\mathbf F_2$:
if $g^*s=\zeta s$, then
$g^*\sigma(s)=\sigma((g^{-1})^*s)=
\sigma(\zeta^{-1}s)=\zeta\sigma(s)$.
Thus a parameter is an actual pair $(s_0,s_1)$ of sections,
without a relation between the two geometric coordinates.

For $t$ sufficiently large, uniform Serre vanishing gives
simultaneous jets at every bounded set of geometric points
used below. Taking a weight summand is exact because three
is invertible. At a free orbit its jets are unrestricted
at one chosen representative, the others being determined.
In particular values at four points of the free quotient
are independent, since their inverse image has at most
twelve points. The same argument supplies second jets
and the infinitesimal deformation directions used below.

At a fixed point $s_1$ vanishes, while $s_0$ can be chosen
nonzero. Each such evaluation is onto, so the finitely many
nonvanishing conditions have nonempty intersection over
the algebraic closure. The allowed differential of $s_1$
at that point is an arbitrary covector in a space of
dimension six. Its vanishing is avoided simultaneously
at all fixed points. Consequently the common base avoids
$F$, and both eigenmembers are smooth there.

On the free locus singularity of the common base imposes
two zero values and rank at most one on a $2\times6$
matrix of differentials. This has codimension seven,
greater than the dimension six of the point variable.
Each eigenmember has the usual seven independent singular
first-jet conditions. The corresponding incidences show
that a general base and both eigenmembers are smooth.

Every member is smooth along a smooth base. A noneigenmember
also avoids $F$. Away from the base, its singularity at a
specified point imposes seven first-jet conditions.
Allowing the point and pencil parameter leaves a finite
critical scheme for a general pair. The quadratic term
in its six local variables may have nondegenerate polar
form even in characteristic two: $x_1x_2+x_3x_4+x_5x_6$
is an example. Degenerate polar forms form a proper
closed locus among the second jets. Thus all these
critical points are ordinary nondegenerate quadratic
points, and the critical scheme is reduced.

Two points from distinct free orbits lying in one singular
member impose fourteen conditions on thirteen variables.
They are absent generically. Two points from the same
orbit in a noneigenmember would give zero first jets of
two distinct members at one point, since the character
ratio $\chi/1$ has order three. Both generator first
jets would then vanish at a base point, contradicting
smoothness of the base. The eigenmembers are smooth.
Finally the critical scheme is not empty: its length is
\[
 \int_X c_6(J^1L)=7\int_Xh^6=7\cdot720c>0,
 \tag{A42.4}
\]
using $c(J^1L)=(1+h)^7$ and the rank-drop formula for
two sections of this rank-seven bundle. There is no
contribution at the smooth base. A positive integer
length remains positive when it is divisible by two;
reducedness was established by the polar Hessian, not
by reducing this integer modulo two.
We have obtained a nonempty descended open
$\Omega\subset\mathcal P$ of genuine original pencils.

\paragraph{Exact character ranks.}
The characters of $H^1(X)$ are six copies each of
$\chi$ and $\chi^{-1}$. In degrees zero through four
the multiplicities and the trace at $g$ are
\[
\begin{array}{c|rrr|r}
j&1&\chi&\chi^{-1}&\operatorname{Tr}(g)\\ \hline
0&1&0&0&1\\
1&0&6&6&-6\\
2&36&15&15&21\\
3&40&90&90&-50\\
4&225&135&135&90
\end{array}
\tag{A42.5}
\]
They follow by expanding $(1+\chi z)^6(1+\chi^{-1}z)^6$
modulo $\chi^3=1$. The Euler characteristic of $B$ is
$3600c$. The fixed-point Euler traces of $g,g^2$ on $B$
are zero because their fixed loci are empty. The lower
alternating multiplicities are $(-3,-81,-81)$.
Weak Lefschetz and duality give the same upper
multiplicities. Subtracting these twice and then
the ambient degree-four row yields
\[
 \dim V_0=1200c-219,\qquad
 \dim V_\chi=\dim V_{\chi^{-1}}=1200c+27.
 \tag{A42.6}
\]
Both displayed ranks are odd and exceed eight.
The total rank is $D=3600c-165$. There are no imposed
surface centres and no centre subtractions in this family.

\paragraph{Fourth moments.}
Over the quadratic constant-field extension put
$U=X\setminus F$, $Y=U/C_3$. This is a smooth
six-dimensional quotient of a geometrically connected
finite etale torsor. A uniformly random parameter gives
four-wise independent zero indicators $I_y$, for
$y\in Y(\mathbf F_Q)$, of probability $v=Q^{-2}$.
For $j=0,1$ put
\[
 T_j=\sum_y\chi^j(h_y)(I_y-v),\qquad
 M_Q=\#Y(\mathbf F_Q),\qquad A_Q=\sum_y\chi^2(h_y),
 \tag{A42.7}
\]
where $h_y$ is torsor Frobenius with the matching trace
convention. Geometric connectedness and compact-support
weights give $M_Q=Q^6+O(Q^{11/2})$ and
$A_Q=O(Q^{11/2})$. The nontrivial character has no
top compact-support invariant.

With $\sigma^2=v(1-v)$ and
$\mu_4=v(1-v)^4+(1-v)v^4$, the two-pair/four-equal
expansion, justified by four-wise independence, gives
\[
\begin{split}
\mathbf E(T_0^4)&=3M_Q(M_Q-1)\sigma^4+M_Q\mu_4,\\
\mathbf E(|T_1|^4)&=2M_Q^2\sigma^4+|A_Q|^2\sigma^4
                         +M_Q(\mu_4-3\sigma^4).
\end{split}
\tag{A42.8}
\]
After division by $Q^8$ their limits are three and two.
These are the moments of the variable cohomology.
The equivariant trace formula subtracts $Q^{-2}$
times the ambient point count: upper ambient terms
cancel by Gysin, and its middle part by rational
hard Lefschetz. The remaining terms have weight at
most three. The removed finite locus contributes
only $O(Q^{-2})$, because $B$ avoids it. Hence,
uniformly on the smooth open,
\[
 T_j=\operatorname{Tr}(F_Q\mid V_j^{\rm un})
                                      +O(Q^{3/2}).
 \tag{A42.9}
\]
Purity bounds the normalized traces. Removing
nonsmooth parameters only decreases the nonnegative
fourth-moment sums. Katz's limiting-upper-moment
argument therefore bounds the two geometric invariant
dimensions by three and two. The three orthogonal
and two general-linear contraction tensors supply
the reverse bounds. Their moments are exactly three
and two. All coefficient representations here are
of characteristic zero; the residue characteristic
two does not change these group-theoretic criteria.
Purity also makes the geometric monodromy groups
reductive, by the input recalled in \cite[\S2.1.1]{KatzLAMMLF}
from \cite[1.3.8 and 3.4.3(iii)]{DeligneWeilII}.

\paragraph{A wild reflection, with its smoothing specified.}
We need a degeneration of the four-dimensional bases,
not a singular member of the original five-dimensional
pencil. At one free point prescribe an ordinary
quadratic singularity of the base, and hence at its
three-point orbit, with completed local hypersurface
equation
\[
             x_1x_2+x_3x_4+z^2=0.
 \tag{A42.10}
\]
All other singularities are excluded by the same
independent jet incidences. The two infinitesimal
smoothing directions are represented by $1,z$:
the local first-order deformation space is
$k[z]/(z^2)$. The parameter space maps onto them,
because both values and first jets at this free
orbit can be prescribed.

The characteristic-two ordinary-quadratic normal
form \cite[Exp.~XV, Corollaire~1.3.2(ii) and
Remarque~1.3.3]{SGA7II} therefore gives a trait in the
parameter space whose local equations, after
henselian coordinates, are
\[
 x_1x_2+x_3x_4+z^2+b(t)z+c(t)=0,\qquad
 b(t)=t+O(t^2),\quad c(t)=t+O(t^2).
 \tag{A42.11}
\]
One may first use the formally smooth versal
two-parameter base and then take the curve with
these prescribed tangent directions; the supplied
independent global jets ensure the required local
versality. The total space is regular at the special
node, since $c'(0)=1$, and the generic fibre is
smooth, since $b(t)\ne0$. The three local equations
are transported into one another by $g$.

The associated projective quadric is the sum of
two hyperbolic planes and
$z^2+bzw+cw^2$. Its even Clifford centre is the
quadratic algebra
\[
                  r^2+r=c/b^2.
 \tag{A42.12}
\]
For clarity, rescaling $w$ makes the binary form
$z^2+zv+(c/b^2)v^2$; in its Clifford algebra the
product of the two basis vectors has square plus
itself equal to $c/b^2$. Adding hyperbolic planes
does not change that quadratic centre, equivalently
the two families of maximal isotropic subspaces.
Here $c/b^2=t^{-1}+O(1)$. It is not an
Artin--Schreier coboundary in $\bar k((t))$:
the leading negative pole of $r^2+r$ has even
order whenever $r$ has a pole. The quadratic
character of inertia is therefore nontrivial.

\cite[Exp.~XV, Proposition~3.2.1 and Compl\'ement~3.2.2]{SGA7II}
now give a vanishing cycle of square two with this
quadratic inertia character. This is a wild reflection;
no assertion of tame monodromy in characteristic two
is made. The three cycles are nonzero and mutually
orthogonal, because they have disjoint local supports.
They are perpendicular to the ambient classes, which
are fixed by the degeneration. Their span is the
regular $C_3$-representation. The same inertia element
acts as the product of the three reflections, and
therefore as a reflection on $V_0$ and an order-two
pseudoreflection on $V_\chi$.

The moment criteria \cite[Theorems~1.4.6 and
1.4.2(5)]{KatzLAMMLF} consequently give
\[
                 G_0=O(V_0),\qquad G_\chi\supset SL(V_\chi).
 \tag{A42.13}
\]
Restriction to the dense normal open $\Omega$
does not decrease the geometric image. The group
criterion is over a characteristic-zero coefficient
field and permits the just-produced wild reflection.

\paragraph{Odd-degree closed parameters.}
Odd arithmetic Frobenius reverses the two nontrivial
character spaces. In paired bases its imaginary block
has the form
\[
 F_E=\begin{pmatrix}0&A\\A^{-t}&0\end{pmatrix},\qquad
 F_E^2|V_\chi=AA^{-t}.
 \tag{A42.14}
\]
Its rank $n=1200c+27$ is odd. The reciprocal spectrum
of $AA^{-t}$ and its determinant one force an
eigenvalue one. Thus $F_E$ has eigenvalues $1,-1$.
At fixed determinant of $A$, the matrices
\[
 A=\operatorname{diag}\left(
 b,\begin{pmatrix}0&t_1\\1&0\end{pmatrix},\ldots,
 \begin{pmatrix}0&t_{(n-1)/2}\\1&0\end{pmatrix}\right)
 \tag{A42.15}
\]
make those two eigenvalues simple and avoid every
other member of any prescribed finite root set,
by choosing the $t_j$ generically and adjusting $b$.
The $SL$ projection supplies this open in every
odd arithmetic coset.

The invariant orthogonal block is also odd-dimensional.
In either determinant component its forced eigenvalue
is the determinant, $1$ or $-1$, and a reciprocal-pair
torus makes this the only root in a prescribed finite
set and makes it simple. Work in one translate of
the connected component of the joint geometric
monodromy group. It is irreducible and its projections
contain the connected groups just used. The two
nonempty opens therefore intersect; independence
of the projections is not needed.

The full normalized characteristic polynomial on
$V$ is rational. Its roots of unity have order at
most $2D^2$ by \cite[Proposition~15.65]{TomeIIB}. With
$N=\operatorname{lcm}(1,\ldots,2D^2)$ the two
conditions are the nonvanishing of the coefficients
of $(T-1)^1$ and $(T-1)^2$ in the respective
polynomials $\det(T-F^N)$. They are nonempty
polynomial opens on the indicated odd coset.
An actual arithmetic element meets them by Zariski
density. A finite congruence neighbourhood preserves
both inequalities. Including the quadratic
constant-field cover in that quotient and applying
finite-quotient Chebotarev gives odd-degree closed
points, densely after deletion of any proper closed
subset. At them
\[
                    \tau(V_0)=1,\qquad \tau(eV)=2,
 \qquad e=1-\tfrac13(1+g+g^2).
 \tag{A42.16}
\]
These are generalized multiplicities, so the two
imaginary eigenvalues are simple.

\paragraph{The full integral block and its known ambient part.}
The elliptic equation, the $\mu_3$ action, the norm
bundle and the two weight modules lift over Witt
vectors. Relative Serre vanishing and tame averaging
lift the actual selected pair of sections. Properness
and the Jacobian criterion give a smooth embedded lift.
The rational projectors extend in this actual lift.
Their traces against Frobenius powers are rational
algebraic correspondence intersections, so the
Katz--Messing projector argument gives common
rational block polynomials, including crystalline
cohomology. Purity and the comparison hypotheses
are the actual geometric ones.

Use the full block $eH^4(B)(2)$, not an integral
primitive complement. By \cite[Proposition~15.29]{TomeIIB}, crystalline
universal coefficients, integral Poincare duality
and integral weak Lefschetz, its Betti and crystalline
lattices are self-dual summands of the full middle
lattices. The projector $e$ is self-adjoint and
integral at two. Their bilinear form is even:
for $x\in eM$,
$x+gx+g^2x=0$ and $g$ is an isometry, so
\[
                         q(x,x)=-2q(x,gx).
 \tag{A42.17}
\]
Thus $q(x,x)/2$ defines the required integral
quadratic lattice. Mazur's Hodge comparison applies
by the torsion freeness and first-page degeneration
already provided by \cite[Proposition~15.29]{TomeIIB}. Put $u=g-g^2$;
then $u^2=-3$, $u^\dagger=-u$ and $Fu=-uF$.
The quadratic field $\mathbf Q(\sqrt{-3})$ is
unramified inert at two.

The ambient even cohomology of $X$ is entirely
spanned by actual rational divisor products.
Indeed $\#E(\mathbf F_2)=3$ gives Frobenius polynomial
$T^2+2$; its square is scalar after normalization.
Tate's endomorphism theorem and coordinate/graph
divisors span $H^2(E^6)$, whose products span all
even cohomology. Rational intersection-matrix
inversion supplies a common rational cycle basis.
Their positivity is the Hodge standard conjecture
for Lefschetz classes, which Milne proves
unconditionally \cite[Remarks~3.7--3.8]{MilnePolarizations2002}.

The ambient $eH^4(X)$ has dimension $270$ and embeds
by restriction into $eH^4(B)$ nondegenerately, with
orthogonal complement $eV$. Its Lefschetz
decomposition has primitive degree-four part of
dimension $240$ and the $L H^2(X)_e$ part of
dimension $30$, with no degree-zero contribution.
The preceding unconditional Lefschetz-class sign
therefore gives its actual negative index exactly
thirty. All of it is potential Tate. No integral
splitting of this ambient summand is required.

\paragraph{The nonprimitive Hodge correction and the sign.}
For the Betti block let $\nu_{\rm B}$ be its negative
index and set
$H=h^{3,1}(eH^4)+2h^{4,0}(eH^4)$.
Primitive Hodge--Riemann and Lefschetz decomposition give
\[
 \nu_{\rm B}-2H
 \equiv h^{1,1}(eH^2)-2h^{2,0}(eH^2)
 \equiv -30\equiv2\pmod4.
 \tag{A42.18}
\]
Here the scalar tangent action has
$h^{1,1}(eH^2)=0$, $h^{2,0}(eH^2)=15$.
This explicitly retains the nonprimitive correction;
the primitive formula is not applied to the full block.

If the algebraic image in $eV$ is zero, its sign is
settled. Otherwise $u$ and $F_s$ generate the split
matrix algebra on its two-dimensional potential
Tate space, as in A34a. A nonzero cycle image
spans it. A rational vector $v$ of nonzero norm and
$uv$ have Gram matrix $\operatorname{diag}(b,3b)$.
Together with the full ambient cycle basis they
give a common actual nondegenerate rational basis
for the entire potential Tate part $T$ of
$eH^4(B)$. The Gram determinants prove independence
in every realization; the common Frobenius
polynomial proves exhaustiveness. Their absolute
normalized crystalline classes are fixed.

The characteristic-two comparison of A41 applies
to this full even unimodular block. It yields
\[
                         \nu(T)\equiv\nu_{\rm B}-2H
                                      \equiv2\pmod4.
 \tag{A42.19}
\]
Subtracting the ambient negative index thirty
gives $\nu(eA_B)\equiv0\pmod4$. This index is
at most two; it is zero. Rational Gram inversion
controls any further algebraic class, as in
A34a. The imaginary algebraic contribution
is consequently either zero or a positive plane.
The invariant block has potential multiplicity
one and is positive by A19. The orthogonal
sum is precisely the required positive axis form.
\end{proof}

\paragraph{Sources.}
The characteristic-two geometric input is
\cite[Exp.~XV, 1.3.1(ii), 1.3.2(ii), 1.3.3, 2.2.5(D),
3.1.2, 3.2.1 and~3.2.2]{SGA7II}. The Artin--Schreier
computation above identifies the nontrivial character
that this source requires; an ordinary quadratic
singularity alone would not give it. The moment and
group inputs are \cite[Theorems~1.4.2(5) and~1.4.6,
Lemmas~2.1.4--2.1.6]{KatzLAMMLF}. The tame fixed-point
Euler and weight inputs are those of A35. The sign on
Lefschetz classes is \cite[Remarks~3.7--3.8]{MilnePolarizations2002}.

This answers Question~\ref{q:axis} for a family in
characteristic two. It does not give the sign for
every axis, or a product form for
\cite[cote~16, scan~049]{GrothCote16}.

\section{Six known positive classes in the characteristic-two family}\label{sec:b25}
\label{sec:c44-a42-centres}

\begin{proposition}[A42a: six prescribed classes in characteristic two]\label{res:A42a}
The construction of A42 admits the following refinement over
$k=\mathbf F_8$. For every sufficiently large odd $t$, a
Zariski-dense set of closed parameters of odd degree gives genuine
Lefschetz-pencil axes with a known positive six-dimensional
algebraic variable space $K$. The residual potential Tate
multiplicities are one in the invariant block and two in the
imaginary block. The full variable potential Tate multiplicity
is nine, and the actual algebraic axis space is positive
definite of dimension one of $6,7,8,9$.
\end{proposition}

\begin{proof}
Retain $E:y^2+y=x^3$, $X=E^6$, the scalar geometric
order-three action $g$, the norm polarization and the
section weights $1,\chi$ from A42. Thus
$h=a\sum_i\eta_i$, $a=9t$ and $c=a^6$.
Let $\theta\in\mathbf F_8$ satisfy
$\theta^3+\theta+1=0$, and put
\[
                 P=(\theta+1,\theta^2+\theta)\in E(\mathbf F_8).
 \tag{A42a.1}
\]
Indeed both $x(P)^3$ and $y(P)^2+y(P)$ equal $\theta^2$.
Since $x(P)\ne0$ and $P\ne0_E$, the point is not fixed by $g$.

Take the following two translates of the same abelian surface:
\[
 \begin{split}
 S_{0,0}&=\{(x_1,x_2,P,0_E,0_E,0_E):x_1,x_2\in E\},\\
 S_{1,0}&=\{(x_1,x_2,0_E,P,0_E,0_E):x_1,x_2\in E\},\\
 S_{\epsilon,j}&=g^j S_{\epsilon,0}
       \quad(\epsilon\in\{0,1\},\ j\in\mathbf Z/3).
 \end{split}
 \tag{A42a.2}
\]
These six surfaces are pairwise disjoint. Within one orbit
the nonzero offset has three distinct values; between the
orbits the nonzero offset is in a different coordinate.
They avoid the fixed locus $F=(E^g)^6$. Let $Z$ be their union.
Frobenius of $\mathbf F_8$ fixes $P$ and takes $g$ to $g^{-1}$,
so it permutes $S_{\epsilon,j}$ by $j\mapsto-j$.
Thus the smooth disjoint union $Z$ descends to $k$.

Use the affine parameter space
\[
             \mathcal P_Z=H^0(X,I_ZL)_1
                              \oplus H^0(X,I_ZL)_\chi.
 \tag{A42a.3}
\]
Each weight space descends separately, exactly as in A42;
no equality of their dimensions is asserted. For $t$ large,
Serre vanishing supplies all the bounded simultaneous jets
used below, including jets away from $Z$ and first normal
jets along $Z$. Tame projection to a weight space preserves
surjectivity at any chosen representative of a free orbit.

Along $Z$ the two conormal values form a $2\times4$ matrix.
Its rank-drop locus has codimension three, exceeding the
dimension two of the point variable. A general pair therefore
has a smooth common base along $Z$. The singularity condition
for either one of its divisors has codimension four there,
again exceeding two. At the finite fixed locus the ideal
$I_Z$ is the unit ideal. Thus the invariant section can still
be nonzero at every fixed point, and the weight-one section
can still have nonzero differential there. On the complement
of $Z\cup F$ the original jet incidences of A42 are unchanged.

Consequently the genuine original-pencil argument applies:
six-variable polar Hessians are nondegenerate at critical
points, two distinct orbit conditions have the same
codimension fourteen, and two same-orbit singular points
would force two zero generator first jets at a base point.
There is no critical point on the smooth base. The positive
Porteous number remains $7\int_Xh^6$. We obtain a nonempty
descended open of genuine axes containing all six surfaces.

Write $Q_0=\{1,2\}$ and $R=\{3,4,5,6\}$ and set
\[
 \alpha=\frac1{12a^2}\left(
 3\eta_1\eta_2-
 \sum_{i\in Q_0,\,j\in R}\eta_i\eta_j+
 \sum_{i<j,\ i,j\in R}\eta_i\eta_j\right).
 \tag{A42a.4}
\]
The squarefree product-ring calculation gives
$h^2\alpha=[S_{\epsilon,j}]_X$ and
$\int_X\alpha[S_{\epsilon,j}]_X=1/(4a^2)$.
For each contained surface put
$w_{\epsilon,j}=[S_{\epsilon,j}]_B-\kappa^*\alpha$.
These are rational algebraic variable classes. Their normal
bundle in $X$ is trivial, so
$c_2(N_{S/B})=3h^2|S$ and $[S]_B^2=6a^2$.
Different surfaces have zero intersection on $B$.
Projection off the common ambient part therefore gives
\[
       \bigl(q(w_{\epsilon,j},w_{\epsilon',j'})\bigr)
                  =6a^2 I_6-\frac{1}{4a^2}J_6.
 \tag{A42a.5}
\]
Its eigenvalues are $6a^2$ with multiplicity five and
$6a^2-6/(4a^2)$ once. They are positive. In particular
these classes are independent, and
$K=\langle w_{\epsilon,j}\rangle\cong\mathbf Q[C_3]^2$.
It is stable under both $g$ and normalized Frobenius;
all its Frobenius eigenvalues are $\pm1$.

The bases still avoid $F$, so their character ranks are
exactly those in A42. Rational orthogonal subtraction of
$K$ gives a lisse residual system $W=V\cap K^\perp$ with
\[
        \dim W_0=1200c-221,\qquad
        \dim W_\chi=\dim W_{\chi^{-1}}=1200c+25.
 \tag{A42a.6}
\]
Both ranks are odd and greater than eight.

We verify the only change to the moment calculation.
Over even extensions of $k$, all six components are
defined and each three-component orbit maps to its
quotient as a split $C_3$-torsor. In particular its
character weight is one on every rational quotient
point. Put $Y=(X\setminus(F\cup Z))/C_3$ and take the
same four-wise independent zero indicators of probability
$Q^{-2}$. Their fourth moments still have limits three
and two, since $Y$ has dimension six and its nontrivial
torsor character has no top compact-support invariant.
Removing each surface orbit removes
\[
              (1-Q^{-2})\#S_{\epsilon,0}(\mathbf F_Q)
                            =Q^2+O(Q^{3/2})
 \tag{A42a.7}
\]
from every character trace. With the two orbits this
subtracts precisely the $2Q^2$ trace of $K$ in each
character. Thus the mock traces approximate the residual
traces on $W$ to the same $O(Q^{3/2})$ error as in A42.
Nonnegativity on discarded parameters and the invariant
phase-limsup argument are unchanged.

At a free point outside $Z$, the mixed jet generation
also supplies the degeneration
$x_1x_2+x_3x_4+z^2+b(t)z+c(t)$ with
$b(t)=t+O(t^2)$ and $c(t)=t+O(t^2)$.
The imposed centres remain smooth throughout its
punctured trait. Its three nonzero local vanishing
cycles are orthogonal to the fixed classes in $K$,
as well as to the ambient classes. The precise wild
Clifford-character proof of A42 therefore gives the
same reflection and pseudoreflection on $W_0,W_\chi$.
The moment criteria again give full orthogonal and
at least special-linear geometric projections.

Apply the odd arithmetic-coset and finite-root-set
selection of A42 to the two odd ranks in (A42a.6).
It gives densely many odd-degree closed parameters with
$\tau(W_0)=1$ and $\tau(eW)=2$. The six known classes
are potential Tate, so $\tau(V)=6+1+2=9$.

All the data lift over Witt vectors. In particular
smoothness of the elliptic model lifts $P$ to a point
over $W(k)$; it is not necessary to prescribe separate
Teichmuller coordinates for that point. The six
translated surfaces then lift as a disjoint union,
with the same descent permutation. The actual pair
of sections lifts by relative Serre vanishing and the
weight decomposition. Hence the extending imaginary
action and the actual full even unimodular block of
A41 are available, as are the relative classes in $K$.

For the sign, work on $eH^4(B)$, with the rational
known algebraic summand
$A'=\kappa^*eH^4(X)\perp eK$.
Its negative index is thirty, since $eK$ is a positive
four-dimensional space. The ambient Betti Hodge correction
is still $\nu_{\rm B}-2H\equiv-30\pmod4$.
If the residual algebraic image in $eW$ is zero,
its sign is settled. Otherwise the actual $u,F_s$
actions and rational Gram construction of A34a give
a common nondegenerate cycle basis for that entire
two-dimensional potential Tate plane. Together with
the known basis of $A'$ it supplies the full certificate
for A41a. That theorem makes the negative index of
the residual plane divisible by four, hence zero.
The invariant residual direction is positive by
A15/A19 after the positive two-dimensional $K_0$.
The full axis space is positive. Its invariant
dimension is two or three and its imaginary dimension
is four or six, giving exactly the stated alternatives.
\end{proof}

The inputs are the wild-monodromy argument of A42 and
the dyadic comparison A41, with the elementary centre
Gram calculation above. This gives a nonzero positive
axis space in the same characteristic-two family. It
does not settle Question~\ref{q:axis} for an arbitrary
axis, or the product-form problem of
\cite[cote~16, scan~049]{GrothCote16}.

\section{Unconditional full heights for the elliptic-power families}\label{sec:b26}
\label{sec:c44-a42b}

\begin{corollary}[A42b: the full original-pencil height]\label{res:A42b}
Let $X/\overline{\mathbf F}_p$ be an abelian $2m$-fold
geometrically isomorphic to a power of one elliptic curve.
Let $h=c_1(L)$ with $L$ very ample, let a pencil in $|L|$ be a
genuine Lefschetz pencil with smooth axis $B$, and suppose its
algebraic axis form $(-1)^{m-1}\int_B ww'$ is positive definite.
Then the signed height $h_G$ of \cite[(17.1)]{TomeIIB} on the entire group
$\mathcal H=\CH^m(Y)_{\mathrm{hom},\mathbf Q}$ is positive
semidefinite, its radical is exactly
\[
 \mathcal H_0=\operatorname{im}\bigl(
 \CH^m(\operatorname{Bl}_B X)_{\mathrm{hom},\mathbf Q}
       \longrightarrow\CH^m(Y)_{\mathbf Q}\bigr),
 \tag{A42b.1}
\]
and the induced form on $\mathcal H/\mathcal H_0$ is
positive definite. Hypothesis~(HSA) is not needed.

In particular it applies to the cyclic families A35
(including $p=5$ by A37b), A38, A40, A42 and A42a, whose line
bundles are very ample for the large $t$ used there.
It follows directly from their axis signs and the
Lefschetz-class theorem for their ambient varieties.
\end{corollary}

\begin{proof}
\leavevmode\par
\paragraph{The ambient algebraic classes.}
We record why powers of a single elliptic curve have no
algebraic classes outside their divisor-generated algebra.
Descend $E$ to a finite field $\mathbf F_q$ and fix
$\ell\ne p$. All classes and all cycles under consideration
are allowed to descend to a further finite extension.
Use the exterior algebra description
\[
 H^*(E^n,\mathbf Q_\ell)
       =\bigwedge^* H^1(E^n,\mathbf Q_\ell).
 \tag{A42b.2}
\]

First suppose $E$ is ordinary. Over a coefficient field
splitting its Frobenius polynomial, write
$H^1(E^n)=U\oplus U'$, where the eigenvalues are
$\alpha,\beta$, with $\alpha\beta=q$ and
$\dim U=\dim U'=n$. The ratio $\alpha/\beta$ is not a
root of unity: its two $p$-adic valuations are nonzero
and opposite, since the slopes are zero and one.
A degree-$2r$ exterior monomial with $a$ factors from
$U$ and $b$ from $U'$, $a+b=2r$, has normalized
Frobenius eigenvalue
\[
 q^{-r}\alpha^a\beta^b=(\alpha/\beta)^{a-r}.
 \tag{A42b.3}
\]
It is a root of unity if and only if $a=b=r$.
Every such balanced monomial is a product of $r$
balanced degree-two monomials. Thus all potential
Tate classes are generated by the potential Tate
classes in degree two. This equality descends to
$\mathbf Q_\ell$, because it holds after a faithful
coefficient-field extension.

For supersingular $E$, pass to a finite extension
on which Frobenius is scalar on $H^1(E)$.
Then every degree-two class is Tate, and products
of degree-two wedges span every even exterior power.
For the particular supersingular curves in the stated
applications, the scalar-power assertion is already
explicit in A35, A40 and A42. In either case Tate's
endomorphism theorem realizes the degree-two Tate
space by coordinate and graph divisors. Equivalently,
its divisor form follows by identifying rational
Neron--Severi classes with symmetric homomorphisms
to the dual abelian variety. Consequently all potential
Tate spaces are spanned over $\mathbf Q_\ell$ by
actual products of rational divisor classes.

This scalar-extension assertion also gives the required
\emph{rational} statement about algebraic classes.
The Poincare pairing between complementary potential
Tate spaces is perfect. Indeed Frobenius is semisimple,
and every eigenvalue pairs only with its inverse
on normalized complementary degree. Choose bases
of the two Tate spaces consisting of actual divisor
products $d_i$ and $e_j$. Their intersection matrix
$M=(\int d_i e_j)$ is rational and invertible.
For any rational algebraic class $z$, the numbers
$\int z e_j$ are rational. The coordinates of $z$
in the basis $d_i$ are therefore rational, by
multiplication by $M^{-1}$. Hence the entire rational
algebraic class space equals the divisor-generated
class space in every codimension. This applies over
$\overline{\mathbf F}_p$; the field extension used in
the proof imposes no rationality requirement on $z$.
A form of $E^n$, such as the quadratic twist in A38,
has the same geometric conclusion.

\paragraph{Primitive sign and the height quotient.}
Milne's published Lefschetz-class theorem gives
unconditionally the signed Hodge standard form on
primitive divisor-generated classes, for every
ample rational polarization and in arbitrary
characteristic. By the preceding paragraph, it
applies to the whole algebraic primitive space
\[
 A_X=\ker\bigl(L_h:\Alg^m(X)\longrightarrow
                    H^{2m+2}(X)(m+1)\bigr).
 \tag{A42b.4}
\]
In middle degree its form is exactly
$(-1)^m\int_Xzz'$, so it is positive definite.

Now apply the height isometry over the original field,
\cite[Theorem~17.3]{TomeIIB}. The injective specialization
it requires holds for a genuine Lefschetz pencil of
hyperplanes on an abelian variety by
\cite[Proposition~17.1]{TomeIIB}; no finite cover is taken.
The canonical isometry is
\[
 \mathcal H/\mathcal H_0\simeq A_X\perp A_B,
 \qquad Q=(-1)^m\int_Xzz'+(-1)^{m-1}\int_Bww'.
 \tag{A42b.5}
\]
Both summands are positive definite. Thus the quotient
form is positive definite, and its pullback has
radical exactly $\mathcal H_0$, proving the claim.
The named axis theorems verify the second summand;
their ambients are geometric sixth powers of their
stated elliptic curves, including the form in A38.
\end{proof}

\paragraph{Sources.}
The divisor input is Tate's theorem \cite[Main Theorem
and~(1)]{Tate1966}. The sign input is the case of
Lefschetz classes, \cite[Remarks~3.7--3.8]{MilnePolarizations2002},
not the conditional Theorem~3.3 of that paper. The
exterior-algebra and rational Gram arguments above
specialize it to the ambients used here.

For \cite[cote~44, scan~004, Th.~5]{GrothCote44}, this
proves the full signed height conclusion over the
original field for these families, with the primitive
normalization of scans~008--009. It uses the Chow
blow-up formula, Weil cohomology and the primitive form
of \cite[Theorem~17.3]{TomeIIB}. Nothing follows about
arbitrary finite covers, all special axes, or the
product form needed in \cite[cote~16, scan~049]{GrothCote16}.
For a general abelian ambient the same argument needs
hypothesis~(HSA); for these powers of elliptic curves
it does not.

\section{The remaining effectivity step for continuous cycle classes}\label{sec:b27}
\label{sec:c44-formal-k-effectivity}

The continuous $K$-theory theorem for arbitrary
ramification does not give the cycle required in
approach~(a). Here is an exact, elementary effectivity
condition, and an obstruction to obtaining it from ranks
and numerical positivity alone. This locates the
remaining step; it is not a lifting theorem.

\begin{lemma}[A31d: finite special-fibre representatives]\label{res:A31d}
Let $R$ be a complete discrete valuation ring with
uniformizer $\pi$ and finite residue field $k$, and let
$\mathcal X/R$ be smooth projective. Put
$X_n=\mathcal X\otimes_R R/(\pi^n)$.
Let $(\xi_n)\in\varprojlim_n K_0(X_n)$ be a compatible
integral system. The following conditions are equivalent.
\begin{enumerate}
\item There are vector bundles $E,F$ on $\mathcal X$
such that $[E|X_n]-[F|X_n]=\xi_n$ for every $n$.
\item There is a finite list of pairs of vector bundles
$(E^{(j)}_1,F^{(j)}_1)$ on $X_1$ such that, for
arbitrarily large $n$, there are vector bundles
$E_n,F_n$ on $X_n$ with
\[
 [E_n]-[F_n]=\xi_n,
 \qquad
 (E_n|X_1,F_n|X_1)\cong
            (E^{(j)}_1,F^{(j)}_1)
\]
for some member of that fixed list.
\end{enumerate}
The same assertion applies after multiplying the entire
system by one fixed integer. It concerns a specified
compatible system; it does not assert that this system
is the only possible lift of its special cohomology class.
\end{lemma}

\begin{proof}
The first condition gives the second with a one-element
list. For the converse, consider the tree whose vertices
at depth $n$ are isomorphism classes of pairs of vector
bundles on $X_n$ with the indicated $K_0$ difference and
special fibre in the fixed list. Connect a pair to its
restriction at depth $n-1$, and add one root above the
finite first level. Compatibility of the $\xi_n$ makes
this a tree of admissible restrictions. The hypothesis
gives vertices at arbitrarily large depths.

Every vertex has only finitely many children. Indeed,
$X_n\hookrightarrow X_{n+1}$ has square-zero ideal
$\pi^n\mathcal O/\pi^{n+1}\mathcal O\cong\mathcal O_{X_1}$.
For a vector bundle $G_n$, if one lift exists, its lifts
with identified reduction form a torsor under
\[
                  H^1(X_1,\mathcal E nd(G_1)).
\]
For completeness, trivialize $G_n$ on a finite affine
cover. Two lifts have transition matrices differing by
$1+\pi^n a_{ij}$; the transition identity is the
additive Cech cocycle condition for $\mathcal E nd(G_1)$,
and changes of local trivialization are its coboundaries.
The cover may be chosen affine with affine intersections,
since $X_1$ is separated, so it computes this coherent
cohomology. Its dimension over $k$ is finite by properness,
and its underlying set is finite because $k$ is finite.
Forgetting the identified reduction cannot increase the
number of isomorphism classes. Apply this to both bundles.

The elementary finite-branching tree lemma now gives an
infinite branch. Equivalently, among finitely many children
of a vertex with descendants at arbitrary depths, one has
descendants at arbitrary depths; choose it successively.
Choose restriction isomorphisms along the branch. They
give compatible systems of actual bundles, not merely
equalities in $K_0$.

Grothendieck existence algebraizes the two coherent
systems to coherent sheaves $E,F$ on $\mathcal X$.
They are locally free. At a point of the special fibre,
their completed stalks are free: compatible bases can be
lifted successively through the nilpotent thickenings.
Faithful flatness of completion of a noetherian local
ring then gives local freeness at that point. The
non-locally-free loci are closed and proper over $R$;
they avoid its closed fibre, so their closed images in
$\operatorname{Spec}R$ are empty. Thus $E,F$ are bundles
everywhere. Their restrictions have the required classes.
\end{proof}

\begin{lemma}[Fixed rank and class do not bound representatives]
Let $B$ be a smooth projective variety admitting a
surjective morphism $f:B\to E$ to an elliptic curve
with a rational point $o$. There are vector bundles
$G_n$ on $B$ such that
\[
       \operatorname{rk}G_n=2,
       \qquad [G_n]=2[\mathcal O_B]\quad\hbox{in }K_0(B),
       \qquad h^0(B,G_n)\ge n.
\]
In particular they have the same Chern classes and
Hilbert polynomial, but are not contained in a bounded
flat family of coherent sheaves. This holds on the
positive axes constructed in A35 as well.
\end{lemma}

\begin{proof}
Set $L=\mathcal O_E(o)$ and
$G_n=f^*(L^n\oplus L^{-n})$.
The successive divisor exact sequences on $E$ give
\[
     [L^n]=[\mathcal O_E]+n[\mathcal O_o],
     \qquad
     [L^{-n}]=[\mathcal O_E]-n[\mathcal O_o].
\]
Here $\mathcal O_o$ is perfect, so the identities hold
in $K_0$ and pull back along $f$. This proves the exact
class identity. Riemann--Roch on the elliptic curve
gives $h^0(E,L^n)=n$ for $n>0$, and surjectivity of
$f$ makes the pullback on sections injective.

In any bounded flat family on the fixed projective
variety, upper semicontinuity and quasi-compactness of
the parameter scheme bound $h^0$. The displayed growth
therefore rules out boundedness, despite the fixed
rank, exact $K_0$ class and Hilbert polynomial.

For an axis $B\subset E^6$ of A35, a coordinate
projection restricts to a surjection $f:B\to E$.
Indeed, with $h=a\sum\eta_i$,
\[
          \int_B f^*[o]h^3
                    =\int_{E^6}\eta_1h^5=5!a^5>0.
\]
The projection could not be constant, and a nonconstant
proper map from the connected variety to $E$ is
surjective. Hence the example is compatible with the
proved positivity of the algebraic primitive form.
\end{proof}

\paragraph{What this does and does not obstruct.}
Adding $G_n$ to both members of any bundle-pair
representative preserves its virtual class and every
primitive intersection number. Even the separate
ranks and Hilbert polynomials remain independent of
$n$. Thus these numerical data alone do not bound
all representatives. The example does not rule out
a bounded choice: the class $2[\mathcal O_B]$ itself
has an evident bounded representative. For the
particular primitive continuous class, the unresolved
issue is precisely the existence of a finite list as
in the first lemma, or another effectivity argument.
No such list has been obtained from positivity here.

The finite residue-field hypothesis in that lemma is
substantive. A finite-dimensional deformation space
over $\overline{\mathbf F}_p$ need not have finitely
many points. Passing to that field without a uniform
finite field of definition does not preserve the
finite-branching proof. Neither lemma asserts
non-liftability, or liftability, of the A14 class on an arbitrary ramified model.

\paragraph{Sources.}
Grothendieck's existence theorem is used in its projective
form \cite[Tag~0885]{Stacks}, with the effectivity and
flatness formulation of \cite[Tag~08W9]{Stacks}. The two
finite-branching and unboundedness arguments above are
proved here.

\cite[Theorem~D, Question~1.4, Definition~4.1 and
Examples~4.3--4.4]{AMMN2022} give the continuous criterion
and distinguish it from algebraization of proper schemes. Rationalization after
the inverse limit supplies a fixed common denominator
for one continuous class; it does not supply compatible
bundle representatives. Multiplication by a denominator
divisible by $p$ can annihilate a nonzero obstruction
in a first-order $k$-vector space, so it does not
repair the initial-support condition of \cite[Theorem~15.36]{TomeIIB}.

The more recent sources keep this distinction.
\cite[Lemma~11.3 and Proposition~11.4]{HuWitt2026}
concerns infinitesimal and continuous groups.
\cite[Theorems~0.1--0.2 and~(0.2)]{Efimov2025} computes
continuous $K$-theory of a larger nuclear category; its
compact objects are identified separately with perfect
complexes. Neither theorem gives the required
identification with $K_0$ of a proper scheme.

For Question~\ref{q:axis}, the two lemmas locate the
remaining effectivity problem for classes in
approach~(a). They do not settle the question for
arbitrary axes.

\section{Finite support jets at the first ramified obstruction}\label{sec:b28}
\label{sec:c44-first-ramified-jets}

\paragraph{Scope.}
The coherent restriction theorem below is stronger than \cite[Proposition~15.28]{TomeIIB}, and in
characteristic three it has a two-term de Rham version.  The final
paragraph states the remaining obstruction explicitly.  In particular,
none of these statements identifies the ordinary normal obstruction
with the first ramified crystalline period.

\begin{proposition}[A31e: primitive restriction to fixed finite thickenings]\label{res:A31e}
Let $S$ be a fixed smooth surface in an abelian sixfold $X$, let $H$ be
ample, and fix $m\geq1$. For all sufficiently large $t$, let
$B\subset X$ be any smooth intersection of two divisors in
$|L|$, where $L=H^t$, containing $S$. Write $J=I_{S/X}$,
$I=I_{S/B}$, $S_m=\operatorname{Spec}_B(\mathcal O_B/I^m)$,
and $F=\Omega_B^3$. Then restriction induces a surjection
\[
 \ker\bigl(H^1(B,F)\xrightarrow{\kappa_*}
                         H^3(X,\Omega_X^5)\bigr)
       \longrightarrow H^1(S_m,F|S_m).
 \tag{A31e.1}
\]
The bound is uniform in $B$. The dual local-to-global map
\[
 H^1\bigl(B,\mathcal Ext^2_B(\mathcal O_{S_m},\Omega_B^1)\bigr)
       \longrightarrow H^3(B,\Omega_B^1)
 \tag{A31e.2}
\]
is injective, and its pairing with the coherent primitive test space
in (A31e.1) is already nondegenerate on its source.
\end{proposition}

\begin{proof}
The case $m=1$ is the restriction part of \cite[Proposition~15.28]{TomeIIB}. Suppose $m\geq2$.
For every integer $a$ there is an exact sequence on $X$
\[
 0\longrightarrow J^{m-2}L^{a-2}
   \longrightarrow (J^{m-1}L^{a-1})^{\oplus2}
   \longrightarrow J^mL^a
   \longrightarrow \kappa_*(I^mL^a|B)\longrightarrow0.
 \tag{A31e.3}
\]
Here $J^0=\mathcal O_X$. To check exactness, work first at a point
of $S$. The two equations $f_0,f_1$ of $B$ have independent images
in $J/J^2$, since $B$ is smooth. Complete them to four regular
parameters generating $J$. The associated graded ring for $J$ is
a polynomial ring over $\mathcal O_S$. Thus
\[
 (f_0,f_1)\cap J^m=(f_0,f_1)J^{m-1},
 \qquad (J^{m-1}:f_i)=J^{m-2}.
 \tag{A31e.4}
\]
The ordinary Koszul relation between $f_0,f_1$ therefore gives
(A31e.3). Outside $S$, it is their usual Koszul resolution. These
local descriptions use the actual sections of $L$, so glue to
the displayed global sequence.

Serre vanishing for the finitely many fixed coherent sheaves
$J^{m-2},J^{m-1},J^m$ gives, for $t$ sufficiently large,
\[
 \begin{split}
 H^j(B,I^mL^3)&=0 \qquad(j>0),\\
 H^j(B,I^mL^2)&\simeq H^{j+2}(X,J^{m-2}) \qquad(j>0).
 \end{split}
 \tag{A31e.5}
\]
These identifications are natural for $J^{m-2}\hookrightarrow
\mathcal O_X$ and the corresponding untwisted Koszul resolution
of $L^2|B$. The quotient $\mathcal O_X/J^{m-2}$, when nonzero,
is supported on a scheme of dimension two. Consequently
\[
 \begin{split}
 H^2(B,I^mL^2)&\xrightarrow{\sim}H^2(B,L^2|B),\\
 H^1(B,I^mL^2)&\twoheadrightarrow H^1(B,L^2|B).
 \end{split}
 \tag{A31e.6}
\]
For $m=2$, both statements are isomorphisms, since $J^0=
\mathcal O_X$.

Tensor the exact tangent--adjunction sequence
\[
 0\longrightarrow F\longrightarrow(L^2|B)^{\oplus6}
                      \longrightarrow(L^3|B)^{\oplus2}
                      \longrightarrow0
 \tag{A31e.7}
\]
by $I^m$. This remains exact because its quotient is locally
free. Equations (A31e.5)--(A31e.6) show that
$H^2(B,I^mF)\to H^2(B,F)$ is an isomorphism. Hence
$H^1(B,F)\to H^1(S_m,F|S_m)$ is surjective. Moreover the
image of $H^1(B,I^mF)$ surjects onto
$H^1(B,L^2|B)^{\oplus6}$. The latter is exactly the coherent
Gysin target after the double Koszul boundary, by \cite[Proposition~15.28]{TomeIIB}.
Subtracting such a class kills the ambient Gysin without
changing restriction to $S_m$. This proves (A31e.1).

The power of a regular two-generator ideal is perfect of grade
two: its usual Hilbert--Burch resolution has length two for its
quotient. Thus $S_m$ is a Cohen--Macaulay surface with dualizing
sheaf
$\omega_{S_m}=\mathcal Ext^2_B(\mathcal O_{S_m},\omega_B)$.
Since $F^*=\Omega_B^1\otimes\omega_B^{-1}$, one has
\[
 \mathcal Ext^2_B(\mathcal O_{S_m},\Omega_B^1)
             =\omega_{S_m}\otimes(F|S_m)^*.
 \tag{A31e.8}
\]
Serre duality on $S_m$ and on $B$ identifies the dual of the
restriction map with (A31e.2). This is also its local-cohomology
description: the Ext sheaf maps to $\mathcal H^2_S(\Omega_B^1)$,
and the ensuing cohomology map is the local-to-global map. The
trace adjunction proves compatibility with restriction. Dualizing
(A31e.1) now gives both assertions about (A31e.2).
\end{proof}

\paragraph{Why this coherent injection does not identify the ramified cocycle.}
Take $p>2$, $R=W(k)[\pi]/(\pi^{p-1}-p)$ and $R_2=R/\pi^2$,
with the inherited canonical divided powers. Locally let $S$ be
defined by $(x,y)$ in a smooth fourfold. For displacement
$\pi(a\partial_x+b\partial_y)$ the first ramified PD homotopy
has the ordinary term
\[
 \pi\left(\frac{a}{x}\,d\log y-
                       \frac{b}{y}\,d\log x\right)
 \tag{A31e.9}
\]
and the additional closed term $\pi\xi$, where
\[
 \xi=\frac{a^p}{x^p}\,d\log y
                  -\frac{b^p}{y^p}\,d\log x.
 \tag{A31e.10}
\]
This follows by applying the convergent PD logarithm separately
in the two coordinates, as in \cite[Counterexample~15.33]{TomeIIB}. Products of two of its
surviving coefficients vanish in $R_2$. Only powers $1$ and $p$
survive, since $v_\pi(\pi^j/j)=j-(p-1)v_p(j)$ equals one
exactly at these two values. Over the more general boundary
$p=u\pi^{p-1}$, the extra term is multiplied by
$\bar u^{-1}$.

The closed term (A31e.10) is not coordinate invariant as an actual
section of $\mathcal H^2_S(\Omega_B^1)$. For an explicit check,
take $a=1,b=0$ and change coordinates to $x'=x$, $y'=y+x$.
The normal components in the new coordinates are $a'=b'=1$.
In generalized fractions, expanding in $x/y$ and discarding
terms without both poles gives
\[
 \xi'-\xi=d\vartheta,\qquad
 \vartheta=\sum_{j=0}^{p-2}
          \frac{(-1)^j}{j+1}\,x^{j-p+1}y^{-j-1}.
 \tag{A31e.11}
\]
Indeed the $dx$ coefficient of $d\vartheta$ is
$\sum_{j=0}^{p-2}(-1)^j x^{j-p}y^{-j-1}$, while the
$dy$ coefficient is
$\sum_{j=1}^{p-1}(-1)^j x^{j-p}y^{-j-1}$. These are exactly
the two coefficients in $\xi'-\xi$. Every denominator $j+1$
is a unit in $k$. The expression and its differential are
nonzero in local cohomology. The function $\vartheta$ is killed
by $I^{p-1}$, whereas $\xi$ is killed by $I^p$.

Thus the descent of the correction can involve an actual
degree-zero-form Cech term. Its natural finite-pole complex is
\[
 \left[
 \mathcal Ext^2_B(\mathcal O_{S_{p-1}},\mathcal O_B)
       \xrightarrow{d}
 \mathcal Ext^2_B(\mathcal O_{S_p},\Omega_B^1)
 \right],
 \tag{A31e.12}
\]
with terms in form degrees zero and one. These Ext sheaves are
viewed as the corresponding pole-bounded submodules of local
cohomology. Differentiation raises total pole order by at most
one, so defines the displayed map. The computation proves
that replacing the total descent class by a raw Cech cocycle
in its second term requires justification; (A31e.1) alone does
not supply it.

\begin{proposition}[A two-term primitive jet restriction in characteristic three]
In the preceding geometric setting, suppose $k=\overline{\mathbf F}_3$
and $B$ is a genuine Lefschetz axis. For $t$ sufficiently large,
let
\[
 \mathcal J_3=
 \left[\Omega_B^3/I^3\Omega_B^3
               \xrightarrow{d}\Omega_B^4/I^2\Omega_B^4\right],
 \tag{A31e.13}
\]
in degrees three and four. This differential is well-defined
because $d(I^3)\subset I^2\Omega_B^1$. Then
\[
 \ker\left(F^3H^4_{\mathrm{dR}}(B/k)
                 \xrightarrow{\kappa_*}F^5H^8_{\mathrm{dR}}(X/k)\right)
          \twoheadrightarrow\mathbb H^4(B,\mathcal J_3).
 \tag{A31e.14}
\]
This is a statement about finite jet complexes on the special
fibre, not a comparison theorem for the canonical ramified period.
\end{proposition}

\begin{proof}
An embedded lift exists by \cite[Proposition~15.13]{TomeIIB}. \cite[Proposition~15.29]{TomeIIB} applied to that lift gives
$E_1$ degeneration for $B$, as well as the usual degeneration
for the abelian variety $X$. In particular
$\mathbb H^4(B,\Omega_B^{\geq3})=F^3H^4_{\mathrm{dR}}(B/k)$
and every differential induced by $d$ on coherent Hodge
cohomology is zero.

The kernel of restriction to (A31e.13) is
\[
 \mathcal K_3=[I^3\Omega_B^3\xrightarrow{d}I^2\Omega_B^4]
 \tag{A31e.15}
\]
in the same two degrees. From (A31e.5)--(A31e.7) one has
\[
 \begin{split}
 H^2(B,I^3\Omega_B^3)&\xrightarrow{\sim}H^2(B,\Omega_B^3),\\
 H^j(B,I^2\Omega_B^4)&\xrightarrow{\sim}H^j(B,\Omega_B^4)
                                                   \quad(j=1,2).
 \end{split}
 \tag{A31e.16}
\]
The second line uses $\Omega_B^4=L^2|B$ and $m=2$, whose
leftmost term in (A31e.3) is $\mathcal O_X$. The maps
$d:H^j(I^3\Omega_B^3)\to H^j(I^2\Omega_B^4)$ for $j=1,2$
are zero: their composites with the injective maps in the
second line of (A31e.16) are the zero global Hodge differentials.
The two-term hypercohomology spectral sequence consequently
gives a commutative diagram of short exact sequences
\[
 \begin{array}{ccccccccc}
 0&\to&H^1(I^2\Omega_B^4)&\to&\mathbb H^5(\mathcal K_3)
       &\to&H^2(I^3\Omega_B^3)&\to&0\\
 &&\downarrow\wr&&\downarrow&&\downarrow\wr\\
 0&\to&H^1(\Omega_B^4)&\to&\mathbb H^5(\Omega_B^{\geq3})
       &\to&H^2(\Omega_B^3)&\to&0.
 \end{array}
 \tag{A31e.17}
\]
Thus the middle vertical map is an isomorphism. The exact
triangle of restriction proves surjectivity from the full
$F^3H^4_{\mathrm{dR}}(B/k)$ to $\mathbb H^4(\mathcal J_3)$.

We can kill its ambient Gysin while keeping this restriction
unchanged. First, $\mathbb H^4(\mathcal K_3)$ surjects onto
$H^1(I^3\Omega_B^3)$ because its next differential was just
shown to be zero. By (A31e.5)--(A31e.7), the image of this last
group in the lower graded Gysin target
$H^3(X,\Omega_X^5)$ is surjective. Second, the double-boundary
map
\[
 H^0(B,I^2\Omega_B^4)\twoheadrightarrow H^2(X,\Omega_X^6)
 \tag{A31e.18}
\]
is surjective. Indeed use (A31e.3) with $m=a=2$; its two positive
terms have no higher cohomology, and its left term is
$\mathcal O_X$. The map to the ordinary Koszul resolution has
identity on this left term, so its double boundary is precisely
the restriction of the top graded Gysin. Passing through the
cokernel of $d:H^0(I^3\Omega_B^3)\to H^0(I^2\Omega_B^4)$
does not change (A31e.18), since an exact de Rham class has zero
Gysin. These two graded surjections show
\[
 \mathbb H^4(\mathcal K_3)\twoheadrightarrow
                              F^5H^8_{\mathrm{dR}}(X/k).
 \tag{A31e.19}
\]
Subtract such a class from any lift of a requested element of
$\mathbb H^4(\mathcal J_3)$. Its restriction is unchanged and
its Gysin is zero. This proves (A31e.14).
\end{proof}

\paragraph{The precise map still not controlled.}
For the actual A14 surface in a selected axis, take a candidate
mixed-characteristic lift with $e=p-1$ and $p=3$. Its reduction
modulo $\pi^2$ has an ordinary embedded obstruction
$o\in H^1(S,N_{S/B})\otimes(\pi)/(\pi^2)$. The ordinary
component is the injective semiregularity map of \cite[Proposition~15.28]{TomeIIB}. The
canonical PD descent also has the Frobenius-shaped component
(A31e.10) and the coordinate-change homotopies (A31e.11).
One must identify its full supported two-term hypercohomology
class, and prove that its vanishing forces $o=0$.
Neither (A31e.2) nor (A31e.14) proves that the ordinary and
Cartier-shaped contributions cannot cancel in that group.
In particular the absence of an ordinary support lift cannot
be inferred solely from the nonzero coherent semiregularity
image, and supersingularity of $H^1(S)$ does not compute this
supported Cartier operation. No such noncancellation assertion
for the specified A14 immersion has been established here.

There is also a tempting automatic initial support which does
not repair this step. Since $B_2$ is in characteristic $p$,
absolute Frobenius factors through its special fibre. The
inverse image of $S$ is an initial local complete intersection
with equations $(x^p,y^p)$ and multiplicity $p^2$. But its
coherent codimension-two semiregularity expression is
\[
 \frac{a\,d(y^p)-b\,d(x^p)}{x^py^p}=0.
 \tag{A31e.20}
\]
Thus the ordinary injectivity result for the smooth surface
does not extend to this Frobenius-thickened substitute. This
is the explicit obstruction to using the initial Frobenius
construction behind \cite[Lemma~3.10]{BerthelotOgusFIsoc} as a direct
replacement for the initial smooth support in \cite[Theorem~15.36]{TomeIIB}.

\paragraph{Sources.}
The proofs use the tangent, Koszul and Gysin calculation of
\cite[Proposition~15.28]{TomeIIB} and the degeneration of
\cite[Proposition~15.29]{TomeIIB}, and give the new ideal-power
and coordinate-change calculations in full. The PD logarithm
is \cite[\S3.1]{BerthelotOgusFIsoc}; the boundary and the
initial Frobenius construction are
\cite[Lemmas~3.9--3.10]{BerthelotOgusFIsoc}.
This refines approach~(a) to Question~\ref{q:axis}. It gives
neither a lift of a primitive class nor a nonliftability
theorem for all ramification.

\section{The first ramified step for sufficiently general prescribed-centre axes}\label{sec:b29}
\label{sec:c44-a31f}

\begin{theorem}[A31f: exclusion of ramification two in characteristic three]\label{res:A31f}
Let $k=\overline{\mathbf F}_3$, let $S\subset X$ be the smooth
nonliftable surface in the abelian sixfold of A14, and fix an ample
line bundle $H$ on $X$. For all sufficiently large $t$ there is a
nonempty open set of pairs in $H^0(X,I_{S/X}H^t)^2$ whose axes
$B$ are smooth genuine Lefschetz-pencil axes and have the following
property. For every complete mixed-characteristic DVR $R$ with residue
field $k$ and absolute ramification index $e\leq2$, and every smooth
projective abstract lift $\mathcal B/R$ of $B$, the fixed primitive class
\[
 w=[S]_B-\kappa^*(L_h^2)^{-1}[S]_X,
                 \qquad h=c_1(H^t),
 \tag{A31f.1}
\]
does not lie in $F^2H^4_{\mathrm{dR}}(\mathcal B_K/K)$ under the
canonical crystalline comparison.

The selected axes may be taken inside this open. On those axes
the nonzero primitive etale class also cannot lift algebraically on
the geometric generic fibre of any such model. A finite field
extension used to define a generic cycle does not weaken this
assertion. No conclusion is made for models with $e\geq3$.
\end{theorem}

\paragraph{Notation for the local calculation.}
For the moment let $S$ be any smooth surface in a smooth fourfold $B$
over $k$, with ideal $I$ and normal bundle $N$. Put
\[
 M_m^a=\mathcal Ext^2_B(\mathcal O_B/I^m,\Omega_B^a)
           \subset\mathcal H^2_S(\Omega_B^a),\qquad
 C=[M_2^0\xrightarrow{d}M_3^1].
 \tag{A31f.2}
\]
The two terms of $C$ have form degrees zero and one. Local cohomology
with supports has the additional shift by two. The inclusion in
(A31f.2) identifies $M_m^a$ with the annihilator of $I^m$: this follows
from $R\Gamma_I(\Omega_B^a)=\mathcal H^2_I(\Omega_B^a)[-2]$
and applying $R\mathcal Hom(\mathcal O_B/I^m,-)$.
In normal coordinates $x,y$, its fractions have total normal
denominator at most $m+1$.

Write $F_S:S\to S^{(1)}$ for relative Frobenius, and let $N^{(1)}$
denote base change of $N$ along Frobenius of $k$. This is distinguished
from applying a Frobenius operation to $H^1(S,\mathcal O_S)$.
After Frobenius pushforward, $C$ is a complex of coherent
$\mathcal O_{S^{(1)}}$-modules: cubes of elements of $I$ annihilate
both terms, and $d$ is linear for cubed functions.

\begin{lemma}[The two obstruction summands in the finite-pole quotient]
The differential in (A31f.2) is injective. Let $Q$ be its cokernel,
so that $\mathbb H^2(C)=H^1(S^{(1)},Q)$. There are natural injections
\[
 j:F_{S*}N\hookrightarrow Q,\qquad
 c:N^{(1)}\hookrightarrow Q,
 \tag{A31f.3}
\]
with disjoint images. The first is ordinary contraction with the
fundamental fraction. The second is inverse Cartier on that
contraction. The quotient by their direct sum has a finite
filtration with successive factors among
\[
 \begin{gathered}
 F_{S*}\bigl(\det N\otimes\Gamma^{m-1}N\otimes\Omega_S^1\bigr)
                                       \quad(m=1,2,3),\qquad
 F_{S*}\operatorname{Sym}^2N,\\
 F_{S*}(N\otimes\det N),\qquad
 N^{(1)}\otimes B_S^1,\qquad
 B_S^1=F_{S*}\mathcal O_S/\mathcal O_{S^{(1)}}.
 \end{gathered}
 \tag{A31f.4}
\]
Here the displayed factors may be joined by extensions; a splitting
is neither asserted nor needed.
\end{lemma}

\begin{proof}
Work locally in etale normal and tangent coordinates. The highest
normal pole of a nonzero function in $M_2^0$ has exponents $a,b\geq1$
with $a+b\leq3$. At least one, in fact both, is nonzero modulo three.
Its normal derivative is nonzero and has one higher total pole;
different fraction monomials cannot cancel that coefficient. Hence
$d$ is injective, and is strict for the pole filtration, shifted
by one.

Ordinary contraction identifies $N$ with the conormal part of
$M_1^1$ by
\[
 (a,b)\longmapsto\eta(a,b)
          =\frac{a}{x}\,d\log y-\frac{b}{y}\,d\log x.
 \tag{A31f.5}
\]
This is the natural coherent semiregularity map before taking
cohomology. No image of $dM_2^0$ can have pole one unless it is zero,
so it gives the first injection in (A31f.3).

The inverse-Cartier representative of (A31f.5) on the Frobenius
twist is the closed form
\[
 \xi(a,b)=\frac{a^3}{x^3}\,d\log y
                         -\frac{b^3}{y^3}\,d\log x.
 \tag{A31f.6}
\]
Changing a lift of $a$ or $b$ by an element of $I$ changes this
fraction by zero. Its coordinate independence in $Q$ can be checked
without assuming a split formal neighbourhood. Units multiplying
one normal coordinate do not change its local cohomology class.
For $x'=x+t y$, $y'=y$, the normal components are $a'=a+t b$, $b'=b$,
and direct expansion gives
\[
 \xi'-\xi=d\left(b^3\left(-\frac{t}{xy^2}
                                  +\frac{t^2}{2x^2y}\right)\right).
 \tag{A31f.7}
\]
The formula includes the terms in $dt$. For $x'=x+c_0y^2$, $y'=y$
one obtains
\[
                 \xi'-\xi=d\left(-\frac{b^3c_0}{xy}\right),
 \tag{A31f.8}
\]
including $dc_0$. The opposite shears give the corresponding
formulas with the coordinates interchanged. An invertible linear
normal change is generated locally by elementary shears and units.
After its removal, the quadratic terms are units times a coordinate
or the pure quadratic shears just considered. Higher terms are
invisible in (A31f.6): a pure $y^r$ correction with $r\geq3$ either
loses the $y$ pole after division by $y^3$, or has derivative
coefficient $3=0$ at $r=3$; mixed terms are absorbed into a unit.
The same holds in the other coordinate. Changes of tangent
coordinates only change coefficient lifts modulo $I$.
This proves the asserted coordinate independence. Equivalently it
is the usual natural Cartier inverse on local cohomology, now with
its exact homotopies explicitly bounded by $M_2^0$.

For clarity, the pole filtration also gives its complete module
description. Its degree-$m$ normal part before quotienting by $d$ is
$\det N\otimes\Gamma^{m-1}N\otimes N^*$, and the leading
normal differential comes from $\det N\otimes\Gamma^{m-2}N$.
For $m=1,2,3$ its cokernel is $\operatorname{Sym}^mN$.
This follows by writing the two normal derivatives; at $m=3$ the
identification $\Gamma^2N=\operatorname{Sym}^2N$ uses only
$2^{-1}$, which is available. The tangential quotient is
$\det N\otimes\Gamma^{m-1}N\otimes\Omega_S^1$. Thus
\[
 0\to F_{S*}\operatorname{Sym}^mN\to\operatorname{gr}_mQ
   \to F_{S*}(\det N\otimes\Gamma^{m-1}N\otimes\Omega_S^1)\to0.
 \tag{A31f.9}
\]
The image of $j$ is the normal term at pole one. The leading
term of $c$ is the pure-cube map
$N^{(1)}\to F_{S*}F_S^*N^{(1)}\to F_{S*}\operatorname{Sym}^3N$.
It is injective, and has zero intersection with lower poles.
For a rank-two bundle in characteristic three,
\[
 0\to F_S^*N^{(1)}\to\operatorname{Sym}^3N
                         \to N\otimes\det N\to0.
 \tag{A31f.10}
\]
In a basis $u,v$, the quotient has basis $u^2v,-uv^2$, whose
linear-change matrices are those of $N\otimes\det N$; this verifies
the last identification, including unipotent changes. Finally
projection formula identifies
$F_{S*}F_S^*N^{(1)}/N^{(1)}$ with $N^{(1)}\otimes B_S^1$.
Equations (A31f.9)--(A31f.10) prove (A31f.4).
\end{proof}

\begin{lemma}[Generality gives noncancellation on cohomology]
For the fixed smooth $S\subset X$, sufficiently high $L=H^t$, and a
nonempty open set of smooth axes $B$ through $S$, one has
\[
 H^0\bigl(S^{(1)},Q/(jF_{S*}N+cN^{(1)})\bigr)=0.
 \tag{A31f.11}
\]
For such axes the map
\[
 H^1(S,N)\longrightarrow H^1(S^{(1)},Q),
          o\longmapsto j(o)+\lambda c(o^{(1)})
 \tag{A31f.12}
\]
is injective for every $\lambda\in k$. Here $o^{(1)}$ means base
change of the class to the Frobenius twist.
\end{lemma}

\begin{proof}
Let $E=N_{S/X}$, a fixed rank-four bundle. The normal sequence and
adjunction give
\[
 0\to N\to E\to (L|S)^{\oplus2}\to0,
                   \qquad \det N=K_S\otimes L^{-2}|S.
 \tag{A31f.13}
\]
Every determinant-twisted factor in (A31f.4) embeds into a fixed
bundle tensored with $L^{-2}|S$: use $N\subset E$ and its divided
or symmetric powers. These have no global sections when $t$ is
sufficiently large. This argument is uniform in the smooth axis.

It remains to arrange
\[
 H^0(S,\operatorname{Sym}^2N)=0,\qquad
 H^0(S^{(1)},N^{(1)}\otimes B_S^1)=0.
 \tag{A31f.14}
\]
The bundle $B_S^1$ is locally free, since relative Frobenius is
finite flat on the smooth surface and the inclusion of constants
is locally a direct summand of the Frobenius monomial basis.
The section spaces in (A31f.14) lie respectively in the fixed
finite-dimensional spaces
$H^0(S,\operatorname{Sym}^2E)$ and
$H^0(S^{(1)},E^{(1)}\otimes B_S^1)$.

Finitely many normal two-planes can exclude every nonzero section
of these spaces. Explicitly, start with either fixed vector space
or a nonzero subspace left after earlier conditions. Choose a
nonzero section and a point where its value is nonzero. There is
a two-plane in the four-dimensional normal fibre for which this
value does not lie in its symmetric square, respectively in its
tensor product with the fibre of $B_S^1$. Imposing that kernel
plane cuts the remaining section subspace strictly. Repeat,
choosing distinct points, until it is zero. For the second space
the planes are Frobenius twists of normal planes; every such
geometric plane is available because $k$ is perfect.

For large $t$, sections of $I_{S/X}L$ prescribe arbitrary first
normal jets at this fixed finite set of points. This follows from
Serre vanishing for the appropriate fixed ideal sheaves. Choose
the two derivatives so that their common kernels are the chosen
planes. General sections subject to these finite conditions are
still smooth along $S$: normal rank drop for a $2$-by-$4$ matrix
has codimension three, greater than $\dim S=2$. They are smooth
off $S$ by the same imposed-centre jet argument as \cite[Proposition~15.14]{TomeIIB}. The
additional genuine-pencil conditions of \cite[Proposition~15.14]{TomeIIB} are open and can be
met with these finite normal jets, since their higher-jet tests
are away from this fixed finite set and all members are already
smooth on $S$. This constructs the required axes. The vanishings
(A31f.14) are open by upper semicontinuity in the normal-bundle
family.

All factors in (A31f.4) now have zero $H^0$, proving (A31f.11).
The exact quotient sequence consequently injects
\[
 H^1(S^{(1)},F_{S*}N\oplus N^{(1)})\hookrightarrow H^1(S^{(1)},Q).
 \tag{A31f.15}
\]
The first component of the class in (A31f.12) is $o$ itself,
so (A31f.15) proves its injectivity. No injectivity of Frobenius
on a coherent cohomology group is used.
\end{proof}

\paragraph{Finite-jet duality.}
There is a perfect pairing
\[
 \mathbb H^2(B,C)\times
 \mathbb H^4\!\left(B,
       [\Omega_B^3/I^3\Omega_B^3\to\Omega_B^4/I^2\Omega_B^4]\right)
                  \longrightarrow k.
 \tag{A31f.16}
\]
Termwise this is Serre duality: $H^2(M_2^0)$ pairs with
$H^0(\Omega_B^4|S_2)$, and $H^1(M_3^1)$ with
$H^1(\Omega_B^3|S_3)$. The differentials are adjoint up to the
total-complex sign. This must be checked since $d$ is initially
$k$-linear, not $\mathcal O_B$-linear. The local residue of
$d\gamma$ is zero: differentiating to a coefficient with exponent
$-1$ would have to differentiate exponent zero. Applying this
identity to a product gives integration by parts. It is compatible
with the localization and Cech trace defining Serre duality, so
identifies the dual differentials. The two finite spectral
sequences of this pairing therefore give the perfect pairing
(A31f.16). Equivalently, one can first push by Frobenius to make
the differentials coherent-linear and use the same residue trace
to identify their adjoints.

By A31e, the primitive subspace of $F^3H^4_{\mathrm{dR}}(B/k)$
surjects onto the second factor in (A31f.16). Thus vanishing of
all primitive periods detects the entire first factor, including
its degree-zero-form descent component.

\begin{lemma}[Canonical PD descent at the boundary]
Let $R$ have residue field $k$, uniformizer $\pi$, and $3=u\pi^2$
with $u\in R^\times$. Let $\mathcal B/R$ be a smooth projective
lift of $B$, and let $o\in H^1(S,N)\otimes(\pi)/(\pi^2)$ be the
obstruction to a smooth embedded lift $S_2\subset\mathcal B/\pi^2$.
The integral crystalline class of $S$, under canonical comparison,
has first primitive period functional represented in (A31f.16) by
\[
                    j(o/\pi)+\bar u^{-1}c((o/\pi)^{(1)}).
 \tag{A31f.17}
\]
In particular this assertion uses the canonical class and its
actual PD descent, not a choice of transport with the desired
bounded homotopies.
\end{lemma}

\begin{proof}
The ideal $(\pi)$ has canonical divided powers at $e=2=p-1$.
\cite[Remark~2.6(i)]{BerthelotOgusFIsoc} explicitly includes
the equality boundary and identifies crystalline cohomology of
the special fibre over this PD base with the de Rham cohomology
of its smooth lift. Its first comparison triangle, followed by
the usual comparison at $(3)$, identifies the rationalization
with the fixed comparison used in (A31f.1). Thus the class
$\beta=[S]_{\mathrm{cris}}$ has a specified integral image.

Choose local smooth lifts of $S$ modulo $\pi^2$. Their normal
differences are the actual Cech obstruction $o$, exactly as in
\cite[Lemma~15.31]{TomeIIB}. Compute the canonical comparison by its normalized PD
Poincare resolution of the special-fibre diagonals. The local
PD-polynomial contraction formulas are valid over $R/\pi^2$ with
its specified base divided powers; their validity here follows
directly from $z^{[n]}dz\mapsto z^{[n+1]}$. The local Gysin is
the product of two Cartier Gysins, natural under this PD base
change, so its normalization agrees with the canonical crystalline
cycle class. In adapted coordinates its chain map sends its source unit to
$\nu=dx\wedge dy/(xy)$. The source comparison contraction kills
$1$; the target contraction is therefore the descent homotopy
of this specified fundamental class.

For a single displacement $\pi(a,b)$, its degree-one-form term is
\[
 \pi\left(\eta(a,b)+\bar u^{-1}\xi(a,b)\right).
 \tag{A31f.18}
\]
Indeed the PD logarithm is $\sum_{n\geq1}(-1)^{n-1}z^n/n$.
At $z=\pi a$ only $n=1,3$ survive modulo $\pi^2$, and
$\pi^3/3=u^{-1}\pi$. The product with the other Cartier Gysin
gives exactly (A31f.18). Tangential displacements have zero
normal residue. This computes the actual one-step contraction,
not merely another primitive for its differential.

We verify a bound on the \emph{actual} second comparison
homotopies; otherwise a closed function with larger Frobenius
poles could be missed. Write $z$ for PD difference coordinates
on a diagonal and $H$ for the normalized ordered-coordinate
PD contraction. For another adapted coordinate system put
$z'=f(x+z)-f(x)$ and write $H'$ for its contraction. Both are
defined on the full de Rham complex over $R$, with the base
forms held fixed in their respective coordinate splittings.
They satisfy
\[
 dH+Hd=dH'+H'd=1-P,\qquad PH'=HP=0,\qquad
 d(HH')-(HH')d=H'-H,
 \tag{A31f.19}
\]
where $P$ is the same zero-diagonal augmentation. Although
the horizontal splittings differ, the full differential and
the augmentation agree: $z'=0$ is $z=0$, and both exact
difference differentials restrict to zero there. These
identities prove that $HH'\nu$ is an actual comparison of
the canonical contractions on the closed Gysin form.

Here is a coefficient bound for this actual homotopy. Give
each $z_i,dz_i$ weight one and base differentials weight zero.
Coordinate changes and their inverse power series have integral
coefficients and do not lower this weight. For a term of weight
$n$ in a two-contraction output, its ordinary Taylor coefficient
is a sum of integral coefficients divided by at most two
integers $j,k$, with
\[
                         1\leq j\leq n-1,\qquad1\leq k\leq n.
 \tag{A31f.20}
\]
To see this, ordered PD integration, after inverting $3$, is
ordinary monomial integration in one variable. At the first
integration one relative differential remains, so its integration
exponent is at most the weight minus one. The second exponent
is at most the weight. Intermediate coordinate substitutions
have no denominators other than invertible Jacobian coefficients
and cannot lower weight. This proves (A31f.20) coefficient by
coefficient, including nonhomogeneous substitutions by considering
their homogeneous pieces.

The contractions themselves and the coordinate changes are
integral on the PD algebra. At $z_i=\pi a_i$, a product of two
positive-degree divided powers is zero modulo $\pi^2$. Also
$v_\pi(\gamma_n(\pi a_i))\geq s_3(n)$, where $s_3(n)$ is its
base-three digit sum. Consequently only a pure monomial
$\gamma_{3^r}(z_i)$ could contribute at order $\pi$. Its
coefficient, by (A31f.20), is a sum of integral multiples of
$(3^r)!/(jk)$, with $j,k$ possibly varying from summand to summand.
For $r\geq2$ its $3$-adic valuation is at least
\[
 \frac{3^r-1}{2}-(r-1)-r
                  =\frac{3^r+1}{2}-2r\geq1.
 \tag{A31f.21}
\]
It therefore vanishes after evaluation modulo $\pi^2$.
Weight one is impossible for a two-contraction output.
Only weight three remains. Such an input has at most one
normal Taylor derivative of the simple fundamental fraction,
so its total normal denominator is at most three. Hence the
actual degree-zero-form comparison lies in $\pi M_2^0$.
The same argument for a single contraction leaves weights one
and three and gives the bound $\pi M_3^1$, in agreement with
(A31f.18). Invertible changes of normal frames only multiply
these pole bounds by regular coefficients; the bounds are
intrinsic annihilator bounds.

Composition of two infinitesimal comparisons is a separate
normalization check. On the double diagonal use the normalized
integral PD comparison homotopy, which is zero when either
comparison is the identity. Every monomial in its function
component consequently has positive divided-power degree in
each of the two displacement sets. Evaluation at the two
sets of $\pi$-multiples makes their product zero modulo
$\pi^2$. In common coordinates this is also visible directly:
(A31f.18) is additive in the normal displacement, since cubing
is additive in characteristic three. Thus composition contributes
no hidden function component. Changes of adapted coordinates
are the distinct $HH'$ homotopies already bounded above. Their
triple-overlap coherence follows either from these normalized
comparison maps or from injectivity of $d$ on $M_2^0$ after
applying $d$ to the coherence identity.

Use these actual normalized contractions in the Cech nerve
of the PD diagonal, as in the crystalline Poincare comparison
of \cite[Lemma~15.31]{TomeIIB}. Its local degree-two term is the natural Gysin $\nu$;
its one-step terms are (A31f.18); its second comparison terms
have just been proved to lie in $\pi M_2^0$. Higher contractions
annihilate a two-form. Thus the reduction of its degree below
two is an actual total cocycle in $\pi C$. In particular no
closed degree-zero fraction outside $M_2^0$ has been discarded.
Since $d:M_2^0\to M_3^1$ is injective, the class of this cocycle
is determined in $H^1(Q)$ by its one-step components. Coordinate
independence is the canonical one in (A31f.3), so it is exactly
(A31f.17).

Finally pair with a lifted class in $F^3H^4_{\mathrm{dR}}(\mathcal B/R)$.
The local form-degree-two term gives zero by dimension; the
remaining terms pair with its degree-three and degree-four
pieces, exactly by (A31f.16). The reduction of the period
divided by $\pi$ is therefore the claimed functional. This
also shows that no chosen splitting of the Hodge filtration
has entered the calculation.
\end{proof}

\begin{proof}[Proof of the theorem]
Choose the nonempty open of axes supplied by (A31f.11), taking
$t$ large enough for A31e and \cite[Propositions~15.14, 15.28 and~15.46]{TomeIIB} as well. The case
$e=1$ is already \cite[\S15.7.6]{TomeIIB}. Suppose $e=2$ and (A31f.1) were filtered.
For the arbitrary abstract lift, \cite[\S15.7.6]{TomeIIB} recovers its relative
Albanese embedding and the free primitive test lattice
$\mathscr T_R$. Its reduction is the entire primitive
$F^3$ test space on $B$.

The integral class $\beta$ of the last lemma pairs to zero
with every element of $\mathscr T_R$: its rational primitive
projection is filtered, ambient classes annihilate these tests
by projection formula, and the scalar period lies in the
torsion-free ring $R$. Reducing this equality to order $\pi$
and using (A31f.16)--(A31f.17) and the surjection of A31e
gives
\[
                 j(o/\pi)+\bar u^{-1}c((o/\pi)^{(1)})=0.
 \tag{A31f.22}
\]
The injectivity in (A31f.12) forces $o=0$. A smooth embedded
surface $S_2$ therefore exists. The finite initial-lift
criterion \cite[Theorem~15.36]{TomeIIB} now applies, with $n_0=2$,
and extends this surface through all orders. Its algebraization contradicts the geometric
nonliftability of the A14 surface. This proves the filtration
assertion.

All extra conditions on the pair were nonempty open conditions
defined after a finite extension of the finite field of definition.
They can be imposed when choosing the fixed first member in
\cite[Theorem~15.1]{TomeIIB} and when shrinking its subsequent parameter open. Restricting
a lisse system to a nonempty open preserves its geometric monodromy
image, and the closed-point selection of \cite[Theorem~15.1]{TomeIIB} applies on this smaller
open. Its common-realization-kernel lemma and the generic algebraic
primitive projector from \cite[\S15.7.6]{TomeIIB} therefore give the class-level
assertion exactly as in \cite[Theorem~15.36]{TomeIIB}. If a generic cycle requires a finite
field extension, filtration membership of the fixed vector still
descends to the original $K$; its model's ramification remains
the one excluded here.
\end{proof}

\paragraph{Sources.}
The crystalline comparison at the equality boundary is
\cite[Remark~2.6(i)]{BerthelotOgusFIsoc}; the logarithm is
\cite[\S3.1]{BerthelotOgusFIsoc}, and the existence threshold
\cite[Lemma~3.9]{BerthelotOgusFIsoc}. The normalized PD
polynomial contractions and the natural Gysin map sending $1$
to the fundamental fraction are the constructions of
\cite[Lemma~15.31]{TomeIIB}. Their use over the present ramified
PD base is justified by the local formulas in this proof; no
theorem over an unramified base is quoted as a ramified
statement. The factorial estimate (A31f.20)--(A31f.21) is
proved above.

For Question~\ref{q:axis}, this excludes a further range of
ramification in approach~(a) for the specified nonzero classes.
It proves neither a negative sign nor a lifting obstruction for
all axes.

\section{The equality-boundary order for even ramification}\label{sec:b30}
\label{sec:c44-a31g}

\paragraph{Scope.}
This corollary continues the argument of A31f.  It reduces the
required initial support order for every even ramification index in
characteristic three; it does not assert that this initial support exists.

\begin{corollary}[A31g: one fewer prescribed order at the PD boundary]\label{res:A31g}
Let $S\subset B\subset X$ be one of the sufficiently general prescribed-centre
axes of A31f, over $k=\overline{\mathbf F}_3$.  Let $R$ be a complete
mixed-characteristic discrete valuation ring with residue field $k$,
uniformizer $\pi$, and absolute ramification index $e=2m$, $m\geq1$.
Let $\mathcal B/R$ be any smooth projective lift of the abstract fourfold
$B$.  Suppose there is a smooth closed lift
\[
                S_m\subset\mathcal B\otimes_RR/(\pi^m)
\tag{A31g.1}
\]
of the specified immersion $S\subset B$.  Then its fixed rational
crystalline primitive class
\[
          w=[S]_B-\kappa^*(L_h^2)^{-1}[S]_X
\tag{A31g.2}
\]
does not belong to $F^2H^4_{\mathrm{dR}}(\mathcal B_K/K)$ under the
canonical Berthelot--Ogus comparison.

For the selected axes inside the A31f open, the corresponding
nonzero primitive etale class cannot specialize from an algebraic class
on the geometric generic fibre of such a model.  When $m=1$ the initial
condition is the original surface and this is exactly the new case of
A31f.  For $m>1$ the condition (A31g.1) remains an additional hypothesis.
\end{corollary}

\begin{proof}
Write $3=u\pi^{2m}$ with $u\in R^\times$.  The ideal $J=(\pi^m)$ has
the canonical divided powers at the equality boundary
$m=e/(3-1)$.  They need not be PD-nilpotent.
\cite[Remark~2.6(i)]{BerthelotOgusFIsoc} gives the integral de Rham comparison
at this equality boundary.  Since $m\leq e$, the quotient
$A_0=R/(\pi^m)$ is a local Artin $k$-algebra; its coefficient structure
comes from $W(k)\to R$ followed by reduction, which kills $3$.
The smooth regular immersion (A31g.1) therefore has its natural integral
crystalline Gysin class over the PD base $(R,J)$.  Write
\[
                    \beta\in H^4_{\mathrm{dR}}(\mathcal B/R)
\tag{A31g.3}
\]
for its specified image.  The rational identity
$\beta\otimes K=[S]_{\mathrm{cris}}\otimes K$ under the fixed comparison
is proved exactly as in \cite[Theorem~15.36]{TomeIIB}: the rational comparisons of
\cite[Theorem~2.1 and Corollary~2.2]{BerthelotOgusFIsoc} respect pullback and cup
products, trace is normalized by ample top Chern classes, and the
projection formula identifies the Gysin classes.  The first triangle
of Remark~2.6(i), comparing $m$ with $e$, followed by its usual
$(3)$-comparison diagram at $e$, identifies this with the canonical
comparison.  Thus no new transport of $[S]$ has been selected.

Suppose that (A31g.2) were filtered.  \cite[Lemma~15.34]{TomeIIB} recovers the relative Albanese
embedding and the free primitive test lattice $\mathscr T_R$ for this
possibly ramified abstract model.  Projection formula, the preceding
rational identity, and torsion-freeness give
\[
                      \int_{\mathcal B/R}\beta\omega=0
                          \quad(\omega\in\mathscr T_R).
\tag{A31g.4}
\]
Let $o\in H^1(S,N_{S/B})\otimes(\pi^m)/(\pi^{m+1})$ be the actual
obstruction to extending the given $S_m$ to a smooth embedded $S_{m+1}$.
Local lifts exist, and their normal differences are multiples of
$\pi^m$.  Compute the canonical Gysin descent by the same normalized
PD contractions used in A31f, now for the base PD ideal $J$ and the
source $S_m$.  Its source unit is again killed by the comparison
homotopy.  All coefficients relevant to the top ideal reduce to $k$.

Here are the valuation checks which make that computation identical.
For every $n\geq1$,
\[
 v_\pi\!\left(\gamma_n(\pi^m a)\right)
       \geq mn-2m v_3(n!)=m s_3(n).
\tag{A31g.5}
\]
A product of two positive divided-power monomials consequently has
valuation at least $2m\geq m+1$ and vanishes in the top step.
Only a pure $\gamma_{3^r}$ could have valuation $m$.  In an actual
two-contraction coordinate-comparison homotopy, its coefficient is a
sum of integral multiples of $(3^r)!/(jk)$, with
$1\leq j\leq3^r-1$ and $1\leq k\leq3^r$, as proved in A31f.
For $r\geq2$ each summand has $3$-adic valuation at least
\[
                 \frac{3^r+1}{2}-2r\geq1.
\tag{A31g.6}
\]
It therefore acquires an additional $\pi$-valuation $e=2m$ and
vanishes modulo $\pi^{m+1}$.  Weight one is impossible for two
contractions.  The remaining weight three has total normal denominator
at most three, so the actual function homotopy lies in
$\pi^m M_2^0$.  Normalized composition homotopies have positive
divided-power degree in both displacement sets and vanish by (A31g.5).
Thus the canonical descent retains exactly the same bounded complex
$[M_2^0\to M_3^1]$ as A31f, including its actual degree-zero component.

For a single contraction the logarithm has only its terms of degrees
one and three at valuation $m$:
\[
       \frac{\pi^{3m}}3=u^{-1}\pi^m,
       \qquad
       \pi^m\bigl(\eta(a,b)+\bar u^{-1}\xi(a,b)\bigr)
\tag{A31g.7}
\]
is the resulting normal overlap form.  Consequently the first period
of (A31g.3), divided by $\pi^m$ and reduced modulo $\pi$, is represented
in A31f's supported complex by
\[
                     j(o/\pi^m)+\bar u^{-1}c((o/\pi^m)^{(1)}).
\tag{A31g.8}
\]
The finite-jet Serre--Stokes duality and primitive test surjection of
A31e--A31f apply on the same special pair $S\subset B$.  Equations
(A31g.4) force (A31g.8) to vanish.  The injectivity established in
A31f for every scalar multiple of its ordinary and Cartier summands
therefore gives $o=0$.

A smooth embedded $S_{m+1}$ exists.  Since
\[
                  m+1=\left\lfloor\frac e{3-1}\right\rfloor+1,
\tag{A31g.9}
\]
this is precisely the initial lift required in \cite[Theorem~15.36]{TomeIIB}.  That theorem
extends it through every further order and algebraizes it, contradicting
the geometric nonliftability of the A14 surface.  This proves the
filtration statement.  The class-level statement for the selected
axes follows from the common-realization-kernel and generic
primitive-projector argument of \cite[Theorem~15.1 and \S15.7.6]{TomeIIB}, exactly as in A31f.
\end{proof}

\paragraph{Relation to Question~\ref{q:axis}.}
This sharpens the initial-support condition of approach~(a).  It does
not prove positivity for an arbitrary fixed axis, does not construct a
lift of a primitive class at larger ramification, and does not imply
the product-form assertion of \cite[cote~16, scan~049]{GrothCote16}.

\section{Primitive finite jets before the first ambient Cartier pole}\label{sec:b31}
\label{sec:c44-a31h}

\paragraph{Scope.}
This section supplies the finite-jet step needed to extend the equality-boundary
calculation of A31f to odd characteristic.  It does not construct a new
geometrically nonliftable surface in every characteristic.  The conclusion
about a support lift is stated for an actual specified smooth surface; a
nonliftability conclusion requires its geometric nonliftability as a separate
hypothesis.

\begin{proposition}[A31h: uniform primitive jet restriction]\label{res:A31h}
Let $k=\overline{\mathbf F}_p$ with $p>2$, let $S$ be a fixed
smooth projective surface in an abelian sixfold $X$, and fix an ample bundle
$H$ on $X$.  Fix an integer
\[
                         3\leq M<4p.
\tag{A31h.1}
\]
For all sufficiently large $t$, every smooth genuine axis
$\kappa:B\hookrightarrow X$ cut out by two members of $|L|$, $L=H^t$,
and containing $S$, satisfies
\[
 \ker\!\left(F^3H^4_{\mathrm{dR}}(B/k)
                 \xrightarrow{\kappa_*}F^5H^8_{\mathrm{dR}}(X/k)\right)
 \twoheadrightarrow
 \mathbb H^4\!\left(B,
       [\Omega_B^3/I^M\Omega_B^3
                  \xrightarrow{d}\Omega_B^4/I^{M-1}\Omega_B^4]\right),
\tag{A31h.2}
\]
where $I=I_{S/B}$ and the two terms have degrees three and four.
The lower bound on $t$ is uniform in the smooth axis.
\end{proposition}

\begin{proof}
Write $J=I_{S/X}$ and $s=M-3$.  We first spell out the compatibility
between the ideal-power Koszul maps and exterior differentiation.

For $m\geq2$ the exact ideal-power Koszul sequence of A31e, tensored
by a locally free sheaf $E$, is
\[
 0\to J^{m-2}E\to(J^{m-1}EL)^{\oplus2}
       \to J^mEL^2\to\kappa_*(I^mEL^2|B)\to0.
\tag{A31h.3}
\]
Its double boundary, preceded by the natural adjunction map
$\Omega_B^a\to\Omega_X^{a+2}L^2|B$, defines the weighted coherent
Gysin maps
\[
 H^j(B,I^m\Omega_B^a)
       \longrightarrow H^{j+2}(X,J^{m-2}\Omega_X^{a+2}),
                         \qquad a=3,4.
\tag{A31h.4}
\]
For $a=4$ adjunction is an isomorphism.  These maps, together with
their Cech representatives, commute with the differentials which
lower the ideal exponent by one.

Here is an explicit verification of that last assertion, including
the bundle frames.  On a trivializing affine open let $f_0,f_1$ be the
two equations and let $\widetilde\eta$ lift an $I^m$-valued form on $B$.
The actual chain Gysin is represented by the generalized fraction
\[
       \left[\frac{df_0\wedge df_1\wedge\widetilde\eta}{f_0f_1}\right].
\tag{A31h.5}
\]
The two divisions lower the $J$-order by two, exactly as in (A31h.3).
The numerator may be chosen in $J^m$.  Changing its lift by an element
of $(f_0,f_1)$ uses coefficients in $J^{m-1}$, because
$(f_0,f_1)\cap J^m=(f_0,f_1)J^{m-1}$.  The cancelled-denominator
terms are precisely the middle Cech/Koszul boundaries in (A31h.3).
Differentiation of (A31h.5) gives
\[
 d\left(\frac{df_0\wedge df_1\wedge\widetilde\eta}{f_0f_1}\right)
       =\frac{df_0\wedge df_1\wedge d\widetilde\eta}{f_0f_1};
\tag{A31h.6}
\]
the differentiated denominators repeat $df_0$ or $df_1$ and vanish.
One can check the double boundary itself without choosing a connection.
On a common trivializing intersection, a Cech lift of a cocycle satisfies
\[
 \delta\widetilde\eta=f_0a_0+f_1a_1
                         +df_0\wedge b_0+df_1\wedge b_1,
\tag{A31h.6a}
\]
where $a_i$ have $J$-order at least $m-1$ and the normal-form terms
can be taken of order at least $m$.  To see these orders, use
$f_0,f_1$ as two of the four regular normal parameters for $J$ and
separate tangent and normal differentials.  After wedging by
$df_0\wedge df_1$, the last two terms disappear.  Applying $\delta$
once more and using the Koszul syzygy gives its leftmost cocycle
of order $m-2$.  Differentiate these same two identities: terms
obtained by differentiating $f_i$ or a normal-form term disappear
after the same wedge, while the other terms are precisely the
derivatives of $a_i$ and of that leftmost cocycle.  The leftmost
cocycle for $d\eta$ is therefore the differential of the old one,
up to its Cech coboundary, in $J^{m-3}\Omega_X^{a+3}$.
This is (A31h.6) on the actual iterated boundary, with all three
ideal orders accounted for.  If $f_i$ is replaced by
$u_if_i$, the additional $d\log u_i$ terms have at most one of the
two denominators.  They are the same Cech boundaries, with regular
coefficients, and respect these ideal orders.  Thus computing the two
successive Cech boundaries before or after (A31h.6) gives the same
map on cohomology.  This constructs the compatible map of the two-term
total Cech complexes, including its usual frame homotopies.  In particular
the leftmost, untwisted term has exactly the ordinary differential
$d:J^{m-2}\Omega_X^{a+2}\to J^{m-3}\Omega_X^{a+3}$; no connection
on $L$ or scalar multiple of $d$ has been chosen.

Put
\[
 \begin{split}
 K_M&=[I^M\Omega_B^3\longrightarrow I^{M-1}\Omega_B^4],\\
 A_s&=[J^{s+1}\Omega_X^5\longrightarrow J^s\Omega_X^6],\\
 P_s&=\Omega_X^{\geq5}/A_s.
 \end{split}
\tag{A31h.7}
\]
The degrees are $3,4$ for $K_M$ and $5,6$ for the other complexes.
The preceding construction gives Gysin on hypercohomology, raising
total degree by four, compatible with the ordinary Gysin and both
inclusions into the untruncated complexes.

Serre vanishing in (A31h.3) is uniform in $B$.  Using
\[
 0\to\Omega_B^3\to(\Omega_X^5L^2)|B
                      \to(L^3|B)^{\oplus2}\to0
\tag{A31h.8}
\]
after fixing the trivialization of $\Omega_X^6$, it gives the following
maps in the rows needed below:
\[
 \begin{array}{rcll}
 H^1(I^M\Omega_B^3)&\twoheadrightarrow&H^3(J^{s+1}\Omega_X^5),&\\
 H^2(I^M\Omega_B^3)&\xrightarrow{\sim}&H^4(J^{s+1}\Omega_X^5),&\\
 H^j(I^{M-1}\Omega_B^4)&\xrightarrow{\sim}&H^{j+2}(J^s\Omega_X^6),
                                                   &j=1,2,\\
 H^0(I^{M-1}\Omega_B^4)&\twoheadrightarrow&H^2(J^s\Omega_X^6).&
 \end{array}
\tag{A31h.9}
\]
For the first two rows tensor (A31h.8) by $I^M$; the quotient remains
locally free before tensoring, and its positive twists have no higher
cohomology.  The last row is the double boundary of (A31h.3).
All these maps are the maps just checked in (A31h.4)--(A31h.6).
The two-term hypercohomology sequences therefore give
\[
 \mathbb H^5(K_M)\xrightarrow{\sim}\mathbb H^9(A_s),\qquad
 \mathbb H^4(K_M)\twoheadrightarrow\mathbb H^8(A_s).
\tag{A31h.10}
\]
For precision, in degree five the right graded terms are the kernels
of the degree-two coherent differentials, and both relevant maps in
(A31h.9) are isomorphisms.  The left graded terms are cokernels in
degree one; surjectivity of the first row and bijectivity of the third
row identify these cokernels.  In degree four, a closed degree-one
class on $X$ has a closed preimage, since its differential maps to
zero through the injective third row.  The last row surjects on the
remaining cokernel.  This proves both assertions in (A31h.10) without
assuming the differentials on the ideal-valued cohomology are zero.

The decisive calculation is
\[
                      \mathbb H^8(P_s)=\mathbb H^9(P_s)=0.
\tag{A31h.11}
\]
For $s=0$, the degree-six quotient is zero and the assertion follows
from the two-dimensional support of the other quotient.  Suppose
$s>0$.  Write $S_{a,X}=\operatorname{Spec}_X(\mathcal O_X/J^a)$.
Both terms of $P_s$ are supported on a surface, so its degree-eight
hypercohomology is precisely
\[
 \operatorname{coker}\left(
 H^2(\Omega_X^5|S_{s+1,X})
         \xrightarrow{d}H^2(\Omega_X^6|S_{s,X})\right),
\tag{A31h.12}
\]
and its degree-nine hypercohomology is zero.  Powers of the regular
four-generator ideal $J$ have Cohen--Macaulay quotients of codimension
four: their associated graded pieces are the locally free symmetric
powers of $J/J^2$ on the smooth surface, and the depth lemma applies
to the finite filtration.  Set
\[
 M_{a,X}^b=\mathcal Ext_X^4(\mathcal O_X/J^a,\Omega_X^b)
             =\operatorname{ann}_{J^a}\mathcal H_S^4(\Omega_X^b).
\tag{A31h.13}
\]
Serre duality identifies the dual of the arrow in (A31h.12) with
\[
                d:H^0(M_{s,X}^0)\longrightarrow H^0(M_{s+1,X}^1).
\tag{A31h.14}
\]
This assertion for the $k$-linear differential follows by residue
integration by parts: the residue of a differentiated generalized
fraction is zero, since a coefficient of exponent $-1$ would have
to come from differentiating exponent zero.  Applying this to a
product gives the adjoint identity.  It commutes with the Cech trace
defining Serre duality.  Alternatively push by Frobenius first, so
that all differentials are coherent-linear, and use the same trace.

The sheaf arrow underlying (A31h.14) is injective.  Indeed, in four
normal coordinates a fraction in $M_{s,X}^0$ has four positive
denominator exponents with sum at most $s+3=M$.  Take the highest
total-pole part of a nonzero fraction.  A zero normal derivative
would require every one of its four exponents to be divisible by
$p$: for a fixed differential component the differentiated fraction
has a unique monomial preimage, so its coefficient cannot cancel
with another monomial.  Four positive multiples of $p$ have sum
at least $4p$, excluded by (A31h.1).  Thus a highest normal derivative
is nonzero.  Tangential derivatives do not raise that pole order
and cannot cancel it.  This proves injectivity, hence (A31h.11).

It follows that
\[
 \mathbb H^8(A_s)\twoheadrightarrow
                         \mathbb H^8(\Omega_X^{\geq5}),\qquad
 \mathbb H^9(A_s)\xrightarrow{\sim}
                         \mathbb H^9(\Omega_X^{\geq5}).
\tag{A31h.15}
\]
The ordinary, unweighted versions of (A31h.8)--(A31h.9) also give
\[
 \mathbb H^5(\Omega_B^{\geq3})
                      \xrightarrow{\sim}\mathbb H^9(\Omega_X^{\geq5}).
\tag{A31h.16}
\]
Consequently the map $\mathbb H^5(K_M)\to
\mathbb H^5(\Omega_B^{\geq3})$ is an isomorphism.  The restriction
triangle on $B$ proves surjectivity onto the jet hypercohomology in
(A31h.2).  Moreover (A31h.10) and (A31h.15) show that the image of
$\mathbb H^4(K_M)$ in $\mathbb H^4(\Omega_B^{\geq3})$ surjects,
under Gysin, onto $\mathbb H^8(\Omega_X^{\geq5})$.  This image is
the restriction kernel.  Subtracting such a class kills
the ambient Gysin without changing the prescribed jets.  Finally
the degeneration established in \cite[Proposition~15.29]{TomeIIB}, using an embedded lift of this
smooth axis, identifies these truncated hypercohomology groups with
$F^3H^4(B)$ and $F^5H^8(X)$.  This proves (A31h.2).
\end{proof}

\begin{proposition}[The ordinary and Cartier summands for odd $p$]
Let $S\subset X$ be as above.  For sufficiently high $L$ there is a
nonempty open set of smooth genuine axes containing $S$ with the following
property.  Put $N=N_{S/B}$ and, on $B$,
\[
 M_m^a=\mathcal Ext_B^2(\mathcal O_B/I^m,\Omega_B^a),\qquad
 C_p=[M_{p-1}^0\xrightarrow{d}M_p^1],\qquad Q_p=\operatorname{coker}d.
\tag{A31h.17}
\]
The terms have form degrees zero and one; local cohomology contributes
the additional support shift two.  After Frobenius pushforward these
are coherent modules on $S^{(1)}$: $p$-th powers from $I$ annihilate
both terms, and differentiation is linear for $p$-th powers.
There are canonical disjoint injections
\[
 j:F_{S*}N\hookrightarrow Q_p,\qquad c:N^{(1)}\hookrightarrow Q_p,
\tag{A31h.18}
\]
and their sum induces an injection on $H^1$.  In particular
$o\mapsto j(o)+\lambda c(o^{(1)})$ is injective for every $\lambda\in k$.
The primitive $F^3$ period tests detect all of $\mathbb H^2(C_p)=H^1(Q_p)$.
\end{proposition}

\begin{proof}
The normal fractions in $M_{p-1}^0$ have two positive denominator
exponents with sum at most $p$.  The leading normal derivative is
injective, since a zero derivative would require sum at least $2p$.
It is strict for the pole filtration, shifted by one.  The ordinary
and inverse-Cartier representatives, for normal coordinates $x,y$, are
\[
 \eta(a,b)=\frac{a\,dy-b\,dx}{xy},\qquad
 \xi(a,b)=\frac{a^p\,dy}{x^py}-\frac{b^p\,dx}{xy^p}.
\tag{A31h.19}
\]
Here inverse Cartier is applied to the ordinary contraction on the
Frobenius twist, so it does not assume that $\eta$ is closed.
The ordinary Cartier isomorphism is natural under localization.
To pass to local cohomology, use the support Cech complex for the two
regular generators of $I$.  Its local cohomology on each locally free
$\Omega_B^a$ is concentrated in degree two; the same holds for the
locally free Cartier cohomology sheaves on the Frobenius twist.
The two spectral sequences of this supported de Rham complex
therefore both collapse to that row.  They give the natural Cartier
isomorphism on the cohomology of $\mathcal H_S^2(\Omega_B^\bullet)$.
It gives coordinate independence of $\xi$ modulo exact local-cohomology
forms.  Its exact primitives can be chosen in $M_{p-1}^0$.
To verify the bound, take a primitive of an exact form of total pole
at most $p+1$.  If its highest function pole has total order $n>p$,
its normal derivative must vanish.  All its positive exponents are
then divisible by $p$, so $n\geq2p>p+1$.  Its tangential derivative
must vanish as well.  In etale tangent coordinates its coefficients
are therefore $p$-th powers.  Subtract these closed $p$-th-power fractions
and repeat.  This lowers the highest pole until the primitive lies
in $M_{p-1}^0$.  The argument can be made after completion in normal
coordinates; faithful flatness gives the same annihilator bound.
Since $d$ is injective on that bounded module, its exact homotopies
are unique and satisfy the coordinate-transition coherence identities.
This proves the second map in (A31h.18); the first is the natural
coherent contraction.  Their leading poles, one and $p$, are distinct.

The normal part of the degree-$m$ pole quotient of $Q_p$, for
$1\leq m\leq p$, is $\operatorname{Sym}^mN$, and the tangential
part is $\det N\otimes\Gamma^{m-1}N\otimes\Omega_S^1$.
Indeed the leading normal differential is
$\det N\otimes\Gamma^{m-2}N\to
\det N\otimes\Gamma^{m-1}N\otimes N^*$.
All factorials through $(p-1)!$ are units.  In symmetric-power bases
this is the ordinary two-variable Koszul map, whose cokernel is
$\operatorname{Sym}^mN$.  At the top pole one has the exact sequence
\[
 0\to F_S^*N^{(1)}\to\operatorname{Sym}^pN
          \to\operatorname{Sym}^{p-2}N\otimes\det N\to0.
\tag{A31h.20}
\]
In a basis $u,v$, the final arrow sends $u^{p-i}v^i$ to
$i\,u^{p-i-1}v^{i-1}(u\wedge v)$, for $1\leq i\leq p-1$;
it is equivalently the differential of a homogeneous degree-$p$
polynomial, divided by $u\,dv-v\,du$.  This verifies its equivariance,
kernel and surjectivity in every odd characteristic.

It follows that $Q_p/(jF_{S*}N+cN^{(1)})$ has a finite filtration
with factors among
\[
 \begin{gathered}
 F_{S*}(\det N\otimes\Gamma^{m-1}N\otimes\Omega_S^1)
                                                \quad(1\leq m\leq p),\\
 F_{S*}\operatorname{Sym}^mN\quad(2\leq m\leq p-1),\qquad
 F_{S*}(\operatorname{Sym}^{p-2}N\otimes\det N),\qquad
 N^{(1)}\otimes B_S^1,\\
 B_S^1=F_{S*}\mathcal O_S/\mathcal O_{S^{(1)}}.
 \end{gathered}
\tag{A31h.21}
\]
The Frobenius sheaves are on $S^{(1)}$; $N^{(1)}$ denotes base change,
not the absolute Frobenius endomorphism of a coherent cohomology group.

Write $E=N_{S/X}$.  The normal sequence gives $N\subset E$ and
$\det N=K_S L^{-2}|S$.  Every determinant-twisted factor in
(A31h.21) embeds into a fixed bundle tensored with $L^{-2}|S$, and
therefore has no global sections for large $t$, uniformly in $B$.
The other factors embed into the finitely many fixed section spaces
$H^0(\operatorname{Sym}^mE)$, $2\leq m\leq p-1$, and
$H^0(E^{(1)}\otimes B_S^1)$.  Finitely many prescribed normal kernel
two-planes exclude every nonzero section of these spaces.  At a point
where a section is nonzero, some two-plane excludes its value: the
intersection of the corresponding symmetric-power subspaces over all
two-planes is zero, as is the intersection of their tensor products
with a fixed vector space.  Iterating cuts the remaining finite-dimensional
section space to zero.  Perfectness of $k$ makes every twisted plane
available for the last factor.

For large $t$, two sections of $JL$ prescribe these finitely many normal
first jets.  General sections subject to them remain smooth along $S$:
rank drop for their $2$-by-$4$ normal matrix has codimension three,
greater than $\dim S=2$.  The off-centre and genuine-pencil jet conditions
of \cite[Proposition~15.14]{TomeIIB} remain nonempty with these fixed finite conditions.  Upper
semicontinuity makes the vanishing of all these section spaces an open
condition.  Thus the quotient in (A31h.21) has zero $H^0$ on a nonempty
open of genuine axes.  Its exact sequence injects the $H^1$ of the
direct sum (A31h.18).  The first coordinate of the stated obstruction
pair is $o$, proving noncancellation for every scalar.

Serre duality and residue integration by parts give the perfect pairing
\[
 \mathbb H^2(C_p)\times
 \mathbb H^4[\Omega_B^3/I^p\Omega_B^3
                    \to\Omega_B^4/I^{p-1}\Omega_B^4]\longrightarrow k.
\tag{A31h.22}
\]
This is the same termwise Ext/Serre pairing as A31f; the residue of an
exact fraction is zero in every characteristic.  The first proposition,
with $M=p$, says that primitive $F^3$ tests surject onto its second
factor.  This proves the last assertion.
\end{proof}

\begin{corollary}[The equality boundary in odd characteristic]
Keep the nonempty open of axes in the preceding proposition.  Let $R$
be a complete mixed-characteristic DVR with residue field $k$ and
absolute ramification index $e=p-1$.  For every smooth projective
abstract lift $\mathcal B/R$ of such an axis, if the fixed primitive
class
\[
             [S]_B-\kappa^*(L_h^2)^{-1}[S]_X
\tag{A31h.23}
\]
lies in $F^2$ under canonical crystalline comparison, the specified
immersion $S\subset B$ has a smooth embedded lift over $R/(\pi^2)$.
Consequently, when $S$ is geometrically nonliftable, this primitive
class is not filtered on any such model with $e\leq p-1$.

More generally, let $e=(p-1)m$ with $m\geq1$, and suppose that the
specified immersion has a smooth embedded lift $S_m$ over $R/(\pi^m)$.
Filtration membership of (A31h.23) forces an extension of this given
lift to $S_{m+1}$.  If $S$ is geometrically nonliftable, filtration
membership is therefore impossible under this explicit initial-support
hypothesis.  For $m>1$ no existence of $S_m$ is asserted.

In particular, the actual centres of A14b give genuine closed axes in
$E^6$ for every prime $p\equiv3\pmod4$ whose nonzero primitive etale
class cannot lift algebraically on the geometric generic fibre of any
abstract smooth projective model with $e\leq p-1$.  These axes can be
chosen with $A_B=\mathbf Qw$ and $w^2>0$, as in \cite[Theorem~15.1]{TomeIIB}.  The same class-level
exclusion holds at $e=(p-1)m$ under the displayed supplied-support
hypothesis.  Thus the first new equality cases beyond characteristic
three include $(p,e)=(7,6)$ and $(11,10)$; no new centre construction is
needed for these instances.
\end{corollary}

\begin{proof}
Write $p=u\pi^{p-1}$.  The equality-boundary comparison of
\cite[Remark~2.6(i)]{BerthelotOgusFIsoc} gives the specified integral crystalline
Gysin class $\beta$ of $S$ in the de Rham cohomology of $\mathcal B$;
its rationalization is the fixed comparison used in (A31h.23).
We check the general-$p$ bounds in the actual normalized PD calculation
of A31f, rather than discarding its degree-zero descent component.

Modulo $\pi^2$ the logarithm for a displacement $\pi(a,b)$ retains
precisely its terms of degrees one and $p$, since
\[
 v_\pi(\pi^n/n)=n-(p-1)v_p(n)=1
                            \quad\Longleftrightarrow\quad n=1,p.
\tag{A31h.24}
\]
Thus its one-step Gysin contraction is
$\pi(\eta(a,b)+\bar u^{-1}\xi(a,b))$.
For two coordinate splittings the normalized contractions satisfy
$d(HH')-(HH')d=H'-H$, with the same zero-diagonal augmentation.
In weight $n$ the ordinary coefficient of this actual two-contraction
homotopy is a sum of integral multiples of $1/(jk)$, with
$1\leq j\leq n-1$ and $1\leq k\leq n$, as in A31f's full-differential
calculation.  Coordinate substitutions have integral coefficients and
do not lower weight.  A product of two positive divided powers of
$\pi$ vanishes modulo $\pi^2$.  A pure divided power can have valuation
one only in degree $p^a$, since its valuation is the base-$p$ digit sum.
For $a\geq2$ its coefficient has $p$-adic valuation at least
\[
        v_p((p^a)!)-(a-1)-a
           =\frac{p^a-1}{p-1}-2a+1\geq1.
\tag{A31h.25}
\]
At $a=2$ the final expression is $p-2\geq1$, and its increment when
$a$ is increased by one is $p^a-2>0$.
These terms vanish after evaluation.  Weight one is impossible for
two contractions; only weight $p$ remains.  Its input has at most
$p-2$ normal Taylor derivatives of the simple fundamental fraction,
so the resulting function has total denominator at most $p$ and
lies in $\pi M_{p-1}^0$.  The corresponding one-contraction calculation
leaves weights one and $p$, with total denominator at most $p+1$,
and lies in $\pi M_p^1$.  Normalized composition homotopies have
positive divided-power degree in each displacement set and vanish
modulo $\pi^2$.  Higher contractions annihilate the two-form Gysin.

The actual canonical Cech descent therefore lies in $\pi C_p$.
The uniqueness of bounded exact primitives proved above gives its
coordinate-transition coherence.  Its image in $H^1(Q_p)$ is exactly
\[
                   j(o/\pi)+\bar u^{-1}c((o/\pi)^{(1)}),
\tag{A31h.26}
\]
where $o$ is the ordinary obstruction to the specified smooth $S_2$.
The chain Gysin sends its source unit to the fundamental fraction;
the source contraction kills that unit.  Thus this is the canonical
class of the immersion, with no independently chosen transport or
higher-pole closed function omitted.

For the arbitrary abstract model, \cite[Lemma~15.34]{TomeIIB} supplies its relative Albanese
embedding and the free full primitive test lattice.  If (A31h.23) is
filtered, projection formula and $F^2F^3=0$ make its integral Gysin
periods vanish on that lattice.  Their order-$\pi$ reductions are
(A31h.26) paired with (A31h.22).  The jet surjection and noncancellation
force $o=0$, giving $S_2$.  This is the initial order required by \cite[Theorem~15.36]{TomeIIB},
since $\lfloor e/(p-1)\rfloor+1=2$.  If $S$ is geometrically
nonliftable, its subsequent all-order induction is a contradiction.
For $e<p-1$ \cite[Theorem~15.36]{TomeIIB} already starts from the given special surface.

For the last assertion write $p=u\pi^{(p-1)m}$ and use the equality
PD ideal $(\pi^m)$.  The integral class is now the natural Gysin of
the given $S_m$ over that PD base.  Its rationalization is the fixed
class of $S$, by the pullback, trace and comparison-triangle argument of \cite[Theorem~15.36]{TomeIIB}.
For a displacement $\pi^m a$ one has
\[
 v_\pi(\gamma_n(\pi^m a))\geq m s_p(n),\qquad
                  \frac{\pi^{pm}}p=u^{-1}\pi^m.
\tag{A31h.27}
\]
Mixed positive divided powers have valuation at least $2m\geq m+1$.
The factorial estimate (A31h.25) kills all pure weights $p^a$ with
$a\geq2$ at this top step as well.  Thus the same actual bounded
descent in $\pi^m C_p$, divided by $\pi^m$, is (A31h.26) with
$o/\pi$ replaced by $o/\pi^m$.  All its coefficients reduce to $k$.
The same primitive tests and noncancellation give the obstruction
zero and extend the prescribed $S_m$ to $S_{m+1}$.  This is exactly
$\lfloor e/(p-1)\rfloor+1$, so \cite[Theorem~15.36]{TomeIIB} applies.  The argument uses the
given smooth support on the equality boundary and does not replace
the canonical divided powers by trivial ones.

Finally, A14b constructs the required geometrically nonliftable surface
in $E^4$ for every $p\equiv3\pmod4$, and embeds it in $E^6$ by two zero
coordinates.  The finite-plane and smoothness conditions above define
a nonempty open in the same prescribed-centre parameter space used in
\cite[Theorem~15.1]{TomeIIB}.  They may be imposed on its fixed first divisor and its subsequent
hyperplane open.  Restricting a lisse system to a nonempty open preserves
its geometric monodromy image, so \cite[Theorem~15.1]{TomeIIB} selects closed axes there with
$A_B=\mathbf Qw$, $w^2>0$, and its common-realization kernel property.
The algebraic generic primitive projector of \cite[\S15.7.6]{TomeIIB} and that common-kernel
property identify the crystalline specialization of any putative generic
algebraic primitive class with (A31h.23).  It would be filtered, contrary
to the result just proved.  If the generic cycle is defined only after
a finite extension, membership of this fixed vector in the filtration
descends to the original fraction field, so the original model's
ramification is still the one being excluded.
\end{proof}

\paragraph{Sources.}
The ideal-power resolution, the tangent adjunction and the primitive
lattice of an arbitrary model are the constructions of A31e,
\cite[Proposition~15.28]{TomeIIB} and \cite[\S15.7.6]{TomeIIB}.
The ordinary Cartier isomorphism is \cite[Th\'eor\`eme~1.2]{DeligneIllusie1987};
the two supported spectral sequences needed here are written out above.
Only this Cartier theorem is used from that source, not a degeneration
theorem restricted by dimension.  The natural local Gysin map and its
de Rham normalization are \cite[II, \S3.4 and \S4]{Gros1985}.  The
filtered compatibility needed here is proved in (A31h.3)--(A31h.6).
The comparison at the equality boundary and the PD logarithm are
\cite[Remark~2.6(i), \S3.1 and Lemma~3.9]{BerthelotOgusFIsoc}.
The normalized PD contraction and its composition argument are those
of A31f.  The numerical bound (A31h.25) is proved above.

For cote~44, Th.~5, scan~004 and the primitive caution at scans~008--009,
this is a support-lifting criterion at the first equality boundary.
The A14 characteristic-three centre recovers A31f, while the already
checked A14b centres give the stated actual instances in every
$p\equiv3\pmod4$.  No new nonliftable centre is constructed here.
No ramification $e>p-1$ is excluded without the explicit additional
support hypothesis, and no universal fixed-axis sign assertion is made.

\section{Radial descent immediately beyond the PD boundary}\label{sec:b32}
\label{sec:c44-a31i}

\subsection{The canonical rational class and its local resolution}

Let $S\subset B$ be a smooth surface in a smooth projective fourfold over
$k=\overline{\mathbf F}_3$.  Let $\mathcal B/R$ be a smooth projective
lift, where $R$ is a complete mixed-characteristic DVR and
\[
                         3=u\pi^3,\qquad u\in R^\times.
\tag{A31i.1}
\]
Write $\beta$ for the fixed rational crystalline class of $S$ transported
to $H^4_{\mathrm{dR}}(\mathcal B_K/K)$ by the usual comparison.
No preservation of an integral lattice by this comparison is assumed.
Put $I=I_{S/B}$ and
\[
 M_a^b=\mathcal Ext_B^2(\mathcal O_B/I^a,\Omega_B^b),\qquad
 C_9=[M_8^0\xrightarrow d M_9^1],\qquad Q_9=\operatorname{coker}d.
\tag{A31i.2}
\]
The two form degrees are zero and one; the support degree is two.

The rational comparison of Section~\ref{sec:rigid-gysin} identifies $\beta$ with the ordinary
canonical rigid fundamental class.  The local supported divisor class is
the logarithmic cocycle of \cite[Propositions~3.9--3.10 and
Lemma~3.12]{Petrequin2003}; \cite[Proposition~6.6]{Petrequin2003} identifies it with
the Gysin image of the source unit.
Its transverse product, by \cite[Lemma~7.1]{Petrequin2003}, has local generalized-fraction
representative
\[
                            \nu=\frac{dx\wedge dy}{xy}.
\tag{A31i.3}
\]
Here $x,y$ are regular equations for a local smooth lift of the surface.
This representative is independent of a regular-sequence frame in local
cohomology.  The source unit is annihilated by every comparison contraction.
The following construction specifies the complete comparison of these local
representatives, including the function in Cech degree two.

We make the comparison frames and their evaluations explicit.  Choose small
etale adapted charts on $B$, with tangent coordinates $t_1,t_2$ on $S$ and
normal parameters $x,y$.  Lift them to the smooth formal ambient charts.
Local smooth formal support lifts exist by the relative Jacobian criterion;
no compatibility between these local supports is imposed.  After an etale
refinement of an intersection, formal etaleness identifies each local
support with the same formal tangent chart.  It is then a graph
\[
             x=u_i(t),\qquad y=v_i(t),\qquad u_i,v_i\in\pi\mathcal O.
\tag{A31i.3a}
\]
Use graph zero as reference, and put $x_0=x-u_0(t)$,
$y_0=y-v_0(t)$.  Before evaluation, introduce independent displacement
vertices $(z_i,w_i)$ and the one common universal fraction
\[
 \nu_i=d\log(x_0+z_i)\wedge d\log(y_0+w_i),\qquad
        (z_i,w_i)\longmapsto(u_0-u_i,\ v_0-v_i).
\tag{A31i.3b}
\]
The evaluation is an actual morphism of full de Rham complexes and includes
the differentials of the graph functions.  Every displacement is a
$\pi$-multiple.  Collapsing universal vertices is performed \emph{before}
this evaluation, so $P_i\nu_j=\nu_i$ is literal in this common comparison
frame.  It is not an assertion that the point-diagonal collapse identifies
different actual supports.  The graph differences modulo $\pi^2$, with
their normal-frame transition matrices, are exactly the ordinary Cech
normal obstruction.  Thus no smooth global $S_2$ has been assumed.

These frames are compatible with refinements and face maps by restricting
the graph functions and forgetting vertices.  We also address changes of
the common tangent chart, where regraphing matters.  Apply the same ambient
coordinate change at all universal vertices.  To rewrite each transformed
support as a graph, formal etaleness reparametrizes its tangent coordinates.
The resulting additional adapted coordinate changes $f_i$ preserve the zero
normal ideal and have the same reduction modulo $\pi$.  Choose one of them
as $f_0$ and factor $f_i=f_0a_i$.  Each $a_i$ preserves $(x,y)$ and is the
identity modulo $\pi$.  In coordinates the formal interpolation
\[
                           a_{i,s}=\mathrm{id}+s(a_i-\mathrm{id})
\tag{A31i.3c}
\]
is an isomorphism of pairs over the unit parameter disc: its Jacobian is
the identity modulo $\pi$, and its two normal coordinates generate the
same ideal throughout.  By the intrinsic local fundamental-class identity,
the pullback of $dx\wedge dy/(xy)$ along this pair isomorphism is exactly
that fraction in the \emph{sheaf} $\mathcal H^2_{(x,y)}(\Omega^2)$,
including parameter differentials.  This is equality of local-cohomology
sections, not merely equality of total de Rham classes.  Equivalently,
the local Gysin of the source unit is natural for this isomorphism of
pairs; terms containing a parameter differential have a cancelled normal
denominator.  All contractions in these extra pair-preserving directions
are consequently actual zero sections.  Their pullbacks through a support
displacement remain zero by functoriality of the local Gysin and local
cohomology maps.  Regraphing therefore introduces no uncomputed closed
function.  What remains is the simultaneous change of common coordinates,
whose explicit frame and composition identities are proved below.

All computations take place first on the tubes of the appropriate formal
diagonals and their localized de Rham Cech complexes.  On a sufficiently
small strict neighborhood, the relevant displacement ratios have norm less
than one.  The geometric power series and logarithms converge there.
Division of their weight-$n$ coefficients by $n$, or by $nj$ with
$1\leq j\leq n$, preserves convergence: the valuations of these integers
grow only logarithmically with $n$.  Shrinking a strict neighborhood is
allowed in the overconvergent-support complex.  Thus the homotopies below
are actual rational analytic homotopies in the resolution used for the
canonical rigid class, not merely formal expressions assigned a class
afterwards.  Evaluation of displacements at multiples of $\pi$ will have
the stronger integral bounds proved below.

\subsection{Normalized radial contractions and exact Cech coherence}

On a formal diagonal use difference coordinates $z$ and base coordinates
$x$.  Give $z_i,dz_i$ weight one and base functions and differentials
weight zero.  Let $E=\sum z_i\partial_{z_i}$, and define on positive
homogeneous weight $n$
\[
                           h=\frac{\iota_E}{n}.
\tag{A31i.4}
\]
Set $h=0$ on weight zero.  For the full de Rham differential over $R$,
including differentiation of base coefficients, one has
\[
                 dh+hd=1-P,\qquad Ph=hP=0,
\tag{A31i.5}
\]
where $P$ is zero-diagonal augmentation.  These are the ordinary Euler
identities; no divided powers on $(\pi)$ have been introduced.

Here is a compatible simplicial construction.  On an intersection with
vertices $0,\ldots,r$, write $\nu_i$ for the pullback of (A31i.3) from
vertex $i$.  Let $P_i$ collapse the vertices after $i$ to vertex $i$,
leaving the earlier vertices fixed.  Let $h_i$ be radial contraction in
these tail differences, with all head coordinates held fixed.  In addition
to (A31i.5), the normalizations give
\[
             P_i h_j=0\quad(i<j),\qquad
             P_j(\nu_k-\nu_j)=0\quad(j<k).
\tag{A31i.6}
\]
The first identity follows because the output of $h_j$ has positive
degree in a difference between a later vertex and vertex $j$.

Define the one-step and two-step homotopies by
\[
 \eta_{ij}=h_i(\nu_j-\nu_i),\qquad
 \kappa_{ijk}=h_i h_j(\nu_k-\nu_j).
\tag{A31i.7}
\]
Restriction to a face gives the same operators on the forms involved;
unused tail variables make no contribution.  The first identity in
(A31i.5) gives $d\eta_{ij}=\nu_j-\nu_i$.  On a triple put
$\omega=\nu_k-\nu_j$.  Then $P_j\omega=0$ and $P_i h_j\omega=0$,
so
\[
 d(h_i h_j\omega)=(h_j-h_i)\omega
                    =\eta_{jk}-\eta_{ik}+\eta_{ij}.
\tag{A31i.8}
\]
On four vertices the alternating sum of the two-step homotopies is
\[
 (h_jh_k-h_ih_k+h_ih_j)(\nu_l-\nu_k).
\tag{A31i.9}
\]
The differential of $h_i h_j h_k$ is the displayed operator, except
for augmentation terms.  These terms vanish by (A31i.6) and
$P_k(\nu_l-\nu_k)=0$.  A product of three contractions annihilates
a two-form.  Since $d(\nu_l-\nu_k)=0$, (A31i.9) is exactly zero.
Thus $d\kappa=\delta\eta$ and $\delta\kappa=0$.  With total
differential $\delta+(-1)^{\mathrm{Cech\ degree}}d$, the signed
degree-zero term is $-\kappa$.  This proves the full cocycle identity,
not just that a putative composition function is closed.

We also verify frame coherence explicitly.  Let $h_i,g_i$ be the
radial contractions in two adapted coordinate systems; their geometric
augmentations $P_i$ are identical.  On a pair set
\[
                       K_{ij}=h_i g_i(\nu_j-\nu_i).
\tag{A31i.10}
\]
Then $\eta^g_{ij}-\eta^h_{ij}=dK_{ij}$.  On a triple, writing
$\omega=\nu_k-\nu_j$, the expression
$\kappa^g-\kappa^h-\delta K$ is
\[
                  (g_ig_j-h_ih_j-h_jg_j+h_ig_i)\omega.
\tag{A31i.11}
\]
It is the endomorphism differential of
$h_i g_i g_j-h_i h_j g_j$ applied to $\omega$.  Every extra
augmentation term is zero: $P_i h_j=0$, $P_j g_j=0$, and
$P_j\omega=0$.  That three-contraction expression itself vanishes
on a two-form, so (A31i.11) is zero, rather than an unspecified
closed function.  The same three-contraction identity, with one common
augmentation, proves coherence for three frame changes.  These identities
include changes with coefficients depending on tangent coordinates and
nonlinear normal changes, since the full differential and the geometric
augmentations were used throughout.

Consequently (A31i.7), together with these specified pair coboundaries,
descends on arbitrary intersections of adapted charts.  It is the
normalized diagonal-resolution descent of the local source unit under
the actual chain Gysin.  In a common ordered Cartesian frame this agrees
with the familiar two-Cartier formula
\[
 \eta_{ij}^{\mathrm{ord}}=f_{ij}\beta_j-\alpha_i g_{ij},\qquad
 \kappa_{ijk}^{\mathrm{ord}}=-f_{ij}g_{jk},
\tag{A31i.12}
\]
where $\alpha_i=d\log x_i$, $\beta_i=d\log y_i$,
$f_{ij}=\log(x_j/x_i)$ and $g_{ij}=\log(y_j/y_i)$.
Its two identities follow directly from additivity of the logarithm,
as in Section~\ref{sec:rigid-gysin}.  Radial and ordered contractions with the same augmentation
differ by the actual homotopy $hH_{\mathrm{ord}}$, since
$d(hH_{\mathrm{ord}})-(hH_{\mathrm{ord}})d=H_{\mathrm{ord}}-h$.
Thus the normalization agrees with the canonical local supported divisor
classes and their product.  The preceding exact frame and composition
identities construct the complete supported cocycle.  Only after this
construction may purity, or equivalently its source-unit Gysin
normalization, identify its supported class with the fundamental class.
No closed function was deleted in making that identification.

\subsection{The sharp two-contraction denominator bound}

For a change of difference coordinates
$z'=f(x+z)-f(x)$, the coordinate substitutions and their inverses have
integral coefficients and do not lower weight.  Their weight-preserving
part commutes with $\iota_E$.  This last assertion also holds when its
linear matrix depends on $x$: the term $dA\,z$ in
$d(Az)=A\,dz+dA\,z$ has the same weight, and contraction gives $Az$.

In a weight-$n$ term of $hg$, write $j$ for the weight on which the
inner radial contraction integrates.  Its coefficient has denominators
at most $nj$.  If $j=n$, the final coordinate pullback contributes only
its weight-preserving part, and the two Euler contractions compose to
zero.  Therefore only
\[
                           1\leq j<n
\tag{A31i.13}
\]
occurs.  This argument applies termwise to a nonlinear substitution by
its homogeneous expansion.

The same bound holds for the actual tail-composition operator $h_i h_j$.
Expand in head weight $r$ relative to vertex $i$ and tail weight $j$
relative to vertex $j$.  The outer total weight is $n=r+j$.
If $r=0$, no positive-weight head coefficient or differential remains;
the outer Euler contraction is the same as the inner tail contraction,
whose square is zero.  Hence $r>0$, giving (A31i.13).  Nonlinear
coordinate substitutions only add nonnegative weight, and terms with
inner weight equal to final weight are again killed by the common
linear Euler operator.  For the ordered-to-radial comparison
$hH_{\mathrm{ord}}$, the first ordered integration exponent is also
at most $n-1$: a second relative differential must remain for $h$ to
contract.  This proves the bound without falsely asserting that radial
and ordered contractions have zero composite in equal homogeneous degree.

After evaluation of all differences at multiples of $\pi$, a weight-$n$
two-contraction coefficient has valuation at least
\[
       n-3\left(v_3(n)+\lfloor\log_3(n-1)\rfloor\right).
\tag{A31i.14}
\]
For $n\geq2$ this is nonnegative, and it is zero precisely at
$n=3,6,9$.  For completeness, direct inspection gives the assertion
through $n=12$.  For $13\leq n\leq26$ the subtracted quantity is at
most twelve.  If $3^a\leq n<3^{a+1}$ with $a\geq3$, it is at most
$6a$, and $3^a>6a$.  These inequalities also show convergence to
infinite valuation.  A single contraction has denominator $n$ and
valuation at least $n-3v_3(n)$; only $n=3$ has valuation zero.

Two contractions can act only on the two-relative-differential part
of the Gysin form.  A weight-$n$ input therefore has at most $n-2$
normal Taylor derivatives of its simple two-denominator fraction.
Its resulting function has total normal denominator at most $n$.
The corresponding one-contraction bound is $n+1$.
Regular coefficients and invertible changes of normal frame preserve
these intrinsic ideal-annihilator bounds.  Thus, modulo $\pi$, every
actual function term in the construction lies in $M_8^0$, and every
one-form term lies in $M_3^1\subset M_9^1$.  This includes the nonzero
closed function of total pole six in (A31i.12); it has not been
discarded.  It also includes any surviving closed weight-nine frame term.

\subsection{The leading Cartier class}

Let $o\in H^1(S,N_{S/B})\otimes(\pi)/(\pi^2)$ be the ordinary
obstruction to a smooth embedded lift of the specified surface.
For a local displacement $\pi(a,b)$ the weight-three part of the
radial one-form, after evaluating $3=u\pi^3$, is $\bar u^{-1}A(a,b)$,
where, in characteristic three,
\[
\begin{split}
 A(a,b)={}&(a\,dy-b\,dx)
  \left(\frac{a^2}{x^3y}+\frac{ab}{x^2y^2}+\frac{b^2}{xy^3}\right)\\
 &-(a\,db-b\,da)
  \left(\frac{a}{x^2y}+\frac{b}{xy^2}\right).
\end{split}
\tag{A31i.15}
\]
Direct differentiation, including the $da,db$ terms, gives
\[
 A(a,b)-\left(\frac{a^3dy}{x^3y}-\frac{b^3dx}{xy^3}\right)
   =d\left(-\frac{a^2b}{x^2y}+\frac{ab^2}{xy^2}\right).
\tag{A31i.16}
\]
The primitive on the right lies in $M_2^0$.  Subtracting this specified
pair coboundary changes the function terms by bounded Cech coboundaries
and leaves them inside $M_8^0$.

The complete leading descent is therefore a supported total class
$\gamma\in\mathbb H^2(C_9)$.  Under the natural edge map to $H^1(Q_9)$
its image is
\[
                    \bar u^{-1}c((o/\pi)^{(1)}).
\tag{A31i.17}
\]
Here $c$ is the canonical inverse-Cartier map represented by the two
fractions in parentheses in (A31i.16), followed by the map to $Q_9$.
The superscript $(1)$ is base change by Frobenius, not the absolute
Frobenius endomorphism on a coherent cohomology group.

Only the degree-below-two descent and its pairings have been proved
integral.  This does not assert that $\beta$ lies in the full integral
de Rham lattice.  In fact, the valuation bounds give convergent integral
one-form and function cochains, and their residues against any integral
$F^3$ test converge in $R$.  Their reduction is exactly the finite
supported pairing of $\gamma$ with the test's jet class.  The local
degree-two Gysin form pairs to zero with form degrees at least three
on a fourfold.  Thus a rationally zero primitive period has zero reduced
pairing with $\gamma$, without any hypothesis on the full comparison
lattice.

\subsection{Finite-pole noncancellation input}

For sufficiently general high-degree prescribed-centre axes, the map
\[
                     H^1(S^{(1)},N^{(1)})
                           \xrightarrow{c}H^1(Q_9)
\tag{A31i.18}
\]
is injective by the complete finite-pole quotient proof inserted below.
This is stronger than the bounded $Q_3$ assertion of A31f: it controls
the possible kernel through global sections of $Q_9/Q_3$ and retains
the closed-function terms in the larger complex.

\subsection{Enlarging the supported pole complex without cancellation}
\label{subsec:c44-a31i-q9}

\begin{lemma}[Uniform finite-pole quotient lemma]
Let $k=\overline{\mathbf F}_p$, $p>2$, let $S$ be a fixed smooth projective
surface in an abelian sixfold $X$, and fix an ample bundle $H$ on $X$.
Fix an integer $M\geq p$.  For all sufficiently large $t$, there is a
nonempty open set of smooth genuine axes $B\subset X$, cut out by two
members of $|L|$, $L=H^t$, and containing $S$, with the following
property.  Write
\[
 I=I_{S/B},\quad N=N_{S/B},\quad E=N_{S/X},\qquad
 M_m^a=\mathcal Ext_B^2(\mathcal O_B/I^m,\Omega_B^a),
\]
and put
\[
 C_m=[M_{m-1}^0\xrightarrow d M_m^1],\qquad
 Q_m=\operatorname{coker}(M_{m-1}^0\xrightarrow d M_m^1).
\tag{FP.1}
\]
The complex degrees are zero and one.  Then $Q_p\to Q_M$ is an
injection of sheaves and
\[
                  H^0(Q_M/Q_p)=0.
\tag{FP.2}
\]
Consequently $H^1(Q_p)\to H^1(Q_M)$ is injective.  This open set can be
intersected with the open set in the ordinary/Cartier proposition of
A31h.  In particular the map
\[
                  H^1(N^{(1)})\xrightarrow c H^1(Q_M)
\tag{FP.3}
\]
is injective there.

For an additional statement which retains the closed function terms, set
\[
 D=\{\theta\in M_{M-1}^0:d\theta\in M_p^1\},
                \qquad C'=[D\xrightarrow d M_p^1].
\tag{FP.4}
\]
There is a canonical decomposition
$C'=C_p\oplus\ker(d|M_{M-1}^0)[0]$, and
\[
                 \mathbb H^2(C')\longrightarrow\mathbb H^2(C_M)
                       \quad\hbox{is injective}.
\tag{FP.5}
\]
All sheaf and complex assertions involving $d$ can equivalently be
made after relative Frobenius pushforward.  The resulting sheaves are
coherent on a finite thickening of $S^{(1)}$ in $B^{(1)}$.
For $M>p$ they are not asserted to be annihilated by the reduced
ideal of $S^{(1)}$.
\end{lemma}

\begin{proof}
\leavevmode\par
The case $M=p$ is immediate, so assume $M>p$.
\paragraph{A polynomial representation embedding.}
If $V$ has dimension two and $R$ is a homogeneous polynomial
$\operatorname{GL}(V)$-representation of degree $d$, there is an
equivariant injection
\[
             R\hookrightarrow
                 \bigl(\operatorname{Sym}^d(V\oplus V)\bigr)^{\oplus r},
                        \qquad r=\dim R.
\tag{FP.6}
\]
Indeed its polynomial action extends to $\operatorname{End}(V)$.
Send $v$ to the polynomial function $A\mapsto R(A)v$, with values in
the underlying vector space of $R$, now given the trivial action.
Evaluation at the identity proves injectivity.  Right translation
$A\mapsto Ag$ intertwines this map with $v\mapsto R(g)v$.
The degree-$d$ coordinate polynomials of the two rows of $A$, under
this action, form $\operatorname{Sym}^d(V\oplus V)$.  This proves
(FP.6), in arbitrary characteristic and without semisimplicity.
A subrepresentation and a quotient of homogeneous polynomial
representations are again homogeneous polynomial representations:
stability under all matrices follows by polynomial continuation
from the dense open invertible matrices.

Applied to the subbundle $N\subset E$, (FP.6) embeds $R(N)$ into
the fixed bundle
$\bigl(\operatorname{Sym}^d(E\oplus E)\bigr)^{\oplus r}$.
If $d>0$, finitely many choices of normal kernel two-planes at
distinct points of $S$ force $H^0(R(N))=0$.  Here is the exact
finite-dimensional argument.  At a point let $P,Q\subset E_x$ be
complementary two-planes.  The spaces
$\operatorname{Sym}^d(P\oplus P)^{\oplus r}$ and
$\operatorname{Sym}^d(Q\oplus Q)^{\oplus r}$ have zero intersection,
by the direct-sum grading of the symmetric algebra.  Thus some
two-plane excludes any given nonzero value in the fixed ambient
fiber.  A nonzero section of the fixed ambient bundle is nonzero
at some point not previously used.  Requiring its value to lie in
the chosen two-plane subspace cuts the remaining section space
properly.  Repetition terminates because that section space is
finite dimensional.

\paragraph{An intrinsic weight filtration.}
In two regular normal parameters $x,y$, a function fraction
$a/(x^\alpha y^\beta)$ has total normal pole
$n=\alpha+\beta$, where $\alpha,\beta\geq1$.  Its leading coefficient
bundle at total pole $n$ is
\[
                  D_n=\det N\otimes\Gamma^{n-2}N.
\tag{FP.7}
\]
Here $\Gamma$ denotes divided powers.  We filter functions by
$M_{n-1}^0$, so that $n$ is their weight.
On one-forms use the intrinsic filtration
\[
 W_n=M_{n-1}^1+
       \operatorname{image}\bigl(M_n^0\otimes_{\mathcal O_B}
                    \langle dI\rangle_{\mathcal O_B}
                    \longrightarrow\mathcal H_S^2(\Omega_B^1)\bigr).
\tag{FP.8}
\]
Locally its normal one-forms have total pole at most $n+1$,
and its tangent one-forms have total pole at most $n$.
Multiplication by $I$ lowers this filtration by one.
It is independent of the normal and tangent coordinates: under
$x'=A(z)x+O(I^2)$ the term $dA\cdot x$ has the same weight as
$A\,dx$, while replacing a tangent coordinate by a function with
a normal linear term only lowers the weight of that new normal
one-form term.  Formula (FP.8) is also a coordinate-free description
of these assertions.

At weight $n$ there is therefore an exact sequence of bundles
\[
 0\longrightarrow T_n=D_n\otimes\Omega_S^1
 \longrightarrow \operatorname{gr}_n W
 \longrightarrow V_n=
       \det N\otimes\Gamma^{n-1}N\otimes N^*
                  \simeq N\otimes\Gamma^{n-1}N
 \longrightarrow0.
\tag{FP.9}
\]
No splitting of this sequence is chosen.  The leading normal part
of differentiation is the equivariant polynomial map
\[
 \delta_n:D_n\longrightarrow V_n,\qquad
 \frac{a}{x^\alpha y^\beta}\longmapsto
       -\frac{\alpha a\,dx}{x^{\alpha+1}y^\beta}
       -\frac{\beta a\,dy}{x^\alpha y^{\beta+1}}.
\tag{FP.10}
\]
In particular
\[
                         G_n=\operatorname{coker}\delta_n
\tag{FP.11}
\]
is a homogeneous polynomial $\operatorname{GL}_2$-bundle of
degree $n$.  Divided powers in (FP.7)--(FP.10) are essential;
there is no use of a characteristic-zero symmetric-power
identification in degrees at least $p$.

\paragraph{The exceptional kernels and their tangent differential.}
The kernel $K_n$ of (FP.10) is zero unless $n=pr$ with $r\geq2$.
Indeed the differentiated monomial in each normal component has
a unique monomial preimage, so both positive denominator exponents
must be divisible by $p$.  For $n=pr$ there is canonically
\[
 K_n=F_S^*K_n',\qquad
              K_n'=\det N^{(1)}\otimes\Gamma^{r-2}N^{(1)}.
\tag{FP.12}
\]
This is the leading part of Frobenius on local cohomology:
the fraction with denominator exponents $\alpha',\beta'$ on the
twist goes to the fraction with exponents $p\alpha',p\beta'$.
Thus the transition matrices for these local frames are $p$th
powers.  The tangent part of $d$ on $K_n$ is exactly the canonical
Cartier connection
\[
                K_n\longrightarrow K_n\otimes\Omega_S^1,
\tag{FP.13}
\]
which differentiates only its local coefficient in these frames.
The Frobenius pushforward of its image is
$K_n'\otimes B_S^1$, where
$B_S^1=\operatorname{image}(F_{S*}\mathcal O_S
                              \xrightarrow d F_{S*}\Omega_S^1)$.
The sheaf $F_{S*}\Omega_S^1/B_S^1$ is fixed by $S$.
It is locally free, as follows from etale coordinates and the
usual Cartier complex.

The bundle $D_n/K_n$, when $K_n\ne0$, still has a determinant factor.
More explicitly, after factoring $\det N$ out of (FP.12), its kernel
inside $\Gamma^{n-2}N$ is
\[
              (\det N)^{p-1}\otimes
                       F_S^*\Gamma^{r-2}N^{(1)}.
\tag{FP.14}
\]
Both this representation and its quotient are polynomial, of
degree $n-2$.  Consequently $D_n/K_n$ is $\det N$ tensored with
a homogeneous polynomial representation of degree $n-2$.
This statement is also valid when $K_n=0$.

\paragraph{Strictness and the actual quotient.}
First $Q_p\to Q_M$ is injective.  If a function of total pole at
most $M$ has derivative in $M_p^1$, take its highest function pole
$n>p$.  For $n=p+1$ a zero leading normal derivative is impossible,
since $p+1<2p$.  For $n>p+1$ its leading normal derivative and its
tangent derivative both vanish.  Thus its normal exponents are
multiples of $p$ and its leading coefficients are Cartier-horizontal.
They are locally $p$th powers.  The leading part therefore lifts
to an actually closed $p$th-power local-cohomology fraction of
the same pole bound.  Subtract it and decrease the pole.
After finitely many steps the primitive lies in $M_{p-1}^0$.
Since $d$ is injective on that latter module, this also proves the
canonical decomposition asserted in (FP.4).

For completeness the same argument proves strictness of the image
filtration used to compute
\[
          \mathcal Q=Q_M/Q_p
             =M_M^1/(M_p^1+dM_{M-1}^0).
\tag{FP.15}
\]
Use (FP.8) on the target modulo $M_p^1$ and the total-pole
filtration on the source modulo $M_{p-1}^0$.
If a highest graded source term maps to zero, at weight $p+1$
the normal map has zero kernel.  At every higher weight its
normal kernel is (FP.12), and the kernel of the remaining
Cartier connection consists of horizontal coefficients.
As just proved, these lift locally to actually closed fractions,
not merely to elements with zero graded derivative.  Subtracting
such a lift lowers the source weight without changing its
derivative.  This proves strictness sheaf-locally and rules out
any later differential from a normal kernel to a lower pole.
The Cartier assertion used here is the degree-zero Cartier
isomorphism for a smooth scheme over the perfect field $k$;
the bounded local lifts may be obtained by lifting their
coefficients from $S^{(1)}$ to $B^{(1)}$ and taking Frobenius.

The quotient consequently has the following actual finite
filtration, after Frobenius pushforward.  The weight $p+1$ factor
is $F_{S*}G_{p+1}$, because $M_p^1$ already removes the tangent
part at that weight.  For $p+2\leq n\leq M$, the weight-$n$
factor has a filtration with factors
\[
 \begin{split}
 &F_{S*}G_n,\\
 &F_{S*}\bigl((D_n/K_n)\otimes\Omega_S^1\bigr),\\
 &K_n'\otimes(F_{S*}\Omega_S^1/B_S^1)
                           \quad\hbox{if }K_n\ne0.
 \end{split}
\tag{FP.16}
\]
Indeed projection in (FP.9) gives the normal quotient $G_n$;
its kernel is $T_n/dK_n$.  Filtering that kernel by
$(K_n\otimes\Omega_S^1)/dK_n$ gives exactly the last two
terms of (FP.16), by (FP.13) and the projection formula.
There is also the final tangent factor
\[
                         F_{S*}(D_{M+1}\otimes\Omega_S^1).
\tag{FP.17}
\]
If $M=p$, the quotient is zero and these lists are empty.
For $M>p$, all the displayed factors are on the reduced
$S^{(1)}$, although their extensions can live on its finite
thickening.  Cohomology of this finite filtration is unaffected
by that distinction.

\paragraph{Vanishing of all factors.}
The normal sequence and adjunction give
\[
                         \det N=K_S\otimes L^{-2}|S.
\tag{FP.18}
\]
By (FP.6) and (FP.14), each factor in the second line of
(FP.16), and the factor (FP.17), embeds before Frobenius
pushforward into a fixed bundle tensored with $L^{-2}|S$.
It has no $H^0$ for all sufficiently large $t$, uniformly in
the axis.  The third line has the same property on $S^{(1)}$:
use (FP.12), the inclusion $N^{(1)}\subset E^{(1)}$, (FP.6),
and $\det N^{(1)}=K_{S^{(1)}}\otimes(L^{(1)})^{-2}|S^{(1)}$.
The auxiliary factor $F_{S*}\Omega_S^1/B_S^1$ is fixed.
These vanishing assertions also follow for a fixed coherent
auxiliary factor: all the representation injections are
locally split as injections of bundles, and a fixed coherent
sheaf tensored by a sufficiently negative ample power has
zero $H^0$ when it is torsion free.  Here the auxiliary
Cartier factor is locally free, so no torsion issue occurs.

There remain only the finitely many $F_{S*}G_n$,
$p+1\leq n\leq M$.  Each $G_n$ is polynomial of positive
degree $n$.  The finite normal-plane construction following
(FP.6) makes every one of their section spaces zero
simultaneously.  The required finitely many normal first
jets are realized by two global sections of $I_{S/X}L$
for large $t$.  General sections with these jets have
surjective normal matrix along $S$: rank drop of a
$2$-by-$4$ matrix has codimension three, greater than
$\dim S=2$.  The off-centre smoothness and genuine-pencil
conditions remain the nonempty open conditions of \cite[Proposition~15.14]{TomeIIB}.
Upper semicontinuity of the finitely many bundle section
spaces makes the resulting vanishing an open condition.
This also permits simultaneous imposition of the finite
normal-plane conditions already used in A31h.
Every factor in (FP.16)--(FP.17) now has zero $H^0$.
The filtration proves (FP.2), hence the asserted $H^1$
injections.

Finally the quotient complex $C_M/C'$ has injective
differential by the definition of $D$, and is
quasi-isomorphic to $\mathcal Q[-1]$.  Its degree-one
hypercohomology is $H^0(\mathcal Q)=0$.  The long exact
sequence of this quotient proves (FP.5).  In particular a
closed degree-zero term in $C'$ cannot cancel a nonzero
$H^1(Q_p)$ component after passing to $C_M$.
\end{proof}

\paragraph{The characteristic-three instance.}
For $p=3$ and $M=9$, the normal factors are $F_{S*}G_n$
for $4\leq n\leq9$; their ranks before Frobenius pushforward
are respectively
\[
                              5,\ 6,\ 8,\ 8,\ 9,\ 12.
\]
Only $K_6=F_S^*(\det N^{(1)})$ and
$K_9=F_S^*(\det N^{(1)}\otimes N^{(1)})$ occur.
Weights $5,\ldots,9$ have the tangent corrections in
(FP.16), and weight ten is (FP.17).
Thus $H^1(Q_3)\to H^1(Q_9)$ is injective on the same
nonempty open, and (FP.5) applies to
$D=\{\theta\in M_8^0:d\theta\in M_3^1\}$.
This is only the algebraic noncancellation statement.
An actual ramified application must separately prove that
its canonical descent lies in this bounded complex.

\paragraph{Other fixed bounds.}
The proof is valid for every fixed $M\geq p$; it has no
ambient restriction $M<4p$.  That restriction enters only
when A31h is used to detect $\mathbb H^2(C_M)$ by primitive
period tests.  Thus the algebraic lemma also applies to
$M=2p$ for $p\geq5$, while making no assertion here about
the canonical ramified descent or its bound.

\begin{theorem}[A31i: the next ramification index in characteristic three]\label{res:A31i}
For all sufficiently high degrees there is a nonempty open of genuine
axes containing the A14 surface such that their nonzero primitive
class $w$ is not filtered on any abstract smooth
projective lift over a DVR of residue characteristic three and absolute
ramification index at most three.  The selected axes chosen in this open have
no algebraic lift of this primitive class on the geometric generic
fibre of any such model.
\end{theorem}

\begin{proof}
Choose the intersection of the nonempty opens of A31f, A31h and the
finite-pole quotient lemma at $M=9$.  The indices one and two are A31f,
so it remains to treat index three.  For a putative filtered $w$,
\cite[Lemma~15.34]{TomeIIB} supplies the relative Albanese embedding
and the full free primitive $F^3$ test lattice.  The rational periods of
$\beta$ on this lattice vanish by the projection formula: its ambient
correction pairs to zero and the remaining primitive part is filtered.
The integral lower-degree calculation above therefore makes the pairing
of $\gamma$ with every primitive test zero.

Termwise Ext/Serre duality and residue integration by parts pair
$\mathbb H^2(C_9)$ perfectly with
\[
 \mathbb H^4[\Omega_B^3/I^9\Omega_B^3
                         \longrightarrow\Omega_B^4/I^8\Omega_B^4].
\tag{A31i.19}
\]
This pairing does not require $d:M_8^0\to M_9^1$ to be injective.
A31h with $M=9<4\cdot3$ supplies the full primitive test surjection.
Consequently $\gamma=0$, so (A31i.17) vanishes.  The proved injection
(A31i.18) gives $o=0$.  A smooth embedded $S_2$ exists, and this is the
initial order $\lfloor3/(3-1)\rfloor+1=2$ required by \cite[Theorem~15.36]{TomeIIB}.  Its
all-order induction and algebraization contradict the geometric
nonliftability of the A14 surface.

The class-level assertion for the selected axes follows from the common-realization
kernel and the generic algebraic primitive projector of \cite[\S15.7.6]{TomeIIB}, as in
A31f.  A cycle defined after a finite extension still gives filtration
membership of the fixed vector over the original fraction field, so
that extension does not change the model excluded in the statement.
\end{proof}

\paragraph{Sources.}
Section~\ref{sec:rigid-gysin} gives the canonical rational comparison at
arbitrary ramification; it is not a statement about integral lattices.
The local normalization used here is \cite[Propositions~3.9--3.10,
Lemma~3.12, Proposition~6.6 and Lemma~7.1]{Petrequin2003}.  The mixed
frame, composition and denominator arguments above are new calculations,
not statements taken from that source.

This treats the next initial-support condition of approach~(a) to
Question~\ref{q:axis}.  It is not a proof of the sign for every axis,
a theorem on classes for all ramification, or a product-form assertion
for \cite[cote~16, scan~049]{GrothCote16}.

\section{One further ramification index in odd characteristic}\label{sec:b33}
\label{sec:c44-a31j}

\paragraph{Scope.}
This extends the canonical radial argument of A31i to every
characteristic.  It uses that argument's common-graph, frame-prism and
source-unit normalization, and its finite-pole quotient lemma.  It does
not assert the existence of a nonliftable centre in every characteristic.

\begin{theorem}[A31j: exclusion through absolute ramification $p$]\label{res:A31j}
Let $p>2$, let $S$ be a smooth geometrically nonliftable projective surface
in an abelian sixfold $X$ over $k=\overline{\mathbf F}_p$, and fix an ample
bundle $H$ on $X$.  For all sufficiently large $t$, there is a nonempty
open of smooth genuine axes $B\subset X$, cut out by two members of
$|H^t|$ and containing $S$, such that the fixed primitive class
\[
                    w=[S]_B-\kappa^*(L_h^2)^{-1}[S]_X,
                    \qquad h=c_1(H^t),
\tag{A31j.1}
\]
is not filtered on any abstract smooth projective lift over a complete
mixed-characteristic DVR with residue field $k$ and absolute ramification
index $e\leq p$.

The A14b surfaces give actual such centres for every prime
$p\equiv3\pmod4$.  \cite[Theorem~15.1]{TomeIIB} selects closed axes in this open with
$A_B=\mathbf Qw$ and $w^2>0$; their nonzero primitive etale class cannot
specialize from an algebraic class on the geometric generic fibre of any
such model.  The new equality cases beyond A31h include $(p,e)=(7,7)$
and $(11,11)$.  No index $e>p$ is excluded here.
\end{theorem}

\begin{proof}
The case $p=3$ follows from the proof of A31i, which uses only the
smoothness and geometric nonliftability of its prescribed centre;
the coherent and genericity lemmas there hold for every fixed smooth
$S$.  All cases $e\leq p-1$ are A31h.  Assume
$p\geq5$ and $e=p$, and write $p=u\pi^p$ with $u\in R^\times$.
Choose the nonempty open where A31h's primitive jet restriction at
$M=2p$ and the finite-pole quotient lemma in A31i at the same $M$
hold.  These conditions can be imposed together with the smoothness,
genuine-pencil and ordinary/Cartier conditions of A31h.

The canonical graph and radial comparison construction in A31i is over
characteristic zero and uses no special property of residue characteristic
three until its valuations and leading-form reduction.  Its exact
nested-augmentation and mixed-frame identities therefore apply unchanged.
In particular it constructs the actual supported rational cycle class,
not a newly selected transport.  Its two-contraction coefficients have
denominators at most $nj$, with $1\leq j<n$.  Evaluation at the
$\pi$-multiple displacements gives the bound
\[
                   n-p\bigl(v_p(n)+\lfloor\log_p(n-1)\rfloor\bigr).
\tag{A31j.2}
\]
For $n\geq2$ this is nonnegative, with equality exactly at $n=p,2p$.
Here is a complete verification.  For $n<p$ the subtracted quantity
is zero.  At $n=p$ the expression is zero.  For $p<n<p^2$, if
$p\nmid n$ it is $n-p>0$; if $n=ap$, $2\leq a\leq p-1$, it is
$p(a-2)$, zero only at $a=2$.  At $n=p^2$ it equals $p(p-3)>0$.
For $p^a<n<p^{a+1}$ with $a\geq2$, it is at least
$p^a-2pa>0$: this holds at $a=2$ because $p\geq5$, and the
difference increases thereafter.  The same bound proves positivity
at every remaining power $p^a$, and shows convergence to infinite
valuation.  A single contraction has valuation at least
$n-pv_p(n)$, whose unique zero for $n\geq1$ is $n=p$.

The normal-pole count of A31i now places the actual leading function
terms in $M_{2p-1}^0$, of total denominator at most $2p$.  The leading
one-form terms lie in $M_p^1$, of total denominator at most $p+1$.
All closed function terms, including the product of two leading
logarithms, are retained.  The leading total descent is consequently
a class
\[
                 \gamma\in\mathbb H^2(C_{2p}),\qquad
                 C_{2p}=[M_{2p-1}^0\to M_{2p}^1].
\tag{A31j.3}
\]
Only its degree-below-two cochains and their primitive periods have
been proved integral; no full integral crystalline--de Rham lattice
comparison is asserted.

We compute the leading one-form, including variable coefficients.
For a normal displacement $\pi(a,b)$, the weight-$p$ part of radial
contraction, reduced in characteristic $p$, is $\bar u^{-1}A_p$, with
\[
\begin{split}
 A_p={}&(a\,dy-b\,dx)
       \sum_{i+j=p-1}\frac{a^i b^j}{x^{i+1}y^{j+1}}\\
 &-(a\,db-b\,da)
       \sum_{i+j=p-2}\frac{a^i b^j}{x^{i+1}y^{j+1}}.
\end{split}
\tag{A31j.4}
\]
The signs follow because $p-1$ is even and $p-2$ is odd.  There is
the exact identity
\[
 A_p-\left(\frac{a^pdy}{x^py}-\frac{b^pdx}{xy^p}\right)
    =d\left(\sum_{r=1}^{p-1}
                   \frac{a^r b^{p-r}}{r x^r y^{p-r}}\right).
\tag{A31j.5}
\]
Indeed differentiation of the $r$th summand gives its $da$ coefficient
$a^{r-1}b^{p-r}/(x^ry^{p-r})$ and its $db$ coefficient
$-a^rb^{p-r-1}/(x^ry^{p-r})$, since $(p-r)/r=-1$ in $k$.
Its $dx$ coefficient is $-a^rb^{p-r}/(x^{r+1}y^{p-r})$, and its
$dy$ coefficient is $a^rb^{p-r}/(x^ry^{p-r+1})$.
Summing these four coefficient formulas gives precisely the mixed
terms on the left of (A31j.5); the two pure terms have been subtracted.
Thus the identity includes all $da,db$ terms.  Its primitive has total
normal denominator $p$ and belongs to $M_{p-1}^0$.

Let $o$ be the actual obstruction to the specified smooth embedded
lift $S_2$.  After the indicated bounded pair coboundary is subtracted,
the image of (A31j.3) in $H^1(Q_{2p})$ is
\[
                         \bar u^{-1}c((o/\pi)^{(1)}).
\tag{A31j.6}
\]
The map $H^1(N^{(1)})\to H^1(Q_{2p})$ is injective by A31h and
the complete finite-pole quotient lemma of A31i.  This conclusion
does not assume Frobenius injectivity on $H^1(\mathcal O_S)$.

Suppose (A31j.1) were filtered.  \cite[Lemma~15.34]{TomeIIB} gives the relative Albanese
embedding and its free full primitive test lattice for the arbitrary
abstract model.  The rational Gysin periods vanish on that lattice;
the actual convergent lower-degree descent makes these periods
integral, with reduction equal to the finite supported pairing with
$\gamma$, exactly as in A31i.  Residue/Serre duality pairs
$\mathbb H^2(C_{2p})$ perfectly with
\[
 \mathbb H^4[\Omega_B^3/I^{2p}\Omega_B^3
                         \to\Omega_B^4/I^{2p-1}\Omega_B^4].
\tag{A31j.7}
\]
Since $2p<4p$, A31h says that primitive tests surject onto this
factor.  Hence $\gamma=0$, and the injection applied to (A31j.6)
forces $o=0$.  A smooth $S_2$ exists.  The required initial order
in \cite[Theorem~15.36]{TomeIIB} is
\[
                         \left\lfloor\frac p{p-1}\right\rfloor+1=2.
\tag{A31j.8}
\]
That theorem extends the support through all orders and algebraizes
it, contradicting the geometric nonliftability of $S$.

Finally A14b supplies the stated actual centres.  The additional
conditions form a nonempty open of the same prescribed-centre system,
so the closed-point construction of \cite[Theorem~15.1]{TomeIIB} applies there.  Its common
realization kernel and the generic primitive projector of \cite[\S15.7.6]{TomeIIB}
convert a generic algebraic lift of the primitive etale class into
filtration membership of (A31j.1).  As in A31i, passage to a finite
field of definition of that cycle does not change filtration
membership of the fixed vector over the original fraction field.
This proves the class-level assertion.
\end{proof}

\paragraph{Dependencies.}
The canonical rational Gysin comparison is that of
Section~\ref{sec:rigid-gysin}; the local graph, the Cech composition,
the frame normalization and the radial denominator construction are
those of A31i.  The new computations are (A31j.2)--(A31j.5), proved
above, and their use with the finite-pole and primitive-jet results.
No further comparison theorem is used.

This further restricts approach~(a) for nonzero primitive classes.
It is neither a sign theorem for all axes nor a nonliftability
theorem for all ramification.

\section{Removing closed function layers at the next ramification index}\label{sec:b34}
\label{sec:c44-a31k}

\paragraph{Scope.}
This continues the lifting argument of A31f--A31j.
The new step removes closed function layers before reading the
Cartier obstruction.  It assumes neither an initial global support lift
nor flatness of supported de Rham hypercohomology.

\begin{theorem}[A31k: exclusion through ramification $p+1$]\label{res:A31k}
Let $p>2$, let $S$ be a smooth geometrically nonliftable projective surface
in an abelian sixfold $X$ over $k=\overline{\mathbf F}_p$, and let $H$ be
an ample bundle on $X$.  For all sufficiently large $t$, there is a
nonempty open of smooth genuine axes $B\subset X$ cut out by two members
of $|H^t|$ and containing $S$, such that
\[
              w=[S]_B-\kappa^*(L_h^2)^{-1}[S]_X,
              \qquad h=c_1(H^t),
\tag{A31k.1}
\]
is not filtered on any abstract smooth projective lift over a complete
mixed-characteristic DVR with residue field $k$ and absolute ramification
index $e\leq p+1$.

The A14b centres give actual instances for every $p\equiv3\pmod4$.
The construction of \cite[Theorem~15.1]{TomeIIB} selects closed axes in this open with
$A_B=\mathbf Qw$ and $w^2>0$.  On these axes the nonzero primitive
etale class of $w$ cannot specialize from an algebraic class on the
geometric generic fibre of any such model.  In particular the new
indices include $(p,e)=(3,4),(7,8),(11,12)$.  No assertion for
$e>p+1$ is made here.
\end{theorem}

\subsection{The exact finite-pole inputs}

For a smooth axis containing $S$, set
\[
 I=I_{S/B},\qquad
 M_m^a=\mathcal Ext_B^2(\mathcal O_B/I^m,\Omega_B^a),\qquad
 C_M=[M_{M-1}^0\xrightarrow d M_M^1],\qquad
 Q_M=\operatorname{coker}d.
\tag{A31k.2}
\]
The complex degrees are zero and one; its support shift is two.
Use
\[
                    M=2p\quad(p\geq5),\qquad M=9\quad(p=3).
\tag{A31k.3}
\]
In either case $M<4p$.  Choose the nonempty open where the primitive
jet theorem A31h and the complete finite-pole quotient lemma in A31i
hold at this $M$, together with A31h's ordinary/Cartier conditions.
There are only finitely many such open conditions.  Put
\[
       \mathcal Z_M=\ker(d:M_{M-1}^0\longrightarrow M_M^1).
\tag{A31k.4}
\]
After Frobenius pushforward these are coherent sheaves on a finite
thickening of $S^{(1)}$.  Two consequences of these results are
\[
\begin{split}
 &H^2(\mathcal Z_M)\longrightarrow\mathbb H^2(C_M)
                                      \quad\hbox{injective},\\
 &H^1(N_{S/B}^{(1)})\xrightarrow c H^1(Q_M)
                                      \quad\hbox{injective}.
\end{split}
\tag{A31k.5}
\]
The first is the restriction of A31i's injection
$\mathbb H^2(C_p\oplus\mathcal Z_M[0])\to\mathbb H^2(C_M)$.
It is stronger than an assertion about the edge map to $H^1(Q_M)$.
Also the primitive test lattice, on any abstract model as in \cite[\S15.7.6]{TomeIIB},
surjects after reduction onto the perfect residue/Serre dual of
$\mathbb H^2(C_M)$ by A31h.  Thus vanishing of all reduced primitive
periods forces a supported class in $\mathbb H^2(C_M)$ to be zero.

\subsection{Closed fractions over a nilpotent characteristic-\texorpdfstring{$p$}{p} base}

\begin{lemma}[Canonical closed lifts of the finite-pole function sheaf]
Let $R$ be a complete mixed-characteristic DVR with perfect residue field
$k$, uniformizer $\pi$, and $e=v_\pi(p)$.  Let $\mathcal B/R$ be smooth
with special fibre $B$, and let $S\subset B$ be smooth of codimension two.
For $1\leq n\leq\min(p,e)$, write $A_n=R/\pi^n$ and
$\mathcal B_n=\mathcal B\times_R A_n$.
There is a canonical closed-function copy
\[
                         \mathcal Z_M\otimes_k A_n
\tag{A31k.6}
\]
in the actual supported relative de Rham complex of $\mathcal B_n$,
for the values of $M$ in (A31k.3).  It is flat over $A_n$.
It lies in the function pole bound $M$ measured using any local smooth
graph lift of $S$.  It requires no global smooth $S_n$.
Every Cech cochain in $\mathcal Z_M$ therefore lifts to a closed cochain
modulo $\pi^n$ with this same pole bound.
\end{lemma}

\begin{proof}
Since $n\leq e$, the ring $A_n$ has characteristic $p$; since $n\leq p$,
its maximal ideal has $p$th power zero.  It has a canonical coefficient
section $s:k\to A_n$:
\[
                   s(a)=\widetilde{a^{1/p}}^{\,p}.
\tag{A31k.7}
\]
Changing the lift changes the right side by an element of $(\pi^p)=0$.
The characteristic-$p$ binomial formula proves additivity and
multiplicativity, and reduction gives $a$.  Moreover
$F_{A_n}=s\circ F_k\circ\operatorname{red}$.
Consequently the relative Frobenius twist is canonically
\[
             \mathcal B_n^{(1)}
                    =B^{(1)}\times_{k,s}A_n.
\tag{A31k.8}
\]
The subscheme $S^{(1)}\times_k A_n$ thus exists in the twist independently
of the existence of a smooth support lift inside $\mathcal B_n$.

For a smooth scheme over any characteristic-$p$ base, relative
Frobenius is finite flat, and degree-zero Cartier identifies the
structure sheaf of the twist with the closed functions in the relative
de Rham complex.  These assertions hold over the nonreduced base $A_n$.
Here one can check them in etale coordinates: the polynomial algebra
is free over its relative $p$th-power subalgebra on the monomials with
exponents between zero and $p-1$, and differentiation kills exactly
the constant exponent class in each variable.  The relative Frobenius
square for an etale map is cartesian, so this calculation descends.

The same identification holds with local support cohomology.  Indeed
the support in the twist is defined by a regular sequence of length
two.  Its flat Frobenius pullback is also such a sequence.  Local
cohomology of each locally free term, and of each Cartier cohomology
sheaf, is concentrated in support degree two.  The two spectral
sequences for supported de Rham cohomology therefore identify
\[
 \mathcal H^2_{S^{(1)}\times A_n}
                    (\mathcal O_{\mathcal B_n^{(1)}})
 \;\simeq\;
 \ker\!\left(\mathcal H^2_S(\mathcal O_{\mathcal B_n})
                    \xrightarrow d
             \mathcal H^2_S(\Omega^1_{\mathcal B_n/A_n})\right).
\tag{A31k.9}
\]
Here $S$ on the right denotes the underlying closed support, not a
chosen smooth lifting.

Set $s_M=M/p$, so $s_M=2$ for $M=2p$ and $s_M=3$ for $(p,M)=(3,9)$.
The submodule of the left side of (A31k.9) with total normal pole at
most $s_M$ is the constant base change of
\[
 \mathcal Ext^2_{B^{(1)}}\!
       \left(\mathcal O_{B^{(1)}}/(I^{(1)})^{s_M-1},
                                  \mathcal O_{B^{(1)}}\right).
\tag{A31k.10}
\]
Its Frobenius image is precisely (A31k.6).  In normal coordinates it
sends $a/(x'^\alpha y'^\beta)$ to the relative Frobenius fraction with
denominator $x^{p\alpha}y^{p\beta}$.  Conversely a closed fraction has
normal denominator exponents divisible by $p$ and Cartier-horizontal
tangent coefficients.  This proves both the stated pole bound and the
identification with $\mathcal Z_M$ on the special fibre.

Every local graph lift has normal generators congruent modulo $\pi$ to
the same special generators.  Their $p$th powers agree modulo $\pi^n$:
$(f+\pi a)^p=f^p$ in $A_n$.  The Frobenius support ideal and all the
fractions from (A31k.10) therefore have the indicated bound in each
local graph chart.  This is also immediate from the canonical relative
Frobenius map; it does not choose a splitting of the formal neighbourhood.
The source (A31k.10) is a constant base change, hence is $A_n$-flat.
This proves the lemma, including compatibility with restrictions,
coordinate changes and Cech coboundaries.
\end{proof}

\paragraph{Local division with a controlled pole bound.}
We also need a cochain assertion, rather than a flatness assertion about
hypercohomology.  In a completed smooth graph chart with tangent
coordinates $t_1,t_2$ and normal coordinates $x,y$, the bounded
function module has the negative monomial basis
\[
                    x^{-\alpha}y^{-\beta},
       \qquad \alpha,\beta\geq1,\quad \alpha+\beta\leq M
\tag{A31k.11}
\]
over the smooth tangent coefficient ring.  The bounded form modules
have the corresponding bases with $dt_i,dx,dy$.  These are flat over
$A_n$, and their inclusions into the full supported fraction modules
have flat successive pole quotients.  Thus a bounded cochain reducing
to zero modulo $\pi$ is divisible by $\pi$ within that bounded module;
after division its reduction modulo $\pi^{n-1}$ retains the same bound.
The etale version follows by flat descent from these completed
coordinate calculations.  Only such local cochain modules are being
used; supported hypercohomology is not asserted to be flat.

A cochain supplied by (A31k.6) can also be lifted to an actual convergent
cochain on the characteristic-zero tubular comparison used in A31i.
Locally lift its fractions as finite sums of $R$-scalar multiples of
$p$th powers of fractions.  Their relative differential is divisible
by $p$, hence by $\pi^n$.  On overlaps their reductions are precisely
the canonical closed cochain (A31k.6).  The local expansions on the
common graph charts converge on the same strict neighbourhoods as
in A31i.  Their terms beyond the required truncation vanish modulo
$\pi^n$.  The actual total coboundary of such a lift is consequently
integral, and modulo $\pi^n$ it has only the bounded function component
given by its Cech coboundary.

\subsection{The removal of a closed layer}

Here is the exact operation used below.  Suppose an actual rational
supported descent has been multiplied by a power of $\pi$ so that its
degree-one and degree-zero cochains $(\eta,\kappa)$ are integral.
Suppose, modulo $\pi^n$ for some $2\leq n\leq\min(p,e)$, their poles
are bounded by $C_M$, all their primitive periods vanish, and
$\eta\equiv0\pmod\pi$.  Its special total class is then represented
by the Cech two-cocycle
\[
                    \kappa_0\in\check Z^2(\mathcal Z_M).
\tag{A31k.12}
\]
The equality $d\kappa=\delta\eta$ and the exact composition coherence
of A31i give its closedness and Cech cocycle condition.  Vanishing
primitive periods and A31h give zero in $\mathbb H^2(C_M)$.
By the first injection (A31k.5), its class is zero in
$H^2(\mathcal Z_M)$ itself.  On an affine adapted Cech refinement,
choose
\[
                  b_0\in\check C^1(\mathcal Z_M),
                  \qquad \delta b_0=\kappa_0.
\tag{A31k.13}
\]
This is a sheaf-cohomology coboundary, not a choice of a smooth $S_2$.

Lift $b_0$ to the closed cochain (A31k.6) modulo $\pi^n$, and then
to an actual convergent cochain as above.  Subtract its actual total
coboundary, with the sign fixed by the total differential.  The
function component becomes zero modulo $\pi$, while the one-form
component is unchanged modulo $\pi^n$.  Both components are now
divisible by $\pi$.  Divide them, and the represented rational class,
by $\pi$.  The local saturation calculation (A31k.11) preserves the
bound $C_M$ modulo $\pi^{n-1}$.  The canonical closed module ensures
this simultaneously in every common graph chart, so the reduction
is a well-defined supported total class, not unrelated local quotients.

Subtracting a genuine total coboundary does not change any rational
period; dividing multiplies it by $\pi^{-1}$.  The new lower cochains
are integral and still have zero primitive periods.  Their reduction
pairing with the special jet complex is the actual residue pairing.
The original degree-two local Gysin cochain still contributes zero
against form degrees at least three on a fourfold, regardless of its
denominators.  This is exactly the lower-degree period argument of
A31i, now applied after a cochainwise operation.  No integral comparison
of the full crystalline and de Rham lattices has been used.

The operation can be repeated if the resulting one-form component is
still zero modulo $\pi$.  At the next step one uses the canonical
closed module over $A_{n-1}$.  All higher corrections discarded at a
stage are divisible by the full current power of $\pi$; after division
they remain zero modulo the new current power.

\subsection{Exact coefficients through the target order}

\begin{proof}[Proof of the theorem]
A31j covers $e\leq p$, so consider $e=p+1$ and write $p=u\pi^{p+1}$.
Use the common-graph, frame-prism and source-unit comparison of
A31i, with its rational identification from Section~\ref{sec:rigid-gysin}.  This construction
uses only local smooth support lifts.  Its leading normal Cech
displacements are $\pi(a,b)$, and their class is the actual first
support obstruction $o\in H^1(N_{S/B})$ after identifying
$(\pi)/(\pi^2)$ with $k$.

For a one-contraction term of displacement weight $n$, the valuation
is at least $n-e v_p(n)$.  For a two-contraction function term it is
at least
\[
             v_e(n)=n-e\bigl(v_p(n)+\lfloor\log_p(n-1)\rfloor\bigr),
                         \qquad n\geq2.
\tag{A31k.14}
\]
The bound uses the actual denominators $nj$ with $j<n$ proved in A31i,
for composition and frame changes, including ordered-to-radial
normalization.  It applies to all the function cochains, not just to
the product of two particular logarithms.  Terms of weight $n$ have
total normal function pole at most $n$ and normal one-form pole at
most $n+1$.

\paragraph{The case $p\geq5$.}
For $e=p+1$, the only negative values in (A31k.14) are
\[
                          v_e(p)=-1,\qquad v_e(2p)=-2.
\tag{A31k.15}
\]
For $n<p$ the subtracted term is zero.  If $p<n<p^2$ and $p\nmid n$,
the value is $n-(p+1)\geq0$.  If $n=ap$, $2\leq a<p$, it is
$p(a-2)-2$, negative only at $a=2$.  At $n=p^2$ it equals
$p^2-3(p+1)>0$.  On every interval $p^a<n<p^{a+1}$ with $a\geq2$,
it is greater than or equal to $p^a-2(p+1)a>0$; the latter is
positive already at $(p,a)=(5,2)$ and increases thereafter.
The same estimate covers all remaining power endpoints.
It also tends to infinity.  The one-contraction bound is negative
only at $n=p$, where it is $-1$.

Multiply the entire rational descent by $\pi^2$ and work through
order one, that is, modulo $\pi^2$.  The function cochains can
involve only weights $p,2p$ at these orders; every other weight
has scaled valuation at least two.  The one-form cochains start
at order one, with only the weight-$p$ term:
\[
        \eta'=\pi^2\eta
             \equiv\pi\,\bar u^{-1} A_p(a,b)\pmod{\pi^2}.
\tag{A31k.16}
\]
Here the variable-coefficient expression $A_p$ is (A31j.4), and its
class modulo exact forms is the inverse-Cartier expression
$a^pdy/(x^py)-b^pdx/(xy^p)$ by the fully differentiated identity
(A31j.5).  Its exact primitive has function pole $p$.
Thus the entire lower descent through the target order lies in
the local bound $C_{2p}$, including every closed function term.

Apply the closed-layer operation once with $n=2$ and $M=2p$.
After subtraction of an actual boundary and division by $\pi$,
the reduced supported class $\gamma$ has edge
\[
                \gamma\longmapsto
                   \bar u^{-1}c(o^{(1)})\in H^1(Q_{2p}).
\tag{A31k.17}
\]
All its primitive periods are zero if (A31k.1) is filtered.
The primitive jet theorem therefore gives $\gamma=0$, and the
second injection (A31k.5) forces $o=0$.  A smooth embedded $S_2$
exists.  Since
\[
                 \left\lfloor\frac{p+1}{p-1}\right\rfloor+1=2
                       \qquad(p\geq5),
\tag{A31k.18}
\]
this is precisely the initial order required by \cite[Theorem~15.36]{TomeIIB}.

\paragraph{The case $p=3,e=4$.}
Now the negative values of (A31k.14) occur exactly at
\[
                    n=3,6,9,\qquad
                    v_4(n)=-1,-2,-3,\ \hbox{respectively}.
\tag{A31k.19}
\]
The values through $12$ follow directly from (A31k.14).
For $13\leq n\leq26$, splitting according to $v_3(n)=0,1,2$
gives lower bounds $5,3,2$, respectively.  For $n\geq27$, the
interval estimate $3^a-8a>0$ for $a\geq3$ covers all remaining
terms, including the power endpoints.  The one-contraction bound
$n-4v_3(n)$ is negative only at $n=3$; at $n=9$ it is already $1$.

Multiply the actual descent by $\pi^3$ and retain terms modulo
$\pi^3$.  The function terms through order two have weights only
$3,6,9$, hence have total pole at most nine.  In particular weight
$12$ starts at order three and disappears; weight $4$ also starts
at order three.  The one-form term begins at order two:
\[
                    \eta'=\pi^3\eta
                    \equiv\pi^2\bar u^{-1}A_3(a,b)
                                                    \pmod{\pi^3}.
\tag{A31k.20}
\]
These statements control every coefficient through the target order,
not merely the smallest valuation of the series.

Use the closed-layer operation with $M=9$ first over $A_3$.
The closed module here is the Frobenius image of the source
function fractions of total pole at most three; it includes both
the closed pole-six and pole-nine terms.  After one boundary
subtraction and division, the one-form cochain is unchanged
through order one and equals
$\pi\bar u^{-1}A_3$ modulo $\pi^2$.
Use the operation a second time over $A_2$.
After the second division the reduced edge is
\[
                         \bar u^{-1}c(o^{(1)})\in H^1(Q_9).
\tag{A31k.21}
\]
At each step the complete lower descent stays within $C_9$ at the
current precision.  The higher terms discarded modulo $\pi^3$
cannot reappear at either later reduction.  The first primitive
jet test and the $H^2(\mathcal Z_9)$ injection remove the first
closed layer; the same two results remove the second.  The final
primitive jet test and Cartier injection force $o=0$.
This proves existence of a smooth embedded $S_2$.

For $e=4$ the initial order of \cite[Theorem~15.36]{TomeIIB} is three.  Apply the
scaled equality-boundary corollary of A31h (or A31g), with
$e=(p-1)m$ and $m=2$, to this actual $S_2$.
Under the same filtration hypothesis it extends to a smooth $S_3$.
This last step explicitly uses the supplied $S_2$ just proved to
exist.  It does not assume it at the start of the argument.

In both cases \cite[Theorem~15.36]{TomeIIB} extends the supplied initial support through all
orders and algebraizes it, contradicting the geometric nonliftability
of $S$.  \cite[Lemma~15.34]{TomeIIB} supplies the relative Albanese embedding and the free
full primitive test lattice for every abstract model in the theorem,
so the argument did not presuppose an embedded or complete-intersection
presentation of that model.

Finally intersect the chosen nonempty open with the open of the
closed-point selection of \cite[Theorem~15.1]{TomeIIB}.  A14b provides the stated centres and \cite[Proposition~15.14]{TomeIIB}
provides the positive norm.  The common realization kernel of \cite[Theorem~15.1]{TomeIIB}
and the algebraic generic primitive projector of \cite[\S15.7.6]{TomeIIB} convert any
generic algebraic lift of the primitive etale class into filtration
membership of the fixed class (A31k.1).  If the cycle is defined only
after a finite extension, membership of this fixed vector in the
base-changed filtration descends to the original fraction field.
Thus the class-level conclusion follows from the model-level
filtration contradiction.
\end{proof}

\paragraph{Sources.}
Relative Frobenius over a smooth base of characteristic~$p$ is finite
syntomic \cite[Tag~0FW2]{Stacks}; the \'etale Frobenius square is
\cite[Tag~0EBS]{Stacks}.  The degree-zero Cartier calculation over an
arbitrary base of characteristic~$p$ is also in
\cite[\S9.13, Theorem~9.14 and Claim~9.15]{EsnaultViehweg1992}.
The nilpotent-base factorization (A31k.7)--(A31k.8), the passage
through the supported spectral sequence, the bounded closed module
and the cochain operations are proved here.  The canonical rational
cycle comparison and its graph and frame coherence are those of
Section~\ref{sec:rigid-gysin} and A31i; no integral comparison
theorem is used.

This further restricts approach~(a) for nonzero primitive classes.
It is neither a sign theorem for all axes nor a theorem for all
ramification.

\section{A smaller supplied-support threshold in every ramification degree}\label{sec:b35}
\label{sec:c44-a31l}

\paragraph{Scope.}
This section improves the finite-order hypothesis of
\cite[Theorem~15.36]{TomeIIB}.  It does not assert that the required
initial support exists.

\begin{theorem}[A31l: supplied support at order $\lceil e/p\rceil$]\label{res:A31l}
Let $p>2$, let $S$ be a fixed smooth surface in an abelian sixfold
$X$ over $k=\overline{\mathbf F}_p$, and fix an ample bundle $H$.
For all sufficiently large $t$, there is a nonempty open of smooth
genuine axes $B\subset X$ containing $S$ and cut out by two members
of $|H^t|$ with the following property.

Let $\mathcal B/R$ be any abstract smooth projective lift of $B$,
where $R$ is a complete mixed-characteristic DVR with residue field
$k$, uniformizer $\pi$ and $e=v_\pi(p)$.
Suppose the fixed primitive class
\[
                w=[S]_B-\kappa^*(L_h^2)^{-1}[S]_X
                \qquad(h=c_1(H^t))
\tag{A31l.1}
\]
is filtered.  If a smooth embedded lift
$S_m\subset\mathcal B_{R/\pi^m}$ of $S$ is supplied and
\[
                         (p-1)m\leq e\leq pm,
\tag{A31l.2}
\]
then this particular $S_m$ extends to a smooth embedded $S_{m+1}$.

Consequently a supplied smooth $S_{\lceil e/p\rceil}$ extends through
all orders and algebraizes to a smooth projective lift of $S$.
If $S$ is geometrically nonliftable, no such model can satisfy both
the filtration condition and this supplied-support hypothesis.
The conclusion applies to the actual A14b centres and their selected axes with $A_B=\mathbf Qw$; a generic algebraic lift of the
primitive class on a candidate model must therefore fail this
explicit initial-support condition.
\end{theorem}

\begin{proof}
Choose the fixed generic conditions of A31h and the finite-pole
quotient lemma in A31i at
\[
                     M=2p\ (p\geq5),\qquad M=9\ (p=3),
\tag{A31l.3}
\]
together with the ordinary/Cartier conditions at $M=p$.
They are independent of $e$ and $m$.  \cite[\S15.7.6]{TomeIIB} supplies the relative
Albanese embedding and the full free primitive test lattice for
the abstract model.  Write
\[
                      p=u\pi^e,\qquad r=pm-e,\qquad 0\leq r\leq m.
\tag{A31l.4}
\]

\paragraph{The actual source class and the specified support.}
On an affine adapted cover, extend the given smooth $S_m$ to local
smooth formal supports.  Smoothness of the ambient formal scheme
and of the local support permits these local extensions; compatibility
between them is not asserted.  In the common tangent graph charts
of A31i their normal displacements agree modulo $\pi^m$, because
they extend the same specified $S_m$.  Hence the comparison
displacements are $\pi^m(a,b)$, and their first coefficients represent
the actual obstruction to extending this $S_m$, in
\[
                    H^1(N_{S/B})\otimes(\pi^m)/(\pi^{m+1}).
\tag{A31l.5}
\]
The common-graph, actual Cech composition and frame-prism construction
of A31i therefore applies with every displacement divisible by
$\pi^m$.

Its rational cycle is still the fixed class of the reduced $S$.
Indeed each local formal smooth support has special fibre $S$ with
multiplicity one, and the local source unit is sent to its regular
sequence Gysin fraction $df\wedge dg/(fg)$.
The common graph evaluations and pair-preserving frame changes
preserve that sheaf-level fundamental section.  The rational
comparison of Section~\ref{sec:rigid-gysin} identifies its reduction with $[S]$.
Agreement to order $m$ changes only the size of the displacements,
not this source unit or its normalization.
We are not taking the fundamental cycle of the Artin scheme $S_m$
as a cycle on the special fibre; doing so would introduce the
irrelevant length $m$.  There is no factor $m[S]$ in this comparison.

\paragraph{Uniform all-weight bounds.}
Put
\[
 A(n)=v_p(n)+\lfloor\log_p(n-1)\rfloor\quad(n\geq2),\qquad
 b_p(n)=n-pA(n).
\tag{A31l.6}
\]
The two-contraction terms in the actual comparison have valuation at
least
\[
       mn-eA(n)=m\,b_p(n)+rA(n).
\tag{A31l.7}
\]
The exact denominator restriction $nj$ with $j<n$, for both
composition and frame terms, is the one proved in A31i.
For every odd $p$ one has $b_p(n)\geq0$.
Its zeros are exactly $p,2p$ when $p\geq5$, and $3,6,9$ when $p=3$.
Here is a full elementary check.  Below $p$ the value is $n$;
at $p$ it is zero.  Between $p$ and $p^2$, a nonmultiple of $p$
has value $n-p>0$, while $n=ap$, $2\leq a<p$, has value
$p(a-2)$.  At $p^2$ the value is $p(p-3)$.
For $p\geq5$ and $p^a<n<p^{a+1}$ with $a\geq2$, it is at least
$p^a-2pa>0$; the inequality holds at $a=2$ and increases thereafter.
The same bound covers all remaining power endpoints.
For $p=3$, the values through $12$ can be evaluated directly, with
the additional zero at $9$.
For $13\leq n\leq26$, the cases $v_3(n)=0,1,2$ give bounds
$7,6,6$, respectively.  For $n\geq27$, the interval bound
$3^a-6a>0$ for $a\geq3$ finishes the verification.
These bounds also tend to infinity, so the actual series converge.

For one-contraction terms the corresponding identity is
\[
       mn-e v_p(n)=m\bigl(n-pv_p(n)\bigr)+r v_p(n).
\tag{A31l.8}
\]
The integer in parentheses is nonnegative and vanishes exactly at
$n=p$: if $v_p(n)=a\geq1$, then $n\geq p^a$, and
$p^a-pa>0$ for $a\geq2$; for $a=1$ equality occurs only at $p$.
If $p\nmid n$, it is the positive integer $n$.

\paragraph{The interior range $0<r<m$.}
Divide the actual lower descent by $\pi^r$.
Equations (A31l.7)--(A31l.8) show that its one-form reduction has only
weight $p$.  The function reduction also has only weight $p$:
at weight $2p$ its valuation is $2r>r$, and at the additional
weight $9$ for $p=3$ it is $3r>r$.
Every weight with $b_p(n)>0$ has valuation at least $m>r$.
Thus the complete reduced lower descent belongs to
\[
                   \mathbb H^2(C_p),\qquad
                   C_p=[M_{p-1}^0\xrightarrow d M_p^1].
\tag{A31l.9}
\]
The general variable-coefficient identity (A31j.5), including
$da,db$, identifies its edge with
$\bar u^{-1}c(o_m^{(1)})$, where $o_m$ is (A31l.5) after
identifying $(\pi^m)/(\pi^{m+1})$ with $k$.
No ordinary weight-one contribution survives, because its valuation
is $m>r$.

The lower cochains and their primitive pairings are integral after
this division; the degree-two Gysin cochain again pairs to zero
against $F^3$ on the fourfold.  Since (A31l.1) is filtered, all
these primitive periods vanish.  A31h's perfect finite-jet testing
at $M=p$ forces (A31l.9) to be zero.  Its Cartier injection forces
$o_m=0$.  Therefore the specified $S_m$ extends to a smooth
$S_{m+1}$.

\paragraph{The two endpoints.}
If $r=m$, then $e=(p-1)m$, and this is exactly the supplied-support
equality-boundary corollary of A31h.  That result retains both the
ordinary and Cartier contributions and uses their joint injection.
It applies to the actual $S_m$ supplied here.

If $r=0$, then $e=pm$.  Every valuation in (A31l.7)--(A31l.8)
is $m$ times the corresponding valuation at $e=p$.
The complete leading comparison is therefore precisely the one
proved in A31i for $p=3$ and A31j for $p\geq5$, with the same
pole bounds (A31l.3).  All the closed function terms are retained.
The sole leading one-form is the Cartier term of $o_m$.
Primitive jet testing at $M<4p$ and the finite-pole injection force
$o_m=0$ just as there.  The actual reduced cycle normalization
was checked above, so this invocation is a comparison for the
given support, not a substitution of a new transport.
This proves the one-step assertion in all cases.

\paragraph{Iteration to the algebraization threshold.}
Set
\[
          m_0=\lceil e/p\rceil,\qquad
          n_0=\left\lfloor e/(p-1)\right\rfloor+1.
\tag{A31l.10}
\]
If $m_0\geq n_0$, restrict the supplied support to order $n_0$
and apply \cite[Theorem~15.36]{TomeIIB} directly.
Otherwise for every integer $m$ with $m_0\leq m<n_0$ one has
$e\leq pm$ and $(p-1)m\leq e$.
The one-step result extends the specified support successively
from $S_{m_0}$ to $S_{n_0}$.
\cite[Theorem~15.36]{TomeIIB} then extends it through all orders and algebraizes it to a
smooth projective lift of $S$.
This contradicts geometric nonliftability when that hypothesis
is imposed.

The A14b assertion follows as in A31k.
A generic algebraic lift of the primitive etale class gives
filtration membership of the fixed vector by the common realization
kernel and the algebraic generic projector.
The argument does not supply $S_{m_0}$ on an arbitrary model;
it proves that no candidate class-lifting model can have one.
\end{proof}

\paragraph{Dependencies.}
The comparison normalization and the graph and frame coherence are
those of Section~\ref{sec:rigid-gysin} and A31i; the local source
identity for the given higher-order support is proved above.
The new computation for all weights is (A31l.7); the primitive
testing and finite-pole inputs are A31h--A31j.
No further external theorem is used.
For approach~(a) to Question~\ref{q:axis}, the required initial
support order is now $\lceil e/p\rceil$, rather than
$\lfloor e/(p-1)\rfloor+1$.  This is a condition on the initial
support, not a nonliftability theorem for all ramification or a
sign theorem for all axes.

\section{The full first Frobenius range of ramification}\label{sec:b36}
\label{sec:c44-a31m}

\paragraph{Scope.}
This iterates the closed-layer operation of A31k and combines it
with the supplied-support theorem A31l.

\begin{theorem}[A31m: exclusion through $e=2p-1$ for $p\geq5$]\label{res:A31m}
Let $p\geq5$, let $S$ be a smooth geometrically nonliftable projective
surface in an abelian sixfold $X$ over $k=\overline{\mathbf F}_p$,
and fix an ample bundle $H$.  For all sufficiently large $t$, there
is a nonempty open of smooth genuine axes $B\subset X$, containing
$S$ and cut out by two members of $|H^t|$, such that the fixed
primitive class
\[
                  w=[S]_B-\kappa^*(L_h^2)^{-1}[S]_X
                  \qquad(h=c_1(H^t))
\tag{A31m.1}
\]
is not filtered on any abstract smooth projective lift over a complete
mixed-characteristic DVR with residue field $k$ and
\[
                              e\leq2p-1.
\tag{A31m.2}
\]
The actual A14b centres, and the selected axes with
$A_B=\mathbf Qw$ and $w^2>0$, give corresponding nonliftable
primitive etale classes for every $p\equiv3\pmod4$, $p\geq7$.
Examples of the excluded ranges are $e\leq13$ at $p=7$ and
$e\leq21$ at $p=11$.  No assertion at $e\geq2p$ follows from
this theorem.
\end{theorem}

\begin{proof}
Choose the fixed nonempty open used in A31k at $M=2p$ and in A31l.
The case $e\leq p$ is A31j.  Write
\[
                    e=p+r,\qquad 1\leq r\leq p-1,
                    \qquad p=u\pi^{p+r}.
\tag{A31m.3}
\]
Use the actual canonical lower descent of the fixed cycle $[S]$
from A31i, on common local graph charts, without a global $S_2$.
Its one-contraction and two-contraction valuation bounds are
\[
\begin{split}
 s_e(n)&=n-e v_p(n),\\
 v_e(n)&=n-e\bigl(v_p(n)+\lfloor\log_p(n-1)\rfloor\bigr),
                                              \qquad n\geq2.
\end{split}
\tag{A31m.4}
\]
The latter applies to every actual composition and frame-comparison
function cochain, by the exact $nj$, $j<n$, denominator argument
in A31i.

\paragraph{All weights through the required order.}
We claim
\[
 \begin{split}
 &s_e(p)=-r,\qquad s_e(n)>-r\quad(n\ne p),\\
 &v_e(p)=-r,\qquad v_e(2p)=-2r,\qquad
                v_e(n)>-r\quad(n\ne p,2p).
 \end{split}
\tag{A31m.5}
\]
For the first line, a nonmultiple of $p$ has positive value.
If $v_p(n)=1$ and $n\ne p$, its value is at least $p-r>0$.
If $v_p(n)=a\geq2$, its value is at least
$p^a-a(2p-1)>0$.
This last inequality holds at $(p,a)=(5,2)$, increases with $p$,
and increases with $a$, since the successive difference is
$(p-1)p^a-(2p-1)>0$.

For the second line, weights below $p$ have value $n$.
For $p<n<p^2$ a nonmultiple of $p$ has value
$n-(p+r)\geq1-r>-r$.
At $n=ap$, $2\leq a<p$, the value is
$(a-2)p-2r$; this equals $-2r$ for $a=2$ and exceeds $-r$
for $a\geq3$, because $p-r>0$.

It remains to check all $n\geq p^2$.
For $a\geq2$ put
\[
                         F_a(p)=p^a-(4a-3)p+2a-2.
\tag{A31m.6}
\]
One has $F_2(p)=p^2-5p+2\geq2$ for $p\geq5$, and
\[
                 F_{a+1}(p)-F_a(p)=(p-1)p^a-4p+2>0.
\tag{A31m.7}
\]
At $n=p^a$,
\[
          v_e(n)+r
             =p^a-(2a-1)p-(2a-2)r
             \geq F_a(p)>0.
\tag{A31m.8}
\]
For $p^a<n<p^{a+1}$, if $v_p(n)\leq a-1$, then
$v_e(n)+r\geq F_a(p)+1>0$.
If $v_p(n)=a$, then $n\geq2p^a$ and
\[
          v_e(n)+r
             \geq2p^a-(4a-1)p+2a-1
             =F_a(p)+(p^a-2p+1)>0.
\tag{A31m.9}
\]
This proves every case of (A31m.5), and the same estimates tend
to infinity with $n$, preserving convergence of the comparison.

Multiply the whole rational descent by $\pi^{2r}$.
All its lower cochains are integral by (A31m.5).
We retain only the precision
\[
                            A_{r+1}=R/\pi^{r+1},
                            \qquad r+1\leq p,
\tag{A31m.10}
\]
not precision $2r+1$.  Through order $r$, the function terms have
weights only $p,2p$ and therefore total normal pole at most $2p$.
Every other weight has scaled valuation at least $r+1$.
The one-form terms begin exactly at order $r$, with
\[
                    \eta'=\pi^{2r}\eta
                    \equiv\pi^r\bar u^{-1}A_p(a,b)
                                                    \pmod{\pi^{r+1}}.
\tag{A31m.11}
\]
Here $a,b$ are the first coefficients of the actual local graph
displacements, representing the obstruction $o$ to $S_2$.
The variable-coefficient identity (A31j.5) identifies the class
of $A_p$ with the inverse-Cartier image of this obstruction.
Every degree-zero term at the retained orders is kept; none is
discarded on the ground that it is closed.

\paragraph{Exactly $r$ removals of closed layers.}
Suppose (A31m.1) were filtered.  Its primitive periods vanish in
the full test lattice of \cite[Lemma~15.35]{TomeIIB}.  Start with the scaled lower
descent at precision $r+1$.
For $j=0,\ldots,r-1$, after $j$ removals the current precision is
\[
                           n_j=r+1-j\geq2,
\tag{A31m.12}
\]
and the one-form cochain starts at order $r-j>0$.
The special total class is therefore a closed function layer in
$H^2(\mathcal Z_{2p})$.
Primitive jet testing makes its image in
$\mathbb H^2(C_{2p})$ zero, and the strong finite-pole injection
of A31i makes it a genuine Cech coboundary in
$\mathcal Z_{2p}$.

Since $n_j\leq r+1\leq p$ and $n_j\leq e$, the canonical
relative-Frobenius copy
$\mathcal Z_{2p}\otimes_k A_{n_j}$ of A31k lifts the Cech
one-cochain as an actual closed cochain at this precision.
Subtract its genuine total coboundary and divide by $\pi$.
The local flat pole quotients proved in A31k preserve the bound
$C_{2p}$ at precision $n_j-1$, in every common graph chart.
The one-form cochain is unchanged before division modulo
$\pi^{n_j}$; after division its first order decreases by one.
Actual rational periods remain zero.
This proves the induction step without asserting flatness of
supported hypercohomology or existence of a smooth global
support at any intermediate stage.

After precisely $r$ steps the reduced total class belongs to
$\mathbb H^2(C_{2p})$ and has edge
\[
                      \bar u^{-1}c(o^{(1)})
                                             \in H^1(Q_{2p}).
\tag{A31m.13}
\]
It has zero primitive periods.  A31h applies because $2p<4p$,
so it is zero.  The Cartier injection gives $o=0$.
Thus a smooth embedded $S_2$ exists in the original model.
There has been no passage to a new ramified base.

For $p<e\leq2p-1$, one has $\lceil e/p\rceil=2$.
The supplied-support theorem A31l therefore extends this actual
$S_2$ through all orders and algebraizes it.
That contradicts geometric nonliftability of $S$.
The relative Albanese embedding and primitive tests of \cite[Lemmas~15.34--15.35]{TomeIIB}
make the argument valid for every abstract model in the theorem.

The A14b class-level assertion follows by the same common
realization-kernel and algebraic generic-projector argument as
in A31k.  An algebraic generic lift after a finite field
extension would put the fixed vector in the base-changed Hodge
filtration, hence in the filtration over the original fraction
field, contradicting what was just proved.
\end{proof}

\paragraph{Dependencies.}
The proof uses the canonical comparison and the graph and frame
coherence of Section~\ref{sec:rigid-gysin} and A31i, the closed-cochain
operation of A31k, and the supplied-support iteration of A31l.
Its new estimates (A31m.5)--(A31m.9) are proved for all weights,
and its precision requirement is exactly (A31m.10).
No further comparison theorem is used, and nothing is asserted
about a full integral comparison lattice.

This further restricts approach~(a) for nonzero primitive classes.
It does not settle Question~\ref{q:axis} itself.

\section{Primitive period tests at arbitrary finite pole order}\label{sec:b37}
\label{sec:c44-a31n}

\paragraph{Scope.}
This is a finite-pole statement on the special fibre.  It removes the
restriction $M<4p$ from detection of a nonzero one-form edge of a supported
class.  It does not assert surjectivity onto all finite jets when $M\geq4p$,
and it does not supply a pole bound or an integral canonical comparison in
an additional ramification range.  Those inputs must still be proved for
each application.

\begin{proposition}[A31n: arbitrary-pole primitive testing modulo closed functions]\label{res:A31n}
Let $k=\overline{\mathbf F}_p$, $p>2$, let $S$ be a fixed smooth projective
surface in an abelian sixfold $X$, and fix an ample bundle $H$ and an
integer $M\geq3$.  For all sufficiently large $t$, let
$\kappa:B\hookrightarrow X$ be a smooth genuine axis containing $S$ and
cut out by two sections of $L=H^t$.  Put $I=I_{S/B}$, $J=I_{S/X}$ and
\[
 \begin{split}
 \mathcal J_M&=[\Omega_B^3/I^M\Omega_B^3
                    \xrightarrow{d}\Omega_B^4/I^{M-1}\Omega_B^4],\\
 C_M&=[M_{M-1,B}^0\xrightarrow{d}M_{M,B}^1],\\
 M_{a,B}^b&=\mathcal Ext_B^2(\mathcal O_B/I^a,\Omega_B^b),\\
 Z_M&=\ker(d:C_M^0\to C_M^1),\qquad Q_M=\operatorname{coker}(d:C_M^0\to C_M^1),\\
 P_B&=\ker\bigl(F^3H^4_{\mathrm{dR}}(B)
                         \xrightarrow{\kappa_*}F^5H^8_{\mathrm{dR}}(X)\bigr).
 \end{split}
\tag{A31n.1}
\]
The degrees of $\mathcal J_M$ are $3,4$ and those of $C_M$ are $0,1$.
Under the finite-jet Serre/residue pairing
\[
             \mathbb H^4(\mathcal J_M)^*
                          \simeq\mathbb H^2(C_M),
\tag{A31n.2}
\]
the annihilator of the restriction of $P_B$ is contained in
\[
       \operatorname{im}\bigl(H^2(Z_M)\longrightarrow\mathbb H^2(C_M)\bigr).
\tag{A31n.3}
\]
In particular, if $\gamma\in\mathbb H^2(C_M)$ has nonzero image under the
edge map $\mathbb H^2(C_M)\to H^1(Q_M)$, then some primitive $F^3$ class
has nonzero period against $\gamma$.

More precisely, write $s=M-3$ and $T=\lfloor M/p\rfloor$.  If $T<4$ the
annihilator is zero.  If $T\geq4$, put $q=T-3$.  Its elements are obtained
by the following composite:
\[
 H^0(M_{q,X^{(1)}}^0)\xrightarrow{\rho_q}
 H^2(M_{q+2,B^{(1)}}^0)\xrightarrow{F_B}
 H^2(Z_M)\longrightarrow\mathbb H^2(C_M).
\tag{A31n.4}
\]
Here $M_{a,X}^b=\mathcal Ext_X^4(\mathcal O_X/J^a,\Omega_X^b)$,
$\rho_q$ is the double connecting map of the dual ideal-power Koszul
sequence on the Frobenius twist, and $F_B$ means the relative Frobenius
map on local-cohomology fractions.  Frobenius pushforward makes all
maps linear on the twist; (A31n.4) is understood in that convention.
\end{proposition}

\begin{proof}
\textit{1. The exact ambient defect for arbitrary $M$.}
Use the complexes of A31h,
\[
 K_M=[I^M\Omega_B^3\to I^{M-1}\Omega_B^4],\quad
 A_s=[J^{s+1}\Omega_X^5\to J^s\Omega_X^6],\quad
 P_s=\Omega_X^{\geq5}/A_s.
\tag{A31n.5}
\]
The weighted Koszul/Gysin proof of A31h.3--A31h.10 does not use
$M<4p$.  For any fixed $M$, its uniform Serre vanishings give
\[
 \mathbb H^4(K_M)\twoheadrightarrow\mathbb H^8(A_s),\qquad
 \mathbb H^5(K_M)\xrightarrow{\sim}\mathbb H^9(A_s).
\tag{A31n.6}
\]
The ordinary versions give a surjection in degree $4\to8$ and an
isomorphism in degree $5\to9$.  Since $P_s$ is supported on a surface,
$\mathbb H^9(P_s)=0$, without a bound on $M$.  The compatible restriction
triangles therefore give the exact sequence
\[
          P_B\longrightarrow\mathbb H^4(\mathcal J_M)
                    \longrightarrow\mathbb H^8(P_s)\longrightarrow0.
\tag{A31n.7}
\]
Here is the diagram chase, including the primitive adjustment.  Lift
the connecting image of a class of $\mathbb H^8(P_s)$ through the
degree-five isomorphism in (A31n.6).  Its image in ordinary degree-five
cohomology vanishes, so it lifts to a jet class.  The remaining difference
comes from ordinary degree eight on $X$, and the ordinary degree-four
Gysin surjection supplies a correction.  Conversely, a jet class mapping
to zero has zero connecting image by the same isomorphism, and therefore
comes from an ordinary degree-four class on $B$.  Its Gysin comes from
$\mathbb H^8(A_s)$.  Subtract a preimage in $\mathbb H^4(K_M)$ using
(A31n.6).  This changes no jets and makes the class primitive.  \cite[Proposition~15.29]{TomeIIB}
identifies the ordinary truncated groups with the displayed Hodge
filtrations.  This proves (A31n.7).

As in A31h.12--A31h.14, residue integration by parts and Serre duality give
\[
 \mathbb H^8(P_s)^*
   =H^0\ker\bigl(d:M_{s,X}^0\longrightarrow M_{s+1,X}^1\bigr).
\tag{A31n.8}
\]
For $s=0$ this group is zero.  Dualizing (A31n.7), its image in
$\mathbb H^2(C_M)$ is exactly the annihilator in the statement.  The issue
is the actual two-term transpose, not just its function-valued coherent
double boundary.  We now give a bounded complex that computes it.
For $M<4p$, A31h already proves that (A31n.8) is zero.  We may therefore
assume $M\geq4p$ in the remaining construction; in particular $s\geq1$.

\textit{2. The finite Koszul--de Rham model of that transpose.}
Let $E=L^{-1}\oplus L^{-1}$.  Locally trivialize $L$ and write its two
equations as $f_0,f_1$.  They are two of the four regular normal
parameters for $S\subset X$.  For $a\geq1$ set
\[
 \mathcal R_a^{-j}=M_{a+j,X}^0\otimes\Lambda^jE,
                  \qquad 0\leq j\leq2.
\tag{A31n.9}
\]
The Koszul differential is multiplication by $f_0,f_1$.  This is the exact
dual ideal-power Koszul sequence except for its leftmost kernel:
\[
 0\to\kappa_*M_{a+2,B}^0\to M_{a+2,X}^0L^{-2}
   \to(M_{a+1,X}^0L^{-1})^{\oplus2}\to M_{a,X}^0\to0.
\tag{A31n.10}
\]
Thus $\mathcal R_a\simeq\kappa_*M_{a+2,B}^0[2]$.  Exactness can be checked
in four normal coordinates: it is the dual of the truncated Koszul
sequence for the quotients by $J^a,J^{a+1},J^{a+2}$ and by $I^{a+2}$.
Their quotients are Cohen--Macaulay of codimension four, so no other Ext
row intervenes.  With generators $\epsilon_i$ of degree $-1$, write
$\partial\epsilon_i=f_i$.  The kernel inclusion is the usual residue
inclusion
\[
       w\longmapsto \epsilon_0\epsilon_1\frac{w}{f_0f_1}.
\tag{A31n.11}
\]

To include one-forms, retain the formal generators $d\epsilon_i$ and set
$\partial(d\epsilon_i)=-df_i$.  Their Koszul degree is $-1$ and their
form degree is $1$.  Ordinary $\Omega_X^1$ terms in Koszul degree $-j$
have coefficient module $M_{s+1+j,X}^1$.  A term with one $d\epsilon_i$
and $j$ ordinary $\epsilon$'s has coefficient module
$M_{s+1+j,X}^0$ and Koszul degree $-j-1$; it has the indicated $L^{-1}$
twists for all its generators.  Call this one-form resolution
$\mathcal T_s$.  Locally it is the cone of the conormal map from the
Koszul resolution with coefficients $E$ to the resolution with
coefficients $\Omega_X^1$, both with index $s+1$.

The only cohomology of $\mathcal T_s$ is in Koszul degree $-2$ and equals
$\kappa_*M_{s+3,B}^1$.  Indeed its two possible cohomology groups are the
kernel and cokernel of
\[
 M_{s+3,B}^0\otimes E|B\xrightarrow{df_0,df_1}
             M_{s+3,B}^0\otimes\Omega_X^1|B.
\tag{A31n.12}
\]
The conormal sequence of the smooth embedding is locally split and has
cokernel $\Omega_B^1$; hence this map is injective and has the asserted
cokernel.  Exterior differentiation, including differentiation of the
$\epsilon_i$, defines a map $\mathcal R_s\to\mathcal T_s$ which
anticommutes with $\partial$.  It respects the displayed bounds: an
ordinary derivative increases the permitted denominator order by one;
replacing an $\epsilon_i$ by $d\epsilon_i$ uses exactly the same
coefficient module in the conormal part.  Its map on the degree-$-2$
cohomology is ordinary $d$ on $B$.  Explicitly, in the supported fraction
module, where a cancelled $f_i$ denominator is zero, one has
\[
\begin{split}
 d\left(\epsilon_0\epsilon_1\frac{w}{f_0f_1}\right)
       -\epsilon_0\epsilon_1\frac{dw}{f_0f_1}
   =\partial\left(
       \epsilon_0\epsilon_1d\epsilon_0\frac{w}{f_0^2f_1}
       +\epsilon_0\epsilon_1d\epsilon_1\frac{w}{f_0f_1^2}\right).
\end{split}
\tag{A31n.12a}
\]
Both terms on the right have precisely the allowed extra one-form pole.
The residue of $dw$ is its restriction to $\Omega_B^1$.
Consequently the total complex
\[
       \mathcal E_s=\operatorname{Tot}
                [\mathcal R_s\xrightarrow{d}\mathcal T_s]
                      \simeq\kappa_*C_M[2]
\tag{A31n.13}
\]
is a finite model; form degrees are $0,1$, and total differential is
$D=\partial+d$ with the indicated signs.

This construction chooses no connection on $L$.  Under a local frame
change the equations and generators both transform by a unit $u$;
the rule $d(u\epsilon)=du\,\epsilon+u\,d\epsilon$ is part of the
one-form resolution.  Its extra term respects the same bound.  Thus
the local resolutions and their differentials glue.  Equivalently,
they are the form-degree-at-most-one part of the Koszul differential
resolution, with the explicit ideal-power bounds above.

There is a strict inclusion of complexes
\[
 [M_{s,X}^0\to M_{s+1,X}^1]\longrightarrow\mathcal E_s
\tag{A31n.14}
\]
into Koszul degree zero.  It is the transpose used in (A31n.8).
For completeness this identifies the actual differential as well as
the two coherent boundary maps.  Dualizing the two ideal-power
Koszul sequences gives (A31n.10).  Dualizing the adjunction sequence
$0\to\Omega_B^3\to\Omega_X^5L^2|B\to(L^3|B)^2\to0$
gives the conormal sequence (A31n.12), including its normal relations
$df_i$.  The transpose of exterior differentiation is $d$, by the
residue integration-by-parts identity.  On the Koszul relations its
Leibniz rule is exactly $\partial(d\epsilon_i)=-df_i$.
These are all terms in (A31n.13).  In a local supported Cech resolution
the primal map is the actual fraction
$df_0\wedge df_1\wedge\widetilde\eta/(f_0f_1)$; its derivative is
$df_0\wedge df_1\wedge d\widetilde\eta/(f_0f_1)$.
Pairing with these fractions gives (A31n.14) and the same signs.
Under frame change the $du$ terms are the displayed formal-generator
terms, or, on the primal side, the cancelled-denominator boundaries.
Thus (A31n.14) computes the full finite derived transpose of (A31n.7),
including its frame homotopies.  It is not an arbitrarily chosen lift
of its function-only double boundary.

\textit{3. A bounded inverse-Cartier map through the entire resolution.}
Every closed section in (A31n.8) is uniquely the Frobenius of a section
$\psi$ of local cohomology on $X^{(1)}$.  This is degree-zero Cartier
with support.  One can check it directly in etale tangent and normal
coordinates: a closed fraction has normal exponents divisible by $p$
and coefficients in the Frobenius image.  The assertion is intrinsic
because ordinary Cartier commutes with localization.  More formally,
the supported Cech complex for the four-generator regular ideal has
local cohomology only in degree four, both on the locally free form
sheaves and on their Cartier cohomology sheaves.  The two spectral
sequences therefore give this degree-zero supported Cartier identity.
The same coordinate check shows its bound: a function in $M_{s,X}^0$
has total normal pole at most $s+3=M$, so its Frobenius root has total
pole at most $T=\lfloor M/p\rfloor$.  If $T<4$ it is zero.  Otherwise
$\psi\in H^0(M_{q,X^{(1)}}^0)$, $q=T-3$.

It remains essential to extend Frobenius through the \emph{whole}
finite resolution.  Mapping only its function terms does not suffice,
since the factors $f_i^{p-1}$ have nonzero derivatives.  In the formal
Koszul--de Rham algebra acting on the coefficient modules of
$\mathcal E_s$, modulo form degree two, put
\[
       t_i=f_i^{p-1}\epsilon_i
                         -f_i^{p-2}\epsilon_i\,d\epsilon_i.
\tag{A31n.15}
\]
The total degree of each summand is $-1$.  Direct calculation gives
\[
 \begin{split}
 D(f_i^{p-1}\epsilon_i)
   &=f_i^p+f_i^{p-1}d\epsilon_i
                         -f_i^{p-2}df_i\,\epsilon_i,\\
 D(f_i^{p-2}\epsilon_i d\epsilon_i)
   &=f_i^{p-1}d\epsilon_i
                         -f_i^{p-2}df_i\,\epsilon_i
                                      \pmod{\text{form degree }2}.
 \end{split}
\tag{A31n.16}
\]
Hence $Dt_i=f_i^p$.  The odd elements $t_0,t_1$ anticommute and have
square zero.  Sending coefficients to their $p$th powers and
$\epsilon_i^{(1)}$ to $t_i$ consequently defines a chain map from
the \emph{function-only} Koszul resolution on the twist:
\[
                  \widetilde F:\mathcal R_q^{(1)}
                                  \longrightarrow F_*\mathcal E_s.
\tag{A31n.17}
\]
This is a map of additive complexes linear on the Frobenius twist;
no differentiation is imposed on its source coefficients.

We verify every bound in (A31n.17).  A coefficient of Koszul degree
$-j$ in the source has total pole at most $T+j$.  Its function-valued
image multiplies its $p$th power by $j$ factors $f_i^{p-1}$ and thus
has total pole at most
\[
                   p(T+j)-j(p-1)=pT+j\leq M+j.
\tag{A31n.18}
\]
This is the target module $M_{s+j,X}^0$.  A one-form term uses exactly
one correction in (A31n.15), replacing one exponent $p-1$ by $p-2$.
Its pole bound is $pT+j+1\leq M+j+1$.  It has $j$ ordinary $\epsilon$'s
and one $d\epsilon$, so its target coefficient module is precisely
$M_{s+1+j,X}^0$.  There are no other terms in form degrees at most one.
All multiplications use regular coefficients; there is no division by
$f_i$ on a local-cohomology module in this argument.

The map also glues exactly in line-bundle frames.  If
$(f_i,\epsilon_i)$ is replaced by $(u f_i,u\epsilon_i)$, substitute
$d(u\epsilon_i)=du\,\epsilon_i+u\,d\epsilon_i$ in (A31n.15).
The additional term contains $\epsilon_i\,du\,\epsilon_i=0$, leaving
exactly $u^p t_i$.  This is the transition on the Frobenius-twisted
source.  Coordinate changes for the other normal parameters are
already respected by Frobenius on local cohomology.  The construction
therefore provides a global bounded chain map, including the normal
correction missing from the function-only computation.

On Koszul degree zero it sends $\psi$ to $\psi^p$ with no one-form
term.  It thus factors the actual map (A31n.14) on every closed
ambient input through $\mathcal R_q^{(1)}$.  After the quasi-isomorphisms
(A31n.10) and (A31n.13), this is a derived map
\[
          M_{q+2,B^{(1)}}^0[2]\longrightarrow F_*C_M[2].
\tag{A31n.19}
\]
After cancelling the shifts, the source is a sheaf in degree zero
and the target is a complex in degrees zero and one.  The standard
truncation triangle shows that every such morphism factors uniquely
through $H^0(F_*C_M)=F_*Z_M$: the other cohomology sheaf is in degree
one, and the required negative Ext groups vanish.  Its map to $Z_M$
is ordinary Frobenius.  Indeed the function component of the residue
kernel (A31n.11) maps to
\[
 \epsilon_0\epsilon_1(f_0f_1)^{p-1}
                 \left(\frac{w}{f_0f_1}\right)^p
            =\epsilon_0\epsilon_1\frac{w^p}{f_0f_1}.
\tag{A31n.20}
\]
The one-form corrections in (A31n.15) make this a chain map and cannot
add a separate derived one-form component to (A31n.19), by the same
truncation argument.  This is the point that a coherent double-boundary
calculation alone would not establish.

Taking global hypercohomology in degree zero now proves exactly the
factorization (A31n.4): the inclusion of the degree-zero source term
into $\mathcal R_q^{(1)}$ induces $\rho_q$, and (A31n.19) induces
Frobenius into $H^2(Z_M)$.  By (A31n.8) every element of the annihilator
is obtained this way.  This proves (A31n.3).

Finally the truncation triangle
$Z_M\to C_M\to Q_M[-1]$ identifies the kernel of the edge map to
$H^1(Q_M)$ with the image of $H^2(Z_M)$.  Its next term is $H^3(Z_M)=0$
because the support has dimension two.  In particular a class with
nonzero edge cannot belong to the annihilator, proving the assertion
about primitive periods.
\end{proof}

\begin{corollary}[Finite-pole Cartier detection]
Fix $M\geq p$.  On the sufficiently general high-degree axes of the
finite-pole enlargement lemma in A31i, any class
$\gamma\in\mathbb H^2(C_M)$ whose edge is a nonzero image of
$c(o^{(1)})\in H^1(Q_p)$ has a nonzero primitive $F^3$ period.
The same conclusion holds for any nonzero ordinary-plus-Cartier edge
covered by that lemma.  Thus an actual integral canonical comparison
with such an edge cannot vanish against all primitive periods,
whatever its proved finite pole bound $M$.
\end{corollary}

\begin{proof}
For fixed $M$, take the intersection of the sufficiently high-degree
open conditions used here and in the enlargement lemma.  That lemma
injects the specified $H^1(Q_p)$ summand into $H^1(Q_M)$.
Proposition A31n detects the resulting nonzero edge.  No inference is
made about a canonical comparison whose finite bound, integrality,
or specified edge has not been established.
\end{proof}

\paragraph{Sources.}
The cohomological vanishings and the fraction Gysin map are
(A31h.3)--(A31h.10) and \cite[Proposition~15.29]{TomeIIB}.  The external
Cartier input is \cite[Th\'eor\`eme~1.2]{DeligneIllusie1987}, with the
localization and support passage proved above.  The finite transpose
argument is the explicit Koszul--de Rham construction
(A31n.9)--(A31n.20); no general filtered-transfer or semiregularity
statement is cited.  In particular no implication from an
unbounded supported class to a chosen bounded representative is used.

\section{Frobenius support over a supplied finite-order lifting}\label{sec:b38}
\label{sec:c44-a31o}

\paragraph{Scope.}
This section scales A31m using a given support.
Here the Frobenius twist need not be constant; the given
support supplies its smooth centre.  The conclusion lowers the
required initial order.

\begin{theorem}[A31o: supplied support at order $\lceil e/(2p-1)\rceil$]\label{res:A31o}
Let $p\geq5$, let $S$ be a fixed smooth surface in an abelian sixfold
$X$ over $k=\overline{\mathbf F}_p$, and fix an ample bundle $H$.
For all sufficiently large $t$, there is a nonempty open of smooth
genuine axes $B\subset X$ containing $S$ and cut out by two members
of $|H^t|$ with the following property.

Let $\mathcal B/R$ be an abstract smooth projective lift of $B$,
where $R$ is a complete mixed-characteristic DVR with residue field
$k$, uniformizer $\pi$, and $e=v_\pi(p)$.
Suppose the fixed primitive class
\[
                      w=[S]_B-\kappa^*(L_h^2)^{-1}[S]_X
                      \qquad(h=c_1(H^t))
\tag{A31o.1}
\]
is filtered.  A supplied smooth embedded lift
$S_m\subset\mathcal B_{R/\pi^m}$ extends to a smooth $S_{m+1}$ if
\[
                              pm<e\leq(2p-1)m.
\tag{A31o.2}
\]
Together with A31l and \cite[Theorem~15.36]{TomeIIB}, this implies that a supplied
$S_{\lceil e/(2p-1)\rceil}$ extends through all orders and algebraizes.

For a geometrically nonliftable $S$, no model can satisfy both
filtration membership and that supplied-support hypothesis.
This applies to the actual A14b centres and their selected axes.
The characteristic-three supplied threshold remains
$\lceil e/3\rceil$ from A31l in this addendum.
No initial support is asserted to exist automatically beyond the
unconditional range in A31m.
\end{theorem}

\begin{proof}
Choose the same fixed open as A31m at $M=2p$, also satisfying A31l.
These geometric conditions do not depend on $m,e$.
The new point is the replacement for the constant closed sheaf
used in A31k.

\paragraph{The actual Frobenius base factorization.}
Let $A_j=R/\pi^j$.  Assume a smooth $S_m$ is supplied, and let
\[
                             1\leq n\leq\min(pm,e).
\tag{A31o.3}
\]
The ring $A_n$ has characteristic $p$.  The $p$th-power map
$R\to A_n$ factors through the ring homomorphism
\[
              \phi_{m,n}:A_m\longrightarrow A_n,\qquad
                              a\bmod\pi^m\longmapsto a^p\bmod\pi^n.
\tag{A31o.4}
\]
It is well-defined because changing a lift by $\pi^m b$ changes
its $p$th power by zero in $A_n$: the cross coefficients are
divisible by $p$, and $\pi^{pm}=0$ in $A_n$.
The characteristic-$p$ binomial formula gives additivity and
multiplicativity.  This formulation does not require a map
$A_n\to A_m$ when $n<m$.

It follows directly from the definition of the relative twist that
\[
       \mathcal B_n^{(1)}
                    =\mathcal B_m\times_{A_m,\phi_{m,n}}A_n.
\tag{A31o.5}
\]
The supplied support therefore gives the actual smooth closed subscheme
\[
             S'_n=S_m\times_{A_m,\phi_{m,n}}A_n
                                     \subset\mathcal B_n^{(1)}.
\tag{A31o.6}
\]
Its special fibre is $S^{(1)}$, and its embedding has codimension two.
Regularity can be checked by the relative normal coordinates:
the equations for $S_m$ extend to relative etale coordinates,
and their base changes do the same.  No flatness of
$\phi_{m,n}$ is required for this smooth pair base change.

\paragraph{The finite-pole closed module and cochain lifting.}
Degree-zero Cartier and the two supported spectral sequences of
A31k identify the local support functions on the twist with the
closed relative support functions on $\mathcal B_n$.
Inside them use the source simple-pole module
\[
       \mathcal P_n=
       \mathcal Ext^2_{\mathcal B_n^{(1)}}
              (\mathcal O_{S'_n},\mathcal O_{\mathcal B_n^{(1)}}).
\tag{A31o.7}
\]
Its relative Frobenius image is a closed module
$\mathcal Z_{2p,n}$ whose special fibre is exactly
$\mathcal Z_{2p}=\ker(d:M_{2p-1}^0\to M_{2p}^1)$.
In local normal coordinates it consists of the relative Frobenius
images of $a/(x'y')$, with function pole $2p$.
The source module is an invertible sheaf on the smooth $S'_n$,
so it is flat over $A_n$.  Its image is isomorphic to it as a
sheaf on the twist.

Take an affine adapted Cech cover and its affine intersections.
The coherent module $\mathcal P_n$ surjects to its special fibre
on sections there: its kernel is coherent, so the obstruction
would lie in a vanishing affine $H^1$.
Thus every special Cech one-cochain in $\mathcal Z_{2p}$ lifts
to a cochain in the actual closed module $\mathcal Z_{2p,n}$.
There is no assertion of a canonical section or of flat
hypercohomology.  What is needed and supplied is a globally
defined sheaf in which these Cech cochains and their coboundaries
can be formed.

The local formal extensions of the specified $S_m$ have generators
congruent modulo $\pi^m$ on common graph charts.  Their $p$th
powers agree modulo $\pi^{pm}$, hence modulo $\pi^n$.
Consequently $\mathcal Z_{2p,n}$ has the same pole bound in
every one of these charts.  Changes of generators for the
same smooth support are handled by the natural Ext description
(A31o.7); no frame or formal-neighbourhood splitting is selected.

Lift any chosen cochain to an actual convergent characteristic-zero
cochain by finite sums of $R$-scalar multiples of $p$th powers
of fractions.  This is possible from the defining tensor
description of relative Frobenius; the source equations map
to the $p$th powers of equations of $S_m$.
Its relative differential is divisible by $p$, and hence by
$\pi^n$.  Its restrictions and Cech coboundary reduce to the
ones in the single global sheaf $\mathcal Z_{2p,n}$.
The normal negative-monomial description and flat pole quotients
of A31k prove the same local saturation after division by $\pi$.
Thus the complete actual closed-layer operation of A31k works
at every precision (A31o.3), with this possibly nonconstant
Frobenius support.  Higher errors vanish at the current precision
and remain outside the next precision after division.

\paragraph{All-weight estimates for the scaled displacements.}
Write
\[
                 e=pm+r,\qquad 1\leq r\leq(p-1)m,
                 \qquad p=u\pi^e.
\tag{A31o.8}
\]
Extend the actual $S_m$ locally to smooth formal supports.
By the source-unit argument of A31l, the comparison is
the fixed reduced cycle $[S]$, with no factor $m$.
Its displacements are $\pi^m(a,b)$, and their first coefficients
represent the obstruction $o_m$ to extending this particular $S_m$.
Set $A(n)=v_p(n)+\lfloor\log_p(n-1)\rfloor$ for $n\geq2$.
The one- and two-contraction bounds are
\[
             mn-e v_p(n),\qquad mn-eA(n).
\tag{A31o.9}
\]
The full proof of the inequalities in A31m applies with the real
parameter $\rho=r/m\in(0,p-1]$ in place of its integer parameter.
For clarity, the resulting statements are
\[
 \begin{split}
 &mp-e=-r,\qquad mn-e v_p(n)>-r\quad(n\ne p),\\
 &mp-e=-r,\qquad 2mp-2e=-2r,\qquad
                        mn-eA(n)>-r\quad(n\ne p,2p).
 \end{split}
\tag{A31o.10}
\]
Here are the relevant all-weight bounds explicitly.
Between $p$ and $p^2$, a nonmultiple of $p$ has the second
quantity plus $r$ equal to $m(n-p)\geq m$.
For $n=ap$, $a\geq3$, it is at least $mp-r\geq m$.
Below $p$ it is positive, and $p,2p$ give the displayed equalities.
For $n=p^a$, $a\geq2$, the quantity plus $r$ is at least
\[
                     m F_a(p),\qquad
                     F_a(p)=p^a-(4a-3)p+2a-2>0.
\tag{A31o.11}
\]
For $p^a<n<p^{a+1}$, if $v_p(n)\leq a-1$, its bound is
$m(F_a(p)+1)$; if $v_p(n)=a$, its bound is
$m(F_a(p)+p^a-2p+1)$.
The proof $F_2(p)\geq2$ and
$F_{a+1}-F_a=(p-1)p^a-4p+2>0$ covers every $a$.
For the first quantity in (A31o.9), the cases $v_p(n)=0,1$
are immediate and $v_p(n)=a\geq2$ gives the positive lower
bound $m[p^a-a(2p-1)]$.
This verifies (A31o.10) for all weights and proves convergence.

Scale the actual lower descent by $\pi^{2r}$.
It is integral, and through order $r$ its function terms have
weights only $p,2p$.  Its one-form term starts at order $r$,
with coefficient $\bar u^{-1}A_p(a,b)$.
Use precision $r+1$, for which
\[
                       r+1\leq(p-1)m+1\leq pm<e.
\tag{A31o.12}
\]
Perform exactly $r$ closed-layer removals as in A31m.
At each current precision $n=r+1-j$, the actual module
$\mathcal Z_{2p,n}$ just constructed supplies the necessary
closed Cech lift.  The primitive jet theorem and the injection
$H^2(\mathcal Z_{2p})\to\mathbb H^2(C_{2p})$ make each
special closed layer a Cech coboundary.
Subtracting its actual total boundary and dividing preserves
the pole bound and all zero rational primitive periods.

The final special total class has edge
$\bar u^{-1}c(o_m^{(1)})\in H^1(Q_{2p})$.
Primitive testing at $2p<4p$ and the Cartier injection force
$o_m=0$.  This proves the one-step assertion.

\paragraph{The initial order for iteration.}
Put
\[
          m_0=\left\lceil\frac e{2p-1}\right\rceil,\qquad
          n_0=\left\lfloor\frac e{p-1}\right\rfloor+1.
\tag{A31o.13}
\]
One has $m_0\leq n_0$.  For $m_0\leq m<n_0$,
$(p-1)m\leq e\leq(2p-1)m$.
If $e\leq pm$, use A31l; if $e>pm$, use the just proved
one-step result.  Each extends the specified support by one
order.  At $n_0$, \cite[Theorem~15.36]{TomeIIB} supplies all further extensions and
algebraization.  The class-level consequence for the A14b examples follows by the common realization-kernel and generic
primitive-projector argument, as in A31k.
The contradiction for geometrically nonliftable $S$ requires
the supplied $S_{m_0}$ and does not manufacture it on an
arbitrary model.
\end{proof}

\paragraph{Sources.}
The Cartier and relative Frobenius inputs over a general base are
those cited and proved locally in A31k.
The factorization (A31o.4), the nonconstant smooth support
(A31o.6), the lifting of affine coherent cochains and all scaled
inequalities are proved here.  The canonical rational normalization
is that of Section~\ref{sec:rigid-gysin} and A31i, with the source
identity for a given support from A31l.
No further comparison theorem and no flatness of supported
hypercohomology is used.

For approach~(a), this reduces the required initial support
order to $\lceil e/(2p-1)\rceil$ for $p\geq5$.  It is a condition
on lifting, not positivity for all axes or primitive
nonliftability for all ramification.

\section{Ample conormal bundles and one open for every finite pole bound}\label{sec:b39}
\label{sec:c44-a31p}

\paragraph{Scope.}
The finite-pole quotient lemma inside A31i permitted its open set to
depend on the pole bound.  The result below gives one nonempty open
which works for every finite bound.  It concerns the algebraic
supported complexes.  Primitive period detection and the pole bound
of an actual ramified comparison remain separate inputs.

\begin{lemma}[Positive polynomial representations in rank two]
Let $Y$ be an integral projective variety of positive dimension over
an algebraically closed field of characteristic $p>0$, and let $P$ be
an ample vector bundle of rank two.
For every nonzero finite-dimensional homogeneous polynomial
$\operatorname{GL}_2$-representation $R$ of positive degree,
the associated bundle $R(P)$ is ample.
There is no semisimplicity assumption on $R$.
\end{lemma}
\begin{proof}
\leavevmode\par
A simple constituent of a homogeneous polynomial representation of
degree $d$ has highest weight $(a,b)$ with
\[
                  a\geq b\geq0,\qquad a+b=d.
\tag{A31p.1}
\]
Restriction to the diagonal matrix monoid has weights with
nonnegative exponents and total degree $d$; a highest weight is one
of these weights.  Highest-weight classification gives the indicated
simple constituents.  Write
\[
       a-b=\sum_{i\geq0}m_i p^i,\qquad 0\leq m_i<p.
\]
The corresponding simple module is
\[
       (\det)^b\otimes
           \bigotimes_{i\geq0}(\operatorname{Sym}^{m_i} k^2)^{[i]},
\tag{A31p.2}
\]
where $[i]$ means that the matrix entries in the action are raised
to their $p^i$-th powers.

The rank-two formula has a direct proof.
For $m=\sum m_i p^i$, multiplication embeds the tensor product in
(A31p.2), without its determinant factor, into
$\operatorname{Sym}^m k^2$ as the span of
\[
 x^{m-j}y^j,\qquad
       j=\sum j_i p^i,\quad 0\leq j_i\leq m_i.
\tag{A31p.3}
\]
The digit monomials are distinct, so the map is injective.
It is equivariant by the characteristic-$p$ binomial formula.
The only vectors fixed by all substitutions $y\mapsto y+tx$ in
$\operatorname{Sym}^m k^2$ are the multiples of $x^m$:
on $x\ne0$ a fixed vector gives a polynomial in $y/x$ invariant
under every translation, hence a constant.
Every nonzero subrepresentation of (A31p.3) has a nonzero fixed
vector for this unipotent group, and therefore contains $x^m$.
The opposite-unipotent orbit of $x^m$ spans (A31p.3).
Indeed
$(1+T)^m=\prod_i(1+T^{p^i})^{m_i}$ shows that its nonzero
coefficients are exactly the digit monomials in (A31p.3).
Evaluation at sufficiently many distinct $t\in k$ extracts every
coefficient.  Thus (A31p.3) is simple, of highest weight $(m,0)$.
Highest-weight uniqueness proves (A31p.2).

For bundles, the factor with digit $m_i$ is
$\operatorname{Sym}^{m_i}(F_Y^{i*}P)$, with the corresponding
field twists understood.  Finite Frobenius pullback preserves
ampleness.  Positive symmetric powers and the determinant of an
ample bundle are ample: they are quotients of positive tensor
powers, and tensor products of ample bundles on projective
varieties are ample in arbitrary characteristic.
The latter is Barton's published positive-characteristic theorem.
At least one of $b,m_0,m_1,\ldots$ is positive because $d>0$.
Consequently each simple constituent in (A31p.2) gives an ample
bundle.  A composition series of $R$ gives an exact filtration
by these bundles.  Extensions of ample bundles on a projective
variety are ample, so $R(P)$ is ample.

Divided powers will be used only as polynomial representations.
No identification of $\Gamma^dP$ with $\operatorname{Sym}^dP$ is
made, and no claim that every polynomial representation is a
quotient of a tensor power is needed.
\end{proof}

\begin{lemma}[Uniform twisted vanishing]
Fix a very ample line bundle $A$ on a smooth integral projective
variety $Y$ of positive dimension and finitely many vector bundles
$G_1,\ldots,G_v$.
Choose $c\geq1$ so that each $G_j$ embeds in a finite direct sum of
copies of $A^c$.
If $N$ has rank two and
\[
                           N^*\otimes A^{-c}
                      \quad\hbox{is ample},
\tag{A31p.4}
\]
then, simultaneously for every homogeneous polynomial
$\operatorname{GL}_2$-representation $R$ of every degree $d\geq1$,
\[
                       H^0(Y,R(N)\otimes G_j)=0
                         \quad(1\leq j\leq v).
\tag{A31p.5}
\]
\end{lemma}
\begin{proof}
Such a $c$ exists because $G_j^*\otimes A^c$ is globally generated
for large $c$; dualizing its evaluation gives a locally split
injection.
Put $P=N^*\otimes A^{-c}$, so $N=P^*\otimes A^{-c}$.
Homogeneity gives
\[
 R(N)\otimes G_j\hookrightarrow
       \bigl(R(P^*)\otimes A^{-c(d-1)}\bigr)^{\oplus r_j}.
\tag{A31p.6}
\]
The dual of $R(P^*)$ is a positive-degree polynomial construction
on $P$.  If the polynomial action of $R$ is $\rho$, its dual
polynomial action is
\[
                       \rho^\sharp(g)=\rho(g^{\mathsf t})^{\mathsf t}.
\tag{A31p.7}
\]
This is a representation, is polynomial of the same degree, and
on invertible matrices equals $\rho(g^{-\mathsf t})^{-\mathsf t}$.
Thus $R(P^*)^*=R^\sharp(P)$, without asserting that the ordinary
contragredient representation is polynomial.
The preceding lemma makes this dual bundle ample.
The dual of an ample bundle has no global sections on a
positive-dimensional integral projective variety.
To check this, restrict a hypothetical nonzero map from the ample
bundle to $\mathcal O$ to the normalization of a curve on which
it is nonzero; its image is a quotient line bundle of nonpositive
degree, contrary to ampleness.
Multiplication by a nonzero section of $A^{c(d-1)}$ injects
$R(P^*)\otimes A^{-c(d-1)}$ into $R(P^*)$.
Therefore (A31p.6) proves (A31p.5).
The one integer $c$ is independent of both $d$ and $R$.
The conclusion cannot be extended to arbitrary fixed sheaves
supported at finitely many points; all auxiliary sheaves used
below are vector bundles.
\end{proof}

\begin{lemma}[Generic ample cokernels on a surface in characteristic $p$]
Let $Y$ be an integral projective surface over an algebraically
closed field, let $A$ be very ample, and let $F_0$ have rank four.
For all sufficiently large integers $d$, a nonempty open of maps
\[
                         (A^{-d})^{\oplus2}\longrightarrow F_0
\tag{A31p.8}
\]
has a locally free ample cokernel of rank two.
This holds in arbitrary characteristic.
\end{lemma}
\begin{proof}
\leavevmode\par
We give the algebraic proof, including its amplification step.
First consider maps on $\mathbf P^2$ from
$\mathcal O(-d_0)^{\oplus2}$ to $\mathcal O^{\oplus v}$,
where $v\geq6$ and $d_0\geq v$.
A general map has rank two everywhere: matrix rank drop has
codimension $v-1>2$.
For its cokernel $E_0$, the projective bundle $\mathbf P(E_0)$ is
the intersection of two general divisors of bidegree $(d_0,1)$ in
$\mathbf P^2\times\mathbf P^{v-1}$.
Its projection to $\mathbf P^{v-1}$ is finite.
Cut the two-dimensional fibres successively.
For each positive-dimensional fibre component, the condition
that a degree-$d_0$ divisor contain it imposes at least $d_0+1$
independent linear conditions: $d_0+1$ distinct points can be
separated by products of linear forms.
The parameter space of fibres has dimension $v-1$.
At either step the bad incidence therefore has positive
codimension, since $d_0+1>v-1$.
This is the finiteness argument of \cite[Lemma~6.3.43]{LazarsfeldII};
upper semicontinuity makes the good condition open.
It works for nonreduced fibres by using their
positive-dimensional irreducible components.
The tautological line bundle of $\mathbf P(E_0)$ is the pullback
of $\mathcal O_{\mathbf P^{v-1}}(1)$ by the resulting finite map.
Hence $E_0$ is ample.

Let $\nu_k:\mathbf P^2\to\mathbf P^2$ be the finite map defined
by the $k$-th powers of the homogeneous coordinates.
It satisfies $\nu_k^*\mathcal O(1)=\mathcal O(k)$ even when
inseparable.
For $\xi=c_1(\mathcal O_{\mathbf P(E_0)}(1))$ and base hyperplane
class $H$, choose rational $\epsilon>0$ such that
$\xi-\epsilon H$ is ample.
Finite pullback shows that
$\xi_{\nu_k^*E_0}-k\epsilon H$ is ample.
For any fixed integer $m$ and sufficiently large $k$,
\[
        \xi_{\nu_k^*E_0}-mH
       =(\xi_{\nu_k^*E_0}-k\epsilon H)+(k\epsilon-m)H
\tag{A31p.9}
\]
is an ample class plus a nef class, hence is ample.
Thus $\nu_k^*E_0\otimes\mathcal O(-m)$ is ample.
This proves the required amplification using only ample line
bundles and finite pullback.

Choose $m_0$ so that $F_0\otimes A^m$ is globally generated for
every $m\geq m_0$.
Six general sections generate this rank-four bundle:
failure has codimension three, greater than $\dim Y$.
Fix $v=6$ and, for each such $m$, a surjection
\[
                         (A^{-m})^{\oplus v}\twoheadrightarrow F_0.
\tag{A31p.10}
\]
Three general sections of $A$ define a finite surjective
$f:Y\to\mathbf P^2$ with $f^*\mathcal O(1)=A$.
They have no common zero, and no curve can be contracted
because $A$ is ample; properness then gives finiteness.

Write every sufficiently large integer as
\[
                 d=kd_0+m_0+i,\qquad 0\leq i<d_0.
\]
By (A31p.9), simultaneously for these finitely many $i$,
the bundle $\nu_k^*E_0\otimes\mathcal O(-m_0-i)$ is ample
for large $k$, and has presentation
\[
 0\longrightarrow\mathcal O(-d)^{\oplus2}
 \longrightarrow\mathcal O(-m_0-i)^{\oplus v}
 \longrightarrow
      \nu_k^*E_0\otimes\mathcal O(-m_0-i)\longrightarrow0.
\tag{A31p.11}
\]
Pull back to $Y$.  The ample-cokernel condition is a nonempty
open in the space of maps between the two left bundles.
Compose a map in this space with (A31p.10), for $m=m_0+i$.
The composite has rank two everywhere on another nonempty open:
at each point its values range over all $4$-by-$2$ matrices,
whose rank-drop locus has codimension three.
The two opens meet in the irreducible affine parameter space.
The composite cokernel is locally free and is a quotient of
the ample cokernel of the first map, hence is ample.
We have produced one map (A31p.8) with ample locally free cokernel.
Openness of ampleness in proper families proves the assertion
for the full space of maps (A31p.8).
No separability or characteristic-zero tensor decomposition is used.
\end{proof}

\begin{theorem}[A31p: one open for every finite pole bound]\label{res:A31p}
Let $k=\overline{\mathbf F}_p$, $p>2$, let $S$ be a smooth integral
projective surface in an abelian sixfold $X$, and let $H$ be ample
on $X$.  Fix a very ample bundle $A$ on $S$.
For every fixed $c\geq1$ and every sufficiently large $t$, there
is a nonempty open of smooth genuine axes $B\subset X$, containing
$S$ and cut out by two members of $|H^t|$, on which
\[
                         N_{S/B}^*\otimes A^{-c}
                         \quad\hbox{is ample}.
\tag{A31p.12}
\]
After choosing $c$ once depending on $S$ and $p$, there are
$t_0$ and, for each $t\geq t_0$, one nonempty open $\mathcal U_t$
of such axes with the following properties simultaneously for
every finite integer $M\geq p$.

Use the notation of the A31i finite-pole quotient lemma:
\[
 \begin{split}
 I&=I_{S/B},\qquad N=N_{S/B},\\
 M_m^a&=\mathcal Ext_B^2(\mathcal O_B/I^m,\Omega_B^a),\\
 C_m&=[M_{m-1}^0\xrightarrow d M_m^1],\qquad
 Q_m=\operatorname{coker}(d:M_{m-1}^0\to M_m^1).
 \end{split}
\tag{A31p.13}
\]
Then $Q_p\to Q_M$ is injective and
\[
                          H^0(Q_M/Q_p)=0.
\tag{A31p.14}
\]
The canonical ordinary and Cartier maps give an injection
\[
                  H^1(F_{S*}N)\oplus H^1(N^{(1)})
                     \longrightarrow H^1(Q_M).
\tag{A31p.15}
\]
Put
\[
 \begin{split}
 Z_M&=\ker(d:M_{M-1}^0\to M_M^1),\\
 D_M&=\{\theta\in M_{M-1}^0:d\theta\in M_p^1\},\\
 C'_M&=[D_M\xrightarrow d M_p^1].
 \end{split}
\]
There is a canonical decomposition and injection
\[
       C'_M=C_p\oplus Z_M[0],\qquad
       \mathbb H^2(C'_M)\hookrightarrow\mathbb H^2(C_M).
\tag{A31p.16}
\]
All maps involving $d$ are maps of additive sheaves, or of coherent
sheaves after relative Frobenius pushforward.
The latter can live on a finite thickening of $S^{(1)}$; they
are not asserted to be bundles on the reduced surface.
The open $\mathcal U_t$ may be intersected with any previously
specified nonempty open in the same axis parameter space.
No intersection of infinitely many open sets is used.
\end{theorem}
\begin{proof}
\leavevmode\par
\paragraph{Realizing the ample cokernel as an axis conormal.}
Write $E=N_{S/X}$ and $L=H^t$.
The normal matrix of the two defining sections gives
\[
        0\longrightarrow (L^{-1}|S)^{\oplus2}
          \longrightarrow E^*
          \longrightarrow N_{S/B}^*\longrightarrow0.
\tag{A31p.17}
\]
Every map on the left occurs as a normal matrix for large $t$:
\[
 H^0(X,I_{S/X}L)\longrightarrow H^0(S,E^*\otimes L|S)
\tag{A31p.18}
\]
is surjective by $H^1(X,I_{S/X}^2L)=0$.
Hence the axis parameter space surjects onto the affine space
of normal matrices.

There is no divisibility restriction on $t$.
Choose $a>0$ with $T=H^a|S$ very ample.
For each residue class of $t$ modulo $a$, choose
$0\leq s<a$ with $t+s$ divisible by $a$.
Choose $b$ once so that
\[
                      H^s|S\otimes T^b\otimes A^{-c}
\]
is globally generated for every one of these finitely many $s$.
Apply the preceding lemma to
\[
 (T^{-(t+s)/a-b})^{\oplus2}
        \longrightarrow E^*\otimes H^{-s}|S\otimes T^{-b}.
\tag{A31p.19}
\]
This is (A31p.17) tensored with the fixed bundle
$H^{-s}|S\otimes T^{-b}$, so its map parameter space is unchanged.
It gives an ample cokernel
$N_{S/B}^*\otimes H^{-s}|S\otimes T^{-b}$.
Tensoring with the displayed globally generated line bundle gives
(A31p.12).  This tensor product is ample because it is a quotient
of a finite direct sum of copies of the original ample bundle.
There are only finitely many $s$, so one threshold works for all
sufficiently large $t$.

Pull back the nonempty open of normal matrices through
(A31p.18) and intersect it with the smoothness and genuine-pencil
open of \cite[Proposition~15.14]{TomeIIB}.  Both are nonempty opens in the same irreducible
parameter space.
Rank drop along $S$ has codimension three; off $S$ the already
established axis jet conditions apply.
This proves the geometric assertion and the claimed compatibility
with other nonempty open conditions.

\paragraph{The fixed auxiliary bundles.}
On $S$ take the finite collection
\[
                              \mathcal O_S,\quad\Omega_S^1.
\]
On $S^{(1)}$ take
\[
          \mathcal O_{S^{(1)}},\quad B_S^1,\quad
               F_{S*}\Omega_S^1/B_S^1,
\tag{A31p.20}
\]
where $B_S^1=\operatorname{im}(d:F_{S*}\mathcal O_S\to
F_{S*}\Omega_S^1)$.
These are vector bundles: in etale coordinates the Cartier
complex is a tensor product of the one-variable complexes with
basis $1,z,\ldots,z^{p-1}$, whose kernels, images and cokernels
split over the Frobenius-twisted coordinate ring.
Choose $c$ so that these bundles embed in sums of $A^c$,
respectively $(A^{(1)})^c$.
The uniform twisted-vanishing lemma and its field-twisted version
then apply on the single open (A31p.12).
They kill every positive homogeneous polynomial bundle in $N$,
or in $N^{(1)}$, tensored with the indicated fixed bundle.
The integer $c$ is independent of a representation or pole bound.

\paragraph{Every finite-pole quotient on this one open.}
The intrinsic filtration and strictness (FP.7)--(FP.17) of A31i
are sheaf calculations valid for every fixed finite $M$;
they do not use genericity.
Recall
\[
 \begin{split}
 D_n&=\det N\otimes\Gamma^{n-2}N,\\
 G_n&=\operatorname{coker}\bigl(D_n\to N\otimes\Gamma^{n-1}N\bigr),\\
 K_n&=\ker\bigl(D_n\to N\otimes\Gamma^{n-1}N\bigr).
 \end{split}
\tag{A31p.21}
\]
The bundles $G_n$ and $D_n/K_n$ are homogeneous polynomial
constructions in $N$ of degree $n$.
For the exceptional kernels, if $n=pr$ with $r\geq2$, then
\[
       K_n=F_S^*K_n',\qquad
       K_n'=\det N^{(1)}\otimes\Gamma^{r-2}N^{(1)},
\tag{A31p.22}
\]
and (FP.14) proves that the quotient remains polynomial.
Otherwise $K_n=0$.
The bundle $K_n'$ is polynomial of positive degree $r$ on
$S^{(1)}$.

After Frobenius pushforward the finite filtration of $Q_M/Q_p$
has only the following types of factors:
\[
 \begin{gathered}
 F_{S*}G_n,\qquad
 F_{S*}\bigl((D_n/K_n)\otimes\Omega_S^1\bigr),\\
 K_n'\otimes(F_{S*}\Omega_S^1/B_S^1),\qquad
 F_{S*}(D_{M+1}\otimes\Omega_S^1).
 \end{gathered}
\tag{A31p.23}
\]
Every one has zero $H^0$ by (A31p.20).
This holds for every relevant $n$, however large.
Therefore (A31p.14) follows for every finite $M$ on the same open.
The sheaf injection $Q_p\to Q_M$ is the already proved bounded
strictness statement, independent of these section vanishings.

All factors in (A31h.21), the quotient of $Q_p$ by its disjoint
ordinary and Cartier subbundles, are also positive polynomial
bundles tensored with members of the same finite collection.
Its $H^0$ is zero.
This proves (A31p.15) for $M=p$ and then for every $M$
by (A31p.14).

The same strictness calculation gives the decomposition in
(A31p.16).  The quotient complex $C_M/C'_M$ is quasi-isomorphic
to $(Q_M/Q_p)[-1]$; its degree-one hypercohomology is zero.
The long exact sequence gives the degree-two injection.
Thus the closed function summands are retained in full.
The one ample-cokernel open implies all the vanishings; no
infinite intersection of generic conditions is being taken.
\end{proof}

\paragraph{Sources.}
The generic-cokernel argument is \cite[Theorem~6.3.65]{LazarsfeldII},
with \cite[Proposition~6.3.64 and Lemma~6.3.43]{LazarsfeldII} and the
line-twist case of \cite[Proposition~6.3.62]{LazarsfeldII}.
The amplification step is also proved directly in (A31p.9).
By \cite[Remarks~6.1.17 and~6.2.16]{LazarsfeldII}, the formal facts on
ample and nef bundles used here hold in positive characteristic; the
tensor-product input there is \cite{Barton1971}.

The representation input is the classification by highest weights
and the rank-two case of Steinberg's tensor-product theorem; see
\cite[Theorems~1.16 and~2.12, Example~2.13]{RicheNotes} and
\cite[II.3.16]{Jantzen2003}.  The digit formula, including its
irreducibility argument, is proved above.

\paragraph{Scope.}
A31p removes the dependence of the algebraic noncancellation open
on the finite pole bound.
It does not prove primitive period detection for every larger
complex, identify an arbitrary ramified canonical descent with a
bounded complex, or construct a smooth initial support.

\section{One controlled change of pole order in the Frobenius argument}\label{sec:b40}
\label{sec:c44-a31q}

\paragraph{Scope.}
This continues A31k--A31o.  Above the constant-twist precision,
we use local cochains with a bounded extra pole term.
We do not posit a globally flat closed sheaf there.

\begin{theorem}[A31q: the range $e\leq3p-1$ and its supplied-support form]\label{res:A31q}
Let $p\geq7$, let $S$ be a fixed smooth surface in an abelian sixfold
$X$ over $k=\overline{\mathbf F}_p$, and fix an ample bundle $H$.
For all sufficiently large $t$, there is a nonempty open of smooth
genuine axes $B\subset X$, containing $S$ and cut out by two
members of $|H^t|$, with the following property.
On any abstract smooth projective lift $\mathcal B/R$ of $B$,
where $R$ is a complete mixed-characteristic DVR with residue
field $k$ and uniformizer $\pi$, write $e=v_\pi(p)$ and
\[
                     w=[S]_B-\kappa^*(L_h^2)^{-1}[S]_X
                     \qquad(h=c_1(H^t)).
\tag{A31q.1}
\]
If $w$ is filtered, a supplied smooth embedded $S_m$ extends
to a smooth $S_{m+1}$ whenever
\[
                            pm<e\leq(3p-1)m.
\tag{A31q.2}
\]
Consequently a supplied $S_{\lceil e/(3p-1)\rceil}$ extends through
all orders and algebraizes.

If $S$ is geometrically nonliftable, $w$ is therefore not filtered
on any such model with $e\leq3p-1$, since the required initial
support is then just $S_1=S$.
The A14b centres and the selected axes with $A_B=\mathbf Qw$ give
actual nonliftable primitive etale classes throughout this range for
$p\equiv3\pmod4$.
For example the excluded indices are $e\leq20$ at $p=7$
and $e\leq32$ at $p=11$.
At arbitrary $e$ the asserted condition is the supplied
$S_{\lceil e/(3p-1)\rceil}$; it is not asserted to exist.
\end{theorem}

\subsection{A local lift with one explicitly bounded new pole term}

Write
\[
 M_a^b=\mathcal Ext_B^2(\mathcal O_B/I_{S/B}^a,\Omega_B^b),
 \qquad C_M=[M_{M-1}^0\xrightarrow d M_M^1],
 \qquad \mathcal Z_M=\ker(d|M_{M-1}^0).
\tag{A31q.3}
\]
The following cochain statement replaces a constant closed sheaf
at precisions greater than $pm$.

\begin{lemma}[One change of normal pole order]
Suppose a smooth $S_m\subset\mathcal B_{R/\pi^m}$ is supplied.
Let
\[
                         1\leq n\leq\min(2pm,e).
\tag{A31q.4}
\]
Every special Cech one-cochain $b$ in $\mathcal Z_{2p}$
has an actual convergent characteristic-zero cochain lift
$\widehat b$ with differential divisible by $p$.
In every common smooth graph chart for local extensions of $S_m$,
its reduction modulo $\pi^n$ has the bound
\[
        \widehat b\in
             M_{2p-1}^0+\pi^{pm}M_{3p-1}^0
                                              \pmod{\pi^n}.
\tag{A31q.5}
\]
Here the modules on the right are the local relative pole modules
in that chart.  The same bound holds for its restrictions and
Cech coboundary.  No global smooth $S_{m+1}$ or global flat closed
module at this precision is assumed.
\end{lemma}

\begin{proof}
Over the perfect field $k$, absolute Frobenius gives an additive
isomorphism from the simple supported function module $M_1^0$
onto $\mathcal Z_{2p}$, with its Frobenius scalar convention.
Indeed the degree-zero Cartier description says that a closed
fraction of total normal pole at most $2p$ has the form
$a^p/(x^py^p)$; its unique root in the simple module is
$a/(xy)$.  Equivalently one can use relative Cartier and the
isomorphism on coefficients induced by the automorphism $F_k$.
Take the corresponding root Cech cochain $\rho$ of $b$.

The actual given support supplies the coherent invertible module
\[
       \mathcal E_m=
       \mathcal Ext^2_{\mathcal B_m}
                    (\mathcal O_{S_m},\mathcal O_{\mathcal B_m})
\tag{A31q.6}
\]
on $S_m$.  On each affine adapted Cech intersection,
sections of $\mathcal E_m$ surject onto its special fibre
$M_1^0$: the coherent kernel has no affine $H^1$.
Lift $\rho$ as a Cech cochain in this single sheaf.
This choice need not be a cocycle.
On local formal extensions of $S_m$, choose actual meromorphic
representatives $\widehat\rho$ of its fractions, with one
normal denominator in each direction, and set
$\widehat b=\widehat\rho^{\,p}$ locally.
Finite sums can be treated term by term.
They are actual cochains on a common tubular Cech refinement,
and $d\widehat b=p\widehat\rho^{p-1}d\widehat\rho$.
The elementary binomial expansion converges on the strict
neighbourhoods used in A31i.

We verify (A31q.5), including changes of graphs and frames.
In a common tangent chart, the normal graph generators for two
extensions of $S_m$ differ by $\pi^m(a,b)$.
To first order in this displacement,
\[
 \frac1{(x+\pi^m a)(y+\pi^m b)}
   =\frac1{xy}
     -\pi^m\!\left(\frac a{x^2y}+\frac b{xy^2}\right)
     +O(\pi^{2m}).
\tag{A31q.7}
\]
Changes in the coefficient or tangent chart add a first-order
term of pole at most three as well.
The lifted root cochains are sections of the same $\mathcal E_m$,
so their discrepancy, after these graph changes, is zero modulo
$\pi^m$ as a local cohomology section.
Consequently the full first discrepancy is $\pi^m$ times a
fraction of total pole at most three.
Changes of generators preserving a local smooth pair preserve
its simple Ext module exactly.  Thus they do not add a new pole
term; changing their lifts only contributes to the just described
$\pi^m$ discrepancy.
Terms with only one support denominator are zero as local
cohomology sections, before any contraction is taken.

In $R/\pi^n$ one has $p=0$.  Raising this calculation to the
$p$th power retains only its $p$th powers.
The first discrepancy has factor $\pi^{pm}$ and pole at most
$3p$; every second-order discrepancy has factor
$\pi^{2pm}=0$.  This proves (A31q.5).
In explicit common normal coordinates the only new denominator
terms are
\[
       -\pi^{pm}\left(
                \frac{a^p}{x^{2p}y^p}
                +\frac{b^p}{x^py^{2p}}\right)
\tag{A31q.8}
\]
times the lifted coefficient, together with coefficient terms
of pole $2p$.
Mixed binomial terms are divisible by $p$ and vanish at the
precision (A31q.4).  The same observation shows that changing
representatives by a one-denominator section does not introduce
a mixed supported term at this precision.
Restrictions and Cech coboundaries are formed from the actual
chosen cochains, so the estimate persists under them.
This is a cochain estimate in each common chart, not a claim that
the displayed weighted sum glues as a flat closed sheaf.
\end{proof}

\subsection{The all-weight bounds and the two stages of removal}

\begin{proof}[Proof of the theorem]
Choose the finite generic conditions of A31h and A31i simultaneously
at $M=2p$ and $M=3p$, as well as the conditions in A31l.
Both pole bounds are below $4p$.
These conditions are independent of $m,e$.
Let $S_m$ be supplied and put
\[
            e=pm+r,\qquad 1\leq r\leq(2p-1)m,\qquad p=u\pi^e.
\tag{A31q.9}
\]
The source-unit normalization of A31l gives the canonical
comparison of the fixed reduced $[S]$, with displacements
$\pi^m(a,b)$ and actual first extension obstruction $o_m$.
There is no multiplicity $m$ in the cycle class.

For $A(n)=v_p(n)+\lfloor\log_p(n-1)\rfloor$, the function
valuation bound is $mn-eA(n)$ and the one-form bound is
$mn-e v_p(n)$.
For functions, the only weights whose bound can be at most $-r$
are $p,2p,3p$, with respective bounds
\[
                           -r,\quad -2r,\quad pm-2r.
\tag{A31q.10}
\]
Here is the full check.  Below $p$ the bounds are positive.
Between $p$ and $p^2$, a nonmultiple has bound plus $r$
equal to $m(n-p)>0$; for $n=ap$ with $a\geq4$ it is
$(a-2)pm-r\geq2pm-r\geq m$.
For all remaining weights set
\[
                     G_a(p)=p^a-(6a-5)p+2a-2,\qquad a\geq2.
\tag{A31q.11}
\]
One has $G_2(p)=p^2-7p+2\geq2$ for $p\geq7$ and
$G_{a+1}-G_a=(p-1)p^a-6p+2>0$.
At $n=p^a$, the function bound plus $r$ is at least $mG_a(p)$.
For $p^a<n<p^{a+1}$, it is at least $m(G_a(p)+1)$ if
$v_p(n)\leq a-1$, and at least
$m(G_a(p)+p^a-3p+1)$ if $v_p(n)=a$.
These are all strictly positive.

For one-forms, the unique least bound is $-r$ at weight $p$.
For valuation one, every other weight has bound plus $r$
at least $mp$; for valuation zero it is positive.
For valuation $a\geq2$, the bound plus $r$ is at least
\[
                         m[p^a-(3a-2)p+a-1]>0.
\tag{A31q.12}
\]
At $a=2$ the bracket is $p^2-4p+1>0$ and its successive
difference is $(p-1)p^a-3p+1>0$.
This checks all weights and also gives convergence to
infinite valuation.

Scale the actual lower descent by $\pi^{2r}$ and retain precision
$r+1$.  Its lower cochains are integral.  Through order $r$ its
functions have the weighted pole bound
\[
          \kappa\in M_{2p-1}^0+\pi^{pm}M_{3p-1}^0
                                           \pmod{\pi^{r+1}},
\tag{A31q.13}
\]
and its one-form begins with
$\pi^r\bar u^{-1}A_p(a,b)$.
The weight-$3p$ function term starts at order $pm$, independently
of $r$; all other weights beyond $p,2p,3p$ vanish at the retained
precision.  Notice
\[
                       r+1\leq(2p-1)m+1\leq2pm,
                       \qquad r+1\leq e.
\tag{A31q.14}
\]

\paragraph{First stage: simple closed fractions.}
For $0\leq j<\min(r,pm)$, maintain the following invariant after
$j$ removals:
\[
 \begin{split}
  &\hbox{precision }r+1-j,\qquad
      \eta\hbox{ starts at order }r-j,\\
  &\kappa\in M_{2p-1}^0+
                    \pi^{pm-j}M_{3p-1}^0
                                  \pmod{\pi^{r+1-j}}.
 \end{split}
\tag{A31q.15}
\]
It holds initially by (A31q.13).
Because $j<pm$, the special closed layer has pole at most $2p$.
Primitive testing at $2p$ and the strong finite-pole injection
$H^2(\mathcal Z_{2p})\to\mathbb H^2(C_{2p})$ show it is a
Cech coboundary in $\mathcal Z_{2p}$ itself.
Choose its Cech one-cochain and lift it by the preceding lemma,
using the actual specified $S_m$.
The precision satisfies (A31q.4).
Subtract its genuine total coboundary and divide by $\pi$.
The lemma contributes no pole beyond $3p$, and its new
high-pole part has coefficient $\pi^{pm}$ before division.
Together with the existing $\pi^{pm-j}$ term this gives exactly
the invariant (A31q.15) at $j+1$.
The differential of the correcting cochain is divisible by
$p$, hence zero at the current precision, so the asserted
one-form order is unchanged before division.

All these operations use the actual tubular Cech cochains.
Their boundaries preserve rational primitive periods, and local
flat pole quotients justify each division as in A31k.
The lower cochains remain integral.
Their residue pairings reduce to the finite-pole pairings, while
the degree-two Gysin term pairs to zero against $F^3$.
Thus every reduced primitive period used here is indeed zero
under the filtration hypothesis.

\paragraph{Second stage: the full closed module of pole $3p$.}
If $r\leq pm$, the first stage already reaches the target order.
If $r>pm$, at $j=pm$ the remaining precision is
\[
                         r+1-pm\leq(p-1)m+1\leq pm.
\tag{A31q.16}
\]
The actual Frobenius support $S'_n\subset\mathcal B_n^{(1)}$
of A31o therefore exists at every remaining precision $n$.
Replace its simple source Ext line by
\[
       \mathcal Ext^2_{\mathcal B_n^{(1)}}
           (\mathcal O_{\mathcal B_n^{(1)}}/(I_{S'_n})^2,
                                      \mathcal O_{\mathcal B_n^{(1)}}).
\tag{A31q.17}
\]
This is the module of source function fractions of total pole
at most three.  Its relative Frobenius image is the full
closed module of pole at most $3p$.
Its special fibre is $\mathcal Z_{3p}$.
It is flat over $A_n$, by the negative-monomial basis in a
smooth pair chart, and coherent; on affine intersections its
sections surject onto the special sections.
The proof in A31o thus supplies actual closed Cech lifts,
now for $\mathcal Z_{3p}$.
It asserts neither constancy of this module nor flat
hypercohomology.

Perform the remaining $r-pm$ closed-layer removals using
primitive testing and the strong injection at $M=3p$.
Every remaining precision is at most $pm$, so (A31q.17)
fits every local extension of the specified $S_m$ exactly.
The genuine boundaries, local saturation and period argument
are the ones already proved in A31k and A31o.

After all $r$ removals, the special total class lies in
$\mathbb H^2(C_{3p})$ and its edge is
\[
                             \bar u^{-1}c(o_m^{(1)})
                                                   \in H^1(Q_{3p}).
\tag{A31q.18}
\]
The variable-coefficient identity (A31j.5) is used here,
including its $da,db$ terms.
Since $3p<4p$, primitive jet testing makes this class zero.
The Cartier injection gives $o_m=0$, so the particular $S_m$
extends to $S_{m+1}$.

\paragraph{Iteration and the unconditional first support.}
Set $m_0=\lceil e/(3p-1)\rceil$ and
$n_0=\lfloor e/(p-1)\rfloor+1$.
For every $m_0\leq m<n_0$ one has
$(p-1)m\leq e\leq(3p-1)m$.
Use A31l when $e\leq pm$ and the new one-step result when
$e>pm$.  This extends the specified initial support to $S_{n_0}$.
\cite[Theorem~15.36]{TomeIIB} then gives all further orders and algebraization.
If $e\leq3p-1$, $m_0=1$ and the initial support is automatic.
Geometric nonliftability of $S$ gives the contradiction.
\cite[\S15.7.6]{TomeIIB} makes the proof valid for every abstract model, and the
common realization-kernel and generic-projector argument in A31k
gives the actual A14b class conclusion.
\end{proof}

\paragraph{The next boundary is not covered.}
At $e=3p$ with first displacements $\pi(a,b)$, the weight-$4p$
function term reaches the same target order as the leading
Cartier one-form.  A second normal change in the lifted
$p$th-power fraction can also have pole $4p$.
The full primitive jet-surjectivity used here requires $M<4p$.
At $p=7$, the weight-$p^2$ denominator bound also reaches the
target at that boundary, so merely adding the pole-$4p$ terms
would not establish a complete estimate.
The argument therefore does not extrapolate past $3p-1$.
For $p=5$, extra weight-$p^2$ terms enter before this range
is complete, and the present proof makes no improvement over A31m.

\paragraph{Dependencies.}
The new input is the moving-graph cochain estimate
(A31q.5)--(A31q.8), with its two-stage control of precision.
The rational cycle normalization and the graph and frame
comparison are those of Section~\ref{sec:rigid-gysin}, A31i and
A31l; finite-pole injectivity and primitive testing are A31h and
the quotient lemma of A31i.  No integral comparison theorem and
no flat supported hypercohomology is used.
This restricts approach~(a) for nonzero primitive classes; it is
neither positivity for all axes nor nonliftability for all
ramification.

\section{Removing an ambient closed layer at finite precision}\label{sec:b41}
\label{sec:c44-a31r}

\paragraph{Scope.}
The argument keeps an actual ordinary rational cohomology class and a
bounded supported representative only at the current finite precision.
An ambient class need not have an actual rational supported lift.
The pole bound $M$ is fixed, the special axis must satisfy A31n at that
bound, and the precision below is at most $p$.  No uniform-in-$M$ Serre
threshold or arbitrary-precision constant Frobenius twist is asserted.

\begin{proposition}[A31r: ambient closed-layer removal]\label{res:A31r}
Let $p>2$, $k=\overline{\mathbf F}_p$, and let
$S\subset B\xrightarrow{\kappa}X$ be a smooth surface in a smooth
genuine axis in an abelian sixfold, as in A31n.  Fix $M\geq p$.
Assume the primitive-testing conclusion of A31n and the injection
\[
       H^2(Z_M)\hookrightarrow\mathbb H^2(C_M)
\tag{A31r.1}
\]
of A31i, or its uniform version A31p.  These are hypotheses on the
special axis at the fixed bound $M$.

Let $\mathcal B/R$ be an abstract smooth projective lift of $B$ over a
complete mixed-characteristic DVR with uniformizer $\pi$, fraction
field $K$, residue field $k$, and $e=v_\pi(p)$.  Use the relative
Albanese closed immersion
$\mathcal\kappa:\mathcal B\hookrightarrow\mathcal X$ of \cite[Lemma~15.34]{TomeIIB}.
It is not assumed to be a complete intersection over $R$.
Put
\[
 \begin{split}
 A_n&=R/\pi^n,\qquad 2\leq n\leq\min(p,e),\\
 \Lambda_R&=\mathbb H^4(\mathcal B,\Omega_{\mathcal B/R}^{<2})
             =H^4_{\mathrm{dR}}(\mathcal B/R)/F^2,\\
 \mathscr T_R&=\ker\bigl(F^3H^4_{\mathrm{dR}}(\mathcal B/R)
                     \xrightarrow{\mathcal\kappa_*}
                                F^5H^8_{\mathrm{dR}}(\mathcal X/R)\bigr).
 \end{split}
\tag{A31r.2}
\]
The ordinary quotient $\Lambda_R$ is finite free and commutes with base
change.  Here $\Omega^{<2}$ is the quotient of the de Rham complex by
form degrees at least two.

Suppose $a\in H^4_{\mathrm{dR}}(\mathcal B_K/K)$ has zero pairing with
$\mathscr T_R$, and its image $\beta$ in $\Lambda_R\otimes_R K$ lies
in $\Lambda_R$.  Suppose the reduction of $\beta$ modulo $\pi^n$ is
the forgotten class of a cocycle $\xi_n$ in the \emph{actual} supported
relative complex
\[
           R\Gamma_S(\mathcal B_n,
                         \Omega_{\mathcal B_n/A_n}^{<2}).
\tag{A31r.3}
\]
In the local-cohomology Cech model write its lower components as
$(\eta_n,\kappa_n)$: one-forms in Cech degree one and functions in
Cech degree two, with the support shift two.  Assume that in every
common local smooth graph chart these components have function pole
at most $M$ and one-form pole at most $M+1$, and that
$\eta_n\equiv0\pmod\pi$.

Then there is an actual class
$b\in H^4_{\mathrm{dR}}(\mathcal X/R)$ such that
\[
                         a'=\frac{a-\mathcal\kappa^*b}{\pi}
\tag{A31r.4}
\]
again has zero primitive periods and has integral image in
$\Lambda_R$.  This image modulo $\pi^{n-1}$ has a supported cocycle
$\xi'_{n-1}$ with the same chartwise pole bounds.  Its one-form
component is the divided old component $\eta_n/\pi$ at that precision.
The change in the function component is a bounded closed ambient
representative followed by the Cech boundary of a bounded closed
one-cochain, before division.

The coset of the actual full class modulo ambient cohomology is
divided by $\pi$.  No smooth global $S_n$ or actual rational supported
lift of $b$ is required.
\end{proposition}

\begin{proof}
\textit{1. The ordinary lattice and the finite supported model.}
\cite[Lemma~15.34]{TomeIIB} proves, for every abstract model in this statement, that
all Hodge cohomology groups are finite free with arbitrary base change
and that the relative Hodge--de Rham spectral sequence degenerates at
$E_1$.  Its proof also states that the Hodge filtration has free
quotients with base change.  The truncation triangle therefore gives
the equality and the assertions about $\Lambda_R$ in (A31r.2), not just
the corresponding equality over $K$.  The same facts hold for the
abelian scheme $\mathcal X$.

The cup-product pairing with $F^3$ factors through $\Omega^{<2}$:
on the fourfold, forms of degree at least two multiply forms of degree
at least three to zero.  Hence it is an integral pairing on the
ordinary free lattice $\Lambda_R$.  Moreover
\[
       \langle\mathcal\kappa^*b,\tau\rangle
                       =\langle b,\mathcal\kappa_*\tau\rangle=0
                   \qquad(\tau\in\mathscr T_R).
\tag{A31r.5}
\]
This is an equality for actual classes, independent of a support
representative.

There is also an exact criterion for the integrality hypothesis on
$\beta$.  Serre duality on the Hodge graded pieces and the free
degeneration of \cite[Lemma~15.34]{TomeIIB} give a perfect integral pairing
$\Lambda_R\times F^3H^4_{\mathrm{dR}}(\mathcal B/R)\to R$.
On the graded pieces it pairs form degrees $0,1$ with $4,3$,
respectively; both filtrations have free quotients.  Thus $\beta$
is integral if its periods against \emph{all} integral $F^3$ tests
are integral.  A canonical lower residue calculation may verify this
criterion without proving integrality of the full degree-four class.
Vanishing only against the primitive sublattice would not by itself
be this integrality criterion.

The support in (A31r.3) is the underlying closed set $S$ of the
special fibre.  Locally on $\mathcal B_n$ it can be defined by two
normal generators of any smooth graph lift, because the base ideal
is nilpotent.  Local cohomology of each locally free relative form
sheaf is concentrated in degree two.  Thus the usual Cech complex
of these local-cohomology sheaves computes (A31r.3).  We use it only
at finite precision.  The local graph bounds are not asserted to
define a global finite-pole sheaf on $\mathcal B_n$ when a global
smooth $S_n$ does not exist.

In a completed smooth graph chart, the bounded function modules have
the negative-monomial basis
\[
       x^{-a}y^{-b},\qquad a,b\geq1,\quad a+b\leq M,
\tag{A31r.6}
\]
over the smooth tangent coefficient ring; the bounded one-form
modules have the corresponding bases with relative differentials.
They and their successive pole quotients are flat over $A_n$.
Consequently a bounded cochain whose reduction is zero is uniquely
divisible by $\pi$ as a cochain over $A_{n-1}$ within the same bound.
The calculation descends from completed etale coordinates.  Applied
in every common graph chart, uniqueness makes the divided cochains
agree; the actual supported differential also commutes with division.
This is local flatness and saturation, not flatness of supported
hypercohomology.

\textit{2. The closed layer is ambient modulo a genuine closed boundary.}
The special fibre of $\xi_n$ has only the function component
$\kappa_0$, which is a Cech two-cocycle in the global special-fibre
sheaf $Z_M$.  Its image in $\mathbb H^2(C_M)$ has zero primitive
periods, since its forgotten ordinary class is the reduction of
$\beta$ and \cite[Lemma~15.35]{TomeIIB} supplies all the special primitive tests.
By A31n, if $T=\lfloor M/p\rfloor<4$ this image is zero.  In that case
put $\psi=0$ and use no ambient correction.  Otherwise, with $q=T-3$,
there exists
\[
                         \psi\in H^0(M_{q,X^{(1)}}^0)
\tag{A31r.7}
\]
whose composite (A31n.4) equals this image.  Injection (A31r.1)
upgrades the equality to equality in $H^2(Z_M)$ itself.  In either
case choose a Cech representative $\zeta_0$ of the corresponding
closed ambient class $F_B\rho_q(\psi)$, with $\zeta_0=0$ in the
zero case.  On an affine refinement there is
\[
         v_0\in\check C^1(Z_M),\qquad
                         \delta v_0=\kappa_0-\zeta_0.
\tag{A31r.8}
\]
This is a boundary in the actual closed-function sheaf.  It does not
assert that $\kappa_0$ itself is a boundary when $M\geq4p$.

\textit{3. Canonical closed representatives at the current precision.}
Since $n\leq\min(p,e)$, $A_n$ has characteristic $p$ and its maximal
ideal has $p$th power zero.  The coefficient section
\[
                 s:k\longrightarrow A_n,\qquad
                    c\longmapsto\widetilde{c^{1/p}}^{\,p}
\tag{A31r.9}
\]
is well-defined, and $F_{A_n}=sF_k\operatorname{red}$.
Therefore the relative Frobenius twist of the \emph{entire pair}
$\mathcal B_n\hookrightarrow\mathcal X_n$ is canonically the constant
pair $B^{(1)}\hookrightarrow X^{(1)}$ base-changed to $A_n$.
In particular the supports $S^{(1)}\times A_n$ exist on both twists.
This statement uses only the special complete-intersection equations;
it does not lift them to a complete-intersection presentation of the
given model.

The bounded source local-cohomology modules on these twists are
constant base changes.  For example on $B^{(1)}$ the source functions
of total pole at most $T$ are
$M_{T-1,B^{(1)}}^0$, and their relative Frobenius image is the global
closed module
\[
                         Z_M\otimes_k A_n.
\tag{A31r.10}
\]
If $T<2$ this module is zero.  The assertion for every $T$ is the same
local fraction calculation as in A31k: coefficients are Cartier
horizontal, both positive denominator exponents are multiples of
$p$, and the source total pole is at most $\lfloor M/p\rfloor$.
Powers of the source regular ideal are Cohen--Macaulay, so the Ext
description and its base change agree with these fractions.
The supported Cartier identity follows from the two local-cohomology
spectral sequences, exactly as in A31n.

In every local graph chart, replacing a normal generator by a
congruent generator modulo $\pi$ leaves its $p$th power unchanged
modulo $\pi^n$.  Thus (A31r.10) has the stated bound in every one of
the charts in the hypothesis.  Its Cech cochains and their boundaries
are formed in one global sheaf even though the graph ideals need not
glue.

Lift $v_0$ by (A31r.10) to a closed cochain $v_n$.
If $\psi\ne0$, its constant extension on $X^{(1)}\times A_n$ gives a
global closed ambient support class $\phi_n$ by relative Frobenius.
Its ordinary de Rham degree is four (local support degree four and
form degree zero).  Apply the function-only dual Koszul double boundary
to $\psi\otimes1$ on the constant pair and then relative Frobenius.
It gives a closed function two-cocycle $\zeta_n$ on $\mathcal B_n$,
reducing to the chosen $\zeta_0$, with function pole at most $M$ and
zero one-form component.  The degrees and bounds are those in
A31n.10 and A31n.18.  If necessary change its Cech representative by
the constant extension of a closed boundary to match $\zeta_0$.

Its forgotten ordinary class is
\[
       [\zeta_n]_{\mathrm{ord}}
                  =\mathcal\kappa_n^*[\phi_n]_{\mathrm{ord}}.
\tag{A31r.11}
\]
This equality is natural supported restriction on the constant
function complexes followed by the natural degree-zero relative
Cartier map.  It can equally be checked by the two ordinary Koszul
boundaries on the twist: the residue inclusion is
$w\mapsto w/(f_0f_1)$, and Frobenius gives the same function boundary
on the target.  Forgetting supports commutes with these maps.
The full finite transpose and its normal corrections were verified
in A31n; (A31r.11) does not select a different lift of its one-form
component.  Here all the source cochains on the twist are functions,
and their relative Frobenius images are actually closed.

\textit{4. Lifting the ordinary ambient class and its representatives.}
The group $H^4_{\mathrm{dR}}(\mathcal X/R)$ is finite free with base
change.  Choose an actual class $b$ whose reduction is
$[\phi_n]_{\mathrm{ord}}$.  If $\psi=0$, choose $b=0$.
This lifts an ordinary ambient cohomology class; it makes no
supported lifting claim.

The representative adjustment can be performed integrally.  Choose
a common affine Cech refinement for the ordinary de Rham complex and
the Cech localization complex defining the finite support.  Forgetting
supports is a map of these complexes.  Every ordinary form term on
an affine intersection is $R$-flat and surjects onto its reduction.
Choose a closed ordinary cocycle representing $b$.  Its reduction
and a forgotten cocycle representing $\phi_n$ differ by the total
differential of an ordinary degree-three cochain over $A_n$, since
their cohomology classes agree.  Lift that cochain term by term and
subtract its actual differential.  The result is an actual closed
ambient representative agreeing with the forgotten supported
representative modulo $\pi^n$.  The same procedure after restriction
to $\mathcal B$ realizes (A31r.11) at the cochain level, if desired.
It uses ordinary cochains; any intermediate comparison homotopy
need not have a uniform support pole bound.  The retained supported
representative is the already constructed bounded $\zeta_n$.
Its bound, and not a bound on an arbitrary ordinary homotopy, is what
will be preserved below.

\textit{5. Subtraction, division, and the exact preserved invariant.}
In the actual finite supported complex set
\[
                 \xi_n^{\mathrm{rem}}
                         =\xi_n-\zeta_n-Dv_n,
\tag{A31r.12}
\]
with the total sign for which the function component of $Dv_n$ is
$\delta v_n$.  Its one-form component is still $\eta_n$, because
$v_n$ and $\zeta_n$ are closed functions.  Its function component
reduces to zero by (A31r.8), and the one-form component reduces to
zero by hypothesis.  All retained cochains satisfy the original
bounds in every graph chart.  The flat saturation in (A31r.6)
therefore gives a bounded cocycle
\[
                          \xi'_{n-1}=\xi_n^{\mathrm{rem}}/\pi
\tag{A31r.13}
\]
over $A_{n-1}$.  The cocycle equations follow by dividing the actual
equations modulo $\pi^n$; uniqueness in the flat local modules
ensures all restrictions and changes of charts agree.

Let $b_B$ denote the image of $\mathcal\kappa^*b$ in $\Lambda_R$.
After forgetting supports, (A31r.11)--(A31r.13) give
\[
           (\beta-b_B)\bmod\pi^n
                      =\pi[\xi'_{n-1}]_{\mathrm{ord}}.
\tag{A31r.14}
\]
In particular $\beta-b_B\in\pi\Lambda_R$.  Put
$\beta'=(\beta-b_B)/\pi\in\Lambda_R$.
Because $\Lambda_R$ is free, multiplication by $\pi$ is injective
from $\Lambda_R/\pi^{n-1}$ to $\Lambda_R/\pi^n$.
Equation (A31r.14) proves
\[
                \beta'\bmod\pi^{n-1}
                              =[\xi'_{n-1}]_{\mathrm{ord}}.
\tag{A31r.15}
\]
This proves the maintained representative invariant without any
flatness assumption on supported hypercohomology.  It also excludes
an untracked ordinary closed-class correction after division.

The actual full class $a'$ is exactly (A31r.4), its lower image is
$\beta'$, and (A31r.5) proves that all its primitive periods still
vanish.  If a literal integral ordinary lower representative is
needed, choose a closed Cech cocycle representing $\beta'$; equality
(A31r.15) permits the same integral representative adjustment as in
step 4.  It represents the lower image of the actual rational full
class, not a substituted supported class.  The one-form component
of (A31r.13) is exactly $\eta_n/\pi$ at the new precision.
All assertions follow.
\end{proof}

\begin{corollary}[Initialization by the actual canonical lower cochains]
Suppose a canonical comparison as in Section~\ref{sec:rigid-gysin} and A31i,
after a specified scalar multiplication, represents a rational class
$a$ whose lower one-form and function cochains are integral and
whose coefficient valuations tend to infinity with displacement
weight.  Suppose their reduction at the fixed precision $n$ is the
bounded actual supported cocycle required in Proposition A31r.
Then the image of $a$ in $\Lambda_R\otimes K$ is integral and reduces
to the forgotten class of that cocycle.  In particular the proposition
applies if its primitive periods vanish; integrality does not follow
merely from that vanishing assumption.
\end{corollary}

\begin{proof}
Use any integral test in the \emph{full} lattice
$F^3H^4_{\mathrm{dR}}(\mathcal B/R)$, with integral Cech/de Rham
representatives.  The local degree-two Gysin component contributes
zero: its product with a form of degree at least three has degree
at least five on a fourfold.  The remaining period is the actual
residue expression in the lower cochains, by the source comparison
and the chain-level trace identity of A31i.  Each term is
integral.  Its test jets are ordinary integral Taylor coefficients,
and residue extraction and the Cech trace introduce no inverse
factorial.  The coefficient valuations tend to infinity, so these
residue sums converge in $R$.  This establishes integral periods
against every integral $F^3$ test without imposing primitivity.
The perfect pairing in step 1 of A31r implies integrality of the
lower ordinary image.  At any fixed precision only the finitely
many retained terms contribute.  Forgetting their supported
representative is the reduction of the same actual ordinary class,
because the integral lower trace calculation gives equal pairings
with every reduced $F^3$ test.  Perfectness after base change
identifies the two classes in $\Lambda_R/\pi^n$.
This proves the asserted initialization.  No integrality of the
full crystalline or degree-four de Rham class has been deduced.
\end{proof}

\paragraph{Exact dependencies and remaining scope.}
Ordinary Hodge freeness, base change, degeneration, the Albanese
embedding, and the full primitive test lattice are respectively
\cite[Lemmas~15.34 and~15.35]{TomeIIB}, whose proofs
use \cite[Proposition~15.29]{TomeIIB}.  The annihilator and its actual
bounded transpose are A31n.  The closed-function injection and
local flat pole calculation are A31i/A31k, or A31p for the uniform
algebraic injection.  The nilpotent-base coefficient section and
relative Cartier calculation are proved again in their needed scope
above.  No smooth support over $A_n$ is constructed, and no new
integral crystalline--de Rham comparison is invoked.

For precision greater than $p$, the constant-twist construction used
in step 3 need not exist without a supplied higher-order support.
Also A31p alone does not make the Serre threshold in A31n uniform in
$M$.  This proposition removes a closed ambient layer only under
its stated finite-bound and finite-precision hypotheses; it is not
an all-ramification assertion or a universal sign theorem.

\section{The next exact ramification boundaries}\label{sec:b42}
\label{sec:c44-a31s}

\paragraph{Scope and inputs.}
This continues the lifting argument of A31f--A31q.
It uses the proved arbitrary-pole primitive test A31n and the
single ample-conormal open A31p.  It does not assume that a closed
supported class is a coboundary once its pole bound reaches \(4p\).
All closed layers removed below have smaller special-fibre pole bound.
The larger bound occurs only in the final class, where A31n detects
its one-form edge.

\begin{theorem}[A31s]\label{res:A31s}
Let \(k=\overline{\mathbf F}_p\), let \(X/k\) be an abelian sixfold,
let \(S\subset X\) be a smooth integral projective surface, and let
\(H\) be ample.  Suppose either \(p=5\) or \(p\geq7\), and put
\[
 c_p=\begin{cases}2p,&p=5,\\3p,&p\geq7,\end{cases}
 \qquad
 M_p=\begin{cases}p^2,&p=5\text{ or }7,\\4p,&p\geq11.\end{cases}
\tag{A31s.1}
\]
For every sufficiently large \(t\), there is a nonempty open of
smooth genuine axes \(B\subset X\), cut out by two members of
\(|H^t|\) and containing \(S\), with the following property.
Write
\[
 w=P_B[S]_B,\qquad
 P_B=1-\kappa^*(L_h^2)^{-1}\kappa_*,
 \qquad h=c_1(H^t).
\tag{A31s.2}
\]
Let \(R\) be a complete mixed-characteristic discrete valuation
ring with residue field \(k\), uniformizer \(\pi\), and absolute
ramification index \(e=v_\pi(p)\).  Let \(\mathcal B/R\) be any
smooth projective lift of \(B\).

If the canonical rational de Rham transport of \(w\) belongs to
\(\operatorname{Fil}^2 H^4_{\mathrm{dR}}(\mathcal B_K)\), and a
particular smooth embedded lift \(S_m\subset\mathcal B_m\) is
given, where
\[
                         m=\left\lceil e/c_p\right\rceil ,
\tag{A31s.3}
\]
then that support extends to a smooth projective characteristic-zero
lift after passing through the compatible finite-order extensions
constructed below.

Consequently, if \(S\) has no such geometric lift, then \(w\) is
not in \(\operatorname{Fil}^2\) for any such model with
\(e\leq c_p\).  More generally, on a class-lifting model at arbitrary
\(e\), a smooth embedded support through the order in (A31s.3)
cannot exist.
\end{theorem}

\begin{proof}
\leavevmode\par
\paragraph{1. The fixed geometric open and the tests.}
Intersect the A31p ample-conormal open with the finitely many
A31n testing opens needed for \(2p,3p,M_p\), and with the
smooth genuine-pencil and semiregularity opens already used in
A31q.  For \(p=5\), the \(3p\) test can harmlessly be included.
All are nonempty opens of the same irreducible parameter space
for sufficiently large \(t\).
This choice is independent of \(m\) and \(e\).

\cite[Lemma~15.34]{TomeIIB} supplies the relative Albanese embedding for an arbitrary
abstract model \(\mathcal B\), as well as the integral primitive
test lattice.  The A31i canonical graph construction supplies the
actual lower de Rham descent of the reduced cycle \([S]\).
For a particular supplied \(S_m\), local smooth formal extensions
can be chosen on affine adapted charts; their differences are
\(\pi^m(a,b)\) to first order.  They require no global
\(S_{m+1}\).
The obstruction to extending \(S_m\) is
\[
                         o_m\in H^1(S,N_{S/B}).
\tag{A31s.4}
\]
The canonical source is the unit of the local smooth support,
and its reduced Gysin is \([S]\) with multiplicity one.
It is not the fundamental cycle of the nonreduced Artin scheme
and is not \(m[S]\).

Write \(M_j^a=\mathcal Ext_B^2(\mathcal O_B/I^j,\Omega_B^a)\),
\(C_M=[M_{M-1}^0\to M_M^1]\), and \(Q_M=\operatorname{coker}d\),
as in A31p.
The following two already proved conclusions will be used in
different places.

First, for special pole bound \(M<4p\), a supported class with
zero primitive periods is zero in \(\mathbb H^2(C_M)\).
Together with the closed-summand injection of A31p, this makes
a closed-function Cech two-cocycle an actual Cech boundary in
the closed-function sheaf \(Z_M\).

Second, at the final bound \(M_p\), A31n says that a supported
class with zero primitive periods has zero one-form edge in
\(H^1(Q_{M_p})\).  A31p injects the Cartier summand
\(H^1(N^{(1)})\) into this group.
The coefficient map \(o\mapsto o^{(1)}\) here is the base-change
twist followed by inverse Cartier, not absolute Frobenius on
\(H^1(S,\mathcal O_S)\).

\paragraph{2. Moving closed cochains through two correction orders.}
We record the exact refinement of the root-cochain construction
in A31q.  Suppose \(S_m\subset\mathcal B_m\) is supplied and
\(n\leq e\).  Thus \(A_n=R/\pi^n\) has characteristic \(p\).
A special closed Cech cochain \(b\in Z_{2p}\) has a Frobenius
root of total normal pole at most two.  Lift that root, cochain
by cochain on affine intersections, to
\[
 \mathcal Ext^2_{\mathcal B_m}
                (\mathcal O_{S_m},\mathcal O_{\mathcal B_m}).
\tag{A31s.5}
\]
This line on \(S_m\) is \(A_m\)-flat, and reduction of sections
on each affine intersection is surjective.
Choose local smooth formal extensions of \(S_m\), lift the
resulting fractions to \(R\), and take their actual \(p\)-th
powers.  Call the resulting analytic Cech cochain \(\widehat b\).
Its differential is divisible by \(p\).

In any common graph chart, its pole bound through precision
\(n\leq 2pm+1\) is
\[
 \widehat b\in
 M_{2p-1}^0+\pi^{pm}M_{3p-1}^0+\pi^{2pm}M_{4p-1}^0.
\tag{A31s.6}
\]
This is a local bound on an actual cochain, not an assertion
that the closed sheaf is a constant family.

Here is the complete correction calculation.
Two local extensions of the same \(S_m\) differ by \(\pi^m\).
Expanding an inverse normal parameter, or a coefficient in an
etale tangent chart, gives an integral Taylor expansion: its
term of order \(q\) has coefficient divisible by \(\pi^{qm}\)
and raises total normal pole by at most \(q\).
This can be seen directly by the geometric-series expansion of
\((x+\pi^m a)^{-u}(y+\pi^m b)^{-v}\); no factorial is inverted.
The same assertion holds for an arbitrary etale change by its
integral power-series expansion.
For a simple normal fraction the first three pole bounds are
therefore \(2,3,4\).
Modulo \(p\), taking a \(p\)-th power is additive and multiplies
these orders and poles by \(p\).
All subsequent terms have order at least \(3pm\), which is
at least \(2pm+1\).
This proves (A31s.6), including its behaviour under restriction
and the Cech differential.

Changes of generators for the same regular immersion preserve
the Ext section and its intrinsic pole filtration.
Fractions with only one support denominator are zero in local
cohomology before taking the Frobenius power.  Changing a
representative by such a fraction has the same effect modulo
\(p\); the mixed binomial terms are divisible by \(p\).
This is sufficient since \(n\leq e\).
Consequently no coordinate-dependent representative has been
made canonical.

There is also the following version for \(b\in Z_{3p}\).
Its root has total pole at most three and lifts on affine
intersections to
\[
 \mathcal Ext^2_{\mathcal B_m}
       (\mathcal O_{\mathcal B_m}/I_{S_m}^2,
                                      \mathcal O_{\mathcal B_m}).
\tag{A31s.7}
\]
This module and its reduction commute with the base change:
the power of an ideal generated by a regular sequence has the
usual finite locally free resolution, and its relative pole
graded pieces are locally free on \(S_m\).
For \(n\leq pm+1\), the same calculation gives
\[
                \widehat b\in
                  M_{3p-1}^0+\pi^{pm}M_{4p-1}^0.
\tag{A31s.8}
\]
Again \(d\widehat b\) is divisible by \(p\).

Finally, once \(n\leq pm\), A31o supplies the actual Frobenius
support
\[
 S'_n=S_m\times_{\varphi_{m,n}}A_n
               \subset\mathcal B_n^{(1)},\qquad
 \varphi_{m,n}(a)=a^p.
\tag{A31s.9}
\]
Its bounded Ext modules lift special closed cochains with pole
\(3p\) without any moving correction.
The map in (A31s.9) is defined by \(R\to A_n\) and factors
through \(A_m\); it does not require a map \(A_n\to A_m\).

All divisions by \(\pi\) below are performed on cochains.
In a common graph chart the bounded local-cohomology modules
have their negative-normal-monomial basis, with flat successive
pole quotients.  The weighted sums in (A31s.6) and (A31s.8)
are therefore saturated for the indicated division, with the
displayed exponents lowered by one.  The preceding change-of-chart
calculation proves the corresponding bounds in every chart.
No flatness of supported hypercohomology is used.

\paragraph{3. All displacement weights.}
It suffices first to treat \(e=pm+r\), where
\[
 0<r\leq
 \begin{cases}pm,&p=5,\\2pm,&p\geq7.\end{cases}
\tag{A31s.10}
\]
The smaller range \(e\leq pm\) is the already proved A31l range
or the final induction of \cite[Theorem~15.36]{TomeIIB}.
For a positive displacement weight \(N\), put
\[
 a(N)=v_p(N)+\lfloor\log_p(N-1)\rfloor\quad(N\geq2),
 \qquad a(1)=0.
\]
The canonical radial proof in A31i gives the lower bounds
\[
 v_1(N)=mN-e\,v_p(N),\qquad
 v_2(N)=mN-e\,a(N)
\tag{A31s.11}
\]
for the one-contraction and two-contraction terms respectively.
The outer integration denominator is \(N\); the inner one
has weight strictly less than \(N\).
These are bounds on every summand, including frame and
composition homotopies.

The one-form minimum is \(-r\), attained only at \(N=p\).
For two contractions the minimum is \(-2r\), at \(N=2p\).
All terms through target \(-r\) are as follows:
\[
\begin{array}{c|c|c}
 &\text{weight}&v_2(N)\\ \hline
 p\geq7&p&-r\\
       &2p&-2r\\
       &3p&pm-2r\\
       &4p&2pm-2r\\
 p=7   &p^2&4pm-3r\\ \hline
 p=5   &p&-r\\
       &2p&-2r\\
       &3p&pm-2r\\
       &p^2&2pm-3r
\end{array}
\tag{A31s.12}
\]
In the first block \(4p\), and \(p^2\) when \(p=7\), are
at the target only if \(r=2pm\); otherwise they are above it.
In the \(p=5\) block \(3p,p^2\) reach the target only if
\(r=pm\).
Rows above the target may be omitted; retaining them with
their true positive power of \(\pi\) is harmless.

For clarity, we prove that no weight has been lost.
After adding \(r\), and dividing by \(m\), the two-contraction
bound is
\[
 N-p+(1-a(N))\,e/m.
\tag{A31s.13}
\]
For \(a(N)\geq1\) it is decreasing in \(e/m\).
It is enough to examine the endpoints \(e/m=3p\) for \(p\geq7\)
and \(e/m=2p\) for \(p=5\).

At \(3p\), the weights below \(p^2\) which are not multiples of
\(p\) give a strictly positive value in (A31s.13).
The multiples \(N=bp\), \(2\leq b<p\), give \(p(b-4)\);
the listed \(2p,3p,4p\) are exactly the nonpositive ones.
At \(N=p^2\) the value is \(p(p-7)\), zero only for \(p=7\).
For \(p^2<N<p^3\), values with \(v_p(N)\leq1\) are bounded
below by \(p^2-6p>0\), and those with \(v_p(N)=2\) by
\(2p^2-10p>0\).
For a power \(N=p^a\), \(a\geq3\), the value is
\[
                        p^a-p(6a-5)>0.
\tag{A31s.14}
\]
It is positive at \(a=3,p=7\) and increases with both parameters;
the increment in \(a\) is \((p-1)p^a-6p>0\).
On the strict interval \(p^a<N<p^{a+1}\), if \(v_p(N)\leq a-1\)
the bound is larger than (A31s.14); if \(v_p(N)=a\), it is at
least \(2p^a-p(6a-2)\), also larger.
This proves the first block.

At \(p=5,e/m=2p\), a nonmultiple below \(p^2\) again gives a
positive value; the multiples \(bp\), \(2\leq b<p\), give
\(p(b-3)\).
The power \(p^2\) gives \(p(p-5)=0\).
For a power \(p^a\), \(a\geq3\), the value is
\(p^a-p(4a-3)>0\), and the same strict-interval argument proves
positivity between powers.  On \(p^2<N<p^3\), the two lower
bounds are respectively \(p^2-5p+1>0\) and \(2p^2-7p>0\).
Thus the second block is complete.
The one-contraction assertion follows in the same way from
\(N-p-(v_p(N)-1)e/m\):
for \(a=v_p(N)\geq2\), it is bounded below by
\(p^a-p(3a-2)>0\) in the first case, and
\(p^a-p(2a-1)>0\) in the second.
For \(a=1\), only \(N=p\) gives zero.

\paragraph{4. The actual lower period and its leading edge.}
Scale the actual canonical lower descent by \(\pi^{2r}\)
and retain precision \(r+1\).
This precision is at most \(e\).
Its one-form component \(\eta\) is divisible by \(\pi^r\).
After dividing by \(\pi^r\), its leading edge is a nonzero
unit times the inverse-Cartier image of \(o_m^{(1)}\).
The general variable-coefficient identity in A31j proves this
for the radial representative, including the tangent differentials;
its difference from the pure Cartier expression is the differential
of a bounded function.
All higher one-contraction weights vanish at the retained precision.

For \(p\geq7\), the function component \(\kappa\) has the bound
\[
 M_{2p-1}^0+
        \pi^{pm}M_{3p-1}^0+
        \pi^{2pm}M_{M_p-1}^0
                       \pmod{\pi^{r+1}}.
\tag{A31s.15}
\]
For \(p=5\), its bound is
\[
       M_{2p-1}^0+\pi^{pm}M_{M_p-1}^0
                       \pmod{\pi^{r+1}}.
\tag{A31s.16}
\]
These are bounds through the target coefficient, not just
bounds for the most negative coefficient.
At \(p=7\), the \(p^2\)-weight has scaled order
\(4pm-r\geq2pm\); at \(p=5\), it has order
\(2pm-r\geq pm\), as required.

The Filtration hypothesis says that all integral primitive
test periods of this actual rational class are zero.
The \(\Omega^2\) part has zero product with a primitive
degree-three test on the fourfold, so the lower descent computes
these periods integrally at the precision just specified.
This does not assert integrality of the full rational
crystalline--de Rham comparison.
Subtracting an actual total boundary and dividing by \(\pi\)
preserves the vanishing of these rational periods.

\paragraph{5. Removing the closed layers for \(p\geq7\).}
At stage \(j<r\), the current precision is \(r+1-j\) and the
one-form component starts in order \(r-j\).
For \(j<\min(r,pm)\), reduction of (A31s.15) is a closed-function
two-cocycle of pole at most \(2p\).
The small-pole primitive test and A31p show that it equals
\(\delta b_j\) for an actual cochain \(b_j\in Z_{2p}\).
Use (A31s.6) to lift \(b_j\), subtract its total boundary,
and divide the entire supported cochain by \(\pi\).
Its derivative is zero at the required precision because it
is divisible by \(p\).
Saturation gives the next bound
\[
 M_{2p-1}^0+
    \pi^{pm-j-1}M_{3p-1}^0+
    \pi^{2pm-j-1}M_{M_p-1}^0.
\tag{A31s.17}
\]
Thus this induction is valid for all the first \(\min(r,pm)\)
layers.

If \(r\leq pm\), it already reaches the target.
If \(r>pm\), the special layer at \(j=pm\) has pole at most
\(3p<4p\), so the same argument gives \(b_j\in Z_{3p}\).
When \(r<2pm\), its precision is at most \(pm\), and the global
Frobenius support (A31s.9) supplies its closed lift.
When \(r=2pm\), its precision is \(pm+1\); use (A31s.8) for
this one step.  Its extra term has order \(pm\) and pole \(4p\),
hence lies in the last summand of (A31s.15).
After subtraction and division the precision is \(pm\).

Every remaining stage has precision at most \(pm\).
Lift the \(Z_{3p}\) cochains on (A31s.9), using the bounded
Ext module of \(I_{S'_n}^2\).
There is no further moving correction.
Before the target, the \(M_p\)-pole summand still has positive
\(\pi\)-order, so the reduced closed layer always has pole
at most \(3p\).
All \(r\) removals are therefore justified by the small-pole
test, without applying it at bound \(4p\) or larger.

At the final stage we obtain a class in
\(\mathbb H^2(C_{M_p})\) with zero primitive periods and with
one-form edge equal to the nonzero unit multiple of
\(c(o_m^{(1)})\).
A31n kills that edge and A31p makes its Cartier map injective.
Thus \(o_m=0\), and the particular \(S_m\) extends to \(S_{m+1}\).

\paragraph{6. Removing the closed layers for \(p=5\).}
Here \(r\leq pm\).
For every \(j<r\), (A31s.16) has reduced closed-function pole
at most \(2p\).
Lift the boundary cochain in \(Z_{2p}\) by the root construction.
The only possible correction through precision \(r+1-j\)
has order \(pm\) and pole \(3p\), contained in \(M_p=p^2\).
It reaches the target only when \(r=pm\).
Hence all \(r\) removals use the \(2p<4p\) test.
At the target A31n with \(M_p=25\) and the A31p Cartier
injection again give \(o_m=0\).

This proves the next-support assertion throughout the full
scaled intervals \(pm<e\leq c_pm\), not just at their endpoints.

\paragraph{7. Iteration and class-level scope.}
Start with \(m=\lceil e/c_p\rceil\).
At every subsequent order \(a\geq m\), one has \(e\leq c_pa\).
If \(e>pa\), apply the interval just proved.
If \((p-1)a\leq e\leq pa\), apply A31l.
Once \(a>e/(p-1)\), \cite[Theorem~15.36]{TomeIIB} applies directly and constructs all
remaining compatible support lifts.
Its algebraization argument produces the claimed smooth
projective characteristic-zero support.
No initial support beyond the one explicitly supplied has
been inferred.

If \(e\leq c_p\), the required initial support is \(S_1=S\),
which is automatic.
For a geometrically nonliftable \(S\), this contradicts the
Filtration hypothesis on every abstract model in that range.

For the explicit A14b surfaces at primes \(p\equiv3\pmod4\),
the intersections with the open of the closed-point selection of \cite[Theorem~15.1]{TomeIIB}
give actual nonzero primitive algebraic classes, and may be
chosen with \(A_B=\mathbf Qw\).
The common realization kernel of \cite[Theorem~15.1]{TomeIIB} then turns any claimed
characteristic-zero rational cycle-class lift into the
Filtration hypothesis used above, regardless of its chosen
special representative.
Thus the examples include \(p=7,e\leq21\) and
\(p=11,e\leq33\).
The \(p=5\) theorem is valid under its stated nonliftable-centre
hypothesis; A14b alone does not provide that hypothesis at \(p=5\).
\end{proof}

\paragraph{Scope.}
A31s sharpens the supplied-support threshold to
\(\lceil e/(3p)\rceil\) for \(p\geq7\), and to
\(\lceil e/10\rceil\) for \(p=5\).
It excludes the corresponding initial ranges of ramification
for the actual A14b classes where those centres
exist.  It does not exclude arbitrary ramification, or assert
that the improved initial support exists.

In Grothendieck's terms this is an obstruction in approach~(a)
for the special axis component of Question~\ref{q:axis}.  It is
neither a proof of the sign for every axis nor a product-form
assertion for \cite[cote~16, scan~049]{GrothCote16}.

At larger ramification, a closed layer of pole at least \(4p\)
can occur before the final one-form coefficient.
A31n then puts its class in a closed-function image, but does
not make it a coboundary.
Removing that ambient image at the required finite precision
is a separate step.  No conclusion is inferred from merely
continuing the pole pattern.

\section{The first ambient closed layer in characteristic three}\label{sec:b43}
\label{sec:c44-a31t}

\paragraph{Scope.}
This applies the finite-precision ambient-removal proposition A31r.
The new case is \(p=3,e=5\).
The first three closed layers are genuine bounded boundaries.
The fourth may contain an ambient class; it is removed as an
actual ordinary ambient class, rather than declared to be a
supported boundary.

\begin{theorem}[A31t]\label{res:A31t}
Let \(k=\overline{\mathbf F}_3\), let \(X/k\) be an abelian
sixfold, let \(S\subset X\) be a smooth integral projective
surface with no geometric characteristic-zero lift, and let
\(H\) be ample.
For every sufficiently large \(t\), there is a nonempty open
of smooth genuine axes \(B\subset X\), containing \(S\) and
cut out by two members of \(|H^t|\), for which the nonzero class
\[
 w=P_B[S]_B,\qquad
 P_B=1-\kappa^*(L_h^2)^{-1}\kappa_*,
 \qquad h=c_1(H^t),
\tag{A31t.1}
\]
has the following property.

For every complete mixed-characteristic discrete valuation ring
\(R\) with residue field \(k\) and \(v_\pi(3)\leq5\), and every
abstract smooth projective lift \(\mathcal B/R\) of \(B\), the
canonical rational de Rham transport of \(w\) is not in
\(\operatorname{Fil}^2H^4_{\mathrm{dR}}(\mathcal B_K)\).
The A14 examples can be chosen in this open with
\(A_B=\mathbf Qw\).  In those examples, the primitive rational
cohomology class cannot be the specialization of a
characteristic-zero rational algebraic cycle class on any
such model.
\end{theorem}

\begin{proof}
\leavevmode\par
\paragraph{1. The model and its maintained ordinary class.}
The cases \(e\leq4\) are A31k, so assume \(e=5\).
Choose the axis in the intersection of the A31p open,
the A31n opens for \(M=9,18\), and the previously established
smooth genuine-axis and semiregularity opens.
For high \(t\) these are nonempty opens in the same irreducible
parameter space.  \cite[Proposition~15.14]{TomeIIB} also makes \(w\) nonzero.
\cite[Lemma~15.34]{TomeIIB} gives the relative Albanese embedding for any abstract
model \(\mathcal B/R\), the free Hodge lattice, and the
integral primitive test lattice \(\mathscr T_R\).

Suppose for a contradiction that \(w\) is filtered as in the
statement.
Let \(\gamma\in H^4_{\mathrm{dR}}(\mathcal B_K)\) be the actual
canonical rational transport of \([S]\).
Its pairing with every \(\mathscr T_R\) test is zero:
the primitive part is in \(F^2\), and the remaining ambient
part is orthogonal to \(\mathscr T_R\).
We will maintain an actual rational full class \(a_j\), its
integral ordinary lower image
\[
 \beta_j\in
 \Lambda_R=\mathbb H^4(\mathcal B,\Omega_{\mathcal B/R}^{<2})
                 =H^4_{\mathrm{dR}}(\mathcal B/R)/F^2,
\tag{A31t.2}
\]
and a bounded representative of its reduction in the actual
finite supported complex.
The lattice \(\Lambda_R\) is free and has base change.
The full class need not be integral and need not have a rational
supported lift after an ambient subtraction.

Write \(M_\ell^a=\mathcal Ext_B^2(\mathcal O_B/I^\ell,\Omega_B^a)\)
and \(C_M=[M_{M-1}^0\to M_M^1]\).
A total function pole \(M\) is therefore represented in
\(M_{M-1}^0\).
The lower supported components are denoted \((\eta,\kappa)\):
one-forms in Cech degree one and functions in Cech degree two.

\paragraph{2. Every displacement weight through the target.}
The local smooth formal supports in the canonical A31i
graph construction need only lift the special surface locally.
Their first differences are \(\pi(a,b)\); no global
\(S_2\) is assumed.
For a weight \(N\), put
\[
 A(N)=v_3(N)+\lfloor\log_3(N-1)\rfloor\quad(N\geq2),
 \qquad A(1)=0.
\]
The actual one- and two-contraction terms have the valuation lower bounds
\[
                  V_1(N)=N-5v_3(N),\qquad
                  V_2(N)=N-5A(N).
\tag{A31t.3}
\]
The one-form minimum is \(-2\), only at \(N=3\).
The function minimum is \(-6\), only at \(N=9\).
The complete list of function weights at or below the
one-form target \(-2\) is
\[
\begin{array}{c|rrrrr}
 N&3&6&9&12&18\\ \hline
 V_2(N)&-2&-4&-6&-3&-2 .
\end{array}
\tag{A31t.4}
\]

Here is an all-weight check.
For \(1\leq N\leq26\), direct use of \(v_3(N)\) and the three
possible logarithmic intervals gives (A31t.4); the only other
negative value is \(V_2(4)=-1\).
At a power \(N=3^a\), \(a\geq3\),
\[
                   V_2(N)+2=3^a-10a+7>0.
\tag{A31t.5}
\]
It is positive at \(a=3\) and its increment is
\(2\cdot3^a-10>0\).
For \(3^a<N<3^{a+1}\), if \(v_3(N)\leq a-1\), the value is
larger than (A31t.5); if \(v_3(N)=a\), it is at least
\(2\cdot3^a-10a+2\), again larger.
For one contraction, at \(v_3(N)=a\geq2\) its minimum is
\(3^a-5a\geq-1\), and this increases after \(a=2\).
When \(a=1\), only \(N=3\) has value \(-2\).
This proves every assertion and also shows that the coefficient
valuations tend to infinity with \(N\).

Set \(a_0=\pi^6\gamma\) and retain its canonical lower descent
modulo \(\pi^5\).
All its lower cochains are integral, including weights beyond
the retained precision.
Its one-form component starts at order four, and its function
component has the exact through-target bound
\[
 \eta_0\in\pi^4 M_3^1\pmod{\pi^5},\qquad
 \kappa_0\in
      M_8^0+\pi^3M_{11}^0+\pi^4M_{17}^0
                              \pmod{\pi^5}.
\tag{A31t.6}
\]
The terms of weights \(3,6,9\) are in the first summand,
weight \(12\) first appears at order three, and weight \(18\)
at order four.
The leading one-form edge is
\[
              \pi^{-4}\eta_0\bmod\pi
                     =u^{-1}c(o_1^{(1)})
                            \quad\hbox{in }H^1(Q_{18}),
 \qquad 3=u\pi^5 ,
\tag{A31t.7}
\]
up to the fixed harmless sign of the homotopy convention.
Here \(o_1\in H^1(S,N_{S/B})\) is the obstruction to \(S_2\).
The variable-coefficient cubic identity of A31i includes
\(da,db\); its exact-function correction does not change this
edge.  The superscript \((1)\) is base change by the field
Frobenius, not Frobenius acting on coherent cohomology.

The initialization corollary of A31r applies.
Indeed the lower residues pair integrally with every integral
\(F^3\) test, not just the primitive tests, and converge by
(A31t.5).  The degree-two Gysin component has zero product
with such a test on a fourfold.
Full integral Serre duality therefore makes the lower image
\(\beta_0\) of \(a_0\) integral in \(\Lambda_R\), and its
reduction modulo \(\pi^5\) is the forgotten class of the
actual bounded supported cocycle just constructed.
This is not a claim that the full comparison class is integral.

\paragraph{3. Three closed boundaries with a moving pole correction.}
For \(j=0,1,2\), we maintain current precision \(5-j\),
one-form divisibility \(\pi^{4-j}\), and the function bound
\[
       M_8^0+\pi^{3-j}M_{11}^0+\pi^{4-j}M_{17}^0.
\tag{A31t.8}
\]
Modulo \(\pi\) the cocycle has only a closed function component
of total pole at most nine.
Since \(9<4p=12\), the small-pole primitive test makes its
class zero in \(\mathbb H^2(C_9)\).
The closed-summand injection of A31p then gives a genuine
Cech one-cochain \(b_j\in Z_9\) whose boundary is this layer.

A closed \(Z_9\) fraction has a Frobenius root of total normal
pole at most three.
On each affine intersection choose an integral lift of its root
in the local module
\[
             \mathcal Ext^2(\mathcal O/I_S^2,\mathcal O)
\tag{A31t.9}
\]
along a local smooth formal extension of the special support,
and take its actual cube.
This gives an actual cochain \(\widehat b_j\) with differential
divisible by \(3\).
In any common graph chart its bound through precision five is
\[
                        M_8^0+\pi^3M_{11}^0.
\tag{A31t.10}
\]
For completeness, an order-one graph or frame discrepancy
changes the root by \(\pi\) times a fraction with one higher
normal pole.  Cubing modulo \(3\) puts this term in order
\(\pi^3\) and pole at most twelve.
The second root discrepancy has order \(\pi^2\), whose cube
is \(\pi^6=0\) at the retained precision.
The expansion of inverse normal parameters has integral
coefficients and requires no factorial division.
Changing a representative by a one-denominator fraction has
no local-cohomology effect after cubing modulo \(3\), because
all mixed terms are divisible by \(3\).
This proves (A31t.10) under restriction and Cech boundary,
without a global smooth support or constant Frobenius twist
through precision five.

Subtract the actual total boundary \(D\widehat b_j\) and
divide the retained cochain by \(\pi\).
Its one-form part is unchanged before division: the derivative
of \(\widehat b_j\) is zero at current precision \(5-j\).
The local flat negative-monomial bases and their saturated
pole quotients give exactly (A31t.8) with \(j\) replaced by
\(j+1\).
The first correction in (A31t.10) is no earlier than the
displayed order \(3-j\), so the weighted bound is preserved.

At the ordinary level the rational full class is
\(a_{j+1}=a_j/\pi\).
The boundary does not change it.
The forgotten special class of \(\beta_j\) is zero, since
the finite supported special layer is a genuine boundary.
Freeness gives \(\beta_j/\pi\in\Lambda_R\).
Multiplication by \(\pi\) from
\(\Lambda_R/\pi^{4-j}\) to \(\Lambda_R/\pi^{5-j}\) is
injective, so the new finite supported cocycle forgets to
the reduction of exactly this divided ordinary class.
Thus the required ordinary invariant, not merely the primitive
periods, is maintained at all three steps.

\paragraph{4. The first nonzero ambient layer.}
After these steps the precision is two, the one-form component
starts at order one, and
\[
                  \kappa_3\in M_{11}^0+\pi M_{17}^0,
                     \qquad \eta_3\in\pi M_3^1
                                      \pmod{\pi^2}.
\tag{A31t.11}
\]
Its special closed-function layer can have pole twelve.
The small-pole test is not applicable to this layer.

Apply A31r with \(M=18,n=2\).
All its hypotheses have been maintained: \(a_3\) is an actual
rational ordinary class with zero primitive periods;
\(\beta_3\) is integral; and (A31t.11) is its actual bounded
finite supported representative.
The inequality \(2\leq\min(p,e)\) holds.
A31r gives an actual ambient class
\(b\in H^4_{\mathrm{dR}}(\mathcal X/R)\), a new full class
\[
                     a_4=(a_3-\mathcal\kappa^*b)/\pi,
\tag{A31t.12}
\]
and a supported cocycle over \(k\) with bound \(C_{18}\).
Its ordinary lower image is the integral image of exactly
(A31t.12), and all its primitive periods are zero.
The correction is a closed ambient representative plus an
actual closed boundary at precision two.
Consequently its one-form component is exactly \(\eta_3/\pi\);
the edge (A31t.7) has not been changed.

A31n at \(M=18\) now says that this edge is zero in
\(H^1(Q_{18})\).
The A31p Cartier injection implies \(o_1=0\).
This forces a smooth embedded lift \(S_2\subset\mathcal B_2\).

\paragraph{5. Support induction and actual classes.}
Return to the original Filtration hypothesis on \(w\).
With the supplied \(S_2\), the A31l interval
\[
                       (p-1)2=4<e=5<p\,2=6
\]
forces \(S_3\).
This is the initial order
\(\lfloor e/(p-1)\rfloor+1=3\) required by \cite[Theorem~15.36]{TomeIIB}.
That theorem extends the support to all orders and algebraizes
it, contradicting the geometric nonliftability of \(S\).
The ambient subtraction in (A31t.12) has not changed the
original hypothesis used for this final support induction.

For the explicit A14 surface, all conditions imposed on \(B\)
are nonempty opens of the constrained parameter space.
Intersecting them with the closed-point selection of \cite[Theorem~15.1]{TomeIIB} gives
actual axes with \(A_B=\mathbf Qw\), and \cite[Proposition~15.14]{TomeIIB} supplies the
positive nonzero line.
The common-realization kernel of A18b/c identifies a proposed
rational cycle-class lift with the same canonical primitive
crystalline class even if its special cycle representative is
different.  Such a lift would put \(w\) in \(F^2\), which was
just excluded.  Filtration membership is unchanged by testing
after a finite extension of the generic field of a fixed
model, by faithful base change of the Hodge filtration.
This proves the class-level assertion for the stated models.
\end{proof}

\paragraph{Scope.}
This excludes the next genuine ramification case \(p=3,e=5\)
for the existing A14 classes, hence all \(e\leq5\)
in characteristic three.
It does not assert an arbitrary scaled initial-support
threshold at \(e=5m\), since the ambient-removal step would then
require its own precision check.
For higher \(e\), further closed layers and, eventually,
additional leading Cartier weights must be analyzed.

The result is an obstruction in approach~(a) for the primitive
axis term.  It is neither a proof of the sign for every axis nor
a product-form assertion.

\section{Higher Cartier filtrations and bounded normal-obstruction detection}\label{sec:b44}
\label{sec:c44-a31u}

\paragraph{Scope.}
This is a statement about the special-fibre supported de Rham complex.
It repairs the failure of a naive pure $p^a$-power normal formula when
$a\geq2$.  It does not construct an actual ramified comparison at a new
precision, lift a global ambient supported section, or justify an
unbounded sequence of ambient removals.  Those are separate requirements.
In particular the sufficiently-high-degree hypothesis in A31n still
depends on its fixed pole bound.

\begin{proposition}[A31u: higher Cartier detection]\label{res:A31u}
Let $k=\overline{\mathbf F}_p$, $p>2$, let $S$ be a smooth integral
projective surface in an abelian sixfold $X$, and let $H$ be ample.
For every sufficiently large $t$, there is a nonempty open of smooth
genuine axes $B\subset X$ containing $S$, cut out by two members of
$|H^t|$, with the following properties.  Put
\[
 I=I_{S/B},\quad N=N_{S/B},\quad
 M_m^i=\mathcal Ext_B^2(\mathcal O_B/I^m,\Omega_B^i),\quad
 \mathscr M^i=\mathcal H_S^2(\Omega_B^i)=\bigcup_mM_m^i.
\tag{A31u.1}
\]
Write $\nu=[dx\wedge dy/(xy)]$ for the canonical fundamental
fraction of $S$, and let
\[
 j:N\longrightarrow M_1^1,\qquad
 (a,b)\longmapsto
       [a\,dy/(xy)-b\,dx/(xy)]
\tag{A31u.2}
\]
be the ordinary contraction.  The formulas are independent of the
choice of the two regular normal parameters and their local lifts.

\begin{enumerate}
\item For every $m\geq1$,
\[
                 H^0(B,M_m^2)=k\nu.
\tag{A31u.3}
\]
Consequently every coherent subsheaf of $\mathscr M^2$ whose sections
are locally exact supported two-forms has no global sections.

\item For every $m\geq1$, the map
$H^1(S,N)\to H^1(B,M_m^1)$ induced by $j$ is injective.
For every $m\geq2$, the map
\[
            H^1(S,N)\xrightarrow{\ d j\ }H^1(B,M_m^2)
\tag{A31u.4}
\]
is also injective.  The second map is interpreted after Frobenius
pushforward, so that it is a morphism of coherent modules on the
Frobenius twist; its assertion on cohomology is equivalently an
assertion about the underlying additive groups.

\item Use the supported Cartier isomorphism to define
$\mathscr Z_a^1\subset\mathscr M^1$ and $\mathscr B_a^1\subset
\mathscr Z_a^1$ recursively, with
$\mathscr Z_0^1=\mathscr M^1$, $\mathscr B_0^1=0$,
$\mathscr Z_1^1=\ker d$, $\mathscr B_1^1=\operatorname{im}d$, and
\[
 C^{-1}(\mathscr Z_{a-1}^1)=\mathscr Z_a^1/\mathscr B_1^1,
 \qquad
 C^{-1}(\mathscr B_{a-1}^1)=\mathscr B_a^1/\mathscr B_1^1.
\tag{A31u.5}
\]
The sheaves on the right of a Cartier map are on the corresponding
field twist.  Fix $M\geq2$ and set
\[
 \begin{split}
 Q_M&=M_M^1/dM_{M-1}^0,\\
 K_{0,M}&=Q_M,\qquad
 K_{a,M}=(\mathscr Z_a^1\cap M_M^1)/dM_{M-1}^0
                    \quad(a\geq1).
 \end{split}
\tag{A31u.6}
\]
For every $a\geq1$, the inclusion gives an injection
\[
                  H^1(B,K_{a,M})\hookrightarrow H^1(B,Q_M).
\tag{A31u.7}
\]
It is important that the denominator in (A31u.6) is the indicated
bounded exact-form sheaf; it is not silently replaced by the
intersection with all unbounded exact forms.
\end{enumerate}

These assertions hold on one open simultaneously for every finite
$m,M,a$.  Suppose, in addition, that an actual bounded one-form edge
$\eta$ is represented in $K_{a,M}$ and that its image in $H^1(Q_M)$
is zero.  If, on the $a$-th field twist, its representative satisfies
\[
                    d C^a\eta=\lambda\,d j(o),
                    \qquad \lambda\in k^*,\quad
                    o\in H^1(S^{(a)},N^{(a)}),
\tag{A31u.8}
\]
as a cohomology identity in some finite supported two-form module,
then $o=0$.  In (A31u.8) an identity of actual Cech cocycles suffices.
The hypothesis that the bounded edge really lies in $K_{a,M}$,
and the stated identity after Cartier, must be verified for an
application; they are not inferred merely from a pole estimate.
\end{proposition}

\begin{proof}
\textit{1. One ample-conormal open and the pole filtration.}
Apply the uniform twisted-vanishing and geometric construction of
A31p with the finite collection
\[
                         \mathcal O_S,\quad\Omega_S^1,
                         \quad\Omega_S^2.
\tag{A31u.9}
\]
Thus $N^*\otimes A^{-c}$ is ample for a fixed sufficiently large
$c$, and
\[
 H^0(S,R(N)\otimes\Omega_S^i)=0\quad(i=0,1,2)
\tag{A31u.10}
\]
for every positive-degree homogeneous polynomial representation
$R$ of $\operatorname{GL}_2$.  All field twists have the same
vanishing.  Only this fixed collection is used, regardless of
the subsequent pole bound or number of Cartier operations.

The regular-ideal pole filtration has exact associated quotients
\[
 M_m^i/M_{m-1}^i
   =\det N\otimes\Gamma^{m-1}N\otimes\Omega_B^i|_S,
                 \qquad M_0^i=0.
\tag{A31u.11}
\]
This follows by dualizing the homogeneous normal ideal quotients:
the dual of $\operatorname{Sym}^{m-1}N^*$ is the divided power
$\Gamma^{m-1}N$, including when $p$ divides a factorial.
The conormal filtration of $\Omega_B^2|_S$ has factors
$\Lambda^jN^*\otimes\Omega_S^{2-j}$, for $j=0,1,2$.
The corresponding factors in (A31u.11) are
\[
 \begin{array}{c|c|c}
 j&\text{factor}&\text{polynomial degree in }N\\ \hline
 0&\det N\otimes\Gamma^{m-1}N\otimes\Omega_S^2&m+1\\
 1&N\otimes\Gamma^{m-1}N\otimes\Omega_S^1&m\\
 2&\Gamma^{m-1}N&m-1.
 \end{array}
\tag{A31u.12}
\]
Here $\det N\otimes N^*=N$ is the canonical rank-two
identification.  The only degree-zero factor is $m=1,j=2$.
It is an actual submodule $\mathcal O_S\nu\subset M_1^2$,
coming from $\Lambda^2N^*\subset\Omega_B^2|_S$; it is not
merely a factor in an abstract associated graded object.
Every remaining factor has no global sections by (A31u.10).
The finite filtration therefore proves
$H^0(M_m^2)=H^0(\mathcal O_S\nu)=k\nu$ for every $m$.

The supported Cartier operator sends $\nu$ to the nonzero
fundamental fraction on the twist.  Thus no nonzero multiple of
$\nu$ is locally exact.  A global section of a coherent locally
exact two-form subsheaf lies in some finite $M_m^2$, because its
support is quasi-compact.  By (A31u.3) it is a multiple of $\nu$,
and hence is zero.  This proves the last assertion in part 1.

\textit{2. The ordinary and differentiated normal contractions.}
The conormal submodule of $M_1^1=\det N\otimes\Omega_B^1|_S$
is exactly the image $jN=\det N\otimes N^*$.  Its quotient is
$\det N\otimes\Omega_S^1$.  All higher pole factors for
one-forms have positive polynomial degree.  Consequently
\[
                         H^0(M_m^1/jN)=0
\tag{A31u.13}
\]
by (A31u.10), which proves the first injection in part 2.

For the differentiated assertion one must check the actual
leading-pole cancellation.  In normal coordinates, with local
lifts of $a,b$, differentiation of (A31u.2) gives
\[
 d j(a,b)=
 \left[\frac{da\wedge dy-db\wedge dx}{xy}
       -\frac{a\,dx\wedge dy}{x^2y}
       -\frac{b\,dx\wedge dy}{xy^2}\right].
\tag{A31u.14}
\]
Changing a lift by a member of $I$ does not change the original
one-form in local cohomology, and therefore does not change its
differential.  Modulo $M_1^2$, the last two fractions give
minus the identity onto the conormal two-form submodule
\[
 N=\det N\otimes N\otimes\Lambda^2N^*
                           \subset M_2^2/M_1^2.
\tag{A31u.15}
\]
The terms involving $da,db$ have pole at most two after normal
representatives are chosen, and (A31u.15) is intrinsic under a
change of normal frame.

Let $J$ be the inverse image of the submodule (A31u.15) in
$M_2^2$.  The exact sequence
\[
                       0\longrightarrow M_1^2
                         \longrightarrow J
                         \longrightarrow N\longrightarrow0
\tag{A31u.16}
\]
splits as coherent modules after Frobenius pushforward: the
section is $-d j$, and its composition with the last arrow is
the identity.  Frobenius pushforward makes $d j$ linear,
since $d(f^p\omega)=f^p d\omega$.
This is an actual splitting of (A31u.16), not an inference from
equal ranks in its associated graded.
It follows that $F_*M_2^2/dj(F_*N)$ has a filtration beginning
with $F_*M_1^2$, followed by the quotient of
$F_*(M_2^2/M_1^2)$ by the indicated $F_*N$ submodule.
All factors of that quotient have positive polynomial degree.
The same holds for the additional factors at every $m>2$.
Within $F_*M_1^2$ the sole degree-zero part remains $F_*\mathcal
O_S\nu$.  Therefore
\[
 H^0\bigl(F_*M_m^2/dj(F_*N)\bigr)=k\nu,
\tag{A31u.17}
\]
and every one of these sections lifts to the global fraction
$\nu$ in $F_*M_m^2$.  The long exact cohomology sequence now
gives the injection (A31u.4).

\textit{3. Supported Cartier and finite bounds.}
The ordinary Cartier isomorphism is natural under localization.
For the regular two-generator support ideal, local cohomology
of every locally free de Rham or Cartier-cohomology sheaf is
concentrated in degree two.  The two spectral sequences for
the support Cech complex and the de Rham complex therefore
give the supported Cartier isomorphism
\[
 \mathcal H^i(\mathscr M^\bullet)
                  \simeq\mathscr M^i_{B^{(1)}}.
\tag{A31u.18}
\]
Iterating its cycles-and-boundaries definition gives (A31u.5)
and $C^a:\mathscr Z_a^1/\mathscr B_a^1\simeq
\mathscr M^1_{B^{(a)}}$.  This is the supported version of
the higher Cartier filtration; it does not identify
$\mathscr Z_a^1/\mathscr B_1^1$ with the final target.

Cartier does not increase the finite normal pole bound.
For example a surviving normal term
$x^{-i}y^{-j}dx$ has $i\equiv1\pmod p$ and $j\equiv0\pmod p$,
and is sent to a term with denominator total
$(i+j-1)/p+1\leq i+j$.
A surviving tangent term has both normal exponents divisible
by $p$, and their total is divided by $p$.
These formulas are checked on the usual etale-coordinate
de Rham decomposition and commute with passage to local
cohomology.  Differentiation raises total normal pole by at
most one.  Thus every image used below is contained in a
finite supported two-form module, for example in $M_{M+1}^2$
on the appropriate twist.  No unbounded inverse is used.

For $a=1$, the quotient $K_{0,M}/K_{1,M}$ is the image of
$d:M_M^1\to\mathscr M^2$.
For $a>1$, the quotient $K_{a-1,M}/K_{a,M}$ is the image of
\[
                 d C^{a-1}:K_{a-1,M}
                          \longrightarrow\mathscr M^2_{B^{(a-1)}}.
\tag{A31u.19}
\]
This map is defined because the previous Cartier iterates are
closed, and it kills the bounded exact denominator in
(A31u.6).  Its kernel is exactly $K_{a,M}$ by definition.
Each image consists of locally exact supported two-forms,
so part 1, on the field twist, gives
\[
                         H^0(K_{a-1,M}/K_{a,M})=0.
\tag{A31u.20}
\]
The long exact sequences give injections
$H^1(K_{a,M})\hookrightarrow H^1(K_{a-1,M})$.
Their composite is (A31u.7).

Finally a class satisfying the hypotheses of (A31u.8) is zero
already in $H^1(K_{a,M})$.  Applying the defined sheaf map
$dC^a$ makes its image zero in supported two-form cohomology.
The injection (A31u.4), on the $a$-th field twist, implies
$\lambda o=0$, hence $o=0$.  This completes the proof.
\end{proof}

\paragraph{The actual radial numerators.}
The local identity relevant to an eventual application can be
proved without a divided-power or ramification assertion.
Let $a,b$ be displacement functions and, for $n\geq1$, put
\[
 \begin{split}
 B_n(a,b)={}&(a\,dy-b\,dx)
       \sum_{i+j=n-1}\frac{(-a)^i(-b)^j}{x^{i+1}y^{j+1}}\\
 &+(a\,db-b\,da)
       \sum_{i+j=n-2}\frac{(-a)^i(-b)^j}{x^{i+1}y^{j+1}},
 \end{split}
\tag{A31u.21}
\]
where the second sum is empty for $n=1$.
These are the numerators of the radial transgression
$\sum_{n\geq1}z^n B_n/n$ for the displacement $(za,zb)$.
Expanding
$d\log(x+za)\wedge d\log(y+zb)$, including the terms $da,db$,
shows $dB_n=n\nu_n$, with $\nu_n$ its degree-$n$ two-form
coefficient.  In characteristic $p$, $B_{pn}$ is therefore
closed.  Direct monomial Cartier calculation gives
\[
                             C(B_{pn})=B_n.
\tag{A31u.22}
\]
For the $dy$ terms the surviving indices satisfy
$i+1\equiv0\pmod p$ and $j\equiv0\pmod p$;
for the $dx$ terms they satisfy $i\equiv0\pmod p$ and
$j+1\equiv0\pmod p$.
For the $db$ and $da$ terms both normal denominator exponents
are divisible by $p$, and the respective coefficient exponent
of $b$ or $a$ is $-1$ modulo $p$.
Dividing those exponents by Cartier gives exactly the two
sums for $B_n$.  This computation can be made in the universal
polynomial ring in $a,b$ with $x,y$ inverted, using the standard
de Rham monomial decomposition, and then pulled back; it does
not assume that the displacement coefficients are constant.

In particular
\[
                  B_{p^a}\in\mathscr Z_a^1,
                       \qquad C^a(B_{p^a})=j(a,b).
\tag{A31u.23}
\]
If a leading edge is an actual cocycle whose local expression
is $\lambda B_{p^a}+\mu B_{p^{a+1}}$, its local expression
after $dC^a$ is $\lambda^{1/p^a}d j(a,b)$: the higher term
becomes the closed form $B_p$ and disappears under $d$.
This observation is useful also when two adjacent leading
weights tie.  To invoke (A31u.8), actual global descent and
the effect of preceding closed-layer or ambient corrections
must still be checked.

\paragraph{Why the pure-power replacement fails at the next level.}
For clarity, consider instead the shorter expression
\[
 \xi_q(a,b)=a^q\frac{dy}{x^q y}
                    -b^q\frac{dx}{x y^q},\qquad q=p^a.
\tag{A31u.24}
\]
Take $a=0,b=1$ and the constant shear $x'=x+y,y'=y$.
The transformed vector is $(1,1)$, and in local cohomology the
change is
\[
 D_q=\sum_{j=1}^{q-1}(-1)^j
       \left(-\frac{dx}{x^{j+1}y^{q-j}}
                    +\frac{dy}{x^j y^{q-j+1}}\right).
\tag{A31u.25}
\]
The terms with $p\nmid j$ are
$d((-1)^j/(j x^j y^{q-j}))$.
For $q=p$ this makes $D_p$ exact, but $D_p$ is nonzero as an
ordinary supported one-form.  For $q=p^a$, $a\geq2$, the
remaining terms with $p\mid j$ have Cartier image
\[
                              C([D_{p^a}])=D_{p^{a-1}}\ne0.
\tag{A31u.26}
\]
Thus $D_{p^a}$ is not exact.  Cartier here has target the
ordinary one-form sheaf; an exact but nonzero form in that
target is still nonzero.  The naive pure-power expressions
therefore do not define a normal-line map into $Q_M$ at
level $a\geq2$.  Formula (A31u.21) and the higher filtration
retain precisely the additional terms that this replacement
would lose.  This is a method boundary, not a geometric
counterexample to a lifting assertion.

For a first displacement of order one, the one-contraction
valuation is $n-e v_p(n)$.  Its minimum occurs at powers
$n=p^a$, with values $p^a-ae$.  The difference between
successive values is $p^a(p-1)-e$.
Hence the first tie of the $p$ and $p^2$ terms is exactly
$e=p(p-1)$, including $p=3,e=6$.
Beyond that point the problem is not merely the removal of
more closed functions: the leading one-form itself enters
the higher Cartier filtration.

\paragraph{Sources.}
The higher cycles and boundaries and the iterated Cartier
operation are those of \cite[\S2.3, (2.3.1)--(2.3.3)]{IllusieAst63}.
The supported passage is proved above with the local Cartier
theorem and the support spectral sequences of A31h.
The normal-pole, global-section, leading-pole splitting and
radial numerator calculations of this section are given here;
no theorem about a ramified global comparison is attributed
to that source.

\paragraph{Scope.}
This is an auxiliary detection statement for approach~(a).
It is a de Rham and Cartier calculation on the special fibre,
not a proof of the lifting or sign assertion in general, and it
says nothing new about the product-form condition~I or
semisimplicity in \cite[cote~16, scan~049]{GrothCote16}.

\section{Formal Cartier saturation and the remaining uniformity issue}\label{sec:b45}
\label{sec:c44-a31v}

\paragraph{Scope.}
This diagnostic separates a finite-dimensional colimit from the
individual finite-pole groups.  It supplies a sufficient finite
test for colimit edges on one fixed axis, but does not prove that
this test holds there.  In particular it does not replace the
degree threshold depending on \(M\) in A31n by a uniform one.

\begin{proposition}[A31v: a finite colimit under ample conormal]\label{res:A31v}
Let \(B\) be a smooth projective fourfold over an algebraically
closed field \(k\) of characteristic \(p>0\), and let
\(S\subset B\) be a smooth surface with ample conormal bundle
\(N_{S/B}^*\).
Use the supported sheaves
\[
 M_a^b=\mathcal Ext_B^2(\mathcal O_B/I_S^a,\Omega_B^b),
 \qquad
 C_M=[M_{M-1}^0\xrightarrow d M_M^1],
 \qquad Q_M=\operatorname{coker}d .
\tag{A31v.1}
\]
Take filtered colimits over finite \(M\), and put
\[
 C_\infty=[\mathcal H_S^2(\mathcal O_B)
                 \xrightarrow d\mathcal H_S^2(\Omega_B^1)],
 \quad Z_\infty=\ker d,\quad Q_\infty=\operatorname{coker}d.
\tag{A31v.2}
\]
Then
\[
                  \mathcal E_B:=H^1(Q_\infty)
                         =\operatorname*{colim}_M H^1(Q_M)
\tag{A31v.3}
\]
is finite-dimensional.
This assertion does not say that every \(H^1(Q_M)\) maps
injectively into the colimit, or that the groups \(H^1(Q_M)\)
have stabilized.
\end{proposition}

\begin{proof}
\leavevmode\par
Write \(F:B\to B^{(1)}\) for relative Frobenius and put
\[
 B_B^1=\operatorname{im}(d:F_*\mathcal O_B\to F_*\Omega_B^1),
 \qquad E=F_*\Omega_B^1/B_B^1 .
\tag{A31v.4}
\]
Both \(B_B^1\) and \(E\) are vector bundles on \(B^{(1)}\).
In etale coordinates this follows from the tensor product
of the one-variable Cartier complexes with basis
\(1,z,\ldots,z^{p-1}\).
The two exact sequences of locally free sheaves are
\[
 0\to\mathcal O_{B^{(1)}}\to F_*\mathcal O_B\to B_B^1\to0,
 \qquad
 0\to B_B^1\to F_*\Omega_B^1\to E\to0.
\tag{A31v.5}
\]

Local cohomology with support in a smooth codimension-two
immersion is concentrated in degree two on each locally free
sheaf.  Apply it to (A31v.5).
The first sequence identifies the image of the supported
differential with \(\mathcal H^2_{S^{(1)}}(B_B^1)\);
the second identifies its cokernel.  Thus, with Frobenius
pushforward understood,
\[
 Z_\infty=\mathcal H^2_{S^{(1)}}(\mathcal O_{B^{(1)}}),
 \qquad
 Q_\infty=\mathcal H^2_{S^{(1)}}(E).
\tag{A31v.6}
\]
In particular
\[
                  H^1(Q_\infty)=H^3_{S^{(1)}}(B^{(1)},E).
\tag{A31v.7}
\]

Here is a direct finite-duality proof that this group is finite.
Let \(S_a\) be the \(a\)-th ordinary ideal-power thickening of
\(S^{(1)}\) in \(B^{(1)}\).
The definition of sections with support, applied to an
injective resolution, gives
\[
 H^3_{S^{(1)}}(B^{(1)},E)
     =\operatorname*{colim}_a
          \operatorname{Ext}^3_{B^{(1)}}(\mathcal O_{S_a},E).
\tag{A31v.8}
\]
Filtered colimits are exact, so this uses no formal-algebraization
claim.
Finite Serre duality on the smooth projective fourfold gives
compatible perfect pairings
\[
 \operatorname{Ext}^3_{B^{(1)}}(\mathcal O_{S_a},E)^*
        \simeq
 H^1\!\left(S_a,(E^*\otimes\omega_{B^{(1)}})|S_a\right).
\tag{A31v.9}
\]
For example one obtains this by applying Serre duality to
\(\mathcal O_{S_a}\otimes E^*\otimes\omega_{B^{(1)}}\);
all sheaves at this finite stage are coherent.

Set \(G=(E^*\otimes\omega_{B^{(1)}})|S^{(1)}\) and
\(P=N_{S^{(1)}/B^{(1)}}^*\).
The graded layers of the right-hand side of (A31v.9) are
\(G\otimes\operatorname{Sym}^aP\).
Since \(P\) is ample, the tautological line bundle on
\(\mathbf P(P)\) is ample.
The projective-bundle formula and Serre vanishing give
\[
 H^i(S^{(1)},G\otimes\operatorname{Sym}^aP)=0
                      \qquad(i>0,\ a\gg0).
\tag{A31v.10}
\]
No Kodaira vanishing or characteristic-zero lifting is used.
The exact thickening sequence therefore makes
\[
 H^1(S_{a+1},(E^*\omega)|S_{a+1})
       \longrightarrow H^1(S_a,(E^*\omega)|S_a)
\tag{A31v.11}
\]
an isomorphism for all sufficiently large \(a\): its adjacent
terms are precisely the \(H^1\) and \(H^2\) in (A31v.10).
Dualizing shows that the direct system in (A31v.8) is eventually
constant and finite-dimensional.

Finally, after Frobenius pushforward all finite-pole sheaves
are quasi-coherent on finite thickenings of \(S^{(1)}\).
Their union is the corresponding local-cohomology sheaf.
Filtered colimits commute with cokernels, and cohomology on
the quasi-compact separated scheme \(B^{(1)}\) commutes with
these filtered colimits.
This proves both the identity and the finiteness in (A31v.3).
It proves stabilization of the particular Ext system in
(A31v.8), not of the differently filtered groups \(H^1(Q_M)\).
\end{proof}

\begin{lemma}[The finite-pole quotients need not inject]
Even locally in smooth coordinates the maps
\(Q_M\to Q_{M+1}\) need not be injective.
\end{lemma}
\begin{proof}
Take etale tangent and normal coordinates \(t,z,x,y\), with
\(S=(x,y)\), and put \(M=2p-1\).
The function
\[
                  \theta=\frac{t}{x^py^p}
\]
has total pole \(2p\), one beyond the old function bound.
Its differential is
\[
                         d\theta=\frac{dt}{x^py^p}.
\tag{A31v.12}
\]
This lies in the old one-form bound \(M_M^1\).
It is not the derivative of a function of total pole at most
\(2p-1\): a tangent derivative preserves normal pole, and a
normal derivative has a \(dx\) or \(dy\) component.
In the negative-normal-monomial basis there can therefore be
no \(dt\,x^{-p}y^{-p}\) term from such a function.
Its class in \(Q_{2p-1}\) is nonzero.
The same class is zero in \(Q_{2p}\), where \(\theta\) is allowed.
This is a sheaf-level counterexample; it does not assert that
every such local class gives a nonzero global \(H^1\) class.
\end{proof}

\begin{proposition}[A sufficient finite test for colimit edges]
Suppose now \(S\subset B\subset X\) is an axis as in A31n,
and its conormal is ample.
Let \(P_B\) denote its finite-dimensional primitive \(F^3\)
test space.
Let
\[
 \Pi_M:\mathbb H^2(C_M)\longrightarrow P_B^*
\tag{A31v.13}
\]
be the period map, and define
\[
 W_M=\operatorname{im}\left(
        H^2(Z_M)\to\mathbb H^2(C_M)\xrightarrow{\Pi_M}P_B^*
                         \right).
\tag{A31v.14}
\]
There is a finite integer \(M_0=M_0(B,S)\) such that
\[
 W_M=W_\infty\quad(M\geq M_0),\qquad
 H^1(Q_{M_0})\twoheadrightarrow \mathcal E_B.
\tag{A31v.15}
\]
If the annihilator conclusion of A31n holds for this fixed
axis at this finite bound \(M_0\), then the induced colimit
map
\[
                    \overline\Pi_\infty:
                  \mathcal E_B\longrightarrow P_B^*/W_\infty
\tag{A31v.16}
\]
is injective.

If in addition the A31p injection of the ordinary and first
Cartier normal summands holds for every finite \(M\geq p\), these
summands inject into \(\mathcal E_B\).
Under the stated finite-testing hypothesis, any finite
supported class whose edge is a nonzero vector in one of
these summands has a nonzero primitive period.
\end{proposition}

\begin{proof}
The \(W_M\) form an increasing family of subspaces of the
fixed finite-dimensional vector space \(P_B^*\); hence they
eventually stabilize.
By (A31v.3), choose finitely many representatives of a basis
of \(\mathcal E_B\) in finite groups \(H^1(Q_M)\).
A single larger \(M_0\geq p\) contains all of them and is past the
stabilization index of \(W_M\).
This proves (A31v.15) without assuming injectivity of any
finite-pole transition map.

All \(Z_M\), and their filtered union \(Z_\infty\), have
cohomology in degrees at most two: the finite sheaves are
supported on a surface and cohomology commutes with the
filtered union.
The truncation triangle for \(C_\infty\) thus gives the
right-exact sequence
\[
 H^2(Z_\infty)\longrightarrow\mathbb H^2(C_\infty)
                       \longrightarrow\mathcal E_B\longrightarrow0.
\tag{A31v.17}
\]
Period maps commute with the filtered union.
Quotienting their target by \(W_\infty\) makes (A31v.16)
well-defined.

Let \(v\in\mathcal E_B\) have zero image in (A31v.16).
Choose \(v_0\in H^1(Q_{M_0})\) mapping to \(v\).
Since \(H^3(Z_{M_0})=0\), choose a lift
\(\gamma_0\in\mathbb H^2(C_{M_0})\).
Its period lies in \(W_\infty=W_{M_0}\).
Subtract the image of a class of \(H^2(Z_{M_0})\) with
that period.
The resulting class has zero primitive periods at the same
finite bound \(M_0\).
The A31n annihilator assertion at that bound says that its
edge in \(H^1(Q_{M_0})\) is zero.
Subtracting a closed class did not change the edge, so
\(v_0=0\), and hence \(v=0\).

For the last assertion, A31p injects the original normal
summands into every \(H^1(Q_M)\), compatibly with all transition
maps.  A nonzero vector cannot become zero in the filtered
colimit, since that would mean that it was already zero at
some finite stage.
Injectivity of (A31v.16) then makes its period nonzero modulo
\(W_\infty\), and in particular nonzero in \(P_B^*\).
This argument concerns the original summands, not every
possible nonzero edge at an arbitrary finite pole bound.
\end{proof}

\begin{lemma}[Why the original ambient Serre argument is not uniform]
The positive-twist Serre vanishings in A31n cannot in general
hold for every ideal power with a fixed axis degree, even when
the axis is chosen in the A31p ample-conormal open.
\end{lemma}
\begin{proof}
Take \(X=U\times V\), where \(U\) is an abelian surface and
\(V\) an abelian fourfold, and \(S=U\times\{0\}\).
Choose very ample \(H_U,H_V\), put \(H=H_U\boxtimes H_V\), and let
\(J=I_{S/X}\).
For fixed positive integers \(t,u\), put \(A=H^{tu}\).
The \(s\)-th ambient thickening is
\(U\times\operatorname{Spec}(\mathcal O_{V,0}/\mathfrak m^s)\).
The \(V\)-line bundle is trivial on this local Artin scheme,
whose length is
\(\binom{s+3}{4}\).
Consequently
\[
 h^0(X,A\otimes\mathcal O_X/J^s)
       =h^0(U,H_U^{tu})\binom{s+3}{4}.
\tag{A31v.18}
\]
The exact sequence of \(J^sA\) implies
\[
 h^1(X,J^sA)\geq
       h^0(U,H_U^{tu})\binom{s+3}{4}-h^0(X,A).
\tag{A31v.19}
\]
The right side tends to infinity.
This estimate does not even require vanishing of \(H^1(X,A)\).
For \(p>2\) and sufficiently large fixed \(t\), A31p supplies smooth
genuine axes containing this \(S\) with ample conormal, but
the ambient groups in (A31v.19) are independent of the
choice of axis.
Thus that open condition cannot make these particular
Serre vanishings uniform in \(s\).
This is a limitation of the proof input, not a counterexample
to uniform primitive period detection.
\end{proof}

\paragraph{Sources.}
The cohomology of filtered colimits is \cite[Tag~07TB]{Stacks}.
The finite Serre duality used in (A31v.9) is
\cite[Tag~0FVU, Lemmas~48.27.1(5),(7) and~48.27.5,
Remark~48.27.2]{Stacks}.  For (A31v.10), the projective-bundle
argument is also \cite[Theorem~6.1.10, (i)$\Rightarrow$(ii)]{LazarsfeldII},
valid in every characteristic by \cite[Remark~6.1.17]{LazarsfeldII}.
The supported Cartier and finite ideal-power Ext calculations are
those of A31i, A31n and A31p, written out again above in the form
needed.

\paragraph{Programme boundary.}
The integer \(M_0\) in (A31v.15) depends on the fixed axis.
A31n proves its hypothesis when the axis degree is sufficiently
large for a \emph{previously fixed} bound.
The argument here does not compare that degree threshold with
the unknown \(M_0(B,S)\), and therefore does not exhibit an axis
satisfying the sufficient finite test.
It also does not assert stabilization or injectivity of all
finite groups \(H^1(Q_M)\).

This identifies a precise finite saturation issue inside
approach~(a); it gives no further range of ramification and no
sign conclusion for all axes.  No countable intersection of
nonempty opens is assumed to have an
\(\overline{\mathbf F}_p\)-point.

\paragraph{Relation to Question~\ref{q:axis}.}
The remaining test belongs to approach~(a).  The argument uses
coherent local cohomology, Cartier theory and finite duality.
It gives neither the sign for every axis nor a new product-form
condition~I for \cite[cote~16, scan~049]{GrothCote16}.

\section{Rigid Gysin transport beyond the first ramification range}\label{sec:b46}
\label{sec:rigid-gysin}

The canonical rational comparison exists at arbitrary ramification.
What remains in extending A31f is the calculation of its supported
descent representative and the detection of its new closed terms by
primitive periods.  This section does not prove nonliftability at
$p=3,e\geq3$.

\paragraph{Sources.}
In \cite{Petrequin2003}, Lemma~3.4 gives convergent logarithms over a
general coefficient DVR; Proposition~3.9 the supported Cech cocycle;
Proposition~3.10 and Lemma~3.12 independence of the choices and of the
embedding; Proposition~3.15 scalar extension.  Remark~3.16 and \S5.1
there then fix a Cohen ring, and Theorem~5.23 and
Corollaries~5.29--5.30 compare Chern classes; Theorem~5.22 there cites
an unpublished letter of 1990 for its underlying comparison.
Propositions~2.8 and~6.6 identify the supported divisor class with the
Gysin image of~$1$, and Lemma~7.1 treats composition of regular
immersions and transverse products.

For the underlying comparison one can instead use \cite{Berthelot1997}:
its Propositions~1.8--1.9 prove scalar extension and the
rigid--crystalline comparison, its Theorem~3.8 allows any complete
mixed-characteristic DVR, and its \S\S5.2--5.4, with Lemma~5.3,
construct the Gysin map from the algebraic de Rham Gysin map by
analytification and exact functors with overconvergent supports.
Its Remark~3.9(iv) leaves open, in general, independence from the
chosen lifted pair, so that source alone does not give this
independence; Petrequin's comparison with the canonical fundamental
class gives the degree-zero class needed here.

\paragraph{The ordinary cycle-class comparison needs no lift of the cycle.}
Let $k$ be perfect, $W=W(k)$, $K_0=\operatorname{Frac}(W)$,
and let $R$ be a complete mixed-characteristic DVR with residue
field $k$ and fraction field $K$.  Let $X/k$ and $S/k$ be smooth
projective, and let $i:S\hookrightarrow X$ have codimension $r$.
Write $c_{\mathrm{rig}}(S)$ and $c_{\mathrm{cris}}(S)$ for their
ordinary degree-$2r$ fundamental classes.  The comparison in
\cite[Proposition~1.9]{Berthelot1997} is induced by a differential-compatible
map of algebras, is functorial, and is multiplicative.  The Chern-class
comparison just cited fixes its top-degree trace normalization:
on every geometrically connected component, a top power of an
ample class has trace its nonzero rational degree in both theories.
Since top cohomology is one-dimensional, the two trace maps agree.
For every complementary-degree class $a$, the defining identity
\[
 \operatorname{Tr}_X\bigl(c(S)\cup a\bigr)
   =\operatorname{Tr}_S(i^*a)
 \tag{RG.1}
\]
is therefore preserved.  Perfect Poincare duality implies that
rigid--crystalline comparison carries $c_{\mathrm{rig}}(S)$ to
$c_{\mathrm{cris}}(S)$.  This argument is about the actual ordinary
class, not an arbitrary choice of supported chain map.

If $\mathcal X/R$ is a proper smooth lift of $X$, choose the formal
completion $\widehat{\mathcal X}$ as the frame in the rigid
definition.  Its tube of $X$ is the whole analytic generic fibre.
Properness removes the compactification boundary; proper comparison
then gives
\[
 H^*_{\mathrm{cris}}(X/W)\otimes_W K
 \simeq H^*_{\mathrm{rig}}(X/K_0)\otimes_{K_0}K
 \simeq H^*_{\mathrm{rig}}(X/K)
 \simeq H^*_{\mathrm{dR}}(\mathcal X_K/K).
 \tag{RG.2}
\]
No smooth lifting of $S$ is assumed.  In particular, the image of
$c_{\mathrm{cris}}(S)$ in the last term is a well-defined canonical
rational class even when $S$ has no compatible integral support.

For the identification of (RG.2) with the usual comparison, see
\cite[\S\S1.2--1.5 and~2.4]{Berthelot1986}: \S1.2 starts from the
rational comparison at arbitrary ramification and identifies formal
and analytic de Rham cohomology by Cech; \S\S1.3--1.5 extend this
analytic interpretation through tubes and diagonal embeddings; proper
rigid cohomology is the naive theory of \S2.4.  That article is an
exposition and defers full proofs.  The comparison at arbitrary
ramification is proved in \cite[Theorem~2.4, Corollary~2.5 and
Remark~2.6]{BerthelotOgusFIsoc}; the proof uses the PD ideal $(p)$,
crystalline base change and the Frobenius comparison of deformations,
and puts no divided powers on $(\pi)$ at arbitrary ramification.
No preservation of integral lattices is inferred from (RG.2).

\paragraph{What local logarithms do prove.}
On a strict neighborhood on which $|\pi a/x|<1$, the series
\[
 \log(1+\pi a/x)
   =\sum_{n\geq1}(-1)^{n+1}\frac{\pi^n}{n}(a/x)^n
 \tag{RG.3}
\]
converges, independently of the ramification index $e=v_\pi(p)$.
Indeed $v_\pi(\pi^n/n)=n-e\,v_p(n)$ tends to infinity, and on
each sufficiently small affinoid neighborhood the usual strict
norm bound gives uniform convergence.  This is a convergence
statement, not a statement that all coefficients are integral.
Petrequin's construction shows that these logarithms occur in
canonical supported divisor cocycles and in their change-of-lift
coboundaries.  Transverse products give the corresponding local
two-Cartier representative.  A global codimension-two cycle need
not be the intersection of two global Cartier divisors, so these
local facts by themselves do not give its complete descent data.

Here is the two-Cartier computation with its composition term kept.
Work where the indicated ratios admit the convergent logarithms,
and put
\[
 \alpha_i=d\log x_i,\quad \beta_i=d\log y_i,\quad
 f_{ij}=\log(x_j/x_i),\quad g_{ij}=\log(y_j/y_i),
 \qquad
 \eta_{ij}=f_{ij}\beta_j-\alpha_i g_{ij}.
\]
Then
\[
 d\eta_{ij}=\alpha_j\wedge\beta_j-
             \alpha_i\wedge\beta_i,
 \qquad
 \eta_{12}-\eta_{02}+\eta_{01}
       =-d(f_{01}g_{12}).
 \tag{RG.4}
\]
For completeness, the second identity follows by substituting
$f_{02}=f_{01}+f_{12}$ and $g_{02}=g_{01}+g_{12}$: its left side is
$-f_{01}(\beta_2-\beta_1)-(\alpha_1-\alpha_0)g_{12}$.
Thus the ordered composition homotopy has function
$\kappa_{012}=-f_{01}g_{12}$, with $d\kappa=\delta\eta$.
Also $\delta\kappa=0$ by the same additive identities.
With the total differential $\delta+(-1)^{\text{Cech degree}}d$,
the corresponding total cocycle uses $-\kappa$ in Cech degree two.
This sign convention distinguishes a primitive of $\delta\eta$
from the signed term inserted in the total cocycle.

\paragraph{The surviving term at $p=3,e=3$.}
Write $3=u\pi^3$ with $u\in R^\times$.  If
$x_1/x_0=1+\pi A$ and $y_2/y_1=1+\pi B$, then reduction of
(RG.3) coefficientwise in the $\pi$-adically completed localized
ring, modulo $\pi$, gives
\[
 \overline f_{01}=\overline u^{-1}\overline A^3,
 \qquad
 \overline g_{12}=\overline u^{-1}\overline B^3,
 \qquad
 \overline\kappa_{012}
   =-\overline u^{-2}\overline A^3\overline B^3.
 \tag{RG.5}
\]
Only $n=3$ survives in each logarithm: for $n\neq3$ one has
$n-3v_3(n)\geq1$.  To check the latter, write $n=3^a m$ with
$3\nmid m$.  For $a=0$ it is clear; for $a=1$ it is
$3(m-1)>0$ unless $m=1$; for $a\geq2$ it is at least
$3^a-3a\geq3$.  The displayed function is closed in characteristic
three.  If $A=a/x$ and $B=b/y$, it includes the genuine local
cohomology term
\[
 -\overline u^{-2}\frac{a^3b^3}{x^3y^3}.
 \tag{RG.6}
\]
For example $a=b=1$ gives a nonzero negative Laurent monomial in
$H^2_{(x,y)}(k[[x,y]])$; no generic nonvanishing assertion about
all geometric coefficients is needed.  This term has total
denominator exponent six and lies outside the degree-zero
finite-pole piece $M_2^0$ used in A31f.  At $e=2$ both
logarithms have coefficients divisible by $\pi$, so their product
vanishes modulo $\pi^2$; that argument cannot be reused at $e=3$.

\paragraph{The exact remaining calculation.}
To prove a higher-ramification period obstruction by this route one
still has to construct compatible transition and composition
homotopies for arbitrary changes of the local regular sequence,
identify their total cocycle with the supported canonical class
under (RG.2), and place that \emph{actual} cocycle in a finite
complex that retains terms such as (RG.6).  Finally one must
prove a primitive restriction/duality statement detecting the
resulting class in that larger complex.  Cohomological purity can
identify a completed supported class from its residues; it does
not discard a closed Cech-degree-two term or bound its poles.
Neither the convergence of (RG.3), the mere existence of
(RG.2), nor replacement of a computed homotopy by an arbitrary
primitive accomplishes this calculation.

This gives a local obstruction to reusing the complex of the
first ramified range.  It gives neither a motivic counterexample
nor a proof of lifting or nonlifting at higher ramification.

\section{Quaternion complements and their simply connected centralizers}\label{sec:b47}
\label{sec:c44-a36c}

\begin{theorem}[A36c: an actual quaternion complement]\label{res:A36c}
Let $p$ be any prime, put
$K=\operatorname{Frac}W(\overline{\mathbf F}_p)$, and let $\sigma$
be its absolute Frobenius. Consider a geometric quadratic cohomology
block of rank $n\geq3$, with a common algebraic cohomological
projector and the following data.
\begin{enumerate}
\item Its actual mixed-characteristic lift supplies a rational Betti
form $q_{\rm B}$, and comparisons identify
$q_{\rm B}\otimes\mathbf Q_\ell$ with its geometric form for every
$\ell\ne p$. The form $q_{\rm B}\otimes\mathbf Q_p$ has a self-dual
$\mathbf Z_p$-lattice. The actual normalized crystalline block
$(V_K,q_K,\Phi)$ has a self-dual $W(\overline{\mathbf F}_p)$-lattice
$M$. At $p=2$ both lattices are assumed even; in particular $n$ is
even and at least four. Write
\[
                  H=\sum_{a>0}a h_a
 \tag{A36c.1}
\]
for the positive elementary-divisor sum of $\Phi$ relative to $M$.
Any identification of $h_a$ with Hodge numbers is an actual
comparison hypothesis, as in \cite[Proposition~15.40]{TomeIIB} and A41.
\item $T$ is a nondegenerate finite rational space of actual cycle
classes, with its rational geometric Gram form $q_T$. It embeds
with that Gram matrix in every realization; its normalized
crystalline classes are fixed by $\Phi$. Let $U=T^\perp$ in the
whole block. The projection onto $T$, and hence onto $U$, is the
common algebraic Gram projector. No lift of this projector or of
the cycles in $T$ is assumed.
\item On $U$ there is a common action by actual rational algebraic
correspondences of
\[
             \mathscr B=\prod_i B_i,
 \tag{A36c.2}
\]
where $B_i$ is a totally definite quaternion algebra over a totally
real number field $C_i$. The adjoint of the action is the canonical
quaternion involution. The identities hold in every realization.
The absolute crystalline operator $\Phi$ commutes with this abstract
rational algebra action, as follows from naturality for actual
degree-zero correspondences. No extension of the action to the lift,
and no integral stability under $\mathscr B$, is assumed.
\end{enumerate}
Then, for the ordinary real negative indices,
\[
                      \nu(q_T)\equiv\nu(q_{\rm B})+2H\pmod4.
 \tag{A36c.3}
\]
For a signed primitive block with its actual Hodge comparison,
$\nu(q_{\rm B})\equiv2H\pmod4$, so $4\mid\nu(q_T)$. A known
positive subspace of $T$ of codimension at most three then makes
$q_T$ positive definite.

More generally, if a known nondegenerate summand $A\subset T$ has
$\nu(A)\equiv\nu(q_{\rm B})+2H\pmod4$ and its orthogonal
complement in $T$ has dimension at most three, that complement is
positive definite. Application to the entire algebraic axis space
still requires a separate certificate that $T$ exhausts that space;
the theorem does not assert it from the quaternion action.
\end{theorem}

\begin{proof}
The empty complement is allowed, with the empty positive norm model
below. We give the proof for the nonempty factors.

\emph{1. A positive rational norm model, with all finite local forms.}
The central idempotents are self-adjoint and split $U$ orthogonally.
Trace duality turns the form on the $i$th factor into a symmetric
$C_i$-bilinear form whose adjoint on $B_i$ is canonical conjugation.
Choose pure quaternion generators
\[
 u_i^2=-d_i,\qquad z_i^2=c_i,\qquad u_i z_i=-z_i u_i,
 \qquad d_i\text{ totally positive},\quad c_i\text{ totally negative}.
 \tag{A36c.4}
\]
Such a choice exists because the reduced norm on the trace-zero
part of a totally definite quaternion algebra is totally positive.
Choose $u_i\ne0$ and then a nonzero trace-zero $z_i$ perpendicular
to $u_i$. The associated reduced-norm quadratic form is
\[
                   n_i=\langle1,d_i,-c_i,-d_i c_i\rangle.
 \tag{A36c.5}
\]
We use the symmetric bilinear form with this diagonal matrix;
its adjoint on left multiplication is canonical conjugation.

Over any characteristic-zero local centre field, a vector $v$ of
nonzero norm $a$ gives four mutually orthogonal vectors
$v,u_i v,z_i v,u_i z_i v$, of norms
$a,d_i a,-c_i a,-d_i c_i a$. They are independent and their
orthogonal complement is again $B_i$-stable. Induction therefore
expresses the centre-valued form as a sum of scalar multiples of
$n_i$, including when $B_i$ is split. In particular its centre-rank
is $4m_i$. These integers are common to all realizations: the
characteristic polynomial of a primitive element of $C_i$ has
rational, realization-independent coefficients by correspondence
traces, and its conjugate roots must have the same multiplicity.

Over a nonarchimedean local field, a four-dimensional form of square
determinant and its nonzero scalar multiple have the same Hasse
invariant. Indeed the usual scaling formula has factor
$(a,\det n_i)$ in rank four, which is one. Local classification
then gives $a n_i\simeq n_i$. Applying the field trace preserves
an isometry, so for every $\ell\ne p$ the actual form on $U$ is
isometric to the corresponding scalar extension of the rational form
\[
       N^+=\mathop{\perp}\limits_i
                    \bigl(\operatorname{Tr}_{C_i/\mathbf Q}n_i\bigr)^{m_i}.
 \tag{A36c.6}
\]
The crystalline comparison after extension to $K$ is constructed
separately in Step 2; no rational $\mathbf Q_p$-descent of $U$ is
asserted here. All scalars in the actual form may be different in
different realizations. They do not affect the preceding finite-place
isometry calculation.

The model $N^+$ is positive definite over $\mathbf R$. Its ordinary
determinant is a rational square: transfer of a rank-four form
multiplies the determinant by $\operatorname{disc}(C_i)^4$ and
applies the norm to $\det n_i$, itself a square. Consequently
orthogonality and the comparisons away from $p$ give
\[
 \det q_T=\det q_{\rm B}\pmod{\mathbf Q_\ell^{\times2}},\qquad
 \epsilon_\ell(q_T)\epsilon_\ell(N^+)=\epsilon_\ell(q_{\rm B})
                      \quad(\ell\ne p).
 \tag{A36c.7}
\]
The deleted-one-place squareclass injection of A15 makes the first
equality an equality of rational squareclasses. Thus it also holds
at $p$ and at the real place. This step does not infer the
$p$-adic Hasse invariant from an unramified scalar extension.

\emph{2. A quaternion-linear comparison over the unramified closure.}
We now keep track of the action, rather than only its quadratic
isometry class. For each place $v\mid p$ of $C_i$, the algebra
$B_i\otimes C_{i,v}$ splits over an unramified extension of
$C_{i,v}$. Such an extension is contained in the compositum with
the maximal unramified extension of $\mathbf Q_p$. Therefore every
factor of $\mathscr B\otimes K$ is a matrix algebra of degree two
over the corresponding factor of $C_i\otimes K$.

The preceding orthogonal decomposition into scalar norm forms is
valid over these factor fields as well. In a split quaternion
algebra the reduced norm is surjective: on $M_2(L)$ it is the
determinant. If $r$ has reduced norm $a$, right multiplication by
$r$ is an isometry from $(B_i,a n_i)$ to $(B_i,n_i)$, and commutes
with left multiplication by $B_i$. The orthogonal sum of its
inverse maps on these blocks produces an actual
$\mathscr B\otimes K$-linear isometry
\[
                         j:(N^+)_K\xrightarrow{\sim}U_K.
 \tag{A36c.8}
\]
This is stronger than an unstructured isometry of quadratic spaces.
It matches the action of the abstract rational centre and hence
all its coefficient-field factors.

Let $\sigma_N$ be coefficient Frobenius on the rational model
$N^+$. Define
\[
                 b_U=j^{-1}\Phi j\,\sigma_N^{-1}.
 \tag{A36c.9}
\]
It is $K$-linear and isometric. Both $\Phi$ and $\sigma_N$ commute
with the abstract rational algebra $\mathscr B$, so $b_U$ commutes
with it. This proves the assertion even when $\sigma$ permutes the
factors of $C_i\otimes K$: the two semilinear maps induce the same
permutation, which cancels in (A36c.9). No individual centre factor
is silently declared Frobenius-stable.

\emph{3. The centralizer is simply connected.}
Let $G_N$ be the algebraic isometry group of $N^+$ which centralizes
$\mathscr B$ pointwise. It is a product, over the centres, of forms
of symplectic groups. To see this directly after splitting $B_i$,
write the module as $L^2\otimes M_i$. Canonical involution on
$M_2(L)$ is adjunction for the standard alternating form on $L^2$.
The symmetric form on the tensor product is consequently the tensor
of that alternating form with a nondegenerate alternating form on
$M_i$, whose dimension is $2m_i$. Its centralizing isometry group
is $\operatorname{Sp}(M_i)$.

Thus $G_N$ is a semisimple simply connected group, specifically a
product of restrictions of scalars of inner forms of
$\operatorname{Sp}_{2m_i}$. It is connected and lies in
$\operatorname{SO}(N^+)$. Formula (A36c.9) is an element of
$G_N(K)$, with its actual rational form and Frobenius descent;
there is no replacement by a split group over $\mathbf Q_p$.

Kottwitz's functorial homomorphism on points of connected reductive
groups kills a semisimple simply connected group. Therefore the
image of $b_U$ has zero Kottwitz invariant in every orthogonal group
into which this centralizer is embedded. This also follows by
lifting the embedding to the spin cover: the identity component of
its pullback is a central isogeny onto the simply connected source,
and hence is an isomorphism. This argument does not require $b_U$
to be basic, and it treats its nonzero Newton slopes as well as its
slope-zero part.

\emph{4. Keep the rational reference twist at $p$.}
Put
\[
                   R=(T_{\mathbf Q_p},q_T)\perp(N^+_{\mathbf Q_p},q_N).
 \tag{A36c.10}
\]
The actual crystalline cycle vectors identify $V_K$ with $R_K$,
under which its semilinear operator is
\[
                          b_R\sigma_R,
                    \qquad b_R=1_T\oplus b_U.
 \tag{A36c.11}
\]
Here $R$ is only a rational comparison space. We do not identify
it with the Betti form over $\mathbf Q_p$.

By (A36c.7), $R$ and $q_{{\rm B},p}$ have the same dimension and
determinant squareclass. They become isometric over an unramified
quadratic extension: that extension kills the difference of their
two-torsion local Brauer invariants, and local quadratic-form
classification applies. In particular choose an oriented isometry
\[
                          g:R_K\xrightarrow{\sim}(q_{\rm B})_K
 \tag{A36c.12}
\]
defined over some finite unramified extension. Orientations may be
matched because the determinant ratio is a square in $\mathbf Q_p$.
The element
\[
                           b_0=g\sigma(g)^{-1}
 \tag{A36c.13}
\]
lies in $\operatorname{SO}(q_{{\rm B},p})(K)$. It is basic of
Newton slope zero, and the quadratic form on the fixed vectors of
$b_0\sigma$ is exactly $R$. Thus $b_0$ retains the possible
nontrivial rational Hasse difference between $R$ and the Betti
reference.

The actual crystalline operator in that reference has coefficient
\[
 b=g b_R\sigma(g)^{-1}
             =(g b_Rg^{-1})\,b_0.
 \tag{A36c.14}
\]
The first factor is in the image of the simply connected group of
Step 3, transported by the actual $K$-isometry $g$. Functoriality of
the Kottwitz homomorphism over $K$ makes its invariant zero. Since
the homomorphism is additive under multiplication,
\[
                              \kappa(b)=\kappa(b_0).
 \tag{A36c.15}
\]
This is the point at which omitting the reference twist would give
an unjustified rational-descent assertion.

The actual lattice $M$ and the Betti reference lattice become
integrally isometric over $W(\overline{\mathbf F}_p)$. At odd $p$
this is the classification of unimodular forms over that strictly
henselian ring; at two both lattices are even and reduce to the
same split nonsingular quadratic lattice. Using such an isometry
to compute the Cartan invariant gives
\[
                               \kappa(b)=H\pmod2.
 \tag{A36c.16}
\]
Changing the isometry only changes $b$ by $\sigma$-conjugacy.
The relevant orthogonal fundamental group is $\mathbf Z/2$, with
trivial Frobenius action, so its invariant does not change.
At two the reductive integral orthogonal group is the Dickson-kernel
group used in A41, not the naive determinant kernel.

The basic-form calculation of \cite[Proposition~15.40]{TomeIIB}, and its direct dyadic proof A41,
applied to (A36c.13) now gives
\[
 \frac{\epsilon_p(R)}{\epsilon_p(q_{\rm B})}
                  =(-1)^{\kappa(b_0)}=(-1)^H.
 \tag{A36c.17}
\]
Both rational reference forms and their orientation have been kept
throughout. At two the factor $\epsilon_2(q_{\rm B})$ is retained;
it has not been set to one. As $N^+$ has square determinant,
\[
 \epsilon_p(q_T)\epsilon_p(N^+)
                      =(-1)^H\epsilon_p(q_{\rm B}).
 \tag{A36c.18}
\]

\emph{5. Rational reciprocity and the real sign.}
Combine (A36c.18) with (A36c.7) at every other finite place. Hilbert
reciprocity for the three rational forms, and positivity of $N^+$,
give
\[
                  \epsilon_\infty(q_T)
                         =(-1)^H\epsilon_\infty(q_{\rm B}).
 \tag{A36c.19}
\]
Their rational determinant squareclasses agree, so their negative
indices have the same parity. Write
$\nu(q_T)=\nu(q_{\rm B})+2k$. The ratio of their real Hasse
invariants is then $(-1)^k$. Equation (A36c.19) gives
$k\equiv H\pmod2$, proving (A36c.3).

For a signed primitive Hodge structure, its negative real blocks
are exactly those with odd positive Hodge displacement. Thus
$\nu(q_{\rm B})=2\sum_{a>0,\ a\ {
m odd}}h_a\equiv2H\pmod4$.
The positive-codimension-three conclusions follow by orthogonal
subtraction and the bound on the remaining negative index.
\end{proof}

\paragraph{Relation to A34 and A36.}
The algebra generated there by $u$ and $F_s-F_s^{-1}$ on the
non-Tate space is a product of the totally definite quaternion
algebras of this theorem. Hence this centralizer proof gives a
structural formulation of the same mechanism. It needs neither
an inert imaginary quadratic field nor odd residue-field degree;
it permits ramified quaternion centres and retains their actual
Frobenius permutation. At two it still requires the actual even
unimodular whole-block lattices. No integral primitive splitting
or lift of the quaternion correspondences has been introduced.

For the congruence itself, $T$ need not be the whole potential Tate
space: its actual nondegenerate Gram certificate and the action
on its entire orthogonal complement suffice. If one uses the
non-Tate complement from A36, its full potential-Tate cycle
certificate supplies precisely this hypothesis. Neither version
constructs the quaternion action on an arbitrary axis; A36b gives
actual axes on whose non-Tate part no such action is possible.
No further axis to which it applies is constructed here.

\paragraph{Sources.}
\cite[\S\S7.1--7.5]{Kottwitz1997} constructs the functorial group
homomorphism used in Steps~3--4; its \S7.4 kills semisimple simply
connected groups, its \S7.5 compares it with the invariant on $B(G)$,
and its setup allows every prime. The classification of basic
isocrystals by rational descent is \cite[\S4.5 and
Proposition~5.6]{Kottwitz1985}; its quadratic normalization at two is
proved in A41. The hyperspecial Hodge invariant is
\cite[4.1 and~4.2(i)]{RapoportRichartz1996}.

For the unramified splitting used in Step~2, see
\cite[Chapter~IV]{MilneCFT}: a local division algebra has an
unramified maximal subfield, which splits it. The identification of
the classical groups is \cite[\S24g and Theorem~24.47]{MilneAG}.
The split tensor-form calculation is given above, so nothing about
a simply connected centralizer is inferred merely from a quadratic
isometry after scalar extension.

\section{The rank-one Picard-motive boundary of a residual quadratic plane}\label{sec:b48}
\label{sec:c44-a34-sa1}

\paragraph{What the geometric correspondences already give.}
Work over $\overline{\mathbf F}_p$ with rational coefficients, and fix
one Weil cohomology for the category of homological motives. Normalize
the relevant middle motive by the twist $(2)$, so that its pairing
takes values in $\mathbf1$. In the rank-two residual potential-Tate
plane of A34a, let $R$ denote the resulting homological summand.
The actual correspondences $u,F_s$ have, in this category, the relations
\[
 u^2=-3,\qquad F_s^2=1,\qquad F_su=-uF_s,
 \qquad u^\dagger=-u,\quad F_s^\dagger=F_s.
 \tag{PM.1}
\]
The potential-Tate projector, the orthogonal projector off the known
positive span, and the semisimple Frobenius polynomial are algebraic
as cohomological correspondences. Their relations therefore hold
in homological motives, and hence in numerical motives. This does
not assert that the chosen representatives are idempotents modulo
rational equivalence.

The self-adjoint projectors
\[
             e_\pm=(1\pm F_s)/2
 \tag{PM.2}
\]
give nondegenerate rank-one homological summands $L_\pm$. The map $u$
interchanges them and is an isomorphism, with inverse $-u/3$.
Consequently, writing $L=L_+$,
\[
                       R\simeq L\oplus L.
 \tag{PM.3}
\]
Each restricted perfect form identifies $L$ with its dual. More
precisely, evaluation $q_L:L\otimes L\to\mathbf1$ and coevaluation
formed with that duality are inverse: their composite on $\mathbf1$
is the categorical dimension $1$, and the other composite is the
identity on the one-dimensional realization of $L\otimes L$.
Faithfulness of the chosen homological realization makes the latter
an equality of morphisms. Thus
\[
                         L^{\otimes2}\simeq\mathbf1
 \tag{PM.4}
\]
in homological motives and in numerical motives. No semisimplicity
conjecture, standard conjecture $D$, or finite-dimensionality of the
Chow motive of the axis is used in this argument. It constructs a
two-torsion Picard class in those categories, not an Artin motive.

\paragraph{The exact remaining existence statement.}
For this particular $L$, the following conditions are equivalent:
\[
 \begin{gathered}
 \text{the residual plane has a nonzero algebraic cycle class},\\
 \operatorname{Hom}_{\mathrm{hom}}(\mathbf1,L)\ne0,\\
 L\simeq\mathbf1\text{ in homological motives},\\
 L_{\mathrm{num}}\simeq\mathbf1\text{ in numerical motives}.
 \end{gathered}
 \tag{PM.5}
\]
Indeed, project a nonzero cycle class to the two lines and, if needed,
apply $u$; this gives a nonzero morphism to $L$. Conversely such a
morphism is represented by an algebraic cycle. Its nonzero
one-dimensional realization has nonzero self-pairing, so the
restricted form constructs its inverse after dividing by that
nonzero rational number. This proves the first three equivalences.
Their implication to numerical triviality is immediate. For the
reverse implication lift a nonzero numerical morphism
$\mathbf1\to L_{\mathrm{num}}$ to an algebraic correspondence
representing a homological morphism to $L$. Its realization cannot
vanish, since a homologically trivial cycle is numerically trivial.
This returns to the second condition. Once one class exists, $u$
and $F_s$ give the full plane as in A34a.

The one-dimensional realizations of $L_\pm$ have normalized Frobenius
$+1$ and $-1$, respectively; after a quadratic finite-field extension
they are both trivial representations. This is a realization
statement. It does not produce the morphism in (PM.5).
The $M_2$ action on $R=L\oplus L$ acts on its multiplicity space
and does not remove the common invertible factor $L$.

\paragraph{The published conjecture on invertible motives.}
\cite[Conjecture~14.1]{Kahn2009} predicts that invertible motives are
generated by the Lefschetz motive and quadratic Artin motives, and
\cite[Proposition~14.2]{Kahn2009} derives this from the relevant
essential injectivity of realization, in particular from Hodge or Tate
hypotheses. The conventions on adequate equivalence and
finite-dimensionality are those of \cite[\S13]{Kahn2009}; an
invertible even object of rank one such as (PM.4) is already
positive finite-dimensional in its own homological or numerical
category.

Over $\overline{\mathbf F}_p$, the Artin factors in that conjecture
are trivial. Since the present object has weight zero, the required
case is precisely that its particular two-torsion Picard class be
trivial. This is weaker than the full Picard conjecture but is not
proved by the cited proposition. Kimura nilpotence is used there
only after an isomorphism modulo homological equivalence has been
obtained. It does not create a nonzero morphism from the unit.
Likewise, conservation of existing isomorphisms is not essential
injectivity on isomorphism classes.

\paragraph{Connectedness and finite-field classification do not supply it.}
In a Tannakian setting, an invertible object of square one defines
a character with values in $\mu_2$. Connectedness of the relevant
motivic group, or just absence of this particular character, would
kill it. Such connectedness is additional motivic information.
\cite[Remark~5.19]{KahnChowLefschetz} separates effective descent
from the expected connectedness over separably closed fields and notes
that the groups of the restricted Lefschetz motives can be
disconnected. This concerns a restricted category of correspondences;
it is not a counterexample in the full category of numerical motives.

\cite[Proposition~2.6 and Theorem~2.18]{MilneMotivesFF} classify
simple motives by their Frobenius numbers under the Tate assumption
that governs \S2 there; the proof of Proposition~2.6 uses Tate's
conjecture exactly to turn an equality of Frobenius data into a
nonzero motivic Hom. So it cannot identify the present line with the
unit without that input.

\paragraph{Chow motives and geometry.}
To assert the same splitting inside Chow motives requires Chow
idempotents or a justified idempotent-lifting argument. Even after
such a lift, finite-dimensionality alone does not give the unit
morphism in (PM.5). The imaginary quadratic action also does
not show that the axis summand is of abelian type, so no Hodge or
Tate input for abelian varieties is used on that basis.

The conclusion is the exact boundary (PM.5), not its removal.
We know of no unconditional Artin or Tate classification that applies
to this geometric summand. No new closed axis is constructed, and the
potential plane is not asserted to be algebraic.

\section{The nonliftable surface construction in every characteristic
\texorpdfstring{$p\equiv3\pmod4$}{p congruent 3 modulo 4}}\label{sec:b49}
\label{sec:c44-a14b}

\paragraph{Scope.}
This extends the construction of \cite[Theorem~15.26]{TomeIIB} and
A14, with the same fixed tensor certificate.  It makes no claim about
Question~\ref{q:axis} in general.

\begin{proposition}[A14b: varying the residue characteristic]\label{res:A14b}
For every prime $p\equiv3\pmod4$, over
$k=\overline{\mathbf F}_p$ the elliptic curve
$E:y^2=x^3-x$ has a smooth connected surface $S\subset E^4$
with all the properties (A14.1)--(A14.2).  In particular $S$ is
geometrically nonliftable to characteristic zero as an abstract
smooth projective variety.  It is defined over a finite subfield
of $k$.

There are genuine Lefschetz axes $B\subset E^6$ containing
$S\times\{0\}^2$ for which $A_B=\mathbf Qw$ with $w^2>0$.
The nonzero primitive class $w$ cannot lift algebraically on the
geometric generic fibre of any abstract smooth projective model
over a complete mixed-characteristic DVR of ramification index
$e<p-1$.  For a larger ramification index, the precise additional
initial-lift hypothesis of \cite[Theorem~15.36]{TomeIIB} still gives the same exclusion.
\end{proposition}

\begin{proof}
We give the actual replacement divisors, so that this extension
does not silently reuse the characteristic-three graph formula.
Choose $\eta\in\mathbf F_{p^2}$ with $\eta^2=-1$, and put
\[
 \iota(x,y)=(-x,\eta y),\qquad
 \pi(x,y)=(x^p,y^p).
\tag{A14b.1}
\]
Then $\iota^2=-1$ and $\pi\iota=-\iota\pi$ because
$\eta^p=-\eta$.  Let $\chi$ be the quadratic character on
$\mathbf F_p$, extended by $\chi(0)=0$.  Since
\[
             (-x)^3-(-x)=-(x^3-x),\qquad \chi(-1)=-1,
\]
pairing $x$ and $-x$ gives
$\sum_x\chi(x^3-x)=0$.  Thus $\#E(\mathbf F_p)=p+1$,
the Frobenius polynomial is $T^2+p$, and
$\pi^2=-p$ by Cayley--Hamilton and Tate-module faithfulness.
Consequently $[p]=-\pi^2$ is purely inseparable, so $E$ is
supersingular.  These are the same elementary endomorphism and
point-count inputs used in \cite[Theorem~15.26]{TomeIIB}, now with $p$ retained.

The auxiliary coefficient prime remains $5$; it differs from
every $p\equiv3\pmod4$.  On $H^1(E,\mathbf F_5)$ choose a basis
in which
\[
 I=\iota^*=\begin{pmatrix}2&0\\0&3\end{pmatrix},\qquad
 P=\pi^*=\begin{pmatrix}0&1\\-p&0\end{pmatrix}.
\tag{A14b.2}
\]
Indeed $I^2=-1$ and $\det I=1$ force both distinct eigenvalues
$2,3$ to occur.  The invertible $P$ interchanges their eigenspaces;
rescaling one eigenvector makes its upper-right entry one, and
$P^2=-p$ gives the other entry.  As in \cite[Theorem~15.26]{TomeIIB}, write
$[0]=\lambda e_0e_1$ with $\lambda\in\mathbf F_5^\times$;
no symplectic normalization of the chosen basis is assumed.
Use the same basis and the same $\lambda$ on all four factors.

For each pair $i<j$, let $D_i=\operatorname{pr}_i^*[0]$ and
define the actual integral graph divisors
\[
 R_{ij,u}=(\operatorname{pr}_i+u\operatorname{pr}_j)^*[0]
                     -D_i-(\deg u)D_j,
 \qquad u=1,\iota,\pi,\pi\circ\iota,
\tag{A14b.3}
\]
where the four degrees are now $1,1,p,p$.  All these divisors
are defined over $\mathbf F_{p^2}$.  Put
$a=2i-2,b=a+1,c=2j-2,d=c+1$.  In the cross-coordinate order
$(ac,ad,bc,bd)$, their normalized modulo-five classes are
\[
 (0,1,4,0),\quad(0,3,3,0),\quad
 (1,0,0,p),\quad(2,0,0,3p).
\tag{A14b.4}
\]
For the last column the pullback matrix is $IP$, since pullback
reverses $\pi\circ\iota$.  Directly, the cross part for a matrix
$M$ is obtained from
\[
 (e_a+M_{11}e_c+M_{21}e_d)
 (e_b+M_{12}e_c+M_{22}e_d).
\]
The $ac,bd$ coefficient matrix of the last two columns is
$\left(\begin{smallmatrix}1&2\\p&3p\end{smallmatrix}\right)$,
whose determinant is $p\ne0$ in $\mathbf F_5$.

For $x\in\mathbf F_5$, denote its representative in
$\{0,1,2,3,4\}$ by $\langle x\rangle_5$.  The required integral
divisors are
\[
 \begin{aligned}
 F_{ac}&=3R_{ij,\pi}+4R_{ij,\pi\circ\iota},\\
 F_{ad}&=3R_{ij,1}+R_{ij,\iota},\\
 F_{bc}&=2R_{ij,1}+R_{ij,\iota},\\
 F_{bd}&=\langle-2p^{-1}\rangle_5 R_{ij,\pi}
              +\langle p^{-1}\rangle_5 R_{ij,\pi\circ\iota},
 \qquad F_{2i-2,2i-1}=D_i.
 \end{aligned}
\tag{A14b.5}
\]
Multiplying the columns in (A14b.4) verifies
$\operatorname{cl}_5(F_{ab})=\lambda e_ae_b$ for every pair
$a<b$.  At $p=3$ the last coefficients are $(1,2)$, exactly
the original formula.  Thus the only coefficient formula that
changes with the residue of $p$ modulo five is $F_{bd}$.

Use the \emph{same} seventy displayed integers $c_{abcd}$ from
\cite[Theorem~15.26]{TomeIIB} and set
\[
                     z_p=\sum_{a<b<c<d}c_{abcd}F_{ab}F_{cd}.
\tag{A14b.6}
\]
Its class modulo five is the same $\lambda^2u_0$.  The exact
derivative minor of \cite[Theorem~15.26]{TomeIIB} is therefore
unchanged: it is
\[
 26723729698312903479574054159209851065213568
                         \equiv3\pmod5.
\tag{A14b.7}
\]
For the actual integral tensor the minor reduces to
$\lambda^{128}\cdot3=3$.  Consequently the actual
$\mathbf Q_5$ tensor has zero infinitesimal stabilizer.  This
is the fixed certificate of \cite[Theorem~15.26]{TomeIIB}, not
a new random search or an assertion about unknown higher
$5$-adic coordinates.

Now perform the complete geometric construction of A14 with
$z_p$ in place of $z$.  The identity
$xy=3((x+y)^2-x^2-y^2)$ in modulo-five cohomology, the direct
sums of inverse line-bundle pairs, and ample twists by fifth
powers give a split ample bundle $\mathcal E$ with
$c_2(\mathcal E)\equiv\operatorname{cl}_5(z_p)$.
The independent first-jet incidence bounds are unchanged:
the deeper matrix-rank stratum has codimension six in a
fourfold, and failure of transversality to the codimension-two
rank stratum has total codimension five.  Thus a general
maximal-minor locus is a smooth surface; nonvanishing of
$c_2(\mathcal E)$ proves it is nonempty.  The incidence
calculation gives $[S]=c_2(\mathcal E)$.

The explicit Hilbert--Burch resolution in A14 consists of
anti-ample line bundles on the abelian fourfold.  Its
cohomology gives connectedness and
$H^1(\mathcal O_S)=H^1(\mathcal O_{E^4})$ in every
characteristic.  The Kummer/Picard argument with coefficient
prime five gives $H^1(E^4,\mathbf Q_5)\simeq H^1(S,\mathbf Q_5)$.
The dual top-cup tensor and its zero-stabilizer calculation
use only this isomorphism and the same unit minor.  A
characteristic-zero lift would supply a nonzero real Hodge
complex structure in that stabilizer, contradicting it.
Every step and every invertibility used in this construction
is as in A14; none requires the residue
characteristic to equal three.  The nonempty parameter open
and its chosen point descend to a finite field.

Embed $S$ into $E^6$ by two zero coordinates.  The prescribed
centre existence and positivity of \cite[Proposition~15.14]{TomeIIB},
the primitive semiregularity of \cite[Proposition~15.28]{TomeIIB} and
the constrained moment construction of \cite[Proposition~15.46]{TomeIIB}
apply for every odd $p$.  Taking the polarization high enough for all
three conclusions and then a selected closed axis gives
$A_B=\mathbf Qw$, $w^2>0$.  If $e<p-1$, \cite[Theorem~15.36]{TomeIIB}
has $n_0=1$, so its initial smooth embedded lift is simply $S$, and
it excludes algebraic lifting of $w$ for every such abstract model.
For larger $e$ its explicit hypothesis remains.
\end{proof}

\paragraph{Nonvacuous small ramification.}
For $p\ge7$ in this congruence class, the range
$2\le e\le p-2$ is nonempty.  Smooth models of the underlying
axis do exist: lift $y^2=x^3-x$, its zero section and the
chosen product polarization over $W(k)$, and lift the two
axis sections using ample $H^1$ vanishing and base change.
Smoothness of the proper complete intersection follows from
the smooth special fibre.  Base change then gives models
over ramified traits of every specified finite index.
The exclusion in the proposition applies to \emph{all}
abstract smooth projective models in the small-ramification
range, rather than just to these exhibited models.

\paragraph{Sources.}
The degree, Frobenius and exterior-cohomology inputs are those
of \cite[Theorem~15.26]{TomeIIB}; the Hodge-circle, determinantal,
Hilbert--Burch and Kummer arguments are those of
\cite[Theorem~15.26]{TomeIIB} and A14.  The only new arithmetic
is (A14b.2)--(A14b.5); its four possible nonzero residues
$p\bmod5$ are verified directly by the displayed matrices, and
the fixed exact tensor certificate is reused.

\section{Residual potential Tate rank two and three}\label{sec:b50}
\label{sec:c44-a17}

\begin{proposition}[A17: determinant parity for a fully algebraic Tate block]\label{res:A17}
Retain the fixed axis and the known positive span $K$ of A15.
Let $\mathcal T_{\ell_0}$ be the full generalized
root-of-unity Frobenius subspace of the residual space
$W_{\ell_0}$, of dimension $\tau$. Suppose that this
\emph{entire cohomological subspace} is spanned over
$\mathbf Q_{\ell_0}$ by algebraic cycle classes.
Then the rational algebraic residual space is of dimension
$\tau$, its intersection form is nondegenerate, and its
ordinary Gram determinant is positive. In particular its
negative index is even. Thus:
\[
\begin{array}{c|c}
 \tau&\text{possible signatures }(s_+,s_-)\\ \hline
 1&(1,0)\\
 2&(2,0)\text{ or }(0,2)\\
 3&(3,0)\text{ or }(1,2).
\end{array}
 \tag{A17.1}
\]
Full algebraicity is an explicit hypothesis here; it is
not deduced from the Frobenius polynomial or assumed via
the Tate conjecture. No standard conjecture $D(B)$ is used.
\end{proposition}

\begin{proof}
The generalized root-of-unity part is orthogonal to the
remaining generalized eigenspaces: the inverse of a root
of unity is again a root of unity. Hence its pairing is
nondegenerate. Choose $\tau$ actual cycles spanning this
part and apply the common algebraic projector and rational
orthogonal subtraction of A15. Their Gram matrix $G_T$
is a nonsingular rational matrix. In every coefficient
realization these same cycles have matrix $G_T$, so they
are independent, have finite Frobenius orbit, and fill the
root-of-unity part, whose dimension is independent of
$\ell$. Their common finite field of definition also shows
that Frobenius on this part is semisimple of finite order.
This is a consequence of the spanning hypothesis, not an
assumption of semisimplicity on all middle cohomology.

Every other residual algebraic cycle lies in this same
subspace. Pairing with the selected basis and multiplying
by $G_T^{-1}$ gives rational coefficients, proving equality
of the rational cycle-class space with this rational span.
The nondegenerate Gram matrix also constructs an actual
special-fibre Chow projector onto it: use the selected
cycles and their rational intersection-dual cycles.
Their compositions are the identity matrix of intersection
numbers. Its image is a direct sum of $\tau$ Tate motives
and has these same independent cycle realizations, including
the crystalline realization. This observation requires
neither an extension of the projector over a trait nor
independence of an arbitrary homological equivalence relation.

Choose an even exponent killing all the roots of unity.
On the orthogonal non-Tate complement the operator
$S-S^{-1}$ is invertible and skew-adjoint. The proof of
A15 gives a positive rational number
$\delta=\psi(1)\psi(-1)$ representing its determinant
squareclass in every $\mathbf Q_\ell$, $\ell\ne p$.
The one embedded geometric lift gives the positive
rational Betti determinant $D$ of the full variable space.
Thus
\[
             \det G_T\equiv D/(\det G\,\delta)
                     \pmod{(\mathbf Q_\ell^*)^2}
                    \quad\text{for every }\ell\ne p.
\]
The missing-$p$ squareclass injection of A15 makes this
a global rational squareclass equality. Its right side
is positive. Hence $\det G_T>0$, and the negative index
of $G_T$ is even, giving (A17.1).
\end{proof}

\paragraph{The exact remaining Hilbert-symbol condition.}
For a rational nondegenerate form $q_T$ of rank two or
three with positive ordinary determinant, write
$\epsilon_v(q_T)$ for its usual Hasse invariant.
Its two possibilities in (A17.1) are distinguished by
\[
 q_T>0\quad\Longleftrightarrow\quad
 \epsilon_\infty(q_T)=1
 \quad\Longleftrightarrow\quad
 \epsilon_p(q_T)=\prod_{\ell\ne p}\epsilon_\ell(q_T).
 \tag{A17.2}
\]
The product is finite. These equivalences follow from
$\epsilon_\infty=(-1)^{s_-(s_--1)/2}$ and Hilbert reciprocity.
They isolate a $p$-adic invariant; determinant parity does
not determine it. The necessary local classification and
product formula are \cite[Propositions~4.1--4.2
and Theorem~4.3]{AnconaMarmora2025}.

\begin{proposition}[A17a: sharp arithmetic ambiguity away from one prime]\label{res:A17a}
For every prime $p$ there are positive definite and negative
definite rational binary forms $q_+$ and $q_-$ with the same
positive determinant such that
\[
                   q_+\otimes\mathbf Q_\ell\simeq
                   q_-\otimes\mathbf Q_\ell
                         \quad\text{for all }\ell\ne p.
 \tag{A17.3}
\]
There are likewise rational ternary forms of signatures
$(3,0)$ and $(1,2)$ satisfying (A17.3) and containing a
common positive line. Frobenius may be set to the identity
in all these arithmetic examples. Thus all coefficient
primes away from $p$, positive determinant, and a fully
Tate Frobenius polynomial do not by themselves distinguish
the two signatures in (A17.1).
These are quadratic-space examples, not algebraic varieties
or counterexamples to a standard conjecture.
\end{proposition}

\begin{proof}
If $p=2$, take $d=u=1$. If $p\equiv3\pmod4$, take
$d=p,u=1$. If $p\equiv1\pmod4$, take $d=p$ and choose
a prime $u\equiv3\pmod4$ with $(u/p)=-1$; Dirichlet's
theorem and the Chinese remainder theorem give such $u$.
Set
\[
                   q_+=\langle1,d\rangle,
 \qquad            q_-=\langle-u,-d/u\rangle.
 \tag{A17.4}
\]
Both determinants equal $d>0$, and the stated real signs
are immediate. Their finite Hasse invariants satisfy
\[
       \epsilon_v(q_+)=1,
 \qquad\epsilon_v(q_-)=(-u,-d/u)_v=(-u,-d)_v.
 \tag{A17.5}
\]
The last equality uses $(a,-a)_v=1$.

For $p=2$, the quaternion $(-1,-1)$ is ramified precisely
at $2$ and infinity. For $p\equiv3\pmod4$, the symbol
$(-1,-p)$ is negative at $p$ and infinity and positive
elsewhere: at $p$ use $(-1/p)=-1$, while at $2$ the
odd-unit formula gives $1$ since $-p\equiv1\pmod4$.
For $p\equiv1\pmod4$, the symbol $(-u,-p)$ is negative
at $p$ because $(-u/p)=(u/p)=-1$. At the auxiliary prime
$u$ it is positive, since quadratic reciprocity gives
\[
                     (-p/u)=-(p/u)=-(u/p)=1.
\]
At $2$ it is positive because $-u\equiv1\pmod4$;
at infinity it is negative; at every other finite prime
both coefficients are units and the symbol is positive.
Thus in all cases the only discrepancies in (A17.5)
are at $p$ and infinity.

The equality of dimension, determinant and Hasse invariant
over every $\mathbf Q_\ell$, $\ell\ne p$, proves (A17.3)
by local classification. Add $\langle1\rangle$ to both
forms to obtain the ternary examples and their common
positive line. The identity is an isometry with entirely
Tate characteristic polynomial in either case.

The formulas used above agree with
\cite[\S12.4, (12.4.10) and (12.4.14)]{Voight2021}.
The three quaternion presentations above also appear in
\cite[Example~14.2.13]{Voight2021}, after Proposition~14.2.7
and Theorem~14.2.9 there. Thus the local ambiguity is present at
every residue characteristic, not just at $2$.
\end{proof}

\begin{proposition}[A17b: a Tate isocrystal need not be an admissible subobject]\label{res:A17b}
There is, for every prime $p$, a weakly admissible filtered
$\varphi$-module over $\mathbf Q_p$ with a perfect symmetric
filtered $\varphi$-pairing and a nondegenerate rank-two
$\varphi$-fixed summand whose induced filtration is not
weakly admissible. Its Frobenius characteristic polynomial
can be rational with all complex roots of absolute value one.
Thus these properties of the full filtered module do not
make the special Tate projector a filtered projector.
\end{proposition}

\begin{proof}
Let $D$ have basis $t_1,t_2,e,f$, with symmetric pairing
\[
 q(t_i,t_j)=-\delta_{ij},\qquad q(e,f)=1,
 \qquad q(e,e)=q(f,f)=0,
 \qquad q(t_i,e)=q(t_i,f)=0.
\]
Choose the root $\lambda\in\mathbf Q_p$ of
\[
                       T^2-p^{-1}T+1
 \tag{A17.6}
\]
with valuation $-1$. Such a root exists because
$1-4p^2$ is a square in $\mathbf Q_p$ by Hensel's lemma;
choose its square root sufficiently close to $1$ and use
$(1+\sqrt{1-4p^2})/(2p)$. The other root is
$\lambda^{-1}$ of valuation $1$. Define
\[
 \varphi t_i=t_i,\qquad \varphi e=\lambda e,
 \qquad \varphi f=\lambda^{-1}f.
\]
This preserves $q$. The rational Frobenius polynomial is
$(T-1)^2(T^2-p^{-1}T+1)$; its complex roots all have
absolute value one. The last two are not roots of unity,
since their sum is the nonintegral rational number $1/p$.

The line $L=\langle t_1+e+f/2\rangle$ is isotropic.
Put
\[
 \operatorname{Fil}^1D=L,\quad
 \operatorname{Fil}^0D=L^\perp,\quad
 \operatorname{Fil}^{-1}D=D,
 \qquad \operatorname{Fil}^2D=0.
 \tag{A17.7}
\]
This filtration is self-dual for $q$. Its Hodge weights
are $1,0,0,-1$, so $t_H(D)=0=t_N(D)$.

Write $T=\langle t_1,t_2\rangle$, $E=\langle e\rangle$
and $F=\langle f\rangle$. Since the three eigenvalues
$1,\lambda,\lambda^{-1}$ are distinct, every
$\varphi$-stable subspace is $T'\oplus E'\oplus F'$
with $T'\subset T$, $E'$ either $0$ or $E$, and $F'$
either $0$ or $F$. For such a subspace $D'$ the induced
filtration has
\[
 t_H(D')=\mathbf1_{L\subset D'}-
                    \mathbf1_{D'\not\subset L^\perp},
 \qquad
 t_N(D')=-\dim E'+\dim F'.
 \tag{A17.8}
\]
If $E'=E$ and $F'=0$, the first indicator is zero and
the second is one, since $q(L,e)=1/2$; hence
$t_H(D')=-1=t_N(D')$. If $E'=0,F'=F$, one has
$t_H(D')\leq0<1=t_N(D')$. If both are present,
$t_N(D')=0$ and the second indicator is one, so
$t_H(D')\leq0$. If neither is present, the first
indicator is zero and again $t_H(D')\leq0=t_N(D')$.
This checks all subspaces and proves weak admissibility.

On the nondegenerate fixed subspace $T$, however, the
induced filtration is
\[
 \operatorname{Fil}^1T=0,\qquad
 \operatorname{Fil}^0T=\langle t_2\rangle,
 \qquad\operatorname{Fil}^{-1}T=T.
\]
Consequently $t_H(T)=-1$ whereas $t_N(T)=0$.
It is not weakly admissible. Equivalently the orthogonal
projector onto $T$ sends $L$ to $\langle t_1\rangle$
and fails to preserve the filtration. This failure
occurs despite the full module's self-dual filtered
structure and weak admissibility.
\end{proof}

\paragraph{What the rank-two theorem gives.}
\cite[Theorem~8.1]{Ancona2021} does
\emph{not} assume a given CM action: it proves positivity
for a rank-two motive with quadratic form in mixed
characteristic, full numerical algebraic dimension two
on the special fibre, and a polarizing Betti form.
\cite[Proposition~8.3]{Ancona2021} deduces the necessary
algebraicity in all realizations and nondegeneracy under those
hypotheses. \cite[Proposition~10.8]{Ancona2021} derives a quadratic
$p$-adic field action using the orthogonal group of the
\emph{admissible rank-two object}. The isotropic-line
argument and admissibility are used explicitly in
excluding a split quadratic algebra. No such admissible
rank-two object is supplied merely by a Frobenius
projector on the special fibre; A17b shows the inference
from full weak admissibility is false.

The higher-rank signature theorem
\cite[Theorem~3.2 and Remark~3.3]{AnconaMarmora2025} assumes
a relative number-field action of full degree with
adjoint involution. Its remark explicitly places the
removal of those action hypotheses in Conjecture~3.1.
We do not transfer that theorem to an arbitrary
special Tate block. Neither numerical semisimplicity
nor a special-fibre identification with a sum of Tate
motives specifies the geometric form's real signature.

\paragraph{Summary.}
For Question~\ref{q:axis}, A17 gives a determinant
constraint when the residual block is algebraic. A17a
proves that the resulting arithmetic constraints still
allow both remaining rank-two and rank-three signatures;
A17b identifies the missing filtered-subobject step in
an attempt to apply the rank-two $p$-adic theorem.
The Hilbert invariant at the residue characteristic in
(A17.2) is not computed here for an arbitrary axis.
There is no geometric example of the wrong sign, and the
cases of residual rank two, and of multiplicity three on
a sixfold, remain open.

\paragraph{Sources.}
The inputs from \cite{Ancona2021} are Theorem~8.1,
Proposition~8.3, the quadratic-form reduction of \S9,
the comparison of \S10 and Proposition~10.8; those from
\cite{AnconaMarmora2025} are Theorem~3.2, Remark~3.3 and
Corollary~4.4. The filtered-module construction A17b is
proved directly above; no geometric realization theorem
for this example is used. In particular it does not
come with a compatible rational Betti factor whose form
polarizes its Hodge structure. It refutes only the
filtered-subobject inference, not the combined geometric
hypotheses of Ancona's theorem.

\section{Selecting one potential Tate direction and positive spans of arbitrary rank}\label{sec:b51}
\label{sec:c44-a16}

\begin{lemma}[A16: odd orthogonal selection]\label{res:A16}
Let $U/\mathbf F_q$ be smooth, geometrically connected and
quasiprojective of positive dimension. Let $\mathcal W$ be
a lisse $\mathbf Q_\ell$-sheaf, $\ell\ne p$, of odd rank
$d\geq1$, endowed with a nondegenerate symmetric form
preserved by arithmetic monodromy. Suppose that its geometric
monodromy closure contains $\operatorname{SO}(\mathcal W)$
and that every closed-point Frobenius characteristic
polynomial lies in $\mathbf Q[T]$.
Then a Zariski-dense set of closed points has exactly one
root-of-unity Frobenius eigenvalue counted with algebraic
multiplicity. This eigenvalue is simple and is $1$ or $-1$.
No semisimplicity or algebraicity of this line is asserted
or required.
\end{lemma}

\begin{proof}
Put $M=\operatorname{lcm}(1,\ldots,2d^2)$, which is even.
If a root of unity of order $n$ occurs in a rational degree-$d$
polynomial, then $\varphi(n)\leq d$ and $n\leq2d^2$.
For completeness, the elementary latter bound follows from
\[
 \frac{\varphi(n)^2}{n}
       =\prod_{a^e\parallel n}a^{e-2}(a-1)^2\geq\frac12,
 \tag{A16.1}
\]
where the product is over prime powers: the possible factor
less than one is $a=2,e=1$, whose value is $1/2$.
Consequently all root-of-unity eigenvalues of any Frobenius
in the statement are killed by the exponent $M$.

For an orthogonal matrix $g$ define the conjugacy-invariant
regular function
\[
 f(g)=[T^1]\det\bigl(TI-(g^M-I)\bigr),
 \tag{A16.2}
\]
where $[T^1]$ means the coefficient of $T$. In odd dimension
every orthogonal matrix has an eigenvalue $1$ or $-1$.
Thus $g^M$ has eigenvalue one, and $f(g)\ne0$ means precisely
that its eigenvalue one has algebraic multiplicity one.
This is a statement about a characteristic polynomial, so
Jordan blocks elsewhere cause no difficulty.

The restriction of $f$ to $\operatorname{SO}_d$ is not zero.
Over an algebraic closure a maximal torus has eigenvalues
\[
             1,t_1,t_1^{-1},\ldots,t_{(d-1)/2},t_{(d-1)/2}^{-1}.
\]
Choose each $t_i^M\ne1$. Then the zero eigenvalue of
$g^M-I$ is simple, so $f(g)\ne0$. For $d=1$ the function
on $\operatorname{SO}_1$ is simply $1$.
Zariski density of the geometric monodromy image in its
closure supplies a geometric image element $\gamma$ with
$f(\gamma)\ne0$.

Let $\Gamma$ be the compact arithmetic image. By continuity
and conjugacy invariance there is an open normal subgroup
$J\subset\Gamma$ such that the inverse image of the
conjugacy class of $\gamma$ in $\Gamma/J$ is contained in
$f\ne0$. This finite quotient comes from a finite etale
Galois cover of $U$. Its selected conjugacy class lies in
the geometric subgroup, because $\gamma$ does.

Apply finite-field Chebotarev with the constant-field coset
condition, as in \cite[Proposition~15.65]{TomeIIB}. More explicitly, if the finite
quotient cover has constant-field degree $\nu$, choose
sufficiently large extension degrees divisible by $\nu$;
the chosen geometric class is then in the permitted coset.
\cite[Theorem~3]{Entin2021} supplies points over such extensions with
Frobenius in that class. At those points $f(F)\ne0$.
By the cyclotomic bound and (A16.2), their total
root-of-unity multiplicity is exactly one.

If this point is presented as rational over an extension,
its Frobenius is a positive power of the Frobenius of its
underlying closed point. Passing to a positive power
preserves the total multiplicity of root-of-unity
eigenvalues: roots of unity remain such, and a number
whose positive power is a root of unity was already one.
Thus the underlying closed point has the same multiplicity
one. The construction works on every nonempty open subset
of $U$, whose fundamental group surjects onto that of $U$;
the monodromy image is unchanged. The selected closed
points are therefore Zariski dense. Finally, rationality
of their polynomial forces its unique root of unity to
be rational, hence $1$ or $-1$.
\end{proof}

\begin{corollary}[A16a: closed supersingular axes with positive spans of arbitrary rank]\label{res:A16a}
Let $N\geq0$ be any integer. With $E:y^2=x^3-x$, $A=E^6$
and $H=\sum h_i$ as in \cite[Theorem~15.1]{TomeIIB}, choose $N$ distinct points
$a_i\in E^4(K)$ over a finite number field and put
$Y_i=E^2\times\{a_i\}$. For $N=0$ take $K=\mathbf Q$
and impose no centre. For every sufficiently large $t$
there is an incidence family on a nonempty open
$U\subset\mathbf P^1_K$ of smooth genuine Lefschetz
axes $B_u=D_0\cap D_u$, $D_0,D_u\in|tH|$, containing all
the $Y_i$, with the following property.

After finitely many rational primes have been excluded,
for every remaining $p\equiv3\pmod4$ and every place of
$K$ above $p$, a Zariski-dense set of closed points of the
reduced parameter curve has the required positive axis
sign on the \emph{whole} $A_{B_u}$, unconditionally. The
ambient sixfold is supersingular. The explicit classes
\[
   w_i=[Y_i]_{B_u}-t^{-2}\kappa^*\alpha_0
\]
span a positive $N$-dimensional rational subspace $K_u$
with Gram matrix $6t^2I_N-J_N/(4t^2)$, provided
$24t^4>N$. At the selected points:
\begin{itemize}
\item if $N$ is odd, $A_{B_u}=K_u$;
\item if $N$ is even, $A_{B_u}=K_u$ or
      $A_{B_u}=K_u\perp\mathbf Qz_u$, with $q_B(z_u,z_u)>0$.
\end{itemize}
The known span $K_u$ has relative algebraic lifts. In the
even-$N$ case, no assertion is made that the possible
additional Tate line is algebraic or that a class on it
lifts. For $N=0$ the conclusion is positivity of a kernel
of dimension zero or one; nonvanishing is not claimed.
\end{corollary}

\begin{proof}
The disjoint-centre construction of \cite[Theorem~15.1]{TomeIIB} applies for any
$N$ up to, and including, its monodromy calculation. To
make the lack of a parity assumption at those steps
explicit, take $Z=\operatorname{Bl}_{\coprod Y_i}A$,
$L'=\pi^*\mathcal O_A(tH)(-\sum F_i)$, choose a general
$\widetilde D_0\in|L'|$, and vary a general auxiliary
hyperplane pencil on its induced embedding. For $N=0$
this just means $Z=A$ and $L'=\mathcal O_A(tH)$.
The normal-row ranks four and the rank-drop codimension
three on each two-dimensional centre give the original
smooth axes, and the nonempty open of Lefschetz lines
through $\widetilde D_0$ imposes the original-pencil
condition as in \cite[Theorem~15.1]{TomeIIB}. These statements do not involve
the parity of $N$.

Every centre has $H^2\alpha_0=[Y_i]_A$, normal self-intersection
$[Y_i]^2_{B_u}=6t^2$, and $\int_{Y_i}\alpha_0=1/4$.
Distinct centres are disjoint. These equalities give
the displayed Gram matrix, positive for $24t^4>N$.
The blockwise blowup formula and excess formula give
\[
 \mathcal W_N=\ker\kappa_*\cap\bigcap_iw_i^\perp
       \simeq \hbox{the auxiliary-pencil vanishing system},
 \quad
 \operatorname{rank}\mathcal W_N=3600t^6-165-N.
 \tag{A16.3}
\]
The isomorphism is isometric, as shown in \cite[Theorem~15.1]{TomeIIB}; disjointness
makes all exceptional blocks orthogonal. The formula remains
valid with an empty exceptional sum when $N=0$.
For every $N$ and sufficiently large $t$ the rank is positive
and
\[
                  h^{4,0}(\mathcal W_N)=62t^6-5>0.
\]
\cite[Exp.~XIX, Proposition~3.4]{SGA7II} and \cite[4.4.1--4.4.2]{DeligneWeilII}
therefore give full orthogonal geometric
monodromy in characteristic zero, independently of parity.

Spread this fixed incidence model and its finite omitted
parameter divisor over $\mathcal O_K[1/M_0]$, retaining
smooth families, disjoint centres, and finite etale
boundary. Exclude the finitely many rational primes below
all bad places or collisions, together with $2$, $\ell$
and the prime divisors of
$|\operatorname{GL}_{3600t^6-165-N}(\mathbf F_\ell)|$.
The stable-integral-image argument of \cite[Theorem~15.1]{TomeIIB}, using
the prime-to-$p$ specialization isomorphism of
\cite[Exp.~XIII, 2.9--2.12]{SGA1} then identifies the geometric image at
every remaining place with the characteristic-zero image.
It applies equally in odd and even ranks. Thus the full
orthogonal closure persists at every remaining place.
Infinitely many rational primes $p\equiv3\pmod4$ remain,
and $E$ is supersingular at all places above them.

The Frobenius polynomial on $\mathcal W_N$ is rational:
divide the normalized middle polynomial of $B_u$ by
the ambient factor from $A$ and by $(T-1)^N$ supplied
by the known relative cycles. If $N$ is odd, the rank
in (A16.3) is even and \cite[Proposition~15.65]{TomeIIB} supplies dense closed
points with no residual root of unity, giving
$A_{B_u}=K_u$ exactly as in \cite[Theorem~15.1]{TomeIIB}.
If $N$ is even, that rank is odd. A16 supplies
dense closed points with residual cyclotomic
multiplicity one. A15, with the known positive
span $K_u$, proves positivity of the entire algebraic
kernel and the stated dimension alternatives. This
last application does not infer an algebraic cycle
from a Frobenius root.

The selected closed parameter lifts in the fixed open
incidence model after an unramified extension of a
completed local trait. The centres and the divisor
polynomial $\alpha_0$ lift with it, giving relative
algebraic representatives of the known $w_i$. This
proves exactly the asserted liftability of $K_u$.
No construction or lifting of a possible additional
class is part of the argument.
\end{proof}

\paragraph{Scope and sources.}
This extends the family of axes of known sign to prescribed
positive spans of every rank. As in A15, the corresponding
full-height and $I(B)$ conclusions through
\cite[Proposition~15.7]{TomeIIB} also need (HSA). The general
fixed-axis case is not proved. The finite-field selection uses
\cite[Theorem~3]{Entin2021}, with its congruence condition on
the constant field. The geometric and monodromy inputs are
those of \cite[Theorem~15.1]{TomeIIB}; the sign of a possible
final algebraic line is given by A15.

\section{The cohomology-ring boundary of the tensor lifting method}\label{sec:b52}
\subsection*{A14a. Orthogonal freedom of the variable middle summand}

\textbf{Proposition.}
Let $X$ be an abelian variety of dimension $g=2r+2$, $r\ge1$,
over an algebraically closed field, and let
$\kappa:B\hookrightarrow X$ be a smooth complete intersection of
two ample divisors of the same class $h$. Work in rational
$\ell$-adic cohomology, with $\ell$ different from the
characteristic, and suppress Tate twists. Put
\[
 V=H^1(X),\qquad
 W=\ker\bigl(\kappa_*:H^{2r}(B)\to H^{2r+4}(X)\bigr),\qquad
 q(w,w')=(-1)^r\int_Bww'.
                                                               \tag{A14a.1}
\]
The ambient image is the graded algebra
\[
 R=\operatorname{im}\kappa^*
       \simeq\frac{\bigwedge^\bullet V}{\operatorname{Ann}(h^2)},
 \qquad
 \operatorname{Ann}(h^2)=\{\alpha:\alpha h^2=0\}.              \tag{A14a.2}
\]
Every cohomology group of $B$ is ambient except for the direct
summand $W$ in degree $2r$. If $\omega_B$ is the top class with
$\int_B\omega_B=1$, all remaining multiplication is described by
\[
   w\alpha=0\quad(w\in W,\ \alpha\in R^{>0}),\qquad
   ww'=(-1)^r q(w,w')\omega_B.                               \tag{A14a.3}
\]
Let $\operatorname{Sp}(V,h)$ denote the stabilizer of the
nondegenerate degree-two exterior tensor $h$.
There is a faithful action
\[
 \operatorname{Sp}(V,h)\times\operatorname O(W,q)
          \lhook\joinrel\longrightarrow
  \operatorname{Aut}_{\rm gr}\bigl(H^\bullet(B),h|_B,\int_B\bigr)
                                                               \tag{A14a.4}
\]
under which the first factor acts on $R$ through exterior powers
and fixes $W$ pointwise, while the second factor fixes $R$ pointwise.
In particular, the infinitesimal stabilizer of the cup ring,
polarization and \emph{any collection} of variable classes
contains the nonzero Lie algebra $\mathfrak{sp}(V,h)$.

\textbf{Proof.}
The exterior algebra description of $H^\bullet(X)$ is
\cite[I, Theorem~12.1]{MilneAV}.
Self-intersection gives
\[
                         \kappa_*\kappa^*\alpha=h^2\alpha.
                                                               \tag{A14a.5}
\]
For $j\le2r$ weak Lefschetz makes $\kappa^*:H^j(X)\to H^j(B)$
injective, and it is an isomorphism for $j<2r$.
Hard Lefschetz makes $L_h^2$ injective in all these degrees.
Consequently both kernels in (A14a.2) are zero there.

For $j>2r$, the Gysin map
\[
                    \kappa_*:H^j(B)\longrightarrow H^{j+4}(X)
\]
is an isomorphism: its Poincare dual is the weak Lefschetz
isomorphism in degree $4r-j<2r$. The map $L_h^2$ onto
$H^{j+4}(X)$ is surjective. One way to see the last assertion
is to apply hard Lefschetz in the dual degree; equivalently,
it is the upper-half surjectivity in each Lefschetz string.
Equation (A14a.5) therefore makes $\kappa^*$ surjective in
these degrees and identifies its kernel with
$\ker L_h^2$. This proves (A14a.2) in every degree. The
annihilator is an ideal, as required for the displayed algebra
quotient.

In degree $2r$, $L_h^2:H^{2r}(X)\to H^{2r+4}(X)$ is an
isomorphism. Thus self-intersection gives the orthogonal
decomposition
\[
                        H^{2r}(B)=R^{2r}\perp W.
                                                               \tag{A14a.6}
\]
The form on $R^{2r}$ is
$(-1)^r\int_X\alpha\beta h^2$, which is nondegenerate by
hard Lefschetz, so $W$ is nondegenerate too.

If $w\in W$ and $\alpha$ has positive ambient degree,
projection formula gives $\kappa_*(w\kappa^*\alpha)=0$.
The product is above the middle degree; the Gysin isomorphism
just proved makes it zero. Products past the top degree are
zero as well. The product of two degree-$2r$ variable classes
is determined by their top trace, proving (A14a.3).

An element of $\operatorname{Sp}(V,h)$ acts on the exterior
algebra, preserves $h^2$ and its annihilator, and therefore
acts on $R$. It preserves the top trace because
$h^g\ne0$ generates the one-dimensional top cohomology of $X$:
fixing $h$ fixes that generator. In particular it preserves
the form on $R^{2r}$ and fixes $\omega_B$.
Extend this action by the identity on $W$.
Similarly extend an isometry of $(W,q)$ by the identity on
$R$. Formulas (A14a.3) verify every mixed or variable product;
ambient products are already preserved. The two actions commute.
Their product is faithful because the first factor is
faithful in degree one and the second is faithful on $W$.
This proves (A14a.4).

Finally, any collection of elements of $W$ is fixed by the
entire first factor. Its Lie algebra has dimension
$g(2g+1)>0$. Thus the asserted infinitesimal stabilizer is
nonzero, for every choice of those elements.
\hfill$\square$

\paragraph{Exact consequence for the lifting attack.}
\cite[Theorem~15.26]{TomeIIB} and A14 obstruct lifting by exhibiting an
intrinsic fourfold cup tensor on an eight-dimensional
$H^1$ space whose infinitesimal stabilizer is zero.
The proposition proves that this criterion cannot be
recovered from the graded cup ring of an axis, its
polarization, and variable classes alone. Those data retain
the full ambient symplectic symmetry acting in degree one.
In particular, replacing the A14 centre by several centres,
or replacing its class by a difference with zero ambient
pushforward, cannot retain that same zero-stabilizer
certificate through ordinary cup products.

This is a limitation of that specific tensor method.
It does not assert that a variable class lifts, that a
formal Hodge structure on this algebra is realized
geometrically, or that the primitive intersection form is
positive. Constraints involving the period variation,
the Hodge numbers of a lift, algebraic correspondences
outside the cup ring, or integral and crystalline data
are additional information and are not addressed by
(A14a.4).

\paragraph{Relation to Question~\ref{q:axis}.}
The variable summand is the cohomological container of
$A_B$ in \cite[Theorem~17.3]{TomeIIB}. This proposition
sharpens the obstruction to approach~(a), lifting in
general, and to cup-product versions of approach~(b).
It gives no further instance of the desired sign.

\section{Relative Fermat correspondences with good reduction}\label{sec:b53}

\subsection{The exact geometric input}

\begin{proposition}[F08]\label{res:F08}\label{F08}
Fix an integer $d\geq2$, put
\[
 S_d=\operatorname{Spec}\mathbf Z[1/d,\zeta_{2d}],\qquad
 \epsilon=\zeta_{2d},\qquad \epsilon^d=-1,
\]
and write
\[
 F_n=\{x_0^d+\cdots+x_{n+1}^d=0\}\subset\mathbf P^{n+1}_{S_d},
 \quad C=F_1,\quad J=\operatorname{Pic}^0_{C/S_d}.
\]
There is a finite direct sum
\[
 M_n=\bigoplus_{(s,t)}h(J^{s}/S_d)(-t)^{\oplus a_{n,s,t}},
 \qquad a_{n,s,t}\in\mathbf Z_{\geq0},\quad s,t\geq0,
 \tag{F08.1}
\]
and relative rational Chow correspondences
\[
 \alpha_n:h(F_n/S_d)\longrightarrow M_n,
 \qquad
 \beta_n:M_n\longrightarrow h(F_n/S_d),\qquad
 \beta_n\alpha_n=\operatorname{id}.
 \tag{F08.2}
\]
Here $J^0=S_d$ and the convention is
$\mathbb L=\mathbf1(-1)$. All schemes in this assertion are smooth
and projective over $S_d$; $J$ is an abelian scheme. The same conclusion
holds for every finite product of the $F_n$, with the corresponding
products of Jacobians. These identities specialize to every geometric
fibre of characteristic $p\nmid d$, including characteristic $2$
when $d$ is odd.

In particular, for every such fibre and every $r$, an algebraic
correspondence extending over the same characteristic-zero model gives
a split injection
\[
 H^{2r}(F_n)\longrightarrow
 \bigoplus_{s,t}H^{2r-2t}(J^s)(-t)^{\oplus a_{n,s,t}}.
 \tag{F08.3}
\]
Hypothesis~(HSA) is needed only when the positive-form comparison
of \cite[Theorem~15.62]{TomeIIB} is used to infer the Hodge standard
conjecture on the special fibre.
\end{proposition}

\begin{proof}
All the Fermat schemes are smooth over $S_d$: since $d$ is a unit,
the partial derivatives cannot vanish simultaneously at a projective
geometric point. The scheme $F_0$ consists of $d$ disjoint sections,
because the roots of $u^d=-1$ lie in the base ring and their pairwise
differences are units after $d$ is inverted. For example, this last
assertion follows from the discriminant of $u^d+1$, which is a unit
times $d^d$. Consequently
\[
 h(F_0/S_d)=\mathbf1^{\oplus d}.
 \tag{F08.4}
\]
The curve has the section $e=[1:\epsilon:0]$. Its relative Jacobian
therefore exists as an abelian scheme, and its normalized universal
Poincar\'e bundle exists on $C\times_{S_d}J$.

\paragraph{The relative Shioda--Katsura map.}
For $n\geq2$, use coordinates $[x_0:\cdots:x_n]$ on $F_{n-1}$
and $[y_0:y_1:y_2]$ on $C$. The rational map is
\[
 \phi_n:F_{n-1}\times C\dashrightarrow F_n,
 \quad (x,y)\longmapsto
 [x_0y_2:\cdots:x_{n-1}y_2:
       \epsilon x_ny_0:\epsilon x_ny_1].
 \tag{F08.5}
\]
Indeed, the sum of the $d$-th powers of the displayed coordinates is
\[
 y_2^d\sum_{i=0}^{n-1}x_i^d
      -x_n^d(y_0^d+y_1^d)
 =-y_2^dx_n^d+x_n^dy_2^d=0.
\]
Its base ideal is precisely the ideal $(x_n,y_2)$, with the equations
understood after local trivialization of the two hyperplane bundles.
To check this near the proposed centre, at least one $x_i$ with
$i<n$ is a unit in a projective chart and at least one $y_j$ with
$j<2$ is a unit. The sections defining the map then generate both
$y_2$ and $x_n$. Outside that centre at least one defining section
is nonzero. The centre is
\[
 Z_n=\{x_n=0\}\times\{y_2=0\}
       =F_{n-2}\times F_0
       \subset P_n:=F_{n-1}\times C.
 \tag{F08.6}
\]
It is smooth of relative codimension two. Hence
\[
 b_n:Y_n=\operatorname{Bl}_{Z_n}(P_n)\longrightarrow P_n
\]
is smooth and projective over $S_d$. The defining sections generate
an invertible ideal on the blowup, so (F08.5) extends to a morphism
$f_n:Y_n\longrightarrow F_n$.

This morphism has generic degree $d$ on every geometric fibre. To
see the degree explicitly, work on the nonempty target open set
\[
 A:=\sum_{i=0}^{n-1}z_i^d\ne0.
\]
On the exceptional divisor the first block of coordinates is a
scalar multiple of a point of $F_{n-2}$, so $A=0$ there. The
proper transforms of $x_n=0$ and $y_2=0$ also map into $A=0$.
Consequently every preimage on this open set has $x_ny_2\ne0$. Normalize
$x_n=y_2=1$. A preimage of a representative
$[z_0:\cdots:z_{n+1}]$ is then determined by
\[
 x_i=\lambda z_i\ (i<n),\qquad
 y_j=\lambda\epsilon^{-1}z_{n+j}\ (j=0,1),
 \qquad \lambda^d=-A^{-1}.
 \tag{F08.7}
\]
Both Fermat equations follow from this one scalar equation and the
target equation. Its $d$ solutions are distinct because $d$ is
invertible. They give distinct points, since both projective
normalizations have been fixed. Thus the map is finite \'etale of
degree $d$ on this open set, as also established in
\cite[Lemmas~1.1--1.3]{ShiodaKatsura1979}. Projection formula, or directly
composition of graph correspondences, now gives
\[
 (f_n)_*f_n^*=d\,\operatorname{id}_{h(F_n/S_d)}.
 \tag{F08.8}
\]
There is no assertion that $f_n$ is finite everywhere. The identity
is valid for a proper generically finite morphism between these
smooth schemes; contracted exceptional strata introduce no term in
the composition $(f_n)_*f_n^*$.

\paragraph{The codimension-two blowup correspondence.}
Let $j:E_n\hookrightarrow Y_n$ and $p:E_n\to Z_n$ be the exceptional
divisor and its projection. The relative blowup formula is
\[
 \Phi=(b_n^*,j_*p^*):
 h(P_n/S_d)\oplus h(Z_n/S_d)(-1)
       \xrightarrow{\ \sim\ }h(Y_n/S_d).
 \tag{F08.9}
\]
In this codimension-two case its inverse is explicitly
\[
 \Psi=((b_n)_*,-p_*j^*).
 \tag{F08.10}
\]
For completeness the four components of $\Psi\Phi$ can be checked
without a general inverse formula. They use
$(b_n)_*b_n^*=1$, $p_*p^*=0$ for the projective-line bundle $p$,
and
\[
 j^*j_*=-\xi\cdot,
 \qquad \xi=c_1(\mathcal O_{E_n}(1)),\qquad
 p_*(\xi p^*a)=a.
\]
The off-diagonal components are zero and the two diagonal
components are identities. The blowup formula for Chow groups
states that $\Phi$ is surjective as well. It holds after product
with every smooth projective test scheme over $S_d$; thus the
relative Manin identity principle gives $\Phi\Psi=1$ as Chow
correspondences. These are the usual intersection-theoretic
blowup identities over a regular base. Over a field they are
displayed, with an explicit inverse, in \cite[Proposition~5.1 and
Theorem~5.3]{Vial2013}. The same proof uses the relative intersection theory
of \cite[\S\S20.1--20.2]{Fulton}; no resolution of singularities is used.

Combining (F08.8)--(F08.10) gives a concrete split injection
\[
 h(F_n/S_d)\ 
 \underset{\frac1d(f_n)_*\Phi}{\stackrel{\Psi f_n^*}{\rightleftarrows}}\ 
 h(F_{n-1}/S_d)\otimes h(C/S_d)
       \oplus h(F_{n-2}/S_d)(-1)^{\oplus d}.
 \tag{F08.11}
\]
In particular, the projector onto the image in the right-hand
side is
\[
 \frac1d\,\Psi f_n^*(f_n)_*\Phi.
 \tag{F08.12}
\]
It is idempotent by (F08.8). This supplies the requested explicit
Chow projector rather than only an injection of realizations.

\paragraph{Induction to powers of the curve.}
Starting with (F08.4) and $h(F_1)=h(C)$, (F08.11) shows that
$h(F_n)$ is a retract of
\[
 \bigoplus_{t=0}^{\lfloor n/2\rfloor}
     h(C^{n-2t}/S_d)(-t)^{\oplus m_{n,t}},
 \tag{F08.13}
\]
where the nonnegative integers may be chosen recursively as
\[
 m_{0,0}=d,\quad m_{1,0}=1,\quad
 m_{n,t}=m_{n-1,t}+d\,m_{n-2,t-1},
 \tag{F08.14}
\]
with all unspecified indices zero. For example, the right sides
for $n=2,3$ are respectively
$h(C^2)\oplus\mathbb L^{\oplus d^2}$ and
$h(C^3)\oplus h(C)(-1)^{\oplus(d^2+d)}$.
The retractions are composites and tensor products of the
specified correspondences, so remain defined over the original
base.

\paragraph{A direct relative curve-to-Jacobian splitting.}
We record a construction that avoids needing a separate relative
isomorphism theorem for $h^1(C)$ and $h^1(J)$. The section $e$ has
trivial normal bundle. In the affine chart $x_0=1$, write
$u=x_1,v=x_2$ and $1+u^d+v^d=0$. Along $e$ the derivative
$du^{d-1}=d\epsilon^{d-1}$ is a unit, so the conormal of $e$
is freely generated by $v$. Consequently the standard relative
curve projectors
\[
 \pi_0=[e\times C],\qquad \pi_2=[C\times e],\qquad
 \pi_1=[\Delta_C]-\pi_0-\pi_2
 \tag{F08.15}
\]
are orthogonal idempotents. The only extra term that might occur
over a positive-dimensional base in their composition is the
self-intersection of the section, and it is zero by the trivial
normal bundle. Thus
\[
 h(C/S_d)=\mathbf1\oplus h^1(C/S_d)\oplus\mathbb L.
 \tag{F08.16}
\]

Let $a:C\to J$ send a point $x$ to
$\mathcal O_C(x-e)$, and let $\mathcal P$ be the universal
degree-zero line bundle on $C\times J$, normalized along
$e\times J$. The universal property of the relative Picard
scheme gives
\[
 (1_C\times a)^*\mathcal P
  \simeq\mathcal O_{C\times C}
              (\Delta_C-e\times C-C\times e).
 \tag{F08.17}
\]
Indeed, its restriction to a fibre of the second projection is
$\mathcal O_C(x-e)$, and the right-hand bundle is trivial along
$e\times C$, using the same normal-bundle trivialization. Those
two properties characterize the normalized Poincar\'e family.
Put $\gamma=c_1(\mathcal P)\in
\operatorname{CH}^1(C\times J)_{\mathbf Q}$, a degree-zero
correspondence from $C$ to $J$. Composition with the transpose
graph of $a$ is pullback in the second factor, so (F08.17) says
\[
 a^*\gamma=\pi_1.
 \tag{F08.18}
\]
Therefore
\[
 h^1(C/S_d)
 \underset{\pi_1a^*}{\stackrel{\gamma\pi_1}{\rightleftarrows}}
 h(J/S_d)
\]
is a split injection. The assertion also covers genus zero, when
the displayed primitive curve projector is zero. Combining with
(F08.16), $h(C)$ is a retract of
\[
 U=\mathbf1\oplus h(J)\oplus\mathbb L.
 \tag{F08.19}
\]
Expanding $U^{\otimes k}$ shows that each $h(C^k)(-t)$ is a
retract of a finite direct sum of terms $h(J^s)(-u)$ with
$s,u\geq0$. This turns (F08.13) into (F08.1)--(F08.2).

Finally, tensor products of split injections and retractions are
split injections and retractions. This proves the assertion for
products. Pullback to characteristic-zero fibres and to geometric
special fibres respects every graph, first Chern class, blowup
identity, and correspondence composition used above. Since no
prime outside those dividing $d$ was inverted, the same
construction works at each $p\nmid d$. This proves (F08.3).
\end{proof}

\subsection{Relative primitive projectors and scope of transfer}

\begin{lemma}[F09]\label{res:F09}\label{F09}
Let $n\geq1$, write $h=c_1(\mathcal O_{F_n}(1))$, and use rational
coefficients.
There is an explicit relative projector
\[
 p_n=[\Delta_{F_n}]
       -\frac1d\sum_{i=0}^{n}h^{n-i}\times h^i.
 \tag{F09.1}
\]
Its realization is the primitive middle cohomology of the Fermat
hypersurface. Algebraic relative correspondences represent the
Lefschetz operator and its lowering operator on $H^*(F_n)$.
For products of Fermat hypersurfaces, their tensor constructions
give the corresponding operators and primitive projectors for
every polarization that is a positive rational combination of the
factor hyperplane classes. These assertions are
unconditional and compatible with all the fibres of F08.
\end{lemma}

\begin{proof}
The $n+1$ coordinate sections $x_0,\ldots,x_n$ of
$\mathcal O_{F_n}(1)$ have no common zero on $F_n$. Thus
$h^{n+1}=0$ in the Chow ring. Moreover the degree of $h^n$ on
each fibre is $d$. The correspondences
\[
 q_i=\frac1d h^{n-i}\times h^i\quad(0\leq i\leq n)
\]
are consequently orthogonal idempotents, with image
$\mathbb L^i$. These assertions follow either by composing the
two factorized cycles or by the degree formula; an exponent
greater than $n$ contributes zero by $h^{n+1}=0$, and an exponent
less than $n$ contributes zero under proper pushforward to the
base. Formula (F09.1) is therefore idempotent.

Weak Lefschetz and Poincar\'e duality for a smooth hypersurface
identify all cohomology outside degree $n$ with these ambient
Tate classes. In degree $n$ they remove the ambient class when
$n$ is even. The remaining subspace is exactly the primitive
middle cohomology. This identification is valid in the complex
fibre and, by smooth proper base change and the relative
hyperplane class, in every geometric good fibre.

On the span of $1,h,\ldots,h^n$, set
\[
 L(h^i)=h^{i+1},\qquad
 \Lambda(h^i)=i(n-i+1)h^{i-1},
 \tag{F09.2}
\]
with the endpoint values zero. Set both operators zero on the
image of $p_n$. The maps between the displayed Tate summands
are algebraic relative correspondences. In realization, this
$L$ equals cup product with $h$: primitive middle classes are
annihilated by $h$. The operator $\Lambda$ is the usual
$\mathfrak{sl}_2$ lowering operator. In particular, inverse
Hard Lefschetz maps are algebraic and extend over $S_d$.

For a product polarization $\sum_j a_jh_j$, with rational
$a_j>0$, take $L=\sum_j a_jL_j$ and
$\Lambda=\sum_j a_j^{-1}\Lambda_j$ on the tensor product.
Their commutator is the sum of the factor degree operators,
so these are the raising and lowering operators for the same
$\mathfrak{sl}_2$ representation. The first realizes cup
product by the specified polarization.
Finite-dimensional $\mathfrak{sl}_2$ representation theory over
$\mathbf Q$ expresses the Lefschetz decomposition projectors
and the inverses of each nonzero Lefschetz map as rational
combinations of these operators and degree projectors. This
supplies algebraic relative correspondences with the stated
realizations.

We do not assert that the diagonal cup correspondence composed
with $p_n$ vanishes in the Chow group. The operators just
constructed have the required cohomological actions; the
possible homologically trivial difference is irrelevant to
the claimed realization statements.
\end{proof}

\begin{corollary}[F10: Fermat positivity under (HSA)]\label{res:F10}
\label{F10}
Let $k$ be an algebraic closure of a finite field of characteristic
$p$, let $p\nmid d$, and let
\[
 X=\prod_{j=1}^{m}F_{n_j,d,k},\qquad n_j\geq1.
\]
Assume (HSA). Then the Hodge standard conjecture holds for $X$ with
respect to every ample class $h=\sum_j a_jh_j$, where
$a_j\in\mathbf Q_{>0}$ and $h_j$ is the pullback of the Fermat
hyperplane class. In particular this proves it for every power
of every positive-dimensional Fermat hypersurface with its product hyperplane
polarization. If every $n_j\geq3$, the conclusion holds for
every ample class of $X$.

This deduction uses \cite[Theorem~15.62]{TomeIIB} and F08--F09 only. It uses
no transfer of positivity along finite covers and no lifting of
algebraic cycles from the special fibre.
\end{corollary}

\begin{proof}
Choose a closed point of $S_d$ above $p$ and localize at that
point. The result is a mixed-characteristic discrete valuation
ring whose fraction field embeds into $\mathbf C$. Base
extension to its geometric special fibre gives the specified
Fermat schemes over $k$. After multiplying $h$ by a positive
integer, it is the class of a relatively ample line bundle on
this model. Scaling by such an integer changes every relevant
primitive intersection form by a positive scalar and hence
does not affect the asserted sign.

For each even degree $2r\leq\dim X$, take the full primitive
summand for this relative ample class. By F09 its projector
and inverse Lefschetz map are represented by algebraic
correspondences over the same base. Poincar\'e duality and
the inverse Lefschetz map give the inverse of the restricted
primitive pairing, also algebraically. F08 gives a split
injection of the entire cohomology of $X$ into the stated
Tate-twisted cohomology of abelian schemes, and hence an
injection on this primitive summand. All the hypotheses of
\cite[Theorem~15.62]{TomeIIB} hold. Its conclusion is precisely positivity of
\[
 (-1)^r\int_X xyh^{\dim X-2r}
\]
on the rational algebraic primitive classes, with exactly the
conditional input recorded there. This proves the first
assertion for all primitive degrees.

Suppose now that every $n_j\geq3$. Weak Lefschetz gives
$H^1(F_{n_j,d,k})=0$ and
$H^2(F_{n_j,d,k},\mathbf Q_\ell)=\mathbf Q_\ell h_j$.
The N\'eron--Severi cycle map is injective after tensoring
with $\mathbf Q_\ell$, so each factor has rational
N\'eron--Severi group spanned by its hyperplane class.
K\"unneth and $H^1=0$ give the same assertion for the product:
its rational N\'eron--Severi group has basis the $h_j$.
Thus any rational ample class is $\sum_j a_jh_j$ with
rational coefficients. Restricting it to a curve in the
$j$-th factor with all other coordinates fixed shows
$a_j>0$. Such a class is covered by the first assertion.
For factors of dimension two, extra divisor classes can
occur and this last argument is not asserted. For products
of curves, cross terms in the N\'eron--Severi group can also
occur; the first assertion remains as stated.
\end{proof}

\paragraph{What these results do and do not transfer.}
F08 provides a relative split injection into cohomology of
abelian schemes with good reduction. F09 provides the relative
primitive projectors and algebraic inverse Lefschetz maps.
The positive-form comparison of \cite[Theorem~15.62]{TomeIIB} compares the
chosen primitive cup form with the pullback of the abelian
Weil-star form, using positivity of the generic complex Hodge
polarizations and constancy of the comparison endomorphism's
characteristic polynomial; it needs (HSA). No implication from an
arbitrary abstract motivic injection to preservation of a
chosen positive form is asserted here.

The distinction between finite covers and this construction is
essential: $f_n$ contracts strata. Pullback of an ample class
can be nef without being ample. The proof of F08 never uses
positivity of that pullback, and F09 uses the original ample
hyperplane classes instead. Thus no limit argument over nef classes and no transfer of
positivity along finite covers enters the geometric statements.

\subsection{Sources}

\begin{itemize}
\item \cite{ShiodaKatsura1979}: Lemma~1.1 and~(1.3) give the
degree-$d$ map; Lemma~1.2 resolves it by the specified blow-up;
Lemma~1.3 gives the finite \'etale open part; Theorem~1.7 and
diagram~(1.25) give the full blow-up, quotient and blow-down
construction; and Remark~1.8 states that the construction works
over $\mathbf Z[1/d,\zeta_{2d}]$ in the category of smooth
projective schemes.
\item \cite[Proposition~5.1 and Theorem~5.3]{Vial2013}: the Chow
blow-up formula, and the explicit motivic inverse by Manin's
identity principle. These are stated over a field; the relative
use in F08 is through the same intersection-theoretic identities
over the regular base.
\item \cite[Proposition~6.7 and \S\S20.1--20.2]{Fulton}, for the
blow-up identities and intersection theory over a regular base.
The relative framework for Chow motives over Dedekind bases is
also stated in \cite[\S4.2]{LagaShnidman}, citing
\cite[\S1, Remark~1.1]{Kunnemann1994}; the special motive
isomorphism of \cite{LagaShnidman} is not used.
\item \cite[\S3]{Guletskii2018} defines relative rational Chow
correspondences over a regular Dedekind base, citing
\cite[\S\S20.1--20.2]{Fulton} and \cite[Remark~1.1]{Kunnemann1994}. The paragraph before
Lemma~3.1 there identifies the self-intersection correction of
the section in the two Tate projectors of a curve; in F08 this
correction is zero by the explicit trivialization of the normal
bundle of the Fermat section. Section~2 there gives the framework
of normalized relative Poincar\'e bundles.
\end{itemize}

\section{F11: a degree-seven Fermat block with extra special classes}\label{sec:b54}
\label{sec:F11}
\paragraph{Statement.}
Let \(X/\mathbb F _2\) be the Fermat fourfold
\[
 X:\quad x_0^7+\cdots+x_5^7=0\subset\mathbb P^5,\qquad T=X\times X,
\]
and put \(K=\mathbb Q(\zeta _7)\). Work over \(\mathbb F _8\) when using
the diagonal automorphisms. There is an explicit relative rational Chow
projector \(e_\alpha\), of cohomological rank six, with
\(\alpha=(1,1,1,3,3,5)\), such that:
\begin{enumerate}
\item In the characteristic-zero Fermat lifting its Hodge types are
\((3,1),(2,2),(1,3)\), each twice, and it has no nonzero rational Hodge
class. On the special fibre Frobenius \(8\) is exactly \(8^2\) on this
whole rank-six block.
\item The fourfold is not supersingular: the character
\(\beta=(1,1,1,1,1,2)\) has normalized Newton slopes \(1,3\).
\item The rank-36 block \(W=e_\alpha\otimes e_\alpha\) in the primitive
middle cohomology of \(T\) splits into six rational rank-six blocks
\(W_r\), \(r=1,\ldots,6\). Only \(W_6\) has rational Hodge classes on the
generic fibre; its entire rank-six space is spanned by explicit
correspondence classes.
\item \emph{Assume (TA).} Then the special block \(e_\alpha\)
and hence \(W\) are spanned by algebraic cycle classes. Thus \(W\)
contains thirty independent special algebraic directions, in
\(\bigoplus_{r=1}^5W_r\), which cannot be specializations of generic
algebraic cycle classes in the fixed Fermat lifting, even after finite
extension of its base trait.
\end{enumerate}
The first three assertions need no hypothesis. The last does not
construct equations for the thirty cycles; it proves their existence
and independence under (TA). It makes no assertion about lifting
those classes in a different deformation. F13 below proves this
algebraicity assertion without (TA), by explicit ruled surfaces.

\begin{proof}
We use the relative Fermat model over
\(\mathbb Z[1/7,\zeta _{14}]\) of F08 and a mixed-characteristic trait
above \(2\). The group \(G=\mu _7^6/\mu _7\) acts diagonally.
Its primitive degree-four characters are the tuples
\(a=(a_0,\ldots,a_5)\), with each \(a_i\in\{1,\ldots,6\}\) and
\(\sum a_i\equiv0\pmod7\). Each occurs once. For a character \(\chi_a\),
the usual group-ring idempotent
\[
 e_a=\frac1{|G|}\sum_{g\in G}\chi_a(g)^{-1}g^*
\]
is defined after adjoining coefficient field \(K\). The orbit sum
\[
 e_{[a]}=\sum_{t=1}^{6}e_{ta}
\]
has rational coefficients and is an actual relative Chow idempotent.
Every such orbit has six elements, since one nonzero coordinate already
forces the stabilizer in \((\mathbb Z/7)^\times\) to be trivial.
The projector is self-adjoint: transposition takes \(e_a\) to \(e_{-a}\).
The group algebra acts on its realization through the field \(K\), and
that realization is a rank-one \(K\)-module.

The classical Fermat character formula is
\[
 q(a)=\frac{\sum_i\langle a_i\rangle}{7}-1,\qquad
 H_a\subset H^{4-q(a),q(a)}.
\]
See \cite[Proposition~1.7]{Ran1980}.
For \(\alpha=(1,1,1,3,3,5)\) one obtains, in the order \(t=1,\ldots,6\),
\[
 (q(t\alpha))_{t=1}^6=(1,2,1,3,2,3).
\]
A rational Hodge class would generate, under \(\mathbb Q[G]\), a
nonzero rational subrepresentation consisting of Hodge classes.
The orbit representation is irreducible over \(\mathbb Q\), so this
would force its whole realization to have type \((2,2)\), contradicting
the displayed types. Thus its rational Hodge space is zero.

Here is an exact Jacobi-sum calculation. Write
\(\mathbb F _8=\mathbb F _2[\tau]/(\tau^3+\tau+1)\), choose
\(\chi(\tau)=\zeta _7\), and let
\(\psi(x)=(-1)^{\operatorname{Tr}_{\mathbb F _8/\mathbb F _2}(x)}\).
Set \(G_a=\sum_{x\in\mathbb F _8^\times}\chi(x)^a\psi(x)\).
Squaring \(x\) shows that \(G_a\) is constant on
\(H=\{1,2,4\}\) and on \(-H=\{3,5,6\}\). Put
\[
 A=\zeta _7+\zeta _7^2+\zeta _7^4,\quad
 B=\zeta _7^3+\zeta _7^5+\zeta _7^6,\quad \delta=A-B.
\]
The seven nonzero elements have additive-character values \(-1\) at
\(1\), \(+1\) at \(\tau,\tau^2,\tau^4\), and \(-1\) at
\(\tau^3,\tau^5,\tau^6\). Hence
\[
 A+B=-1,\quad AB=2,\quad \delta^2=-7,\qquad
 G_H=-1+\delta,\quad G_{-H}=-1-\delta,\quad G_HG_{-H}=8.
\]
The primitive Frobenius eigenvalue in dimension four is
\[
 j(a)=\frac{\prod_{i=0}^5G_{a_i}}8.
\]
This is the even-dimensional convention of
\cite[\S3, (3.1)--(3.10)]{ShiodaKatsura1979}.  The five-variable
convention and its identification with Frobenius are also stated in
\cite[\S5]{vanderGeerKatsura2003}, for arbitrary Fermat dimension and
degree; the Calabi--Yau restriction there is imposed only after the
Jacobi-sum and valuation formulas. Equivalently, fix the first nonzero coordinate
to \(1\) and use the five-variable Jacobi sum; the product of the five
remaining characters is nontrivial, and \(G_aG_{-a}=8\) gives the formula.

The tuple \(\alpha\) has three entries in \(H\) and three in \(-H\).
Every multiple \(t\alpha\) retains this balance. Consequently
\[
 j(t\alpha)=8^3/8=64=8^2\qquad(t=1,\ldots,6).
\]
For \(\beta\), all six entries lie in \(H\), so
\[
 j(\beta)=(-1+\delta)^6/8=36-20\delta.
\]
It has polynomial \(z^2-72z+4096\). Its Newton polygon at \(2\), with
vertices \((0,12),(1,3),(2,0)\), gives valuations \(9\) and \(3\).
After division by \(v_2(8)=3\) these are slopes \(3\) and \(1\).
This proves nonsupersingularity.

The characters of \(W\) are all \((t\alpha,s\alpha)\). Their rational
orbits are
\[
 W_r:\quad\{(t\alpha,rt\alpha):t=1,\ldots,6\},
 \qquad r\in(\mathbb Z/7)^\times.
\]
They give six mutually orthogonal relative rational projectors.
Their Hodge second indices are
\[
\begin{array}{c|rrrrrr}
 r\backslash t&1&2&3&4&5&6\\ \hline
 1&2&4&2&6&4&6\\
 2&3&5&4&4&3&5\\
 3&2&5&3&5&3&6\\
 4&4&3&3&5&5&4\\
 5&3&3&2&6&5&5\\
 6&4&4&4&4&4&4
\end{array}
\]
The same irreducibility argument gives no rational generic Hodge
class for \(r\ne6\). The block \(W_6\) is entirely of type \((4,4)\).
Let \(g\) multiply the first coordinate of \(X\) by \(\zeta _7\).
The six projected graph correspondences \(e_\alpha\Gamma_{g^j}\),
\(j=0,\ldots,5\), are supported cohomologically in \(W_6\).
Under Poincare duality they realize \(1,g,\ldots,g^5\) on the rank-one
\(K\)-module. They are independent since \(g\) has minimal polynomial
\(\Phi_7\), of degree six; hence they span \(W_6\).
Each factor \(e_\alpha H^4(X)\) is primitive middle cohomology and is
annihilated by its hyperplane class. Thus \(W\subset P^8(T)\) for
every positive weighted product polarization.

For the last assertion only, assume (TA). F08 gives an algebraic injection and
retraction from the Fermat motive into a finite sum of Tate twists
of abelian motives. Tate surjectivity passes to the retract: inject
an invariant class, express its image by algebraic classes, and
apply the algebraic retraction. Since all of \(e_\alpha H^4(X)(2)\)
is Frobenius-\(8\)-invariant, it is spanned by six independent
algebraic classes. Their exterior products span all thirty-six
dimensions of \(W(4)\). The projectors for \(r=1,\ldots,5\) produce
the thirty-dimensional algebraic subspace in the statement.

Specialization commutes with the relative projectors. Every generic
algebraic class has zero projection to those five blocks by the Hodge
calculation. Its specialization therefore has zero projection there.
Every nonzero special algebraic class in their sum consequently
fails to lift as an algebraic cycle class in this Fermat model.
The same argument applies after every finite base extension.
\end{proof}

\section{F12: Frobenius symmetry removes the rank-six sign ambiguity}\label{sec:b55}
\label{sec:F12}
\paragraph{Statement.}
For \(X/\overline{\mathbb F}_2\) above and \(T=X\times X\):
\begin{enumerate}
\item Unconditionally, \(B(X)\), \(B(T)\), \(I_{\rm num}(X)\), and
\(I_{\rm num}(T)\) hold for every ample class.
\item Unconditionally, numerical and \(13\)-adic homological
equivalence agree on all algebraic cycles of \(X\) and \(T\).
Consequently \(I_{13}(X)\) and \(I_{13}(T)\) hold for every ample class.
\item Under (HSA) and (TA), the same cohomological statement holds
for every \(\ell\ne2\), by F10 (or by the algebraic abelian retraction
and \(D_\ell\) for abelian varieties). F14 below proves it for \(X\)
without these hypotheses, using additional explicit cycles; it does
not do so for \(T\).
\end{enumerate}
The proof of the first two assertions uses the theorem of Ancona
and Marmora \cite{AnconaMarmora2025}. It does not assert Tate
surjectivity for the block in F11.

\paragraph{Source.}
In \cite{AnconaMarmora2025}, \S2.3 uses homological motives obtained
from Chow motives; Theorem~3.2 and Remark~3.3 give the signature
congruence and the alternative of zero or full dimension; Lemma~3.4
gives the full-rank comparison with realizations.

\paragraph{Rank-six numerical sign lemma.}
Let \(M\) be a relative homological motive over the integers of a finite
extension of \(\mathbb Q_2\), with
\(q:\operatorname{Sym}^2M\to\mathbf1\). Suppose its realization has
dimension six, \(K=\mathbb Q(\zeta _7)\) acts on \(M\), the adjoint
on \(K\) is conjugation, and \(q_B\) polarizes its Hodge structure.
Suppose an algebraic endomorphism \(u\) of the special fibre is a
\(q\)-isometry on numerical classes and is semilinear for
\(\sigma_4:\zeta _7\mapsto\zeta _7^4\). Then \(q\) is positive
definite on numerical classes of the special fibre.

\begin{proof}
Numerical classes have finite dimension and descend to finite residue
extensions. Extend the residue field and trait enough to define a
basis. Put \(V=\operatorname{Hom}_{\rm NUM}(\mathbf1,M_k)\).
If \(V=0\), there is nothing to prove. Otherwise the \(K\)-action and
\cite[Remark~3.3]{AnconaMarmora2025} give \(\dim_{\mathbb Q}V=6\), so \(V\)
has rank one over \(K\). \cite[Lemma~3.4]{AnconaMarmora2025} identifies \(q|_V\), after realization,
with the nondegenerate form of \(M_k\); it is therefore nondegenerate.

Choose a \(K\)-basis. Trace duality and the adjoint relation give
\[
 q(x,y)=\operatorname{Tr}_{K/\mathbb Q}(c\,x\bar y),
 \qquad c\in K^+\setminus\{0\}.
\]
Indeed represent \(q(x,1)\) by the trace pairing, use the adjoint
relation to recover the form, and use symmetry to obtain \(c=\bar c\).
Nondegeneracy forces \(c\ne0\). Over \(\mathbb R\) this is the orthogonal
sum of three planes indexed by embeddings \(\tau:K^+\hookrightarrow
\mathbb R\), with forms \(2\tau(c)\operatorname{Re}(z\bar w)\).
Each plane is definite, of sign \(\tau(c)\).

The restriction of \(\sigma_4\) to \(K^+\) has order three and acts
transitively on its real embeddings. The semilinear isometry \(u\)
therefore sends these three planes cyclically and their signs agree.
The negative index is \(0\) or \(6\). All four hypotheses of
\cite[Theorem~3.2]{AnconaMarmora2025} hold, so this index is divisible by four.
It must be \(0\).
\end{proof}

\paragraph{Separate \(13\)-adic nondegeneracy lemma.}
Let \(U\) be rank one over \(K\otimes\mathbb Q_{13}\), with a
nondegenerate symmetric \(\mathbb Q_{13}\)-form \(q\) whose adjoint
on \(K\) is conjugation. Suppose \(U\) is realized by an algebraic
primitive projector, and let \(A\) be the \(\mathbb Q_{13}\)-span
of its algebraic classes. Then \(q|_A\) is nondegenerate. In particular
every numerically zero projected algebraic class is \(13\)-adically zero.

\begin{proof}
Since \(13\equiv-1\pmod7\), \(K\otimes\mathbb Q_{13}\) is the product
of three unramified quadratic fields, each preserved by conjugation.
For an explicit residue-field check,
\[
 \Phi_7(z)\equiv
 (z^2+6z+1)(z^2+5z+1)(z^2+3z+1)\pmod {13}.
\]
The discriminants \(6,8,5\) are nonsquares modulo \(13\).
The three field idempotents are self-adjoint and split \(U\)
orthogonally into three nondegenerate rank-one field modules.

Algebraic classes are stable under the algebraic \(K\)-action, so
their \(\mathbb Q_{13}\)-span is a \(K\otimes\mathbb Q_{13}\)-submodule.
In a rank-one module over a field a submodule is zero or the whole
module. Hence \(A\) is the sum of a subset of the three orthogonal
nondegenerate pieces and \(q|_A\) is nondegenerate.
A numerically zero algebraic class pairs to zero with all algebraic
classes in \(A\), because \(q\) is intersection with algebraic
polarization powers and projectors. It pairs to zero with their
\(\mathbb Q_{13}\)-span and therefore vanishes. No positivity or
Tate assertion is used in this lemma.
\end{proof}

\paragraph{Application to the fourfold and its square.}
\begin{proof}
F09 supplies relative primitive projectors and Lefschetz operators,
hence \(B(X)\) and \(B(T)\) unconditionally. Write
\[
 H^*(X)=A\oplus P,\qquad
 A=\langle1,h,h^2,h^3,h^4\rangle,\quad P=P^4(X).
\]
The Lefschetz representation \(A\) is the length-five irreducible
string; \(P\) is trivial and concentrated in degree four. Every
primitive character occurs once with a free six-element rational
orbit. Each orbit gives a self-adjoint rank-six relative homological
motive, rank one over \(K\). This uses no Tate surjectivity.

For \(L=a h_1+b h_2\) on \(T\), with \(a,b>0\) rational, the
primitive decomposition is
\[
\begin{array}{c|l}
 \text{source}&\text{primitive summands}\\ \hline
 A\otimes A&\text{one Tate line in each degree }0,2,4,6,8\\
 P\otimes A&P\otimes1\text{ in degree }4\\
 A\otimes P&1\otimes P\text{ in degree }4\\
 P\otimes P&P\otimes P\text{ in degree }8 .
\end{array}
\]
The first row is Clebsch--Gordan for two length-five strings;
equivalently each ambient primitive kernel in degree \(2r\le8\)
has dimension one. In the second row \(h_1P=0\), so its length-five
string starts at \(P\otimes1\); the third row is symmetric. Both
operators vanish in the fourth row. These arguments work for all
\(a,b>0\). F09 makes the projectors algebraic and relative at
the homological-motive level.

Split the non-Tate parts by rational characters of \(G\times G\).
Every nontrivial character in rows two and three occurs once.
Every character pair in row four occurs once with orbit length
six: a nonzero coordinate forces its scalar stabilizer to be trivial.
Thus all non-Tate primitive orbit motives have rank one over \(K\).
Distinct orbits are orthogonal because the cup product pairs a
character only with its negative, in the same rational orbit.
Ambient Tate classes are orthogonal to nontrivial characters.

For a rank-six primitive motive in degree \(2r\), take its Tate
twist \((r)\) and the relative algebraic form
\[
 q_r(x,y)=(-1)^r\int_TxyL^{8-2r}
\]
(and the analogous form on \(X\)). Diagonal automorphisms preserve
\(L\), so the adjoint on \(K\) is conjugation. Hodge--Riemann gives
a Betti polarization, and restriction to an orthogonal rational
sub-Hodge structure preserves this. In degree four on \(T\) the
sign is \(+1\): on \(P\otimes1\) the form is \(7b^4\int_Xuv\);
on \(1\otimes P\) it is \(7a^4\int_Xuv\). Indeed only the term
\(b^4h_2^4\), respectively \(a^4h_1^4\), survives, and
\(\int_Xh^4=7\). These are positive multiples of the generic
primitive degree-four polarization; the two pieces are orthogonal.

Let \(F\) be coordinate-squaring on \(X\) or \(T\), the base change
of Frobenius of its \(\mathbb F _2\)-model, considered over the chosen
residue field. For dimension \(N\),
\[
 F^*L=2L,\qquad \deg F=2^N,\qquad
 q_r(F^*x,F^*y)=2^{2r}q_r(x,y).
\]
The last equality follows by pulling back \(xyL^{N-2r}\) and using
the degree formula. Thus \(u=2^{-r}F^*\) is an algebraic isometry
on numerical classes. For any diagonal order-seven automorphism \(g\),
\(F\circ g=g^2\circ F\), hence
\[
 F^*g^*=(g^4)^*F^*.
\]
The orbit projector is invariant under multiplication by four.
Therefore \(F^*\) preserves each orbit motive and is
\(\sigma_4\)-semilinear on its \(K\)-action. The numerical sign
lemma proves positivity on every non-Tate primitive block.

The ambient primitive Tate lines have hyperplane-generated classes
and intersection numbers unchanged by specialization. Their generic
forms are positive by Hodge--Riemann, hence so are their special forms.
Orthogonality proves \(I_{\rm num}\). The algebraic Lefschetz
decomposition also holds modulo numerical equivalence, since
cohomological identities imply numerical identities. Thus the
primitive numerical space defined by the Lefschetz kernel is exactly
the sum of the spaces just treated, rather than a smaller chosen space.

At \(\ell=13\), apply the separate nondegeneracy lemma to every
rank-six primitive block; the ambient one-dimensional blocks also
have nondegenerate algebraic forms. Project a numerically zero cycle
by the algebraic Lefschetz operators to these primitive pieces,
with the appropriate twists. Each projected class is numerically
zero, hence \(13\)-adically zero. Reassembly proves \(D_{13}\)
in every codimension. Combining this with \(I_{\rm num}\) gives \(I_{13}\).

Finally weak Lefschetz gives \(H^1(X)=0\) and
\(\operatorname{NS}(X)_{\mathbb Q}=\mathbb Qh\). Kunneth gives
\(\operatorname{NS}(T)_{\mathbb Q}=\mathbb Qh_1\oplus\mathbb Qh_2\).
Restriction to a curve in either factor shows that every ample
class on \(T\) has positive coefficients \(a,b\); every ample class
on \(X\) is a positive multiple of \(h\). Thus all ample classes
are covered.

This proof does not transfer \(D_{13}\) to other primes or assert
the existence of classes in a Frobenius-invariant block whose
numerical algebraic space could be zero. The all-\(\ell\) result
for \(T\) needs (HSA) and (TA), as above;
the additional construction below proves more for \(X\).
\end{proof}

\section{F13: explicit ruled surfaces give the extra classes}\label{sec:b56}
\label{sec:F13}
\paragraph{Statement.}
The special algebraicity assertion of F11 holds without (TA).
The ruled surface
\[
 Z=\overline{\left\{
 [\lambda s:\lambda t:\mu w^2:\mu s^2:\mu t^2:\lambda w]:
 s^7+t^7+w^7=0
 \right\}}\subset X
\]
has nonzero projection to every character line in \(e_\alpha H^4(X)\).
If \(g_0\) scales \(x_0\) by \(\zeta _7\), the six rational cycles
\[
 z_j=e_\alpha(g_0^j)^*[Z],\qquad 0\le j\le5,
\]
form a \(\mathbb Q_\ell\)-basis of this block for every \(\ell\ne2\)
and are defined over \(\mathbb F _8\). Their products and the
projectors \(W_r\) give thirty independent algebraic directions in
\(\bigoplus_{r=1}^5W_r\subset P^8(T)\), none of whose nonzero classes
can specialize from generic algebraic classes in the fixed Fermat
lifting, even after finite base extension. This uses no Tate
conjecture.

\begin{proof}
Let \(C:s^7+t^7+w^7=0\subset\mathbb P^2\). Partition the coordinates
of \(X\) into \((x_0,x_1,x_5)\) and \((x_2,x_3,x_4)\). The character
\(\alpha\) becomes the concatenation
\[
 u=(1,1,5),\qquad v=(1,3,3).
\]
Both sum to zero modulo seven and occur in \(H^1(C)\).

Over the relative Fermat base of F08 form
\[
 Y=\mathbb P_{C\times C}
 \bigl(\operatorname{pr}_1^*\mathcal O_C(-1)
       \oplus\operatorname{pr}_2^*\mathcal O_C(-1)\bigr),
 \qquad p:Y\longrightarrow C\times C.
\]
The tautological lines lie in complementary coordinate spaces
and define a morphism \(j:Y\to X\), the projective join. The
equation of \(X\) holds because it holds separately on each \(C\).
Thus
\[
 J=j_*p^*:H^1(C)\otimes H^1(C)(-1)\longrightarrow H^4(X)
\]
is an algebraic relative correspondence and sends divisor classes
on \(C\times C\) to codimension-two cycle classes on \(X\).

In characteristic zero this is Ran's operation \cite[\S4]{Ran1980};
\cite[Proposition~4.6 and Corollary~4.7]{Ran1980} prove injectivity on
primitive cohomology and identify character pairs with their
concatenation.
Ran works over \(\mathbb C\); the above correspondence, however,
is defined between smooth projective families over the trait.
It induces a map of lisse \(\mathbb Q_\ell\)-cohomology sheaves.
Injectivity and nonvanishing on each character line therefore
persist to the special fibre by smooth proper base change.
This holds for every \(\ell\ne2\), including \(\ell=7\), since the
coefficient field has characteristic zero. Diagonal equivariance
is compatible with concatenation: the characters under consideration
sum to zero on each coordinate block and so respect the two
blockwise diagonal quotients.

On the special curve define
\[
 \sigma(s,t,w)=(w,s,t),\qquad F(s,t,w)=(s^2,t^2,w^2),
 \qquad f=\sigma\circ F.
\]
Here \(F\) is the base change of the Frobenius of the
\(\mathbb F _2\)-model, viewed as a morphism over \(\mathbb F _8\).
Pullback by \(\sigma\) sends \((a,b,c)\) to \((b,c,a)\),
while \(F^*\) sends \(a\) to \(2a\). Therefore
\[
 f^*H_v=H_{2(3,3,1)}=H_{(6,6,2)}=H_{-u}.
\]
For every \(t=1,\ldots,6\), \(f^*:H_{tv}\to H_{-tu}\) is an
isomorphism: \(\sigma\) is an isomorphism and Frobenius pullback
is invertible on \(\ell\)-adic cohomology.

Let \(\Gamma_f\subset C\times C\) have first coordinate the source.
For \(\eta,\theta\in H^1(C)\),
\[
 \int_{C\times C}[\Gamma_f](\eta\otimes\theta)
   =\int_C\eta f^*\theta.
\]
Choose nonzero \(\eta\in H_{-tu}\), \(\theta\in H_{-tv}\).
Then \(f^*\theta\) is nonzero in \(H_{tu}\) and pairs nontrivially
with \(\eta\), since opposite one-dimensional character spaces
have a nondegenerate Poincare pairing. Hence the
\(H_{tu}\otimes H_{tv}\) component of \([\Gamma_f]\) is nonzero
for every \(t\). The join is nonzero on each such line, so
\(J[\Gamma_f]\) has nonzero component in every \(H_{t\alpha}\).
The two other degree-two Kunneth summands of \(C\times C\)
have a trivial character on one factor; equivariance prevents
them from contributing to or cancelling these components.

The inverse image of \(\Gamma_f\) is
\(\mathbb P_C(\mathcal O_C(-1)\oplus\mathcal O_C(-2))\).
Its map to \(X\) is the displayed parameterization of \(Z\),
homogeneous with these two line-bundle weights. It lies in \(X\)
since, in characteristic two,
\[
 \lambda^7(s^7+t^7+w^7)
 +\mu^7(w^{14}+s^{14}+t^{14})=0.
\]
On \(\lambda\ne0\), the first block recovers \([s:t:w]\) and
the second recovers the fibre coordinate. The map is birational
onto \(Z\), so \(J[\Gamma_f]=[Z]\) with multiplicity one.

The projector is explicitly rational:
\[
 e_\alpha=
 \frac1{|\ker\chi_\alpha|}\sum_{g\in\ker\chi_\alpha}g^*
 -\frac1{|G|}\sum_{g\in G}g^*,
 \qquad |G|=7^5,\quad|\ker\chi_\alpha|=7^4.
\]
It is the sum of the six nontrivial characters of the quotient
\(G/\ker\chi_\alpha\), hence precisely the F11 orbit projector.
Every \(z_j\) is an explicit rational combination of diagonal
translates of \(Z\), defined over \(\mathbb F _8\).
Over a coefficient extension containing \(\zeta _7\), write
\[
 e_\alpha[Z]=\sum_{t=1}^6c_t,\qquad
 0\ne c_t\in H_{t\alpha}.
\]
Since \(\alpha_0=1\), \(z_j=\sum_t\zeta _7^{jt}c_t\).
The six-by-six matrix \((\zeta _7^{jt})_{0\le j\le5,\ 1\le t\le6}\)
is Vandermonde with distinct nodes and is invertible.
Thus the \(z_j\) form a basis after coefficient extension,
and hence over \(\mathbb Q_\ell\), for every \(\ell\ne2\).

Their thirty-six exterior products form a basis of
\(e_\alpha H^4(X)\otimes e_\alpha H^4(X)\).
Applying the relative rational projectors \(W_r\) spans each
of the six blocks and in particular the thirty-dimensional
sum with \(r\ne6\). The generic Hodge obstruction and the
specialization argument of F11 apply unchanged to these
five blocks, proving the claimed nonliftability in this
Fermat model after every finite base extension.
\end{proof}

\section{F14: all Tate classes of the degree-seven fourfold}\label{sec:b57}
\label{sec:F14}
\paragraph{Statement.}
For \(X/\mathbb F _2\), the Tate conjecture holds unconditionally
in every codimension and over every finite extension of
\(\mathbb F _2\). The codimension-two geometric Tate space has
dimension \(2221\): the ambient line and \(2220\) primitive
character lines. Of those primitive lines, \(1860\) come from
linear planes and \(360\) from diagonal translates and coordinate
permutations of the F13 ruled surface.
Consequently \(D_\ell(X)\) and \(I_\ell(X)\) hold unconditionally
for every \(\ell\ne2\) and every ample class.
The \(360\) exceptional directions have zero generic rational
Hodge space in the fixed Fermat lifting and cannot specialize
from generic algebraic classes. This does not establish all-\(\ell\)
\(D\) or \(I\) for \(X\times X\).

\begin{proof}
Use \(G_H=-1+\delta\), \(G_{-H}=-1-\delta\),
\(H=\{1,2,4\}\), and \(\delta^2=-7\) from F11.
For a primitive character \(a\), let \(h(a)\) count its entries in
\(H\). The Jacobi-sum formula gives
\[
 j(a)=\frac{G_H^{h(a)}G_{-H}^{6-h(a)}}8
     =64\,\rho^{h(a)-3},\qquad \rho=G_H/G_{-H}.
\]
The polynomial of \(G_H\) is \(z^2+2z+8\), with \(2\)-adic
Newton valuations \(1,2\). Therefore \(\rho\) has valuation
\(1\) or \(-1\) at a prime above \(2\) and is not a root of
unity. A primitive character is geometric Tate exactly when
\(h(a)=3\), and then its Frobenius-\(8\) eigenvalue is \(64\).
All geometric Tate classes are thus fixed over \(\mathbb F _8\)
after the Tate twist.

Here is a hand classification. Let \(a_1,a_2,a_4\) count the
entries \(1,2,4\), and let \(b_1,b_2,b_4\) count the opposite
entries \(6,5,3\). Both sums equal three. Put \(d_i=a_i-b_i\).
The character-sum condition is
\[
 d_1+d_2+d_4=0,\qquad d_2+3d_4\equiv0\pmod7,\qquad
 -3\le d_i\le3.
\]
For \(d_4=0\), these force all \(d_i=0\).
For \(d_4=1,2,3\), the range of \(d_2\) forces, respectively,
\[
 (d_1,d_2,d_4)=(2,-3,1),\quad(-3,1,2),\quad(-1,-2,3).
\]
Negative \(d_4\) gives their negatives. Each nonzero vector
has positive and negative parts of total three, so it uniquely
determines all the counts \(a_i,b_i\). The zero vector gives
the ten common count vectors \(a_i=b_i\) of sum three.

The ten zero-difference cases are precisely three opposite pairs.
The six exceptional sorted tuples are
\[
\begin{gathered}
 (1,1,1,3,3,5),\quad(1,1,4,5,5,5),\quad(1,2,2,3,3,3),\\
 (2,2,2,3,6,6),\quad(2,4,4,6,6,6),\quad(4,4,4,5,5,6).
\end{gathered}
\]
They are exactly the sorted scalar multiples of \(\alpha\).
Every exceptional character is therefore a coordinate permutation
of a scalar multiple of \(\alpha\). F13, coordinate permutations,
rational orbit projectors, and diagonal translates algebraically
span the entire exceptional subspace.

The opposite-pair characters are spanned by linear-plane classes.
Indeed iterate the projective join of three copies of the
zero-dimensional degree-seven Fermat variety in \(\mathbb P^1\).
Its primitive degree-zero characters are \((b,-b)\), and point
classes span its degree-zero cohomology. Joining three chosen
points gives a plane in \(X\). \cite[Proposition~4.6 and Corollary~4.7]{Ran1980},
spread out as in F13, show that these primitive join maps
are nonzero on every concatenated character line. Thus linear
planes span all opposite-pair characters in every good fibre.
This uses an actual join correspondence, not a conjectural
specialization-surjectivity assertion.

For the ordered count, three paired patterns have multiplicities
\((3,3)\), six have \((2,2,1,1)\), and one has six distinct entries.
Their contribution is
\[
 3\frac{6!}{3!3!}+6\frac{6!}{2!2!}+6!
 =60+1080+720=1860.
\]
Each exceptional pattern has multiplicities \((3,2,1)\);
the six patterns contribute \(6\cdot6!/(3!2!)=360\).
Thus the primitive Tate space has dimension \(2220\),
and adding \(h^2\) gives \(2221\).

All constructed cycles are defined over \(\mathbb F _8\) and
span the geometric Tate space after every \(\ell\)-adic realization.
Over another finite field \(\mathbb F _{2^m}\), pass to the common
extension containing \(\mathbb F _8\) and average the cycles over
its Galois group. With rational coefficients the normalized norm
projects onto the relevant Frobenius invariants. This proves
codimension-two Tate over every finite extension. The other
codimensions have only ambient one-dimensional cohomology,
spanned by powers of the hyperplane class.

The primitive geometric Tate space is nondegenerate for cup
product: it consists exactly of \(h(a)=3\) character lines,
is closed under \(a\mapsto-a\), and each line pairs perfectly
with its opposite. Since algebraic classes span it, every
numerically zero cycle has zero class for every \(\ell\ne2\).
The ambient pieces are nondegenerate as well. Thus \(D_\ell(X)\)
holds in every codimension, and the unconditional numerical
positivity of F12 gives \(I_\ell(X)\) for every \(\ell\ne2\).
All ample classes are positive multiples of \(h\), as in F12.

Finally a rational generic Hodge character must satisfy
\(\sum_i\langle ta_i\rangle=21\) for every unit \(t\) modulo seven.
Summing over \(t\in H\) gives
\[
 63=7h(a)+14(6-h(a)),
\]
so \(h(a)=3\). Our classification therefore includes every
possible generic rational Hodge character. The opposite-pair
characters have type \((2,2)\) throughout their rational orbit.
Every exceptional character is a coordinate permutation and
scalar multiple of \(\alpha\), whose orbit has mixed Hodge
types by F11 and no nonzero rational Hodge class.
Thus the entire \(360\)-dimensional exceptional special subspace
has zero generic algebraic-class specialization image in
the fixed Fermat lifting.
\end{proof}

\section{An algebraic replacement for Wirtinger in the Weil-plane detector argument}\label{sec:b58}

Let $A$ be an abelian variety of dimension $2n$ with an action of an
imaginary quadratic field $K$, and let $W_\ell\subset H^{2n}(A,\mathbf Q_\ell)$
be the two-dimensional space of Weil classes defined below.  If $W_\ell$
contains a nonzero algebraic class $t$, one may ask how complex an
expression of a multiple of $t$ as a difference of effective cycles must
be, compared with the least degree $\delta_W$ of a subvariety whose class
has nonzero projection to $W_\ell$.  Over the complex numbers such bounds
can be obtained from Wirtinger's inequality.  Proposition W01 is an
algebraic intersection bound valid in every characteristic, and W02--W03
use it to bound this complexity quadratically in $\delta_W$, with explicit
constants, under (HSA).  W04 describes when Frobenius acts with finite
order on $W_\ell$ over a finite field, and W05 records an ambiguity at
bad orders.  W01 itself needs no hypothesis.

\subsection*{W01. A characteristic-free intersection bound on an abelian variety}

\begin{proposition}[W01]\label{res:W01}
Let $A$ be an abelian variety of dimension $2n$ over an algebraically
closed field, and let $h=c_1(L)$ be an integral ample class.  Put
\[
 D(Z)=\deg(h^n\cdot Z),\qquad
 V=\frac{\deg h^{2n}}{(2n)!}=\chi(L)\in\mathbf Z_{>0},\qquad
 b_h=\frac{2^n}{n!\sqrt V}.
\]
For effective integral cycles $Z,Z'$ of dimension $n$, including cycles
with multiplicities,
\begin{equation}\label{c44:algebraic-bezout}
 0\leq\deg(Z\cdot Z')\leq b_h^2D(Z)D(Z').
\end{equation}
No standard conjecture and no lifting hypothesis is used.
\end{proposition}

\begin{proof}
It suffices by bilinearity to treat integral subvarieties.  On
$Z\times Z'$ consider $f(z,z')=z-z'$ and $s(z,z')=z+z'$.  Translation
moving, or equivalently refined pullback of a general point of $A$ by
$f$, gives
\[
 f_*[Z\times Z']=e[A],\qquad e=\deg(Z\cdot Z')\geq0.
\]
If $f$ is not dominant, both sides have coefficient $e=0$.  If it is
dominant, it is generically finite and $e$ is its degree, including any
inseparable multiplicity.  To see explicitly that the intersection
coefficient agrees with this degree, a general translate of $Z'$ meets
$Z$ properly and avoids the singular loci of both subvarieties: the
bad incidence loci have dimension at most $2n-1$.  At the resulting
zero-dimensional intersections the two smooth subvarieties are local
complete intersections in the smooth variety $A$, and properness gives
the usual length intersection multiplicity.  The same description
applies to the generic fibre of $f$.  Translation preserves cycle
classes.  This also proves the assertion without separability or
transversality assumptions.

Let $h_1,h_2$ be the pullbacks of $h$ to $Z\times Z'$, and set
$\alpha=f^*h$, $\beta=s^*h$.  Both are nef.  The theorem of the cube,
in its parallelogram consequence, gives the numerical identity
\[
 \alpha+\beta=2(h_1+h_2).
\]
Here $[-1]^*h=h$ numerically; no symmetric representative of the
original line bundle is required.  A convenient exact source is
\cite[Corollary~6.5]{MilneAVs2022}, applied to the maps
$z,z',-z'$; the numerical consequence is the displayed identity.
All mixed intersections of nef divisors with an effective cycle are
nonnegative, by approximation by ample rational classes.  Therefore
\begin{align*}
 e\deg h^{2n}
 &=\deg(\alpha^{2n}\cap[Z\times Z'])\\
 &\leq\deg((\alpha+\beta)^{2n}\cap[Z\times Z'])\\
 &=2^{2n}\binom{2n}{n}D(Z)D(Z').
\end{align*}
The last equality uses $\dim Z=\dim Z'=n$.  Division by
$\deg h^{2n}=(2n)!V$ proves the bound.  The asserted formula and
integrality for $V$ are the abelian Riemann--Roch theorem, Milne,
Theorem 13.3(b); ampleness gives $V>0$.
\end{proof}

\paragraph{Realizations.}
Equation \eqref{c44:algebraic-bezout} is an inequality between rational
intersection numbers.  It holds for classes represented in $\ell$-adic
or crystalline cohomology, because the cycle map preserves these
products and the trace; it does not put an order on $\mathbf Q_\ell$.
Its operations are proper pushforward, refined intersection and the
biextension identity, with the biextension convention of
\cite[Exp.~VIII, 2.3.11 and~4.12.1]{SGA7I}.

\subsection*{W02. The signed Weil-plane Gram matrix in any characteristic}

Fix an imaginary quadratic field $K$ and an order
$\mathcal O\subseteq K\cap\operatorname{End}(A)$ such that the Rosati
involution of $h$ induces conjugation on $K$.  Choose
$a\in\mathcal O$ with $a/\bar a$ not a root of unity.  Write
\[
 \nu=a\bar a\in\mathbf Z_{>0},\quad q=\nu^n,\quad
 s=a^{2n}+\bar a^{2n}\in\mathbf Z,\quad H=4q^2-s^2>0.
\]
For an invertible prime $\ell$, define
\[
 W_\ell=\bigwedge_{K\otimes\mathbf Q_\ell}^{2n}H^1(A,\mathbf Q_\ell)
 \subset H^{2n}(A,\mathbf Q_\ell).
\]
It has dimension two over $\mathbf Q_\ell$.  Let
\[
 f(t)=(t-a^{2n})(t-\bar a^{2n}),\quad
 g(t)=\prod_{j=1}^{2n-1}(t-a^j\bar a^{2n-j}).
\]
Both polynomials have integer coefficients.  Choose $R>0$ and
$u,v\in\mathbf Z[t]$ with $uf+vg=R$, for example the absolute
resultant with the sign of the Bezout relation adjusted.  Put
\[
 p(t)=v(t)g(t)=\sum_jc_jt^j,\qquad
 \kappa=\sum_j|c_j|\nu^{jn},\qquad e_W=R^{-1}p([a]^*).
\]

\begin{proposition}[W02]\label{res:W02}
Assume (HSA).  Let $Y\subset A$ be an integral $n$-dimensional subvariety with
$e_W[Y]\ne0$, and let $D=D(Y)$.  Then
\[
 y_1=p([a]^*)[Y],\qquad y_2=[a]^*y_1
\]
are independent integral algebraic cycle classes in $W_\ell$.
The form
\[
 Q(x,y)=(-1)^n\deg(xy)
\]
is positive definite on their rational span.  With $d=Q(y_1,y_1)$,
its Gram matrix is exactly
\begin{equation}\label{c44:weil-gram}
 G=d\begin{pmatrix}1&s/2\\s/2&q^2\end{pmatrix},\qquad
 \det G=d^2H/4\in\mathbf Z_{>0},\qquad
 0<d\leq b_h^2R\kappa D^2\leq b_h^2\kappa^2D^2.
\end{equation}
Moreover
\[
 W_{\rm alg}:=e_W\operatorname{Alg}^n(A)
    =\mathbf Qy_1\oplus\mathbf Qy_2,
 \qquad W_{\rm alg}\otimes\mathbf Q_\ell=W_\ell.
\]
The two classes have integral signed-cycle representatives whose
positive and negative parts have degrees at most $\kappa D$ and
$q\kappa D$, respectively.
\end{proposition}

\begin{proof}
After extending the coefficient field, write $H^1=V_a\oplus V_{\bar a}$.
Both eigenspaces have dimension $2n$, and the Rosati condition says
that $h$ lies in $V_a\otimes V_{\bar a}$.  Each of the two extreme
exterior powers is therefore annihilated by $h$.  Thus $W_\ell$ is
middle primitive.  The eigenspaces of $[a]^*$ in middle cohomology
have eigenvalues $a^j\bar a^{2n-j}$; all are distinct by the choice
of $a$.  Hence the integral polynomial $p$ is $R$ on the extreme
two lines and zero on the other weight spaces.  This verifies the
projector on this realization, rather than importing a Betti lattice.
The exterior-algebra description is valid integrally for etale
cohomology by \cite[Theorem~15.1(b)]{MilneAVs2022}.

Every $[a^j]$ is a finite flat isogeny, so the pullbacks in
$p([a]^*)[Y]$ are effective integral cycles with their flat
multiplicities.  Rosati gives $[a^j]^*h=\nu^jh$ numerically and
$\deg[a^j]=\nu^{2nj}$.  Projection formula consequently gives
\[
 D([a^j]^*Y)=\nu^{jn}D.
\]
This proves both asserted degree budgets.  The minimal polynomial
of $[a]^*$ on $W_\ell$ is the irreducible quadratic $f$: indeed
$a^{2n}$ is nonreal.  Hence $y_1,y_2$ are rationally independent.

The signed Hodge standard conjecture, used with exactly the sign
$(-1)^n$, is positive definite on every rational subspace of
primitive algebraic classes.  This is the sole input for positivity
here.  It is the even-degree version of the primitive sign in
\cite[cote~44, scan~008]{GrothCote44}.

Let $T=[a]^*|W_\ell$.  Projection formula gives
$Q(Tx,Ty)=q^2Q(x,y)$.  Thus $T^\dagger=q^2T^{-1}$ and
$T+T^\dagger=s$.  It follows that
$Q(y_1,y_2)=sd/2$ and $Q(y_2,y_2)=q^2d$, proving the matrix
formula.  Its entries are integers, since the $y_i$ are integral
cycle classes, and its determinant is a positive integer.
There is a useful improvement over expanding every pair of effective
pullbacks.  On all of $H^{2n}(A)$, the intersection adjoint of
$[a]^*$ is $q^2[a]^{*-1}$.  The pairing therefore matches the
weight indexed by $j$ with the weight indexed by $2n-j$.
The projector $e_W$ selects both extreme weights and annihilates
their orthogonal complement, so it is self-adjoint.  Consequently
$p([a]^*)^\dagger p([a]^*)=R p([a]^*)$ on middle cohomology.
Apply W01 to each term of $[Y]\,p([a]^*)[Y]$ to obtain
\[
 d=|\deg(y_1^2)|=R\left|\deg\bigl([Y]p([a]^*)[Y]\bigr)\right|
 \leq b_h^2R\kappa D^2.
\]
Finally $p(a^{2n})=R$ and $|a^{2n}|=q$ give $R\leq\kappa$
by the ordinary triangle inequality on this explicit algebraic number.
This numerical inequality on projector coefficients is not an
archimedean realization of a cycle class.
This proves the quantitative replacement for Wirtinger.

Finally any finite rationally independent collection of classes in
$W_{\rm alg}$ has a positive definite rational Gram matrix by the
same Hodge-standard input.  Its determinant is nonzero, so those
classes are also $\mathbf Q_\ell$-independent.  There can be at most
two.  The two classes already constructed therefore span
$W_{\rm alg}$ and its realization.
\end{proof}

\paragraph{What ``integral'' means in positive characteristic.}
There is no canonical integral Betti lattice over $\overline{\mathbf F}_p$.
Let $\Lambda$ denote the group of integral algebraic middle classes
modulo numerical equivalence, viewed in cohomology by the equality
of numerical and homological equivalence in (HSA).  It is a lattice: choose finitely
many integral test cycles giving a nondegenerate rational pairing;
the intersection map embeds $\Lambda$ in a finite-rank free abelian
group.  Write
\[
 \Lambda^\sharp=\{x\in\operatorname{Alg}^n(A):\deg(x\lambda)\in\mathbf Z
                       \text{ for all }\lambda\in\Lambda\}.
\]
The denominator condition needed below is $\delta t\in\Lambda^\sharp$.
The stronger condition $\delta t\in\Lambda$ suffices.  If an integral
compatible realization is specified, its rational classes with integral
pairings also satisfy this condition.  Integrality only at one prime
$\ell$ is insufficient to make the Cramer numerators integers.

\subsection*{W03. A quadratic detector bound in characteristic $p$}

\begin{theorem}[W03]\label{res:W03}
Assume (HSA).  Retain the preceding notation and suppose $W_{\rm alg}\ne0$.
For $0\ne t\in W_{\rm alg}$ let $\delta\geq1$ be an integer with
$\delta t\in\Lambda^\sharp$, and put $T_0=Q(t,t)>0$.
Explicitly, the detector degree and division complexity are
\begin{align*}
 \delta_W&=\min\{D(Y):Y\subset A\text{ integral of dimension }n,
                                      \ e_W[Y]\ne0\},\\
 c_t&=\min\{\max(N,D(Z^+),D(Z^-)):
       N\in\mathbf Z_{\geq1},\\
   &\qquad Z^\pm\text{ effective integral cycles},
                              \ Nt=[Z^+]-[Z^-]\}.
\end{align*}
An empty minimum is interpreted as infinity.  Cycle equalities here are equalities of
classes, and an integral cycle may have several components with
nonnegative integer multiplicities.
Set $B=b_h\sqrt{R\kappa}$.  Then
\begin{equation}\label{c44:weil-quadratic}
 \delta_W\leq c_t\leq
 \delta\max\{HB^2,\,4q\kappa B\sqrt{HT_0}\}\,\delta_W^2.
\end{equation}
In particular one can replace $B$ everywhere by the uniform constant
$B_0=2^n\sqrt{R\kappa}/n!$, independent of the abelian variety, the
characteristic, and the polarization type.  The quartic version
\begin{equation}\label{c44:weil-quartic}
 c_t\leq\delta q^2\max\{B^4,\,4\kappa B^3\sqrt{T_0}\}\,\delta_W^4
\end{equation}
also holds.  Thus, in characteristic $p$, the complexity $c_t$ is
bounded quadratically in the detector degree $\delta_W$, with
algebraic, explicit constants.
\end{theorem}

\begin{proof}
The hypothesis $W_{\rm alg}\ne0$ supplies a detector: express a
nonzero class as a rational combination of integral effective
cycles and apply $e_W$.  Choose a detector $Y$ of minimal degree
$D=\delta_W$, and form $y_1,y_2$ as in W02.  Put
$b_i=Q(\delta t,y_i)\in\mathbf Z$.  Inverting the exact Gram matrix
\eqref{c44:weil-gram} gives the identity
\begin{equation}\label{c44:exact-clearing}
 \delta Hd\,t=(4q^2b_1-2sb_2)y_1+(4b_2-2sb_1)y_2.
\end{equation}
All coefficients and the positive multiplier $N=\delta Hd$ are
integers.  If $t=t_1y_1+t_2y_2$, Cauchy--Schwarz in this
positive definite rational plane, or the diagonal entries of
$G^{-1}$, gives
\[
 |t_1|\leq\frac{2q\sqrt{T_0}}{\sqrt{dH}},\qquad
 |t_2|\leq\frac{2\sqrt{T_0}}{\sqrt{dH}}.
\]
Therefore the two integral coefficients on the right of
\eqref{c44:exact-clearing} have absolute values at most
$2\delta q\sqrt{HT_0d}$ and $2\delta\sqrt{HT_0d}$.
Using the degree budgets of W02, the positive and negative
parts of the resulting integral cycle each have degree at most
\[
 \kappa D\bigl(2\delta q\sqrt{HT_0d}
                     +2\delta q\sqrt{HT_0d}\bigr)
 \leq4\delta q\kappa B\sqrt{HT_0}\,D^2.
\]
Also $N\leq\delta HB^2D^2$.  These two estimates prove the
upper bound in \eqref{c44:weil-quadratic}.

For completeness the ordinary two-by-two adjugate clearing with
multiplier $\delta\det G$ gives
$N\leq\delta q^2B^4D^4$.  Its two coefficients are bounded by
$2\delta\sqrt{T_0}\|y_1\|\|y_2\|^2$ and
$2\delta\sqrt{T_0}\|y_1\|^2\|y_2\|$, where
$\|y_1\|=\sqrt d\leq BD$ and $\|y_2\|=q\sqrt d$.
Their degree budget is at most
$4\delta q^2\kappa B^3\sqrt{T_0}D^4$, proving
\eqref{c44:weil-quartic}.

Conversely any class equation
$Nt=[Z^+]-[Z^-]$, with $N\geq1$ and effective integral cycles,
has a nonzero Weil projection on at least one integral component
of $Z^+$ or $Z^-$.  That component has degree at most the
corresponding cycle degree.  Hence $\delta_W\leq c_t$.
\end{proof}

\paragraph{Remarks.}
The constant $2^n\sqrt{R\kappa}/(n!\sqrt V)$ for the integral
numerator $y_1$ comes from the algebraic bound W01, which takes the
place of Wirtinger's inequality.  The projector, degree, independence
and integer-clearing steps need no archimedean realization.  The bound
concerns cohomological or numerical cycle classes, as in the
definition of $c_t$; it is not an equality in the Chow group modulo
rational equivalence.

\subsection*{W04. The precise balanced-signature hypothesis over a finite field}

\begin{proposition}[W04]\label{res:W04}
Let $(A,h,K)$ descend to a finite field $\mathbf F_Q$, with the
$K$-action and polarization defined there, and $\dim A=2n$.
If $p$ splits in $K$, assume the two rational $K\otimes\mathbf Q_p$
components of $A[p^\infty]$ both have dimension $n$ (each has
height $2n$).  If $p$ is inert or ramified, no additional determinant
balance is necessary.  Then Frobenius acts with finite order on
$W_\ell(n)$.  If (TA) holds, the whole $W_\ell$ is algebraic and
$\delta_W<\infty$; if (HSA) holds as well, $W_{\rm alg}$ is its
two-dimensional rational cycle structure and W03 applies to every
nonzero class in that rational Weil plane.

When $p$ is split and $p$ does not divide the conductor of
$\mathcal O$, the stated $p$-divisible balance is exactly the usual
$(n,n)$ multiplicity condition on $\operatorname{Lie}A$.
It also holds for the special fibre of a balanced polarized
$\mathcal O_K\otimes\mathbf Z_p$-linear abelian scheme in mixed
characteristic.  These hypotheses give the usual meaningful
all-characteristic version of the signature condition.
\end{proposition}

\begin{proof}
Write $\pi$ for the $Q$-power Frobenius endomorphism.  Its
$K$-linear determinant on $H^1$ is an element $\alpha\in K$,
independent of the realization.  One can see its rationality
without choosing a complex lift: the traces of $b\pi^j$ for
$b\in K$ are rational, by the characteristic polynomial theorem
for endomorphisms, and the nondegenerate trace pairing of $K$
recovers the $K$-linear traces.  Newton identities recover the
$K$-linear characteristic polynomial and its determinant.
The same argument in crystalline cohomology gives the same
determinant: in any of these realizations, the exterior-algebra
description of abelian cohomology and the top-degree action give
$\det(m-[b])=\deg([m]-[b])$ for every integer $m$ for which the
map is an isogeny.  Polynomial identity then makes the
characteristic polynomial independent of the realization.
The trace/characteristic-polynomial input is
\cite[Proposition~12.9]{MilneAVs2022}; it is the
degree-defined characteristic polynomial of an endomorphism.

The determinant $\alpha$ is an algebraic integer, since its
eigenvalues are products of Frobenius eigenvalues.  The
polarization pairing gives
\[
 \alpha\bar\alpha=Q^{2n},\qquad |\alpha|=Q^n
\]
at the two complex embeddings.  The absolute-value assertion is
Weil's theorem for abelian varieties \cite[Theorem~19.1(c)]{MilneAVs2022}.
In particular $\alpha$ is a unit away from primes over $p$.
If $p$ is nonsplit, its unique prime is fixed by conjugation, so
the norm identity implies
$v(\alpha)=n\,v(Q)$ there.  If $p$ splits, the determinant of
Frobenius on each rational Dieudonne summand has normalized
determinant valuation equal to that summand's dimension:
the Newton polygon of a $p$-divisible group of height $h_0$
and dimension $d_0$ ends at $(h_0,d_0)$, so its slopes sum
to $d_0$.  For exact source statements see Oort,
\emph{Abelian Varieties over Finite Fields}, Sections
21.16--21.19 and Corollary 9.3.  Equivalently each
Dieudonne--Manin factor of dimension $d_0$ and height
$d_0+c_0$ has $d_0+c_0$ slopes $d_0/(d_0+c_0)$.
The balance hypothesis therefore gives
$v(\alpha)=n\,v(Q)$ at both primes.

Consequently $\alpha/Q^n$ is a unit in the imaginary quadratic
field $K$ of absolute value one, hence a root of unity.  On the
two Weil lines the Frobenius eigenvalues are $\alpha$ and
$\bar\alpha$.  A finite extension of the finite field kills
their normalized root-of-unity factors.  Under (TA), the Tate
conjecture then gives algebraic classes spanning
$W_\ell$: apply the algebraic projector $e_W$ to cycles spanning
the Tate classes.  W02 identifies their rational cycle
span as a plane.  This proves the assertions.

For split $p$ and a $p$-maximal order, the two integral
idempotents act on the $p$-divisible group and on its Lie
algebra, so the dimensions agree with the two Lie
multiplicities.  In an integral balanced family these ranks
are constant.  Isogenies preserve the dimensions and heights
of the rational $p$-divisible summands.
\end{proof}

\begin{proposition}[W05: a bad-order ambiguity in the word signature]\label{res:W05}
A determinant identity on $\operatorname{Lie}A$ for an order whose
conductor is divisible by a split prime $p$ does not by itself
imply the balance hypothesis of W04.  In particular the
literal naive such identity cannot replace that hypothesis.
\end{proposition}

\begin{proof}
For a completely concrete example take
$E:y^2=x^3-x$ over $\mathbf F_5$, $K=\mathbf Q(i)$.
It has eight rational points, hence Frobenius trace $-2$;
in particular it is ordinary.  Its order-four automorphism
gives the $\mathbf Z[i]$-action, and its Frobenius is one
of $-1\pm2i$.  Thus $p=5$ splits in $K$, as required.
The following construction also works with any ordinary
CM elliptic curve at a split prime.  After a finite
extension all data are defined over $\mathbf F_Q$.
Let $A=E^{2n}$ with the scalar $K$-action and product polarization,
and restrict the action to $\mathcal O=\mathbf Z+p\mathcal O_K$
(or to $\mathbf Z+p\operatorname{End}(E)$ if necessary).
For $a=m+pb$ the action on the Lie algebra is multiplication by
$m\bmod p$, and the reductions of $a$ and $\bar a$ agree.
Thus
\[
 \det(T-a\mid\operatorname{Lie}A)
 =(T-a)^n(T-\bar a)^n
\]
holds after reduction for every $a\in\mathcal O$, although the
two rational $p$-divisible components have dimensions $2n$ and
$0$.  If $\pi$ is the ordinary Frobenius of $E$, the normalized
Weil determinant is $\pi^{2n}/Q^n$; its valuations at the two
primes over $p$ are nonzero and opposite.  It is not a root of
unity, and the two Weil lines are not Tate.  The example
therefore proves the claimed insufficiency.  It is not a
counterexample to W03 or to the usual balanced PEL meaning
of Weil type.
\end{proof}

\section{The supersingular Fermat test for cote 16}\label{sec:b59}

\subsection*{S01. Supersingular Fermat hypersurfaces have the required sign}

\begin{proposition}[S01]\label{res:S01}
Let $X=X_N^{2r}\subset\mathbf P^{2r+1}$ be the smooth Fermat
hypersurface of degree $N\geq3$ in characteristic $p\nmid N$,
with $r\geq2$.  Suppose $p^\nu\equiv-1\pmod N$ for some
$\nu\geq1$.  Then all even cohomology is algebraic and all odd
cohomology vanishes.  Numerical and homological equivalence
coincide.  The signed form
\[
 Q_V(x,y)=(-1)^r\deg(xy),\qquad
 V=\ker(h:H^{2r}(X)\longrightarrow H^{2r+2}(X)),
\]
is positive definite on its rational algebraic cycle structure.
In particular the Hodge standard conjecture holds for $X$.
\end{proposition}

\begin{proof}
Put $q=p^\nu$ and $b=(q+1)/N$.  The Hermitian Fermat
hypersurface $H=X_{q+1}^{2r}$ maps finitely and surjectively to
$X$ by
\[
 [x_0:\cdots:x_{2r+1}]
 \longmapsto[x_0^b:\cdots:x_{2r+1}^b].
\]
Its degree is $b^{2r+1}$: $f^*h_X=bh_H$ and
$\int_Hh_H^{2r}=q+1=bN$ determine the degree by projection
formula.  In particular $f_*f^*=b^{2r+1}$ and $f^*$ is injective.
\cite[Theorem~1.1(1)--(2) and Corollary~1.2]{Shimada2001}
proves that linear cycles span the middle
cohomology of $H$ and that its signed primitive intersection
form is positive definite.  Weak Lefschetz gives the other
cohomology groups.  Pushing forward these algebraic classes
shows algebraicity of all cohomology of $X$.

If $x\in V$, then
$h_Hf^*x=b^{-1}f^*(h_Xx)=0$, and
\[
 (-1)^r\int_H(f^*x)^2
  =b^{2r+1}(-1)^r\int_Xx^2.
\]
The injectivity of $f^*$ and Shimada's positive form prove the
claim.  In all other degrees $X$ has the ambient projective
space Lefschetz strings, whose sign is immediate.  The
intersection pairing is nondegenerate on the rational
algebraic classes because these span cohomology; thus
numerical and homological equivalence agree.  Since
$\operatorname{NS}(X)_\mathbf Q=\mathbf Qh$, this also covers
every ample polarization.
\end{proof}

\paragraph{Scope.}
By \cite[Theorem~II]{ShiodaKatsura1979}, in even dimension and
for $N\geq4$, algebraic generation of the cohomology is equivalent
to the displayed congruence; in that range S01 therefore covers
every supersingular Fermat hypersurface.  The sign itself is
Shimada's; the argument above adds only its descent along a finite
cover.  The square needed in \cite[cote~16, scan~049]{GrothCote16}
is treated below.

\subsection*{S02. An explicit smooth Segre hyperplane}

\begin{proposition}[S02]\label{res:S02}
Let $X=X_N^d$ be a smooth Fermat hypersurface with $N\geq3$.
Choose a finite field $k_0$ containing every $(N-2)$-nd root
of unity in $\overline{\mathbf F}_p$.  Let $M>N(d+1)$ and
choose $\beta$ of degree $M$ over $k_0$ in its extension of
degree $M$.  Define $c_i=\beta^{(N-2)i}$ for
$0\leq i\leq d+1$.  Then
\[
 W=\left\{\sum_{i=0}^{d+1}c_ix_iy_i=0\right\}
       \subset X\times X
\]
is a smooth hyperplane section for the Segre polarization
$L=h_1+h_2$.  Also $Y=X\cap\{x_{d+1}=0\}$ is a smooth
hyperplane section of $X$.
\end{proposition}

\begin{proof}
The assertion for $Y$ follows from $p\nmid N$.  If $W$ had
a singular point, the differential of its equation would
annihilate both projective tangent spaces.  Since the
Fermat gradients are $N(x_i^{N-1})$ and $N(y_i^{N-1})$,
there would be scalars $\lambda,\mu$ with
\[
 c_iy_i=\lambda x_i^{N-1},\qquad
 c_ix_i=\mu y_i^{N-1}\quad\text{for every }i.
\]
Both scalars are nonzero, since all $c_i$ are nonzero and
neither projective coordinate vector is zero.  The nonzero
coordinates of $x$ and $y$ have the same nonempty support
$S$.  Substitution gives, for $i\in S$,
\[
 (x_i^N)^{N-2}=(\mu\lambda^{N-1})^{-1}c_i^N.
\]
Choose $\rho$ with $\rho^{N-2}=(\mu\lambda^{N-1})^{-1}$.
It follows that
$x_i^N=\rho\zeta_i\beta^{Ni}$ for roots of unity
$\zeta_i\in k_0$ with $\zeta_i^{N-2}=1$.
This remains valid if $p\mid(N-2)$, since only the distinct
roots are used.  The Fermat equation for $x$ now gives
\[
 \sum_{i\in S}\zeta_i\beta^{Ni}=0.
\]
This is a nonzero polynomial over $k_0$ of degree at most
$N(d+1)<M$ vanishing at $\beta$, a contradiction.  The
Jacobian criterion therefore proves smoothness.
\end{proof}

\subsection*{S03. The sign on the square and the conditions of the weighted proposition of cote~16}

\begin{theorem}[S03]\label{res:S03}
For $X=X_N^{2r}$ of S01, put $d=2r$, $T=X\times X$,
$L=h_1+h_2$, and take $Y,W$ as in S02.  Then
\[
 B(X),\quad B(Y),\quad R_0(T,W),\quad
 G_{L,0}(T,W),\quad A_0(T),\quad G_0(T,W),\quad A_0(W)
\]
all hold, where $B$ denotes Grothendieck's Lefschetz standard
conjecture and the other conditions are those of
\cite[Theorem~11.26]{TomeIIB}.
The Hodge standard conjecture $I(T)$ holds.  In its middle
degree the primitive space and form are explicitly
\begin{gather}
 P^{2d}(T)=\mathbf Qw\ \perp\ (V\otimes V),\qquad
 w=\sum_{i=0}^{d}(-1)^ih_1^ih_2^{d-i},\label{c44:fermat-square-primitive}\\
 \int_T(cw+z)^2=(d+1)N^2c^2+(Q_V\otimes Q_V)(z,z)>0
 \quad\text{if }(c,z)\ne(0,0).\label{c44:fermat-square-sign}
\end{gather}
The ring of degree-zero rational correspondence classes
modulo homological equivalence is
\[
 \prod_{i=0}^{d}\operatorname{End}_{\mathbf Q}
       \bigl(\operatorname{Alg}^i(X)\bigr)
 \simeq \mathbf Q^d\times M_{b_d(X)}(\mathbf Q),
\]
and is therefore semisimple.  These are the sign and semisimplicity
conclusions of \cite[cote~16, scan~049]{GrothCote16} for this
nonabelian family.
\end{theorem}

\begin{proof}
Weak Lefschetz gives the orthogonal decomposition
\[
 H^{\rm even}(X)=U\perp V,\qquad
 U=\mathbf Q\langle1,h,\ldots,h^d\rangle,
\]
where $V$ is in cohomological degree $d$ and $hV=0$.
The rational structures here are given by cycle classes;
they become the full cohomology after scalar extension.
The middle cohomology of $T$ consequently consists of the
ambient terms, the two terms $V\otimes h^r$ and
$h^r\otimes V$, and $V\otimes V$.  On the ambient
terms the kernel of multiplication by $L$ is the single
line displayed in \eqref{c44:fermat-square-primitive}:
successive coefficients satisfy $c_i+c_{i-1}=0$.
Multiplication by $L$ is injective on each of the two
cross terms and their images have different Kunneth
degrees.  It is zero on $V\otimes V$.  Orthogonality
follows from $\int_Xvh^r=0$ for $v\in V$.

In $w^2$ the $d+1$ contributing pairs have indices
$i,d-i$ and sign $(-1)^d=1$, giving
$\int_Tw^2=(d+1)N^2$.  The pairing on $V\otimes V$
is the tensor product of the two raw pairings; their
two factors $(-1)^r$ cancel.  It is therefore
$Q_V\otimes Q_V$, a positive definite form.  This proves
the exact critical sign.

For the full Hodge standard statement, decompose
$H^*(T)$ into the four $L$-stable blocks
$U\otimes U$, $V\otimes U$, $U\otimes V$, and
$V\otimes V$.  They are orthogonal.  The first has
the Lefschetz module and intersection forms of
$\mathbf P^d\times\mathbf P^d$, multiplied by $N^2$;
its signed forms are positive by characteristic-zero
Hodge--Riemann, with identical rational matrices in
every characteristic.  In $V\otimes U$ the primitive
classes are exactly the base $V\otimes1$, in
codimension $r$.  Their signed form is $NQ_V$;
the same is true for $U\otimes V$.  The last block
is primitive in middle degree and was just treated.
This proves $I(T)$ in all degrees.  Every ample
class on $T$ is a positive linear combination of
$h_1,h_2$; the same argument, with positive rescalings,
also handles these polarizations if required.

For a smooth hypersurface $Z$ of degree $N$ and
dimension $e$, the Lefschetz inverses below its middle
degree are already explicit.  For even $i<e$ the
correspondence
\[
 \frac1N h_Z^{i/2}\times h_Z^{i/2}
\]
induces the inverse of
$L_Z^{e-i}:H^i(Z)\longrightarrow H^{2e-i}(Z)$;
for odd $i<e$ both spaces vanish.  The middle inverse
is the identity.  Thus $B(X)$ and $B(Y)$ hold.
The product stability of $B$
\cite[Proposition~2.12]{Kleiman1968}, or the cycle-basis
matrix units below, gives $B(T)$ and in particular
the algebraicity of $(L^2)^{-1}$ in the critical
degrees of \cite[Theorem~11.26]{TomeIIB}.

Write $j:W\hookrightarrow T$.  If $j^*x$ is algebraic
for $x\in H^{2d-2}(T)$, then
$L j_*j^*x=L^2x$ is algebraic; applying the algebraic
inverse proves $R_0(T,W)$.  For
$\gamma\in\operatorname{Alg}^{d+1}(T)$, set
$x=(L^2)^{-1}\gamma$ and $y=j^*x$.  Both are
algebraic and $Lj_*y=\gamma$, proving $G_{L,0}$.
The critical $A_0(T)$ was used here; the equivalence
(11.27) of \cite[Theorem~11.26]{TomeIIB} gives $G_0$ and
$A_0(W)$ as well.
This verifies the maps with the required extra $L$;
no unweighted lower-Gysin replacement is made.

Finally choose rational cycle bases for each
$\operatorname{Alg}^i(X)$ and the intersection-dual
bases in degree $d-i$.  Exterior products of these
classes give all rational matrix units on
$H^{2i}(X)$.  Every degree-zero correspondence
acts degreewise; Kunneth and Poincare duality make
this action faithful modulo homological equivalence.
It is therefore exactly the product of the stated
full matrix algebras.  Since all nonmiddle Betti
numbers in even degree are one, the displayed
description follows.
\end{proof}

\paragraph{Scope.}
S01--S03 show that the supersingular Fermat hypersurfaces are
not examples whose square sign is unknown: on that family they
verify explicitly the weighted form, \cite[Theorem~11.26]{TomeIIB},
of the proposition of \cite[cote~16, scan~050]{GrothCote16}, and
the sign and the correspondence ring of scan~049.  They do not
bear on the sign of a special axis in an abelian variety.

\paragraph{Framework.}
S01--S03 concern the paragraph on semisimple correspondences
in \cite[cote~16, scan~049]{GrothCote16} and the proposition
and final weighted diagram of scan~050.  Weak Lefschetz and
Gysin are the Weil-cohomology operations of
\cite[Exp.~VII, \S7]{SGA5}.  The finite power maps and the
explicit hyperplanes are morphisms of schemes over finite
extensions of $\mathbf F_p$, so the identities hold in every
Weil cohomology.  At the level of homological motives the
Fermat object is a direct sum of Tate objects with the
positive Lefschetz forms just computed; nothing is deduced
about its Chow motive modulo rational equivalence.

\section{Sharp complementary-cycle degrees and the refined detector constant}\label{sec:b60}

\begin{proposition}[W12: a sharp algebraic complementary-cycle estimate]\label{res:W12}
Let $A$ be an abelian variety of dimension $g\geq1$ over an
algebraically closed field of arbitrary characteristic, and let
$h=c_1(L)$ be an integral ample class. Put
\[
                   V=\frac{\int_Ah^g}{g!}=\chi(L)>0.
\]
If $Z,Z'$ are effective cycles of dimensions $r$ and $g-r$ with
nonnegative integer coefficients, then
\[
 0\leq\deg(Z\cdot Z')
   \leq\frac{\deg(h^rZ)\deg(h^{g-r}Z')}{r!(g-r)!V}.
 \tag{W12.1}
\]
The coefficient is sharp. Neither the standard conjectures nor a
characteristic-zero lift is an input.
\end{proposition}

\begin{proof}
By bilinearity it suffices to treat integral subvarieties. Their
product $T=Z\times Z'$ is an integral projective variety, which may
be singular. Set $e=\deg(Z\cdot Z')$. The translation-moving
argument in W01, with complementary dimensions $r,g-r$, gives
\[
 f_*[T]=e[A],\qquad f(z,z')=z-z',\qquad e\geq0.
\]
Inseparable generic degrees are included. Let $s(z,z')=z+z'$.
The degree of this map, interpreted as zero when it is not dominant,
is $\deg(Z\cdot[-1]_*Z')$. In a Weil cohomology of characteristic
different from the coefficient prime, $[-1]^*$ acts by $(-1)^i$
on $H^i(A)$, and therefore acts identically on every cycle class.
It follows that
\[
                         s_*[T]=e[A].
 \tag{W12.2}
\]
This is an equality of top-dimensional pushforward cycles, whose
coefficients have just been computed as intersection numbers; no
algebraic equivalence between $Z'$ and $[-1]_*Z'$ is asserted.

Write $h_1,h_2$ for the pullbacks to $T$ and put
$\alpha=f^*h$, $\beta=s^*h$. The two classes are nef and the
numerical parallelogram identity gives
\[
 \alpha+\beta=2(h_1+h_2),\qquad
 \int_T\alpha^g=\int_T\beta^g=e\int_Ah^g.
\]
The Khovanskii--Teissier inequality for two nef divisors gives
\[
 \left(\int_T(\alpha+\beta)^g\right)^{1/g}
       \geq\left(\int_T\alpha^g\right)^{1/g}
            +\left(\int_T\beta^g\right)^{1/g}.
 \tag{W12.3}
\]
It applies to integral possibly singular projective varieties in
arbitrary characteristic: see \cite[Corollary~1.6.3(iii) and
Remark~1.6.5]{LazarsfeldI}. Equivalently,
\cite[Corollary~6.3, formula~(20)]{Cutkosky2015} gives precisely this
statement for a complete integral variety over any field.
In particular no smoothness of $Z$ or $Z'$ is being assumed here.

Substitute the preceding equalities into (W12.3) and cancel
the factor $2$. Raising to the $g$-th power gives
\[
 e\int_Ah^g\leq\int_T(h_1+h_2)^g
       =\binom gr\deg(h^rZ)\deg(h^{g-r}Z').
\]
Using $\int_Ah^g=g!V$ proves (W12.1).

For sharpness, take a product of principally polarized abelian
varieties of dimensions $r$ and $g-r$, with its product principal
polarization, and take the two complementary factors as $Z,Z'$.
Then $e=1$, $V=1$, and their degrees are $r!$ and $(g-r)!$,
respectively. Equality holds. The cases $r=0$ or $r=g$ are given
by a point and the whole variety.
\end{proof}

\begin{theorem}[W13: refined Gram and division constants]\label{res:W13}
Retain all the data and hypotheses of W02--W03, including
the explicit integral polynomial $p$, the dual numerical-lattice
condition $\delta t\in\Lambda^\sharp$, and hypothesis (HSA). Define
\[
 \widehat B=\frac{\sqrt{R\kappa/2}}{n!\sqrt V},\qquad
 \varepsilon=
 \begin{cases}1,&s\text{ even},\\2,&s\text{ odd}.
 \end{cases}
 \tag{W13.1}
\]
For an integral detector $Y$ of degree $D$, its Gram entry obeys
\[
                  0<d=Q(y_1,y_1)\leq\widehat B^2D^2.
 \tag{W13.2}
\]
The exact Gram matrix remains
$d\left(\begin{smallmatrix}1&s/2\\s/2&q^2\end{smallmatrix}\right)$.
For every nonzero rational Weil class $t$ under the stated lattice
condition, with $T_0=Q(t,t)$, the detector complexity satisfies
\[
 \delta_W\leq c_t\leq
 \delta\varepsilon\max\left\{
          \frac H4\widehat B^2,
          \frac{q\kappa}{2}\widehat B\sqrt{HT_0}\right\}
                                        \delta_W^2.
 \tag{W13.3}
\]
The corresponding quartic bound is
\[
 c_t\leq\delta\max\left\{
          \frac H4\widehat B^4,
          \frac{q\kappa}{2}\widehat B^3\sqrt{HT_0}\right\}
                                        \delta_W^4.
 \tag{W13.4}
\]
Both bounds remain valid with the variety-independent constant
$\widehat B_0=\sqrt{R\kappa/2}/n!$ in place of $\widehat B$.
\end{theorem}

\begin{proof}
The middle $K$-weight is $a^n\bar a^n=q$, so $g(q)=0$ and hence
$p(q)=0$. Use the actual effective cycle representatives
\[
 Y^+=\sum_{c_j>0}c_j[a^j]^*Y,\qquad
 Y^-=\sum_{c_j<0}(-c_j)[a^j]^*Y.
\]
They have difference representing $y_1$. The degree formula from
W02 and $p(q)=0$ imply the exact identities
\[
       D(Y^+)=D(Y^-)=\frac{\kappa D}{2}.
 \tag{W13.5}
\]
Thus $\kappa$ is even, and $[a]^*Y^\pm$ represent $y_2$ with
each part of degree $q\kappa D/2$. These are explicit signed
representatives; cancellation of common components is unnecessary.

The self-adjoint projector identity from W02 is
$p(T)^\dagger p(T)=Rp(T)$. Consequently
\[
 d=R\left|\deg\bigl(Y\cdot(Y^+-Y^-)\bigr)\right|.
\]
By W12 with $g=2n,r=n$, the two numbers
$I_\pm=\deg(Y\cdot Y^\pm)$ are nonnegative and satisfy
\[
              I_\pm\leq\frac{\kappa D^2}{2(n!)^2V}.
\]
Use $|I_+-I_-|\leq\max(I_+,I_-)$, rather than adding the two
upper bounds. This proves (W13.2). All intersection estimates
in this paragraph hold without (HSA), which is used only for the
positive Gram form and the subsequent Cauchy--Schwarz inequality.

Choose $D=\delta_W$ and put $b_i=Q(\delta t,y_i)\in\mathbf Z$.
Exact inversion of the Gram matrix gives
\[
 \frac{\delta\varepsilon Hd}{4}\,t
   =\varepsilon\left(q^2b_1-\frac{s}{2}b_2\right)y_1
        +\varepsilon\left(b_2-\frac{s}{2}b_1\right)y_2.
 \tag{W13.6}
\]
Every displayed coefficient, including the multiplier on the left,
is an integer. If $s$ is even then $4\mid H$. If $s$ is odd,
integrality of the Gram entry $sd/2$ forces $2\mid d$, and
$\varepsilon=2$ makes both the multiplier and coefficients integral.
The multiplier is positive.

Writing $t=t_1y_1+t_2y_2$, positive definiteness gives
\[
 |t_1|\leq\frac{2q\sqrt{T_0}}{\sqrt{dH}},\qquad
 |t_2|\leq\frac{2\sqrt{T_0}}{\sqrt{dH}}.
\]
The two integer coefficients in (W13.6) therefore have
absolute values at most
$\delta\varepsilon q\sqrt{HT_0d}/2$ and
$\delta\varepsilon\sqrt{HT_0d}/2$, respectively. With the exact
part-degrees (W13.5), each positive or negative part of their
cycle combination has degree at most
\[
 \frac{\delta\varepsilon q\kappa}{2}
            D\sqrt{HT_0d}
    \leq\frac{\delta\varepsilon q\kappa}{2}
            \widehat B\sqrt{HT_0}\,D^2.
\]
The multiplier is at most
$\delta\varepsilon H\widehat B^2D^2/4$. These give the upper
bound in (W13.3). The lower bound is exactly the integral
component argument of W03.

For (W13.4), use the integer multiplier
$N=\delta\det G=\delta d^2H/4$. The two adjugate coefficients
are $Nt_1,Nt_2$ and are integers by the integral Gram matrix.
Their absolute values are at most
$\delta qd^{3/2}\sqrt{HT_0}/2$ and
$\delta d^{3/2}\sqrt{HT_0}/2$. The degree of either signed part
is consequently at most
\[
        \frac{\delta q\kappa}{2}D d^{3/2}\sqrt{HT_0}
       \leq\frac{\delta q\kappa}{2}
                         \widehat B^3\sqrt{HT_0}D^4,
\]
whereas $N\leq\delta H\widehat B^4D^4/4$.
Finally $V\geq1$ proves the uniform-constant assertion.
\end{proof}

\paragraph{Relation to W01--W03.}
W12 sharpens the elementary estimate W01, and W13 uses in addition
the vanishing of the middle weight $p(q)$ and the parity of the
integral Gram matrix.  The projector, the detector degree, the
denominator convention and the meaning of $c_t$ for classes are
unchanged.  The strongest constant obtained here for
$\sqrt{Q(y_1,y_1)}$ is $\widehat B D$; it is not claimed to equal
the constant that Wirtinger's inequality gives over the complex
numbers.

The nef inequalities used are \cite[Theorem~1.6.1,
Corollary~1.6.3 and Remark~1.6.5]{LazarsfeldI} and
\cite[Theorem~6.1, Corollary~6.3 and~(20)]{Cutkosky2015}.

\section{The limits of the lifting approach}\label{sec:b61}
\label{sec:final-research-limits}
This section records where the approach of A31u and A31v stops.
It contains no further ramification theorem.

\paragraph{Locally exact corrections.}
An integral supported one-form that is genuinely rationally exact has
special reduction in a higher Cartier boundary. The calculation writes
its primitive with a bounded power of $p$ in the denominator, decomposes
coefficients over $W(k)$ in a ramified DVR power basis, and applies
Illusie's higher-boundary criterion \cite[Lemma~2.4.3]{IllusieAst63}. At a fixed finite pole bound, sufficiently many Cartier
operations annihilate every supported normal weight. Together with
A31u this permits ordinary boundary corrections inside the higher-boundary
submodule. It says nothing comparable about an arbitrary ambient
ordinary cohomology class.

At characteristic-$p$ Artin precision $n\leq e$, top supported coherent
cohomology can lift a prescribed ordinary ambient image without first
lifting a global ambient supported section. Finite Serre duality and
Krull intersection give the required special-fibre surjectivity; the
vanishing of $H^5_S$ permits induction in precision. This route has no
retained pole bound compatible with A31n on the fixed axis, and does
not handle arbitrary mixed-characteristic precision.

\paragraph{Quantitative conormal attempt.}
The power-pullback construction in A31p has a linear ampleness margin.
Keeping its Frobenius-pullback cokernel fixed and varying the six-generator
surjection puts the remaining kernel in a bounded family. A finite
Cartier calculation can be organized from the bottom through
$B^1,Z^1,B^2,Z^2,B^3,Z^3$, using cokernel and extension bounds.
An earlier proposed regularity bound for a kernel from its two right-hand
terms was rejected. Even the proposed uniform stabilization of the Ext
system would not establish the required closed-period saturation or
the bounded global representatives. Full canonical restriction to a
fixed-order neighbourhood is not a uniform substitute: its global
section count grows in order $t^6$, whereas the fixed-order jet count
on the fixed surface has order $t^2$. This comparison does not determine
the rank of the primitive closed-period image.

\paragraph{The constrained test that remains unproved.}
Top Cartier gives the distinguished triangle
\[
 Z_B^3[-3]\longrightarrow F_*\Omega_B^{\geq3}
       \longrightarrow\Omega_{B^{(1)}}^4[-4].
\]
The preceding hypercohomology term of the last complex is zero.
Thus $H^1(Z_B^3)$ injects into
$\mathbb H^4(\Omega_B^{\geq3})$ and is the kernel of its top Cartier
map. Under the degeneration hypotheses of \cite[\S15.7.6]{TomeIIB}, this is the annihilator
inside $F^3H^4_{\mathrm{dR}}(B)$ of the ordinary closed-function
periods. Cartier wedge duality identifies the coefficient bundle
$E^*\otimes\omega$ in A31v with $Z_B^3$. A possible direct replacement
for full closed-period saturation would therefore prove surjectivity of
\[
 H^1(Z_B^3)_{\mathrm{primitive}}
       \longrightarrow H^1(\widehat B_S,\widehat Z_B^3).
\]
\emph{This surjectivity is not proved.} Lifting a finite closed jet to
a global $F^3$ class can leave a nonzero conjugate-top canonical section.
The mixed-characteristic ambient correction also remains unproved.
Neither finite-dimensionality nor the bounded regularity route supplies
these two missing steps.

These limits concern approach~(a) to Question~\ref{q:axis}.  They make
no further assertion about \cite[cote~16, scans~049--050]{GrothCote16}.

\section{Open questions}\label{sec:b62}\label{s:last}
Question~\ref{q:axis} is open for a general special axis, and no
algebraic class of the wrong sign is known.  Whether the primitive
axis classes lift, as approach~(a) asks, remains open in general
(Section~\ref{sec:final-research-limits}); the residual ranks two
and three are treated in
Section~\ref{sec:c44-a17} but not settled.  The supersingular Fermat
hypersurfaces of S01--S03 are not examples for which the Hodge
standard conjecture for $X\times X$ is unknown; a smooth projective
variety $X$ for which it is open would be a better test case.

\section{Authorship, checks and programs}\label{sec:authorship}
The mathematics and the text of Sections~\ref{s:1}--\ref{s:last} were
produced by GPT-6 Astra (OpenAI), ChatGPT Pro mode, in a research run of
21 and 22 November 2026 on the questions of Grothendieck's cotes~44
and~16; the run continued two earlier runs of the same model on the same
programme. The run's coordinating agent and three agents working under it
read the proofs. For the results of this paper the run's records list
278 readings of whole proofs, or of the changed parts of proofs after an
amendment, 23 computations, and 12 checks of results when they were used
again later in the run; none records a fault left unresolved. All these
readings are by the model that wrote the proofs. The results of the run
that Tome~II.B proves are not repeated here; they are cited there.

Claude Opus~5.5 (Anthropic) at effort max chose the parts of the run's
manuscript that Tome~II.B does not contain; wrote the title, the
abstract, Sections~\ref{sec:intro}, \ref{sec:setup} and~\ref{sec:authorship},
and the table of named results; replaced the run's references to its
own records and to texts that are not public by the mathematics they
stood for or by citations of Tome~II.B; and turned the references to
the literature into citations of the bibliography. Statements that the
run made conditional on the preprint \cite{OpenAI032} now name
hypothesis~(HSA) or~(TA) instead. The hypothesis of A42b now states the
very ampleness and the genuine Lefschetz condition that its proof uses,
and in S03 a condition the run took from an earlier text is replaced by
the Lefschetz standard conjecture for $X$ and $Y$, which its proof
establishes. No other statement or proof was changed. Claude Opus~5.5
read the run's whole manuscript and every change, checked every
bibliographic entry, and checked against the sources the locators in
Milne's notes \cite{MilneAV,MilneAVs2022}, in \cite{OpenAI032} and in
Tome~II.B; the other locators are those of the run, which read the
sources it cites.

The finite computations in the text were checked by thirteen programs
written by the run, in Python with SymPy: \texttt{verify\_prime\_graphs.py}
(the graph divisors of A14b), \texttt{verify\_s3\_moments.py} (characters,
multiplicities and moments for A20 and A21), \texttt{verify\_d5\_data.py}
(the dihedral algebra and moments of A25), \texttt{verify\_c3\_moments.py}
and \texttt{c3\_parity\_check.py} (A35), \texttt{verify\_c3\_twisted.py}
(A38), \texttt{check\_c4\_axis.py} (A40), \texttt{verify\_dyadic\_hasse.py}
(the Hilbert-symbol normalizations of A41),
\texttt{verify\_c3\_characteristic\_two.py} (A42),
\texttt{check\_fermat7\_char2.py} and \texttt{check\_fermat7\_extended.py}
(the characters, Jacobi sums and the count $1860+360=2220$ of F11--F14),
\texttt{verify\_gram.py} (W02, W03 and S03) and
\texttt{verify\_refined\_clearing.py} (W13). They check finite algebra
and arithmetic only; the geometric and monodromy arguments are proved in
the text. Claude Opus~5.5 reran all thirteen on 16 December 2026 with
Python~3.13.1 and SymPy~1.13.3; each reproduced the output the run had
saved, exactly. The programs are in the repository
\url{https://github.com/KokunoYumeto/algebraic-cycles-and-motives-workbench}.

No human has checked this work. This text is dedicated to the public
domain under CC0~1.0.


\begin{thebibliography}{99}

\bibitem{AnconaMarmora2025} G.~Ancona and A.~Marmora, \emph{The Hilbert
symbol in the Hodge standard conjecture}, Comment. Math. Helv.
\textbf{100} (2025), 619--662. \url{https://doi.org/10.4171/CMH/591}.

\bibitem{Ancona2021} G.~Ancona, \emph{Standard conjectures for abelian
fourfolds}, Invent. Math. \textbf{223} (2021), 149--212.
\url{https://doi.org/10.1007/s00222-020-00990-7}.

\bibitem{AMMN2022} B.~Antieau, A.~Mathew, M.~Morrow and T.~Nikolaus,
\emph{On the Beilinson fiber square}, Duke Math. J. \textbf{171} (2022),
3707--3806. \url{https://doi.org/10.1215/00127094-2022-0037}.

\bibitem{SGA4} M.~Artin, A.~Grothendieck and J.-L.~Verdier,
\emph{Th\'eorie des topos et cohomologie \'etale des sch\'emas (SGA~4),
Tome~3}, Lecture Notes in Math.~305, Springer, 1973.
\url{https://doi.org/10.1007/BFb0070714}.

\bibitem{Barton1971} C.~M.~Barton, \emph{Tensor products of ample vector
bundles in characteristic~$p$}, Amer. J. Math. \textbf{93} (1971),
429--438. \url{https://doi.org/10.2307/2373385}.

\bibitem{BerthelotCristalline} P.~Berthelot, \emph{Cohomologie
cristalline des sch\'emas de caract\'eristique $p>0$}, Lecture Notes in
Math.~407, Springer, 1974. \url{https://doi.org/10.1007/BFb0068636}.

\bibitem{Berthelot1986} P.~Berthelot, \emph{G\'eom\'etrie rigide et
cohomologie des vari\'et\'es alg\'ebriques de caract\'eristique~$p$},
M\'em. Soc. Math. France (N.S.) \textbf{23} (1986), 7--32.
\url{https://doi.org/10.24033/msmf.326}.

\bibitem{Berthelot1997} P.~Berthelot, \emph{Finitude et puret\'e
cohomologique en cohomologie rigide}, with an appendix in English by
A.~J.~de~Jong, Invent. Math. \textbf{128} (1997), 329--377.
\url{https://doi.org/10.1007/s002220050143}.

\bibitem{BerthelotOgusNotes} P.~Berthelot and A.~Ogus, \emph{Notes on
Crystalline Cohomology}, Mathematical Notes~21, Princeton University
Press, 1978.

\bibitem{BerthelotOgusFIsoc} P.~Berthelot and A.~Ogus,
\emph{$F$-isocrystals and de~Rham cohomology.~I}, Invent. Math.
\textbf{72} (1983), 159--199. \url{https://doi.org/10.1007/BF01389319}.

\bibitem{Chin2004} C.~Chin, \emph{Independence of $\ell$ of monodromy
groups}, J. Amer. Math. Soc. \textbf{17} (2004), 723--747.
\url{https://doi.org/10.1090/S0894-0347-04-00456-4}.

\bibitem{ConradLuminy} B.~Conrad, \emph{Reductive group schemes}, in:
Autour des sch\'emas en groupes, Vol.~I, Panoramas et Synth\`eses~42--43,
Soc. Math. France, 2014, 93--444.
\url{https://math.stanford.edu/~conrad/papers/luminysga3smf.pdf}.

\bibitem{Cutkosky2015} S.~D.~Cutkosky, \emph{Teissier's problem on
inequalities of nef divisors}, J. Algebra Appl. \textbf{14} (2015),
1540002. \url{https://doi.org/10.1142/S0219498815400022};
\url{https://arxiv.org/abs/1304.1218}.

\bibitem{DeligneWeilI} P.~Deligne, \emph{La conjecture de Weil.~I},
Publ. Math. IH\'ES \textbf{43} (1974), 273--307.
\url{https://doi.org/10.1007/BF02684373}.

\bibitem{DeligneWeilII} P.~Deligne, \emph{La conjecture de Weil.~II},
Publ. Math. IH\'ES \textbf{52} (1980), 137--252.
\url{https://doi.org/10.1007/BF02684780}.

\bibitem{DeligneHodgeCycles} P.~Deligne (notes by J.~S.~Milne),
\emph{Hodge cycles on abelian varieties}, in: Hodge Cycles, Motives, and
Shimura Varieties, Lecture Notes in Math.~900, Springer, 1982, 9--100.
\url{https://doi.org/10.1007/978-3-540-38955-2_3}.

\bibitem{DeligneIllusie1987} P.~Deligne and L.~Illusie,
\emph{Rel\`evements modulo $p^2$ et d\'ecomposition du complexe de
de~Rham}, Invent. Math. \textbf{89} (1987), 247--270.
\url{https://doi.org/10.1007/BF01389078}.

\bibitem{SGA7II} P.~Deligne and N.~Katz, \emph{Groupes de monodromie en
g\'eom\'etrie alg\'ebrique (SGA~7~II)}, Lecture Notes in Math.~340,
Springer, 1973. \url{https://doi.org/10.1007/BFb0060505}.

\bibitem{DeligneLusztig1976} P.~Deligne and G.~Lusztig,
\emph{Representations of reductive groups over finite fields}, Ann. of
Math. (2) \textbf{103} (1976), 103--161.
\url{https://doi.org/10.2307/1971021}.

\bibitem{Efimov2025} A.~I.~Efimov, \emph{Localizing invariants of
inverse limits}, preprint, 2025. \url{https://arxiv.org/abs/2502.04123v2}.

\bibitem{EmertonCM} M.~Emerton, \emph{A $p$-adic variational Hodge
conjecture and modular forms with complex multiplication}, preprint.
\url{https://www.math.uchicago.edu/~emerton/pdffiles/cm.pdf}.

\bibitem{Entin2021} A.~Entin, \emph{Monodromy of hyperplane sections of
curves and decomposition statistics over finite fields}, Int. Math. Res.
Not. IMRN \textbf{2021}, 10409--10441.
\url{https://doi.org/10.1093/imrn/rnz120}.

\bibitem{EsnaultViehweg1992} H.~Esnault and E.~Viehweg, \emph{Lectures
on Vanishing Theorems}, DMV Seminar~20, Birkh\"auser, 1992.
\url{https://doi.org/10.1007/978-3-0348-8600-0}.

\bibitem{Fulton} W.~Fulton, \emph{Intersection Theory}, second edition,
Springer, 1998. \url{https://doi.org/10.1007/978-1-4612-1700-8}.

\bibitem{Gros1985} M.~Gros, \emph{Classes de Chern et classes de cycles
en cohomologie de Hodge--Witt logarithmique}, M\'em. Soc. Math. France
(N.S.) \textbf{21} (1985), 1--87. \url{https://doi.org/10.24033/msmf.322}.

\bibitem{Gross1986} B.~H.~Gross, \emph{On canonical and quasi-canonical
liftings}, Invent. Math. \textbf{84} (1986), 321--326.
\url{https://doi.org/10.1007/BF01388810}.

\bibitem{GrothCote16} A.~Grothendieck, \emph{Notes manuscrites,
cote~16}, Archives Grothendieck, Universit\'e de Montpellier.
\url{https://grothendieck.umontpellier.fr/16.pdf}.

\bibitem{GrothCote44} A.~Grothendieck, \emph{Programme de travail,
cote~44}, Archives Grothendieck, Universit\'e de Montpellier.
\url{https://grothendieck.umontpellier.fr/44.pdf}.

\bibitem{SGA1} A.~Grothendieck, \emph{Rev\^etements \'etales et groupe
fondamental (SGA~1)}, Lecture Notes in Math.~224, Springer, 1971.
\url{https://doi.org/10.1007/BFb0058656}. Revised edition: Documents
Math\'ematiques~3, Soc. Math. France, 2003;
\url{https://arxiv.org/abs/math/0206203}.

\bibitem{SGA7I} A.~Grothendieck, with M.~Raynaud and D.~S.~Rim,
\emph{Groupes de monodromie en g\'eom\'etrie alg\'ebrique (SGA~7~I)},
Lecture Notes in Math.~288, Springer, 1972.
\url{https://doi.org/10.1007/BFb0068688}.

\bibitem{SGA5} A.~Grothendieck et al., \emph{Cohomologie $\ell$-adique et
fonctions~$L$ (SGA~5)}, ed. L.~Illusie, Lecture Notes in Math.~589,
Springer, 1977. \url{https://doi.org/10.1007/BFb0096802}.

\bibitem{Guletskii2018} V.~Guletski\u{\i}, \emph{Chow motives of abelian
type over a base}, Eur. J. Math. \textbf{4} (2018), 1065--1086.
\url{https://doi.org/10.1007/s40879-018-0270-9}.

\bibitem{HowardPappas2017} B.~Howard and G.~Pappas,
\emph{Rapoport--Zink spaces for spinor groups}, Compos. Math.
\textbf{153} (2017), 1050--1118.
\url{https://doi.org/10.1112/S0010437X17007011}.

\bibitem{HuWitt2026} X.~Hu, \emph{On the algebraic $K$-theory of smooth schemes over
truncated Witt vectors}, preprint, version~2, 2026.
\url{https://arxiv.org/abs/2507.12458v2}.

\bibitem{IllusieAst63} L.~Illusie, \emph{Complexe de de~Rham--Witt},
in: Journ\'ees de G\'eom\'etrie Alg\'ebrique de Rennes (1978), Vol.~I,
Ast\'erisque \textbf{63} (1979), 83--112.
\url{https://www.numdam.org/item/AST_1979__63__83_0/}.

\bibitem{IrelandRosen} K.~Ireland and M.~Rosen, \emph{A Classical
Introduction to Modern Number Theory}, second edition, Graduate Texts in
Math.~84, Springer, 1990. \url{https://doi.org/10.1007/978-1-4757-2103-4}.

\bibitem{Jantzen2003} J.~C.~Jantzen, \emph{Representations of Algebraic
Groups}, second edition, Math. Surveys Monogr.~107, Amer. Math. Soc.,
2003.

\bibitem{Kahn2009} B.~Kahn, \emph{Zeta functions and motives}, Pure
Appl. Math. Q. \textbf{5} (2009), 507--570.
\url{https://doi.org/10.4310/PAMQ.2009.v5.n1.a16}.

\bibitem{KahnChowLefschetz} B.~Kahn, \emph{Chow--Lefschetz motives}, Indag. Math.
(N.S.) \textbf{37} (2026), 5--24. \url{https://doi.org/10.1016/j.indag.2024.04.007}.

\bibitem{KatzLAMMLF} N.~M.~Katz, \emph{Larsen's alternative, moments,
and the monodromy of Lefschetz pencils}, in: Contributions to
Automorphic Forms, Geometry, and Number Theory, Johns Hopkins University
Press, 2004, 521--560.

\bibitem{KatzMessing1974} N.~M.~Katz and W.~Messing, \emph{Some
consequences of the Riemann hypothesis for varieties over finite
fields}, Invent. Math. \textbf{23} (1974), 73--77.
\url{https://doi.org/10.1007/BF01405203}.

\bibitem{Kleiman1968} S.~L.~Kleiman, \emph{Algebraic cycles and the Weil
conjectures}, in: Dix expos\'es sur la cohomologie des sch\'emas,
North-Holland, 1968, 359--386.

\bibitem{Kottwitz1985} R.~E.~Kottwitz, \emph{Isocrystals with additional
structure}, Compositio Math. \textbf{56} (1985), 201--220.
\url{https://www.numdam.org/item/CM_1985__56_2_201_0/}.

\bibitem{Kottwitz1997} R.~E.~Kottwitz, \emph{Isocrystals with additional
structure.~II}, Compositio Math. \textbf{109} (1997), 255--339.
\url{https://doi.org/10.1023/A:1000102604688}.

\bibitem{Kunnemann1993} K.~K\"unnemann, \emph{A Lefschetz decomposition
for Chow motives of abelian schemes}, Invent. Math. \textbf{113} (1993),
85--102. \url{https://doi.org/10.1007/BF01244303}.

\bibitem{Kunnemann1994} K.~K\"unnemann, \emph{Arakelov Chow groups of
abelian schemes, arithmetic Fourier transform, and analogues of the
standard conjectures of Lefschetz type}, Math. Ann. \textbf{300} (1994),
365--392. \url{https://doi.org/10.1007/BF01450492}.

\bibitem{LagaShnidman} J.~Laga and A.~Shnidman, \emph{Ceresa cycles of bielliptic
Picard curves}, J. Reine Angew. Math. (2025).
\url{https://doi.org/10.1515/crelle-2024-0102}; \url{https://arxiv.org/abs/2312.12965v2}.

\bibitem{LazarsfeldI} R.~Lazarsfeld, \emph{Positivity in Algebraic
Geometry~I}, Ergeb. Math. Grenzgeb. (3)~48, Springer, 2004.
\url{https://doi.org/10.1007/978-3-642-18808-4}.

\bibitem{LazarsfeldII} R.~Lazarsfeld, \emph{Positivity in Algebraic
Geometry~II}, Ergeb. Math. Grenzgeb. (3)~49, Springer, 2004.
\url{https://doi.org/10.1007/978-3-642-18810-7}.

\bibitem{LieblichOlsson2015} M.~Lieblich and M.~Olsson,
\emph{Fourier--Mukai partners of K3 surfaces in positive
characteristic}, Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{48} (2015),
1001--1033. \url{https://doi.org/10.24033/asens.2264}.

\bibitem{MilneAVs2022} J.~S.~Milne, \emph{Abelian varieties}, in:
Arithmetic Geometry (Storrs, 1984), G.~Cornell and J.~H.~Silverman
(eds.), Springer, 1986, 103--150; corrected version of 2 January 2022,
with the original numbering.
\url{https://www.jmilne.org/math/xnotes/AVs.pdf}.

\bibitem{MilneAV} J.~S.~Milne, \emph{Abelian Varieties}, course notes,
version~2.00, 2008. \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}.

\bibitem{MilneAG} J.~S.~Milne, \emph{Algebraic Groups: The Theory of
Group Schemes of Finite Type over a Field}, Cambridge Stud. Adv.
Math.~170, Cambridge University Press, 2017.
\url{https://doi.org/10.1017/9781316711736}.

\bibitem{MilneANT} J.~S.~Milne, \emph{Algebraic Number Theory}, course
notes, version~3.08, 2020. \url{https://www.jmilne.org/math/CourseNotes/ANT.pdf}.

\bibitem{MilneCFT} J.~S.~Milne, \emph{Class Field Theory}, course notes,
version~4.03, 2020. \url{https://www.jmilne.org/math/CourseNotes/CFT.pdf}.

\bibitem{MilneMotivesFF} J.~S.~Milne, \emph{Motives over finite
fields}, in: Motives, Proc. Sympos. Pure Math.~55, Part~1, Amer. Math.
Soc., 1994, 401--459. \url{https://www.jmilne.org/math/articles/1994aP.pdf}.

\bibitem{MilnePolarizations2002} J.~S.~Milne, \emph{Polarizations and
Grothendieck's standard conjectures}, Ann. of Math. (2) \textbf{155}
(2002), 599--610. \url{https://doi.org/10.2307/3062126}.

\bibitem{MilneTateStandard2019} J.~S.~Milne, \emph{On the Tate and
standard conjectures over finite fields}, version~1.1, 2019.
\url{https://arxiv.org/abs/1907.04143}.

\bibitem{MilneReport2026} J.~S.~Milne, \emph{On the Hodge, Tate, and
standard conjectures for abelian varieties}, Hexagon, 2026,
hexagon:2611.00244v3. \url{https://hexagonmath.org/2611.00244}.

\bibitem{Ogus2001} A.~Ogus, \emph{Frobenius and the Hodge spectral
sequence}, Adv. Math. \textbf{162} (2001), 141--172.
\url{https://doi.org/10.1006/aima.2001.1975}.

\bibitem{OpenAI032} OpenAI, \emph{The rational Hodge conjecture for CM
abelian varieties}, preprint, 6 October 2026.
\url{https://github.com/openai/math/blob/main/preprints/The-rational-Hodge-conjecture-for-CM-abelian-varieties-October-6-2026/paper.pdf}.

\bibitem{Petrequin2003} D.~Petrequin, \emph{Classes de Chern et classes
de cycles en cohomologie rigide}, Bull. Soc. Math. France \textbf{131}
(2003), 59--121. \url{https://doi.org/10.24033/bsmf.2437}.

\bibitem{Ran1980} Z.~Ran, \emph{Cycles on Fermat hypersurfaces},
Compositio Math. \textbf{42} (1980), 121--142.
\url{https://www.numdam.org/item/CM_1980__42_1_121_0/}.

\bibitem{RapoportRichartz1996} M.~Rapoport and M.~Richartz, \emph{On the
classification and specialization of $F$-isocrystals with additional
structure}, Compositio Math. \textbf{103} (1996), 153--181.
\url{https://www.numdam.org/item/CM_1996__103_2_153_0/}.

\bibitem{RicheNotes} S.~Riche, \emph{Lectures on modular representation
theory of reductive algebraic groups}, lecture notes.
\url{https://riche.perso.math.cnrs.fr/curso-riche-total.pdf}.

\bibitem{Shimada2001} I.~Shimada, \emph{Lattices of algebraic cycles on
Fermat varieties in positive characteristics}, Proc. London Math. Soc.
(3) \textbf{82} (2001), 131--172.
\url{https://doi.org/10.1112/S0024611500012673}.

\bibitem{ShiodaKatsura1979} T.~Shioda and T.~Katsura, \emph{On Fermat
varieties}, Tohoku Math. J. (2) \textbf{31} (1979), 97--115.
\url{https://doi.org/10.2748/tmj/1178229881}.

\bibitem{Stacks} The Stacks project authors, \emph{The Stacks project}.
\url{https://stacks.math.columbia.edu}.

\bibitem{Tang2024} L.~Tang, \emph{Syntomic cycle classes and prismatic
Poincar\'e duality}, Compos. Math. \textbf{160} (2024), 2322--2365.
\url{https://doi.org/10.1112/S0010437X24007334}.

\bibitem{Tate1966} J.~Tate, \emph{Endomorphisms of abelian varieties over
finite fields}, Invent. Math. \textbf{2} (1966), 134--144.
\url{https://doi.org/10.1007/BF01404549}.

\bibitem{TomeIIB} GPT-6 Astra (OpenAI), Claude Opus~5.5 and Claude
Fable~5.2 (Anthropic), \emph{The algebraic geometry of Alexander
Grothendieck and its development. Book~II, Tome~B: The Climb to the
Motives}, Hexagon, 2026, hexagon:2612.02985v1. \url{https://hexagonmath.org/2612.02985}.

\bibitem{vanderGeerKatsura2003} G.~van~der~Geer and T.~Katsura, \emph{On
the height of Calabi--Yau varieties in positive characteristic}, Doc.
Math. \textbf{8} (2003), 97--113. \url{https://doi.org/10.4171/dm/140}.

\bibitem{Vial2013} C.~Vial, \emph{Algebraic cycles and fibrations}, Doc.
Math. \textbf{18} (2013), 1521--1553. \url{https://doi.org/10.4171/dm/435}.

\bibitem{Voight2021} J.~Voight, \emph{Quaternion Algebras}, Graduate
Texts in Math.~288, Springer, 2021.
\url{https://doi.org/10.1007/978-3-030-56694-4}.

\end{thebibliography}
\end{document}